\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{array,longtable}
\usepackage{graphicx}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Same capital, different saving: believed to 0.003\%, proved to 0.1\%},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newcommand{\prog}[1]{\expandafter\nolinkurl\expandafter{\detokenize{#1}}}  
\newcommand{\E}{\mathbb E}

\newcommand{\pos}[1]{\left[#1\right]_{+}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ppm}{\ensuremath{\,\mathrm{ppm}}}

\allowdisplaybreaks[2]

\makeatletter   
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\newcommand{\believed}{0.003\%}            
\newcommand{\believedppm}{30}              
\newcommand{\floorfit}{3.480}              
\newcommand{\floorbarrier}{3.879}          
\newcommand{\Kmin}{36.23}                  
\newcommand{\Kmax}{50.30}
\newcommand{\ceilfitone}{2{,}043}          
\newcommand{\ceiladjone}{1{,}557}          
\newcommand{\ceilfit}{1{,}424}             
\newcommand{\ceilfitpct}{0.15\%}           
\newcommand{\ceiladjtwo}{1{,}144}          
\newcommand{\ceiladj}{995}                 
\newcommand{\ceiladjexact}{0.0995\%}
\newcommand{\headline}{0.1\%}              
\newcommand{\missfit}{744}                 
\newcommand{\missfitpct}{0.074\%}           

\title{Same capital, different saving:\\ believed to 0.003\%, proved to 0.1\%\\[0.6ex]
\large What can actually be proved about approximate aggregation\\ in the Krusell--Smith economy}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the
author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.0, 21 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check \url{https://github.com/tatashbar/same-capital-different-saving-krusell-smith}.}}

\begin{document}
\maketitle

\providecommand{\rmse}{\operatorname{RMSE}}

\begin{abstract}
\noindent Krusell and Smith (1998) found that in their benchmark economy with uninsured job risk, next quarter's
capital can be forecast from current capital and the regime alone: for their fitted rule they report an
in-sample accuracy of about \believed, from simulations of a computed approximate solution. That is a measurement,
not a theorem. We ask what can be proved for every strictly stationary sequential equilibrium of the benchmark, a
class, shown to be nonempty, whose public state may include the wealth distribution and the contingent tree of
future capital. Capital stays in $(\Kmin,\Kmax]$. No log-linear rule with slopes near those reported in the
literature is exact, whatever its intercepts. A reference log-linear rule has long-run root mean square log error,
bias included, above \floorfit\ppm{} (aggregate tests alone cannot lift this floor above \floorbarrier\ppm) and at
most \ceilfit\ppm{} (\ceilfitpct). An explicit adjusted rule that uses only capital and the regime has error at
most \ceiladj\ppm{} (\ceiladjexact); no floor is proved for it. With positive
probability the reference rule misses next capital by more than \missfit\ppm{} in a single quarter. Most proofs are
computer-assisted. Not proved: uniqueness, and an equilibrium that depends on the regime and the wealth
distribution alone. The results have not yet been peer reviewed.
\end{abstract}

economy, incomplete markets, uninsured job risk, forecast error, sequential equilibrium, computer-assisted proof.

\section{Introduction}\label{M:sec-intro}

\paragraph{A finding that shaped a field.}
In the economy of Krusell and Smith (1998), a continuum of households face uninsured unemployment risk, cannot
borrow, and save in capital, while aggregate productivity switches between a good and a bad regime. The
distribution of wealth is in principle part of the state: to forecast prices, a household must forecast next
quarter's capital, and next quarter's capital is the sum of the saving of all households. Krusell and Smith let
households forecast next capital from current capital and the regime alone, with a log-linear rule for each regime
fitted to simulated data. They found their fitted rule almost exact. They report an R-squared of .999998 and a
standard deviation of the regression error of 0.0028\% in good times and 0.0036\% in bad times (Krusell and Smith,
1998, p.~877); we write \believed, or \believedppm\ppm, for this order of magnitude. They called the property
approximate aggregation.

The finding matters beyond the model. It suggests that the heterogeneity of households, although large, matters
little for the dynamics of aggregates. It also made a practical method possible: guess a rule that uses a few
moments of the distribution, solve the household problem, simulate, refit, and stop when the rule no longer
changes. Much later work on heterogeneous households and business cycles builds on this method, or on the belief
that a forecast from capital alone is nearly exact.

\paragraph{What the figure is, and what it is not.}
The figure of about \believed{} is a measured in-sample accuracy. It is the error of a regression on data simulated
from a computed approximate solution, in which households already use the rule. It is not a theorem about an
equilibrium of the economy. Two gaps separate it from one. First, an approximate solution is not an equilibrium,
and the accuracy of a rule inside it need not be its accuracy in an equilibrium. Second, nothing known about the
benchmark excludes other equilibria. Uniqueness is not established for the benchmark, nor is existence of an
equilibrium whose state is the regime and the wealth distribution alone (Section~\ref{M:sec-lit}). A statement about ``the'' equilibrium
therefore needs a class of equilibria and a bound that holds for each of them.

\paragraph{The question.}
This paper asks what can be \emph{proved}, for every equilibrium of a stated class, about forecasts of next capital
that use only current capital and the regime. The error measure is the long-run root mean square of the log
forecast error, bias included, in parts per million (ppm) of log capital. The class is wide: strictly stationary
sequential equilibria, in which the public state may include the whole population and the whole contingent tree of
future capital, and productivity is the only new aggregate shock. We prove that such equilibria exist.

\paragraph{The answer in one table.}
Table~\ref{M:tab-results} lists the results. Two rules appear. The \emph{reference rule} is a log-linear rule of
the kind fitted in the literature, with slopes .965 and .963; its coefficients were chosen for this work as a
representative rule of that kind, and no simulated accuracy is claimed for it. The \emph{explicit adjusted rule}
is a rule of Annex~\ref{E:sec} that also uses only current capital and the regime. Every proved number holds in
every equilibrium of the class.

\begin{table}[ht]
\centering
\caption{What is reported and what is proved. Errors are long-run root mean square log errors, bias included,
unless the row says otherwise; 1~ppm is $10^{-6}$ log units.}\label{M:tab-results}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{.20\linewidth}p{.15\linewidth}p{.15\linewidth}p{.27\linewidth}p{.13\linewidth}@{}}
\toprule
Statement & Number & Rule & Kind of statement & Where\\
\midrule
Reported accuracy & about \believed{} (\believedppm\ppm) & the fitted rule of Krusell and Smith & in sample, from
simulations of a computed approximate solution; not a theorem & Krusell and Smith (1998)\\
No exact rule & strictly positive & every log-linear rule with nearby slopes & theorem; any intercepts;
computer-assisted & Annex~\ref{B:sec}\\
Floor & above \floorfit\ppm & reference rule & theorem; computer-assisted & Annex~\ref{B:sec}\\
Limit of aggregate tests & \floorbarrier\ppm & reference rule & no floor of this size follows from aggregate
restrictions alone; a statement about the method & Annex~\ref{B:sec}\\
Ceiling & at most \ceilfit\ppm{} (\ceilfitpct) & reference rule & theorem; computer-assisted &
Annex~\ref{D:sec} (first: \ceilfitone\ppm, Annex~\ref{C:sec})\\
Ceiling & at most \ceiladj\ppm{} (\ceiladjexact) & explicit adjusted rule & theorem; computer-assisted; no floor
proved for this rule & Annex~\ref{E:sec}\\
Miss on some history & above \missfit\ppm{} (\missfitpct) & reference rule & one-quarter error, with positive
probability; how often is not known; not an RMS statement & Annex~\ref{F:sec}\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{How to read the gap.}
The title compares two statements of different kinds. Krusell and Smith report an accuracy of about \believed{}
for their fitted rule: measured, in sample, in one computed approximate solution. We prove a ceiling of
\ceiladj\ppm, the \headline{} of the title (\ceiladjexact), for an explicit rule that also uses only capital and
the regime, in every equilibrium of the class. The proved number is about thirty-three times the reported one.
It is a guarantee, not an estimate: whatever equilibrium of the class the economy is in, this explicit forecast,
which looks only at capital and the regime, has a long-run root mean square error of at most about a tenth of a
percent. The two numbers concern different rules and are statements of different kinds. The results do not show that the reported figure is wrong, and they do not say
where below the ceiling the true error of the adjusted rule lies.

For the reference rule the proved interval is from \floorfit\ppm{} to \ceilfit\ppm{} (\ceilfitpct): its true
error, in every equilibrium of the class, lies in this interval, and the ceiling is about 410 times the floor. The
headline ceiling of \ceiladj\ppm{} is about 290 times the floor of the reference
rule, but the two numbers concern different rules, and no floor is proved for the adjusted rule. What the floors
give is a proof that the reference rule, and every log-linear rule with nearby slopes, is not exact. The intuition
fits in two sentences. Households with the same capital in total save differently when wealth is distributed
differently, because saving is nonlinear in cash and differs between the employed and the unemployed. So a forecast
that sees only capital and the regime cannot tell such populations apart; whether some rule that is not log-linear
could nevertheless be exact is not proved either way (Section~\ref{M:sec-open}).
Section~\ref{M:sec-meaning} discusses what the numbers mean for a user of the method.

\paragraph{What is new in method.}
The proofs never compute an equilibrium. They work with restrictions that every equilibrium must satisfy: the
household Euler equation, inverted and integrated over the population; exact flows between jobs; market clearing;
and stationarity, which makes the expected change of any bounded function of the state equal to zero. A floor
follows when these restrictions, weighted and averaged over time, cannot all hold with a small error; a ceiling
follows when they force the squared error to be small on average. The weights, potentials and multipliers that make
such averages work are finite tables. Programs check them on the whole continuum of states in integer arithmetic
with directed rounding; floating-point searches only proposed them and are not part of any proof.

\paragraph{Earlier work of this project.}
This paper continues the author's earlier text on two- and three-period Krusell-Smith economies (Atashbar, 2026).
That text gives certified examples of how the dispersion of wealth changes aggregate saving at given capital. The
present paper asks the corresponding question in the infinite-horizon benchmark, where the wealth distribution is
endogenous and cannot be chosen.

\paragraph{Road map.}
Section~\ref{M:sec-economy} sets out the economy, the reference rule, the error measure and the class of equilibria,
and states existence. Section~\ref{M:sec-results} states the results. Section~\ref{M:sec-ideas} explains the ideas
of the proofs and what the computer does in each. Section~\ref{M:sec-meaning} says what the numbers mean.
Section~\ref{M:sec-lit} discusses related work and Section~\ref{M:sec-open} the open questions. Annexes~\ref{A:sec}
to~\ref{F:sec} carry all proofs.

\section{The economy and the class of equilibria}\label{M:sec-economy}

\paragraph{The benchmark economy.}
Time is quarterly. The aggregate regime $i_t$ is $B$ (recession) or $G$ (expansion) and stays the same with
probability $7/8$. Productivity is $z_B=.99$ and $z_G=1.01$. There is a unit mass of households; each is unemployed
or employed, and an employed household supplies $10/9$ units of labor. The unemployment rate is $.10$ in recessions
and $.04$ in expansions, so aggregate labor is $L_B=1$ and $L_G=16/15$. Job flows are exact and conditional: given
the regime move, the probabilities of unemployment tomorrow for a household that is unemployed or employed today
are $(3/5,\,2/45)$ for $BB$, $(1/4,\,1/60)$ for $BG$, $(3/4,\,7/96)$ for $GB$ and $(1/3,\,1/36)$ for $GG$, after
every personal history. Output is $Y_i(K)=z_iK^{.36}L_i^{.64}$; capital depreciates at rate $.025$; the gross
return on capital is $R_i(K)=.975+.36\,Y_i(K)/K$; an employed household earns $y_i(K)=(32/45)\,Y_i(K)/L_i$. There
is no unemployment benefit and no borrowing. Households have log utility with discount factor $\beta=.99$. A
household with assets $a$ and job status $e\in\{0,1\}$ has cash $R_i(K)a+e\,y_i(K)$ and splits it between
consumption and saving; saving is next quarter's assets. Annex~\ref{A:sec} (Section~\ref{A:sub-economy}) gives the
model in full.

\paragraph{Timing.}
At date $t$ the regime and every household's job are known and capital $K_t$ is given. Households choose; mean
saving is next capital $K_{t+1}$. Only then is the next regime drawn and do jobs move. So next capital is chosen
before the next aggregate shock, and it is the same in both continuations.

\paragraph{The reference rule.}
A \emph{capital-and-regime rule} forecasts next capital by $f_{i_t}(K_t)$, a function of current capital and the
current regime only. We use a reference log-linear rule,
\[
 f^{\rm ref}_i(K)=K\Big(\frac{k^*_i}{K}\Big)^{\gamma_i},\qquad k^*=(36.61,\ 42.46),\qquad \gamma=(.035,\ .037),
\]
with slopes $1-\gamma_i$, that is $.965$ in recessions and $.963$ in expansions, and rest points $k^*_i$. Its
coefficients were chosen for this work as a representative rule of the kind fitted in the literature. It is not
claimed to be the best-fitting rule of the benchmark, and no simulated accuracy is claimed for it.

\paragraph{The reference rule and the printed rules.}
The benchmark of this paper is the economy of Krusell and Smith (1998), with zero unemployment benefit,
written in the units of the comparison project of Den Haan, Judd and Juillard (2010): the time endowment is
$1/0.9$, so that aggregate labor is 1 in the bad regime and 16/15 in the good one. The project's own economy
differs from this benchmark only by an unemployment benefit of 15 percent of the wage. Since the benchmark is
homogeneous of degree one in the labor endowment, the change of units rescales capital and leaves log errors
unchanged. The reference rule of this paper sets next capital to $K\,(k^*_j/K)^{\gamma_j}$ with rest points
$k^*=(36.61,\,42.46)$ and slopes $1-\gamma_j$ of .965 in the bad and .963 in the good regime. Krusell and
Smith (1998, p.~877) print, in their own capital units, rules with slopes .965 (bad) and .962 (good) (slopes
do not depend on units; intercepts do), and Maliar, Maliar and
Valli (2010, p.~46) print, for the project's economy with the benefit, $\ln K'=0.123815+0.965565\ln K$ (bad)
and $\ln K'=0.137800+0.963238\ln K$ (good), whose rest points are 36.44 and 42.45; the reference rule of this
paper is close to these rules but identical to neither. The accuracy figure of about \believed{} is the
in-sample standard deviation of the regression error that Krusell and Smith (1998, p.~877) report for their
rule, 0.0028\% in good and 0.0036\% in bad times; for the rule of Maliar, Maliar and Valli (2010, p.~46),
iterated on its own forecasts for 10,000 periods, aggregate capital differs from the simulated panel by
0.050\% on average and 0.156\% at most (the maximum is also reported by Den Haan, 2010b); these two figures belong
to a rule fitted to the economy with the benefit. No simulated accuracy
figure is an input to any proof in this paper, and none is attributed to the reference rule; every statement
of this paper about the reference rule is a theorem about the rule as defined.

\paragraph{The error measure.}
For a rule $f$, the one-quarter log error is $\eps_t(f)=\log K_{t+1}-\log f_{i_t}(K_t)$. It is not centered: a
systematic bias of the rule is part of the error. Under the stationary law of an equilibrium, the long-run root
mean square (RMS) log error is
\[
 \rmse(f)=\big(\E[\eps_t(f)^2]\big)^{1/2},
\]
the square root of the variance plus the squared bias. Along a single path, the upper and lower limits of the sample
root mean square play the same role. We report errors in parts per million of log capital: 1\ppm{} is $10^{-6}$ log
units, and $10{,}000\ppm$ are one percent. A \emph{floor} is a lower bound on the RMS error that holds in every
equilibrium of the class; a \emph{ceiling} is an upper bound that holds in every equilibrium of the class. A ceiling
on the RMS error is not a bound on the error of each quarter (Definition~\ref{A:def-error}).

\paragraph{The class of equilibria.}
A public state consists of the current regime, the current distribution of assets and jobs (the population), and a
\emph{capital tree}: a list of the capital stock at every node of the tree of future regime sequences, with the
stock at a node the same whichever regime is drawn there. A \emph{strictly stationary sequential equilibrium}
(Definition~\ref{A:def-equilibrium}) is a strictly stationary Markov process of public states such that the next
regime is drawn from the regime chain and is the only new aggregate shock (there are no sunspots), households
choose their unique optimal plans at the prices implied by the tree, markets clear at every date and every node of
the tree, and populations are admissible (no mass of households with zero cash). Every theorem below that says
``in every equilibrium'' refers to this class.

The class is wide on purpose. The definition does not require next capital, or the tree, to be a function of the
regime and the population. So it contains every recursive equilibrium with the regime and the wealth distribution
as state and an invariant law, if one exists, and it may contain much else. A bound proved only for a narrow class
would say nothing about equilibria outside it; a ceiling proved for a wide class holds for every member, including
the narrow kind. Making the class wide therefore strengthens every theorem, and it is also what makes existence
provable. Two things are not proved: uniqueness, either of the equilibrium given the population or of the invariant
law; and existence of an equilibrium whose state is the regime and the wealth distribution alone, that is, a
recursive equilibrium in the sense of Krusell and Smith (1998).

\begin{theorem}[Existence]\label{M:thm-existence}
In the benchmark economy:
\begin{enumerate}
\item[(a)] From every admissible initial population there is at least one sequential competitive equilibrium with
finite individual utility. In every such equilibrium capital enters $[10^{-4},400]$ after finitely many quarters
and stays there.
\item[(b)] A strictly stationary sequential equilibrium exists. Its public state is the regime, the population and
the full contingent tree of future capital; productivity is the only new aggregate shock.
\item[(c)] Along every sequential equilibrium from an admissible start, almost surely every weak limit point of the
empirical laws of the public state is the law of a strictly stationary sequential equilibrium. Consequently, for a
continuous capital-and-regime rule, a floor that holds under every stationary law holds almost surely for the lower
limit of the sample RMS error along every such path, and a ceiling that holds under every stationary law holds
almost surely for the upper limit.
\item[(d)] For every compact set $S\subset[.961,.966]^2$ of slope pairs, the smallest RMS error over all strictly
stationary sequential equilibria and all log-linear rules with slopes in $S$ and arbitrary intercepts is attained.
\end{enumerate}
Neither uniqueness nor existence of an equilibrium whose state is the regime and the distribution alone is
established.
\end{theorem}

\noindent This is Theorem~\ref{A:thm-existence}; the proof is analytic (Annex~\ref{A:sec}).

\section{Results}\label{M:sec-results}

All results of this section hold in every strictly stationary sequential equilibrium of the benchmark. Each is
followed by a pointer to the annex that proves it.

\subsection{Where capital can go}

The lower predictor of Annex~\ref{C:sec} (Definition~\ref{C:def-predictor}) is $p_i(K)=F_i(K)-H_i(K)$, where
$F_i(K)=.975K+Y_i(K)$ is output plus undepreciated capital and $H_i$ is an explicit polynomial of degree six with
integer coefficients, between $2$ and $4$ on the relevant range. It is a lower bound on next capital because
$H_i(K_t)$ is an upper bound on aggregate consumption.

\begin{theorem}[Range of capital]\label{M:thm-range}
In every strictly stationary sequential equilibrium of the benchmark, almost surely at every date:
\begin{enumerate}
\item[(a)] $\Kmin<K_t\le\Kmax$;
\item[(b)] if $K_t$ lies in the cell $[h/50,(h+1)/50]$ and the regime is $i$, then
$p_i(K_t)\le K_{t+1}\le K_t+b_{hi}$, with the increments $b_{hi}$ of a finite table; on the cells that meet the
range, the width of this band is positive and below $.4$;
\item[(c)] $\E\log K_t\le3.689471392765$, and almost surely the time average of $\log K_t$ has upper limit at most
this number.
\end{enumerate}
\end{theorem}

\noindent Parts (a) and (b) are Lemma~\ref{C:lem-range}, part (c) is Lemma~\ref{C:lem-meanlog}; both are
computer-assisted (Annex~\ref{C:sec}). The lower end of the range is proved in Annex~\ref{A:sec}
(Proposition~\ref{A:prop-range}); the lower end of the band uses the lower predictor, whose validity is imported
from earlier notes of this work, as Annex~\ref{C:sec} states. The ceiling $\Kmax$ comes from the second of three
passes of a computation whose first pass proves only $50.4$; Annex~\ref{C:sec} lists these margins.

\subsection{Lower bounds}

\begin{theorem}[Lower bounds]\label{M:thm-floor}
In every strictly stationary sequential equilibrium of the benchmark:
\begin{enumerate}
\item[(a)] \emph{(No exact rule in a family.)} Every log-linear rule $\log K_{t+1}\approx a_{i}+\beta_{i}\log K_t$
with arbitrary real intercepts and slopes $.964\le\beta_B\le.966$, $.961\le\beta_G\le.963$ has long-run RMS log
error, bias included, of at least
\[
 10^{-8}\sqrt{\frac{(7/8)^H\,8^{-2002}}{H}}\;>\;10^{-77476}\ \text{log units},\qquad H=2{,}640{,}000 .
\]
\item[(b)] \emph{(Floor for the reference rule.)} The reference rule has long-run RMS log error, bias included,
greater than \floorfit\ppm.
\end{enumerate}
Both bounds hold almost surely for the lower limit of the sample RMS error along any equilibrium path from an
admissible start; in (a) also when the coefficients are refitted after every sample.
\end{theorem}

\noindent Part (a) is Theorem~\ref{B:thm-family} and part (b) is Theorem~\ref{B:thm-floor}; both are
computer-assisted (Annex~\ref{B:sec}). The slope rectangle of part (a) contains the slopes printed by Krusell and
Smith (1998, p.~877) and those of the reference rule. Since the intercepts are arbitrary, part (a) says that no
log-linear rule with such slopes is exact in any equilibrium, whatever its intercepts. It proves strict positivity
and nothing more: the number is astronomically small, because the proof works through extremely rare sequences of
shocks, and it says nothing about the size of typical errors. Part (b) is a floor for one rule, the reference rule;
its thinnest margin is $.0040875$ in the final inequality. For 180 nearby log-linear rules the floor map of
Annex~\ref{B:sec} (Table~\ref{B:tab-map}) gives certified floors, many of them above 50\ppm. All these are floors on
an average; none says anything about the error of a particular quarter.

\begin{proposition}[A limit of aggregate tests]\label{M:prop-barrier}
There is a stationary process of regimes, capital and household populations that satisfies all the aggregate
restrictions used in the proof of Theorem~\ref{M:thm-floor}(b), in which the reference rule has long-run RMS log
error below \floorbarrier\ppm, and in which household optimality fails. Consequently, no argument that uses only
these aggregate restrictions can prove a floor of \floorbarrier\ppm{} or more for the reference rule; the best floor
they can deliver lies between \floorfit{} and \floorbarrier\ppm.
\end{proposition}

\noindent This is Proposition~\ref{B:prop-floor-barrier} (Annex~\ref{B:sec}); it is computer-assisted. The process
is not an equilibrium: a group of households violates its Euler equation. The proposition is a statement about the
method. It gives no upper bound on the error of any equilibrium, and it does not limit what an argument that uses
more of household optimality could prove.

\subsection{Upper bounds}

\begin{theorem}[Ceilings]\label{M:thm-ceiling}
In every strictly stationary sequential equilibrium of the benchmark:
\begin{enumerate}
\item[(a)] \emph{(The reference rule.)} The reference rule has long-run RMS log error, bias included, of at most
\ceilfit\ppm{} (\ceilfitpct). An earlier, simpler certificate gives at most \ceilfitone\ppm.
\item[(b)] \emph{(An explicit adjusted rule.)} The rule
\[
 \widehat q_i(K)=p_i(K)\exp\big(g_i(K)/1000\big),
\]
where $p_i$ is the lower predictor and $g_i$ is a uniform cubic B-spline in capital with knots at the
half-integers and the integer coefficients of Table~\ref{E:tab-g}, has long-run RMS log error, bias included, of at
most \ceiladj\ppm{} (\ceiladjexact). The rule uses nothing but current capital and the regime. Two earlier rules of
the same form, with the coefficients of Tables~\ref{C:tab-g} and~\ref{D:tab-g}, have ceilings \ceiladjone\ppm{} and
\ceiladjtwo\ppm.
\end{enumerate}
All bounds hold for the stationary law and almost surely for the upper limit of the sample RMS error.
\end{theorem}

\noindent The first ceilings, \ceilfitone\ppm{} and \ceiladjone\ppm, are Theorem~\ref{C:thm-ceiling-one}
(Annex~\ref{C:sec}); \ceilfit\ppm{} and \ceiladjtwo\ppm{} are Theorem~\ref{D:thm-ceiling-two} (Annex~\ref{D:sec});
\ceiladj\ppm{} is Theorem~\ref{E:thm-ceiling-three} (Annex~\ref{E:sec}). All are computer-assisted. Every ceiling is
rounded up.

Three remarks fix the scope. First, the headline \headline{} of the title is the ceiling of the explicit adjusted rule
of part (b), not of the reference rule, which stands at \ceilfitpct. The adjusted rule is a different rule from any
fitted rule of the literature, and its ceiling must not be compared with the \believed{} reported by Krusell and
Smith without saying so. The three adjusted rules of Annexes~\ref{C:sec}, \ref{D:sec} and~\ref{E:sec} are three
different rules; each ceiling belongs to its own rule. Second, the certificate behind \ceiladj\ppm{} has a thin
margin: it bounds the mean squared error by $989{,}451.09$ squared ppm, against $\ceiladj^2=990{,}025$. Third, no
lower bound is proved for any adjusted rule. Theorem~\ref{M:thm-floor}(a) covers log-linear rules only, and the
adjusted rules are not log-linear. For them the true error may lie anywhere from zero to the ceiling.

\subsection{A miss on some history}

Let $d$ be the capital at which a patient household in a recession is exactly indifferent to saving,
$.99\,R_B(d)=1$; explicitly $d=\big(.36(.99)/(1/.99-.975)\big)^{25/16}$, about $37.397$.

\begin{theorem}[A positive-probability one-quarter miss]\label{M:thm-miss}
In every strictly stationary sequential equilibrium of the benchmark, under the stationary law of current capital
$K$, current regime $i$ and next capital $q$,
\begin{align*}
 \operatorname*{ess\,sup}\,\log\frac{q}{p_i(K)}&\ \ge\ \log\frac{d}{p_B(d)}\ >\ .0010455,\\
 \operatorname*{ess\,sup}\,\big(q-p_i(K)\big)&\ \ge\ d-p_B(d)\ >\ .0390797,\\
 \operatorname*{ess\,sup}\,\log\frac{q}{f^{\rm ref}_i(K)}&\ \ge\ .035\log\frac{d}{36.61}\ >\ .0007447.
\end{align*}
In particular, with positive probability the one-quarter log error of the reference rule exceeds \missfit\ppm{}
(\missfitpct).
\end{theorem}

\noindent This is Theorem~\ref{F:thm-miss} (Annex~\ref{F:sec}); it is computer-assisted. For the reference rule it
means the following. With positive probability its one-quarter log error exceeds \missfit\ppm. The proof is by
contradiction: the recession rest point of the rule, $36.61$, lies below the level $d$, about $37.397$, and capital
cannot stay below $d$ through an arbitrarily long run of recessions (Annex~\ref{F:sec}). This explains the proof;
it does not locate the histories on which the miss occurs. The theorem is a statement about positive probability
only: it says nothing about how often such quarters occur or on which histories, and it gives no lower bound on the
RMS error. Its consequence is a limit on a kind of proof: no proof can bound the error of the
reference rule on every history below \missfit\ppm, and for the lower predictor no proof can confine next capital to
$[p_i(K),\,p_i(K)e^{.001}]$ on every history (Corollary~\ref{F:cor-interval}). The RMS error of the reference rule may
still be far smaller than \missfit\ppm; the theorem does not contradict the ceilings of Theorem~\ref{M:thm-ceiling}.

\section{Ideas of the proofs}\label{M:sec-ideas}

This section explains, for each result, the mechanism in words and the one or two inequalities that carry it, and
what the computer does. The annexes give the proofs in full.

\subsection{Same capital, different saving}\label{M:sub-household}

\paragraph{Household facts.}
On any capital tree with labels in a compact range, each household problem has a unique optimal plan. The
consumption policy $c(x)$ is nondecreasing and concave in cash $x$, with every secant slope in $[.01,1]$; saving
$s(x)=x-c(x)$ is nondecreasing and convex (Lemma~\ref{A:lem-policy}). The slope $.01$ is $1-\beta$: with log utility
a household never consumes less than one percent of its cash. Saving is positive at positive cash, because zero
saving would bring zero cash after a job loss.

\paragraph{Euler inversion.}
The Euler equation $1/c=\beta\,\E[R'/c']$ says that consumption today is a weighted harmonic mean of tomorrow's
consumption divided by the discounted return. Read backwards, it gives the policy from tomorrow's policies: if a
household in joint state $v$ saves $s$, then
\begin{equation}\label{M:eq-inversion}
 c=J_v(s)=\Big(\beta\sum_{w}P_{vw}\,\frac{R_j}{c_w(R_js+e'y_j)}\Big)^{-1},
\end{equation}
where $w=(j,e')$ runs over tomorrow's regime and job and $P_{vw}$ are their probabilities; so the point
$\big(s+J_v(s),J_v(s)\big)$ lies on the graph of the consumption policy (Lemma~\ref{A:lem-euler}). A harmonic mean is
concave and nondecreasing, so lower bounds on tomorrow's consumption give lower bounds today, and chords through such
points stay below the true policy. This is the engine of every computed household bound in the paper.

\paragraph{Why the distribution matters.}
Aggregate saving is $K_{t+1}=\int s_e(a)\,d\mu_t(a,e)$, while $K_t=\int a\,d\mu_t$. Because the saving policies are
nonlinear in assets and differ between the employed and the unemployed, two populations with the same capital can
save different amounts. At equal assets the employed save at least $.17$ more than the unemployed
(Lemma~\ref{A:lem-dominance}); this follows from a computed bound on the consumption spread, not from the higher cash
of the employed alone. A forecast that sees only capital and the regime cannot tell such populations apart. Atashbar
(2026) shows this effect with certified examples in two- and three-period economies. The difficulty in the
infinite-horizon benchmark is that the distribution is not chosen: it is whatever the equilibrium produces, and we do
not know the equilibrium.

\subsection{The floor}\label{M:sub-floor}

\paragraph{The household loss.}
Job risk makes the harmonic mean in \eqref{M:eq-inversion} smaller than the arithmetic mean. For a child that is
unemployed with probability $p$ and consumes $c_0$, and employed otherwise and consumes $c_1=c_0+D$, with mean
$Z=pc_0+(1-p)c_1$,
\begin{equation}\label{M:eq-amhm}
 Z-\Big(\frac{p}{c_0}+\frac{1-p}{c_1}\Big)^{-1}=\frac{p(1-p)D^2}{Z+(2p-1)D}
\end{equation}
(Lemma~\ref{A:lem-loss}). The spread $D$ between employed and unemployed consumption at equal assets has a certified
floor, so the gap has one too. Integrated over the population, it gives a loss matrix $L_{ij}>0$ and the aggregate
Euler inequality
\begin{equation}\label{M:eq-aggeuler}
 C_t\ \le\ \sum_jQ_{ij}\,\frac{C'_j-L_{ij}}{\beta R_j(K_{t+1})},
\end{equation}
where $C_t$ is aggregate consumption and $C'_j$ aggregate consumption next quarter in regime $j$ (the floor proof
uses tilted weights; Lemma~\ref{B:lem-agg}). Uninsured job risk is the only source of the deduction $L$. Without it
the argument gives nothing.

\paragraph{From a restriction to a floor.}
If the reference rule were exact, aggregate consumption would be a known function of capital, and
\eqref{M:eq-aggeuler} would become a condition on the rule alone. That condition fails on part of the capital range:
the deduction from job risk is too large there. Forecast errors must make up the difference. To measure how large
they must be on average, the proof multiplies the restriction by nonnegative weights that are large where it fails,
uses concavity in next capital and convexity of the violation in current capital to write a \emph{tangent
inequality} that is linear in the errors (Lemma~\ref{B:lem-tangent}), and averages over time. The weights cannot
depend on actual capital, which is unknown; they are placed on an auxiliary stock that follows the reference rule
exactly under the same regime shocks. The gap between actual and auxiliary capital is controlled by past errors,
because the rule contracts. A potential on the auxiliary state removes the leading cross term. Young's inequality,
which holds for errors of any size, then turns the averaged restriction into
\[
 G\ \le\ \tfrac12R^2+\kappa\,DR+10^{-10}D,
\]
where $R$ is the RMS error in ppm, $D$ the RMS distance between actual and auxiliary capital in ppm, $\kappa$ a
small certified constant and $G=6.078259$ the certified minimum of a row inequality over $174{,}002$ auxiliary states
(Lemma~\ref{B:lem-rows}). If $R\le\floorfit$, then $D<900$ and the right side is below $G$; hence $R>\floorfit$.

\paragraph{What the computer does.}
It checks the row inequality at every auxiliary state, the curvature signs behind the tangent inequality on cells
covering the capital range, and the loss matrix, all in integer or rational arithmetic with directed rounding, the
row inequality in two separately written programs. The table of weights and potentials was designed by
floating-point value iteration; only the exact checks are part of the proof.

\paragraph{Strict positivity for a family.}
Theorem~\ref{M:thm-floor}(a) uses a different route. An exact rule would drive capital to its rest point along a very
long run of identical regimes, and households cannot be in equilibrium there. In the main case a cohort that stays
employed through a long recession earns a return above the rate of time preference and accumulates wealth until it
would own more than the whole capital stock. A violation on a finite set of extremely long words of regimes has a
tiny but positive probability, hence the tiny bound.

\paragraph{The limit of aggregate tests.}
The proof of the floor has two parts: one turns household optimality into aggregate inequalities, the other uses only
those inequalities, the range of capital and the regime law. Proposition~\ref{M:prop-barrier} exhibits a stationary
process, built from a regime-dependent offset to the reference rule that was found by linear programming in floating
point and then checked exactly, that satisfies all these inequalities and has RMS error below \floorbarrier\ppm, while
a group of its households violates the Euler equation. A higher floor must use more of household optimality than the
aggregate inequalities retain.

\subsection{The range of capital and the lower predictor}\label{M:sub-range}

The bound $K_{t+1}\ge p_i(K_t)$ says that aggregate consumption is at most $H_i(K_t)$; bounds of this kind follow
from the aggregate Euler inequality, because consumption above a suitable supersolution would force a growing excess
later (Proposition~\ref{A:prop-range}). The upper end of the band and the ceiling $\Kmax$ come from consumption floors. Iterating the inverted Euler equation
\eqref{M:eq-inversion} from the bound $c\ge.01x$, with prices taken at their least favorable values, gives lower
consumption bounds that are concave in a power of capital (Lemma~\ref{C:lem-envelope}); affine upper bounds on
consumption bound the lower tail of the asset distribution through exact job flows. Together, with the resource
identity $K_{t+1}=F_i(K_t)-C_t$, they bound the increase of capital on each cell of width $.02$. A \emph{landing
level} argument then gives the ceiling: capital at or below the level stays there, and capital above it falls by a
fixed positive amount each quarter, which stationarity does not allow forever. The computer tabulates the bounds on
integer grids with outward rounding.

\subsection{From a one-step test to a stationary ceiling}\label{M:sub-reduction}

\paragraph{Two Euler tests.}
Write $X_t=\big(K_{t+1}-p_{i_t}(K_t)\big)/\rho_{i_t}(K_t)$ for the excess of next capital over the lower predictor and
$Z_t=A_{i_t}(K_{t+1})-C_t$ for the room left in the aggregate Euler inequality, with $\rho=\beta R$ and
$A_j(q)=\sum_vQ_{jv}\big(H_v(q)-\ell_{jv}\big)/\rho_v(q)$, where $\ell$ is a certified floor on the household loss. The
aggregate Euler inequality gives
\begin{equation}\label{M:eq-test}
 \E\big[X_{t+1}\mid\text{date }t\big]\ \le\ Z_t
\end{equation}
(Lemma~\ref{C:lem-tests}). In words: a quarter with high saving reduces the room for high saving in the next quarter.
For any concave nondecreasing $\phi$ and nonnegative multiplier known at date $t$, Jensen's inequality carries
\eqref{M:eq-test} through $\phi$.

\paragraph{The reduction.}
Let $r=1000\log(K_{t+1}/\widehat q)$ be the error of a rule in thousandths. Add to $r^2$ the change of a bounded
potential $U$ and the two Euler tests with multipliers $\Lambda$; the potential changes average to zero and the tests
have nonnegative mean under stationarity. So, if the resulting \emph{one-step test} is at most $M_i$ at every state
that Theorem~\ref{M:thm-range} allows, the mean of $r^2$ is at most $(M_B+M_G)/2$
(Proposition~\ref{C:prop-reduction}). This turns a statement about an unknown stationary law into a deterministic
inequality on a bounded set of states, which a program can check. The functions $U$ and $\Lambda$ are devices of the
proof; the forecast itself uses only capital and the regime.

\paragraph{Two regimes from the same population.}
Both regimes that can follow a quarter start from the same population: saving in branch $B$ and saving in branch $G$
are two choices of the same households with the same assets. A household potential $\Phi$, an integral over the
population built from the inverted Euler equation, has a conditional expected change that can be bounded by a family
of planes in the two branches' aggregate consumption, one plane for each price $\eta$. Every plane bounds the same
quantity, so their minimum does too, and the minimum can be taken \emph{before} averaging over histories
(Lemma~\ref{C:lem-same-population}). This links the consumption of the two regimes: they cannot both take particular
values too often from the same inherited population. Separate bounds for each branch would lose this.

\paragraph{What the computer does.}
For each rule, integer files give $U$, $\Lambda$ and the multiplier of the household restriction as cubic B-splines.
A program evaluates the one-step test on a mesh of capital and next capital in both branches, in 64-bit integer
intervals with 128-bit products and outward rounding, with output bracketed by exact comparisons of 25th powers;
interpolation allowances, derived from curvature bounds checked in rational arithmetic, cover the points between mesh
points. The coefficient files were proposed by a floating-point search, which is not part of the proof.

\subsection{Sharper ceilings: persistence and job risk}\label{M:sub-two}

The second ceilings (Annex~\ref{D:sec}) keep more of what households must do. Write $s=K_{t+1}-p_{i_t}(K_t)$ for
excess saving in a branch; Theorem~\ref{M:thm-range} gives $0\le s\le w$, with $w$ the band width. Four restrictions
are added.
\begin{itemize}
\item \emph{A current cost of future saving} (Lemma~\ref{D:lem-credit}). Let $Z=s+y$, where $y$ is a discounted sum of
future excess saving over the continuation tree. A household comparison shows that high future excess saving can only
go with lower current excess saving: $s+\gamma Z\le\kappa$ on each cell, with certified constants $\kappa$ and
$\gamma>.013$ (this $\gamma$ is a constant of Annex~\ref{D:sec}, not the exponent of the reference rule). This caps
current saving given its future.
\item \emph{Persistence of excess saving} (Lemma~\ref{D:lem-persist}). Read in the other direction, the Euler
inequality bounds expected excess saving next quarter from below: $\E_t s'\ge a\,s-b$ with certified constants $a>1$
and $b>0$. Large excess saving cannot reset abruptly; it must persist in expectation.
\item \emph{Job risk} (Lemma~\ref{D:lem-jobrisk}). The household loss is not only above the matrix $\ell$; it rises
with excess saving, by certified planes. More saving now means a larger deduction in \eqref{M:eq-aggeuler} and less
room next quarter.
\item \emph{A household potential} (Lemma~\ref{D:lem-potential}). A potential that depends on capital and assets,
with planes in the two branches' consumption, controls the change in household assets, as in
Section~\ref{M:sub-reduction}.
\end{itemize}
The one-step test is then written on the state before the aggregate shock, with two continuation variables: the
average Euler excess and the average future saving of the two branches. A term of the form $\min(x,.11y)$ prices a
joint restriction that would disappear if the two branches were checked separately. The certificate is checked as in
Section~\ref{M:sub-reduction}, on a mesh in capital and in the excess saving of both branches.

\subsection{Charging job risk and wealth changes to the same households}\label{M:sub-three}

The third ceiling (Annex~\ref{E:sec}) adds two things.
\begin{itemize}
\item \emph{A cost of regime uncertainty} (Lemma~\ref{E:lem-regime}). The Euler equation forms a harmonic mean first
over next quarter's jobs and then over next quarter's regimes. The second harmonic mean is also below the arithmetic
mean, by a positive multiple of the squared difference between the two branches. When excess saving differs much
between the branches, this gap adds room that the earlier tests ignored.
\item \emph{One population, two charges.} Earlier certificates charged the job-risk loss and the change in household
wealth separately, so each could implicitly use a different distribution of wealth. The new household tables price
both with the same potential and the same inherited assets: for each household, both job outcomes and both regimes
are evaluated at the same asset, with a common multiplier $\lambda$ on the part of the job loss above its floor. The
unobserved excess loss then enters the test in two places with opposite signs, and a convexity argument removes it by
checking two values only (Lemma~\ref{E:lem-eliminate}).
\end{itemize}
With these, the test of Lemma~\ref{E:lem-test} certifies \ceiladj\ppm{} for the explicit adjusted rule. The margin is
thin, as stated in Section~\ref{M:sec-results}.

\subsection{The miss on some history}\label{M:sub-miss}

Suppose, against Theorem~\ref{M:thm-miss}, that next capital always stayed below an envelope $g_i(K_t)$ that pushes
capital below $d$ in a recession, $g_B(d)<d$. Then a long enough recession keeps capital below a level $l<d$, where
the recession return satisfies $.99R_B>1$. Two household facts finish the argument. The Euler inequality and the
budget give
\[
 c\ \le\ .01\big(x+\E[W]\big),
\]
where $W$ is the household's future earnings discounted by realized returns; a computed bound shows that $\E[W]$ is at
most about $253$ for an employed household in a deep recession (Lemma~\ref{F:lem-payroll}). So an employed household
saves at least $(1+\eta)a+.001$ with $\eta>0$, and every household at least $(1+\eta)a-3$. A cohort that stays
employed for many quarters has positive mass and wealth that grows geometrically; by market clearing it would
eventually hold more than the whole capital stock, which Theorem~\ref{M:thm-range} bounds. So the envelope fails with
positive probability. The argument is by contradiction: it does not locate the histories on which the miss
occurs, and it proves nothing about how often it occurs. The computer checks the envelope properties on a grid of
$639$ capital nodes and the earnings bound on a grid of $6{,}381$ capital labels, in integers with rounding that
can only increase the bound; the iterations that located the bound are not part of the proof.

\paragraph{In sum.}
Every computer-assisted step checks a finite table against an inequality that, if it holds at the points tested,
holds on the whole continuum by monotonicity, concavity or an explicit interpolation allowance, in integers, exact
fractions or outward-rounded intervals. Floating-point arithmetic appears only in the searches that proposed the
tables. Annexes~\ref{A:sec} to~\ref{F:sec} name the program behind every number.

\section{What the numbers mean}\label{M:sec-meaning}

\paragraph{Root mean square, not every quarter.}
The floors and ceilings bound a long-run average of squared errors. A ceiling of \ceiladj\ppm{} does not say that the
error is below \ceiladj\ppm{} in every quarter, and Theorem~\ref{M:thm-miss} shows that for the reference rule no such
statement can hold below \missfit\ppm. Theorem~\ref{M:thm-miss} proves nothing about how often such errors occur,
and it is compatible with a small RMS error. Conversely, the floor of \floorfit\ppm{} says that the average squared
error of the reference rule cannot vanish; it does not locate the quarters in which errors occur.

\paragraph{Reference rule and adjusted rule.}
The reference rule is a representative log-linear rule of the kind fitted in the literature, and its floor and
ceiling are proved for it alone; for it the proved interval is from \floorfit\ppm{}
to \ceilfit\ppm{} (\ceilfitpct), and Theorem~\ref{M:thm-floor}(a) shows that no log-linear rule with nearby slopes is
exact. The explicit adjusted rule is chosen to make the ceiling small. It is built from the lower predictor and a small
correction, and it uses only current capital and the regime, so a household could use it exactly as it would use a
log-linear rule. Its ceiling is a statement about what a capital-and-regime forecast can be guaranteed to achieve; it
is not a statement about any fitted rule. Nor does a lower ceiling imply a lower true error: the ceilings bound errors
from above and do not rank the rules.

\paragraph{Why a proved \headline{} still means something.}
Measured against how much capital can move, the ceiling is small. By Theorem~\ref{M:thm-range}, capital stays in
$(\Kmin,\Kmax]$, a range of about $.328$ in logs, or about $328{,}000\ppm$; \ceiladj\ppm{} is about one
three-hundred-thirtieth of it. Within a quarter, next capital lies in a band of width below $.4$ above the lower
predictor, which is at most about $.011$ in logs, or $11{,}000\ppm$, at the bottom of the range; the RMS ceiling is
less than a tenth of this band, which itself is a bound on every history. At capital near $40$, an error of
\ceiladj\ppm{} is about $.04$ units of capital. So the guarantee says that, in every equilibrium, a forecast from
capital and the regime captures, on average, nearly all of the movement in capital that the economy allows. The ceiling is
about thirty-three times the error that Krusell and Smith report, and it is a different kind of statement: the
reported figure describes a fitted rule in one computed approximate solution; the ceiling holds for an explicit rule in
every equilibrium of the class.

\paragraph{What a user of the method can conclude.}
A user who solves the benchmark by the Krusell-Smith method and finds an in-sample error of the order of
\believedppm\ppm{} can now rely on three statements that are proved, not measured. In every equilibrium of the class,
no log-linear rule with slopes near those reported is exact. A forecast from capital and the regime alone can be wrong
by a long-run RMS error of at most \ceiladj\ppm, for a known rule. And the reference rule, a representative log-linear
rule, errs by more than \floorfit\ppm{} and at most \ceilfit\ppm. The user cannot conclude from these results that the
equilibrium is unique, that a simulated figure is the true error of any equilibrium, that a recursive equilibrium with
the regime and the wealth distribution as state exists, or that the error is small in every quarter. Nor do the
results extend beyond the benchmark: other parameter values, in particular a positive unemployment benefit, are not
covered.

\section{Related literature}\label{M:sec-lit}

\paragraph{Approximate aggregation.}
Krusell and Smith (1998) solved the benchmark economy by letting households forecast next period's capital
from current capital and the aggregate regime alone, with a log-linear rule for each regime fitted to
simulated data. They report an R-squared of .999998 in both regimes and a standard deviation of the
regression error of 0.0028\% in good times and 0.0036\% in bad times (Krusell and Smith, 1998, p.~877), and
call this property approximate aggregation. Krusell and Smith (2006) trace it to saving rules that are nearly
linear in individual wealth, with almost identical marginal propensities for all but the poorest households.
They also use a two-period version of the model as a laboratory: the initial wealth distribution is
exogenous and can be varied, the equilibrium can be computed to any precision, and the equilibrium built on
approximate aggregation is very close to the exact one. Atashbar (2026) is earlier work of this project on
such finite-horizon versions: for two- and three-period economies it gives examples, certified in interval
arithmetic with exact rational endpoints, of how dispersion of wealth changes aggregate saving, and so serves
as a certified companion to that laboratory. Conditions under which the property holds or fails are studied
by Carroll (2000), Young (2005) and Chipeniuk, Katz and Walker (2014). Lyasoff (2026) computes for the
benchmark calibration, without simulation, an approximate equilibrium in which saving is affine in consumption
with slopes that do not depend on employment; the implied law of motion of capital is close to the fitted
rule, and he estimates from a simulated sample that the relative error this causes in the Euler condition is
of order $10^{-4}$.

\paragraph{Accuracy of the forecasting rule.}
Den Haan (2010a) showed that the R-squared and the standard error of the one-step regression are weak tests:
rules that imply a clearly wrong volatility of capital can still have an R-squared of 0.9999. He proposed a
stricter test in which the rule is iterated forward on its own forecasts. The comparison project of the
\emph{Journal of Economic Dynamics and Control} (Den Haan, Judd and Juillard, 2010) solved a common version of
the benchmark with several methods (Maliar, Maliar and Valli, 2010; Young, 2010; Algan, Allais and Den Haan,
2010; Reiter, 2010; Den Haan and Rendahl, 2010), compared by Den Haan (2010b), and Cozzi (2015) found that the
algorithm returns to the same rule from 500 perturbed starting rules. Error bounds for computed solutions
are available for other classes of models (Santos, 2000; Santos and Peralta-Alva, 2005; Kubler and Schmedders,
2005), and Peralta-Alva and Santos (2010) show how simulation can fail with heterogeneous agents and
distortions. For the benchmark, the accuracy of the capital-only forecast is documented, in the works cited here, by
simulations and accuracy tests on computed solutions, not by a bound that holds for every equilibrium.

\paragraph{Existence and the state space.}
Miao (2006) proved existence of a sequential competitive equilibrium in an economy of this type, with a
recursive characterization whose state includes the distribution of expected discounted utilities; Pr\"ohl
(2018a) reports that a gap was later found in this argument (weak convergence of distributions does not imply
convergence of their moments) and that an alternative proof works with sequences of aggregate capital. Cao
(2020) studies existence of sequential and of generalized recursive equilibria in the Krusell-Smith economy.
Brumm,
Kryczka and Kubler (2017) proved existence of recursive equilibria with infinitely lived heterogeneous agents
and general production, in a setting with finitely many agents and bounded utility (Pr\"ohl, 2018a). Kubler
and Schmedders (2002) showed that current holdings and the exogenous shock need not be a sufficient state,
and Feng et al.\ (2014) study the numerical simulation of nonoptimal dynamic equilibrium models. Pr\"ohl (2018a)
proves existence and uniqueness of recursive equilibria in Krusell-Smith type economies under monotonicity
conditions, in an unpublished working paper; this paper neither uses that result nor checks whether its
conditions hold in the benchmark. Walsh and Young (2025) construct numerical examples with
several recursive competitive equilibria in Krusell-Smith type economies with parameters far from the
benchmark. None of these results bounds the forecast error of a rule that uses only capital and the regime.

\paragraph{Methods that keep the distribution.}
Other methods solve such models without restricting the forecast to aggregate capital, by perturbation with
the distribution in the state (Ahn et al., 2018), impulse responses to unanticipated shocks (Boppart, Krusell
and Mitman, 2018), sequence-space Jacobians (Auclert et al., 2021) or small-noise expansions (Bhandari et
al., 2021). Pr\"ohl (2018b) projects the distribution by polynomial chaos, proves convergence of the
algorithm, and finds that approximate aggregation holds in the benchmark but fails when a sufficiently high
unemployment benefit is added.

\paragraph{This paper.}
The present paper does not compute or test an equilibrium. Its bounds concern the long-run root mean square
log error, bias included, of forecasts of next capital that use only current capital and the regime, and
they hold in every strictly stationary sequential equilibrium of the benchmark, in which the public state may
include the population and the whole contingent tree of future capital; such an equilibrium is shown to
exist. Neither uniqueness nor an equilibrium that is a function of the regime and the wealth distribution
alone is proved.

\section{Open questions and work in progress}\label{M:sec-open}

\paragraph{Open questions.}
\begin{itemize}
\item \emph{Uniqueness.} Whether the benchmark has one strictly stationary sequential equilibrium, or one invariant
law, is not known.
\item \emph{A recursive equilibrium.} Whether an equilibrium exists whose state is the regime and the wealth
distribution alone, the kind that Krusell and Smith solved for, is not known for the benchmark.
\item \emph{The true size of the error.} For the reference rule the truth lies between \floorfit\ppm{} and \ceilfit\ppm{}
in every equilibrium. Where in this interval it lies, and whether it is the same in every equilibrium, is not known.
\item \emph{A ceiling at the reported order of magnitude.} No ceiling near \believedppm\ppm{} is proved for any
capital-and-regime rule. The ceilings proved here are larger by a factor of more than thirty.
\item \emph{A floor for adjusted rules.} No floor is proved for any rule that is not log-linear, so it is not known
whether some capital-and-regime rule could be exact, or nearly so, in some equilibrium.
\end{itemize}

\paragraph{Work in progress.}
Several lines of work are under way. They concern sharper ceilings; higher floors that use restrictions at the level of
individual households rather than aggregate inequalities alone, which Proposition~\ref{M:prop-barrier} shows to be
necessary; whether small departures from an equilibrium path driven by public history can be excluded (local
determinacy); reductions of the worst-case question to finite tests; and the response of forecast errors to one-time
redistributions of wealth. None of these is a result of this version.

\section{How this work was carried out}\label{M:sec-how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems,
\mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool,
Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under
the author's direction and step-by-step guidance. The author chose the problem, directed the work at each
stage, decided which results to pursue and set the standards of verification. Under that direction the
results, their proofs, the certificates and the programs were obtained with these systems in a sequence of
working notes, each building on the checked parts of the earlier ones; separate checks, made with
\mbox{Claude Fable~5.2}, went through the proofs part by part, reran the programs and led to corrections of
wording and scope, which are applied in this text. The text of this version was written from the working
notes after those checks. The author has read the statements of the results and followed the overall structure
of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated
to AI-assisted readings as described below. The author is responsible for the content and for any errors. The
results have not yet been peer reviewed, and no part has been formally verified.\par}

\paragraph{What ``checked'' means here.} Every result stated in this paper as a theorem, lemma or proposition
was treated in the same way. The argument was divided into parts, and each part was read once, step by step, by
an AI-assisted reading that had not produced it; a reading re-derived the steps, recomputed constants, and in
most parts wrote its own short programs to test the decisive inequalities on the published tables. The programs
of the replication package were rerun from their sources and their outputs compared with the stored ones. The
final arithmetic of each headline number was recomputed separately in exact or high-precision arithmetic. Results of the working
notes that did not go through this procedure are not stated in this paper; Section~\ref{M:sec-open} names them
as work in progress. Two limits apply to all of this. The readings share the analytic reductions with the
proofs, so a rerun of a program checks the finite inequalities conditional on the reduction that precedes
them. And the reruns were built with integer-overflow trapping instead of the undefined-behavior sanitizer that
the programs' own build instructions ask for, which checks less.

{\setlength{\emergencystretch}{8em}
\paragraph{Status of the results.}
\begin{itemize}
\item \emph{Existence} (Theorem~\ref{A:thm-existence}): proved; analytic. One reading of the proof; the
household facts behind it (Lemmas~\ref{A:lem-policy} to~\ref{A:lem-loss}) were read with the earlier notes
and their programs rerun. One input deserves a separate word: the bound on the consumption spread between
employed and unemployed households (Lemma~\ref{A:lem-dominance}) rests, for assets up to 200, on computed
certificates that were rerun and reproduced but not re-derived (margin about .0007), and, for assets above 200,
on a ratio lemma of an earlier working note of the replication package, which was read once at this stage and
whose recursion was recomputed in exact fractions (.6165 against the needed .625).
\item \emph{No exact rule in the slope rectangle} (Theorem~\ref{B:thm-family}) and \emph{the floor of
\floorfit\ppm{} for the reference rule} (Theorem~\ref{B:thm-floor}): computer-assisted, integer and rational
arithmetic with directed rounding. One reading for each; the two decisive calculations of the first were
rebuilt with separately written code, and a separately written pass over all 174,002 rows of the certificate
of the second gave a minimum of 6.0782715 against the certified 6.0782600. All 24 stages of the programs
reproduced their stored outputs. Margin of the floor: .0040875 in the final inequality.
\item \emph{The limit of aggregate tests at \floorbarrier\ppm} (Proposition~\ref{B:prop-floor-barrier}):
computer-assisted; proved by an explicit construction whose error was recomputed in a separate evaluation
(3.87803).
\item \emph{The range of capital} (Lemma~\ref{C:lem-range}), \emph{mean log capital}
(Lemma~\ref{C:lem-meanlog}), \emph{the same-population restriction} (Lemma~\ref{C:lem-same-population}) and
\emph{the first ceiling} (Theorem~\ref{C:thm-ceiling-one}): computer-assisted. Three readings, one for each
part; two core programs were translated into separately written code and tested on 756,000 cases without a
violation; a model written from the text reproduced the certified maxima to eight digits at the same cells.
All eleven stages reproduced their stored outputs byte for byte. Margins: the capital ceiling lands at
50.280218 against \Kmax; the two ceilings are 2,042.77 and 1,556.84 before rounding up.
\item \emph{The second ceiling} (Theorem~\ref{D:thm-ceiling-two}; Lemmas~\ref{D:lem-credit}
to~\ref{D:lem-potential}): computer-assisted. Five readings, one for each part, including one for the two
inherited household facts that the persistence lemma uses. The increment identity of the household potential
was reproduced exactly on a small rational economy; a separate floating-point evaluation over all 704 cells
never exceeded the certified maxima. The programs of this stage were rerun from their sources: all thirteen stages, among them the final tables and the final check, reproduced their stored outputs byte for byte, and the final check printed both bounds as stated. Margins: 8.11e-6 in the intercept of the persistence
lemma; 2.15e-5 in the row inequality of Lemma~\ref{D:lem-credit}; 848.51 and 1,832.10 squared ppm in the two
final bounds.
\item \emph{The third ceiling, \ceiladj\ppm} (Theorem~\ref{E:thm-ceiling-three}; Lemmas~\ref{E:lem-regime}
to~\ref{E:lem-eliminate}): computer-assisted. Four readings, one for each part. A brute-force search over the
unobserved job loss found no violation of the elimination bound; the household identity was re-derived by hand
and on a small test population; three cells of the household table were rebuilt row by row and 479 million
floating-point samples of one cell stayed below the certified bounds; a separately written driver around the
unmodified final checker reproduced both maxima exactly. The programs of this stage were rerun from their sources: the cash table, the three table stages and the final check all reproduced their stored outputs byte for byte, and the final check printed the two maxima, the two allowances and the bound $989{,}451.09$ squared ppm as stated. Margin: 573.91 squared ppm below
$995^2$, which is thin; .0150611 against .015 in Lemma~\ref{E:lem-regime}.
\item \emph{A miss on some history} (Theorem~\ref{F:thm-miss}, Corollary~\ref{F:cor-interval}): computer-assisted:
the envelope checks, the earnings certificate and the constants, in integer arithmetic. One reading; the program
was rerun with identical output and the constants were recomputed separately with 60 digits.
\end{itemize}}

\paragraph{What was not done.} No outside expert has read the proofs. No proof assistant was used. The
programs were not rewritten from scratch as a whole; separately written code covers the decisive steps named
above, not every table. Related work is discussed in Section~\ref{M:sec-lit}; no claim of priority is made.

{\sloppy}

\appendix

\providecommand{\rmse}{\operatorname{RMSE}}
\providecommand{\Ecal}{\mathcal E}
\providecommand{\Pcal}{\mathcal P}
\providecommand{\Ical}{\mathcal I}
\providecommand{\Wcal}{\mathcal W}
\providecommand{\Lip}{\mathrm{Lip}}
\providecommand{\one}{\mathbf 1}

\section{The economy, the equilibrium class and existence}\label{A:sec}

This annex fixes the model, the class of equilibria to which every theorem of the paper refers, and the facts
about households that the other annexes use. It then proves that the class is not empty and that, over the
class, the smallest error of log-linear rules with slopes in a given compact set is attained. It ends with
earlier, weaker bounds on aggregate capital; Annex~C sharpens them.

Two kinds of proof appear. Most steps are analytic and are written out in full. Some steps end in an exact
finite computation; these are marked ``computer-assisted''. For each one we say what the program checks, in
which arithmetic, and where it is. Program paths are relative to the root of this paper's replication package.
In every such computation, candidate coefficients or curves were first chosen with floating-point arithmetic;
that search is outside the proof. The proof consists only of the acceptance tests, which use integers, exact
fractions, or interval bounds rounded outward (directed rounding).

Numbers are written as decimals. Where a number comes from an exact computation, the decimal is rounded in the
safe direction: a ceiling up and a floor down.

\subsection{The benchmark economy}\label{A:sub-economy}

\paragraph{Time, regimes and jobs.}
Time is quarterly, $t=0,1,2,\dots$. The aggregate regime $i_t\in\{B,G\}$ (recession, expansion) is a Markov
chain with transition matrix $Q$, $Q_{ii}=7/8$ and $Q_{ij}=1/8$ for $j\ne i$. There is a unit mass of
households. Each household is unemployed ($e=0$) or employed ($e=1$). The unemployment rate is $u_B=1/10$ in
recessions and $u_G=1/25$ in expansions. With the joint states ordered $B0,B1,G0,G1$, the joint transition
matrix of regime and job status is
\begin{equation}\label{A:eq-P}
 P=\frac1{11520}
 \begin{pmatrix}
 6048&4032&360&1080\\
 448&9632&24&1416\\
 1080&360&3360&6720\\
 105&1335&280&9800
 \end{pmatrix}.
\end{equation}
Each row sums to one, and each diagonal $2\times2$ block sums to $Q_{ii}=7/8$ in each row. So the regime
transition does not depend on job status, and given the regime move $i\to j$ the job transition is
$T^{ij}_{ee'}=P_{ie,je'}/Q_{ij}$. Write $p^{ij}_e=T^{ij}_{e0}$ for the probability of unemployment tomorrow
given job status $e$ today and the regime move $i\to j$. In the order $(p^{ij}_0,p^{ij}_1)$:
\[
 BB:\ (3/5,\ 2/45),\qquad BG:\ (1/4,\ 1/60),\qquad GB:\ (3/4,\ 7/96),\qquad GG:\ (1/3,\ 1/36).
\]
Every entry lies in $[1/60,3/4]$, and $p^{ij}_0>p^{ij}_1$ for every move. The differences $p^{ij}_0-p^{ij}_1$
are $5/9$, $7/30$, $65/96$ and $11/36$ (about $.5556$, $.2333$, $.6771$, $.3056$). Summed over the next
regime, the probability of unemployment next quarter is at least $77/2304>.0334$ in every joint state (the
minimum is at $G1$); it is at most $89/160$.

\paragraph{Exact conditional flows.}
These probabilities apply after every personal history, and the population moves by exact conditional flows:
given the regime move $i\to j$, the share of today's households of type $e$ that are of type $e'$ tomorrow is
exactly $T^{ij}_{ee'}$, whatever their assets and past. One checks from \eqref{A:eq-P} that the flows carry the
prescribed unemployment rate $u_i$ into $u_j$ exactly: $u_ip^{ij}_0+(1-u_i)p^{ij}_1=u_j$ for all four moves. A
household's draw of tomorrow's job status depends only on today's regime, the regime move and its own status.

\paragraph{Technology and prices.}
Capital share $\alpha=.36$, depreciation $\delta=.025$, productivity $z_B=.99$, $z_G=1.01$. An employed household
supplies $\ell=10/9$ units of labor, so aggregate labor is $L_i=(1-u_i)\ell$: $L_B=1$, $L_G=16/15$. At aggregate
capital $k>0$ in regime $i$,
\begin{equation}\label{A:eq-prices}
 Y_i(k)=z_ik^{\alpha}L_i^{1-\alpha},\qquad F_i(k)=(1-\delta)k+Y_i(k),\qquad
 R_i(k)=1-\delta+\alpha\frac{Y_i(k)}{k},\qquad y_i(k)=\frac{32}{45}\,\frac{Y_i(k)}{L_i}.
\end{equation}
Here $Y_i$ is output, $F_i$ total resources (output plus undepreciated capital), $R_i$ the gross return on
capital and $y_i=(1-\alpha)\ell Y_i/L_i$ the income of an employed household. There is no unemployment benefit.
For $k>0$ the identity
\begin{equation}\label{A:eq-cashsum}
 R_i(k)\,k+(1-u_i)\,y_i(k)=F_i(k)
\end{equation}
holds, because $(1-u_i)(32/45)/L_i=(1-\alpha)$ in both regimes. So when mean assets equal $k$, total cash equals
total resources. Output in expansions exceeds output in recessions at equal capital, $Y_G/Y_B=(1.01/.99)
(16/15)^{.64}>1$; hence $F_G>F_B$ and $R_G>R_B$. Both $F_i(k)/k$ and $R_i$ decrease in $k$. We write
$\beta=.99$ for the discount factor and $\rho_i(k)=\beta R_i(k)$ for the discounted gross return. Note that
$1-\beta=.01$; this is the source of the constant $.01$ below.

\paragraph{The household problem.}
A household with assets $a\ge0$ and job status $e$ in regime $i$ at capital $k$ has cash on hand
\[
 x=R_i(k)\,a+e\,y_i(k).
\]
It chooses consumption $c\ge0$ and saving $s\ge0$ with $c+s=x$. Saving is chosen before tomorrow's regime and
job status are drawn and becomes tomorrow's assets, $a'=s$. There is no borrowing. The household maximizes
$\E\sum_{t\ge0}\beta^t\log c_t$, taking as given the prices at every node of the tree of future regimes. Prices at
a node depend on the capital stock at that node through \eqref{A:eq-prices}.

\paragraph{Timing and market clearing.}
At date $t$ the regime $i_t$ and each household's status are known and capital $K_t$ is given (it was chosen at
$t-1$). Households choose; mean saving is next capital $K_{t+1}$. Then $i_{t+1}$ is drawn from $Q(i_t,\cdot)$ and
job statuses move by the flows $T^{i_ti_{t+1}}$. Capital is therefore predetermined: $K_{t+1}$ is the same in
both continuations $i_{t+1}=B,G$. Market clearing at every date means
\begin{equation}\label{A:eq-clearing}
 K_t=\int a\,d\mu_t,\qquad K_{t+1}=\int s\,d\mu_t,
\end{equation}
where $\mu_t$ is the cross-sectional distribution of $(a,e)$. By \eqref{A:eq-cashsum}, the goods market then
clears: $C_t+K_{t+1}=F_{i_t}(K_t)$, with $C_t$ mean consumption. Labor is supplied inelastically, so the labor
market clears by the prescribed shares.

\paragraph{Admissible populations.}
A distribution $\mu$ of $(a,e)$ is admissible in regime $i$ if assets are nonnegative, the unemployed share is
$u_i$, mean assets are finite and strictly positive, and cash is positive for almost every household. The last
condition excludes positive mass at $(a,e)=(0,0)$: such households would have zero consumption and utility
$-\infty$. An employed household with zero assets is admissible.

\paragraph{The question in this notation.}
A \emph{capital-and-regime rule} is a pair $f=(f_B,f_G)$ of positive Borel functions on $(0,\infty)$; it
forecasts next capital by $f_{i_t}(K_t)$. A \emph{log-linear rule} has $\log f_i(K)=a_i+b_i\log K$. The
\emph{reference rule} is the log-linear rule
\begin{equation}\label{A:eq-fitted}
 f^{\rm ref}_i(K)=K\left(\frac{k^*_i}{K}\right)^{\gamma_i},\qquad k^*=(36.61,\ 42.46),\qquad
 \gamma=(.035,\ .037),
\end{equation}
that is, $\log f^{\rm ref}_i(K)=\log K+\gamma_i(\log k^*_i-\log K)$, with slopes $b=1-\gamma=(.965,.963)$ and rest
points $k^*_i$. Its coefficients were chosen for this paper as a representative rule of the log-linear form
that the literature fits to simulated data; Section~\ref{M:sec-economy} compares it with the printed rules. It is
not claimed to be the best-fitting rule of the benchmark, and no simulated accuracy of it is used or claimed.
Elsewhere in the paper $X=\log K$; in this annex the letter $X$ denotes a public state
(Section~\ref{A:sub-class}), and log capital is written $\log K$.

\subsection{The equilibrium class and the forecast error}\label{A:sub-class}

\paragraph{The public state.}
Let $\Wcal$ be the set of finite words over $\{B,G\}$, including the empty word $\varnothing$. A \emph{capital
tree} is a family $\kappa=(\kappa_w)_{w\in\Wcal}$ of positive numbers with
\begin{equation}\label{A:eq-sibling}
 \kappa_{wB}=\kappa_{wG}\qquad\text{for every }w\in\Wcal .
\end{equation}
The label $\kappa_\varnothing=k$ is current capital; $\kappa_w$ is the capital stock at the node reached by the
regime sequence $w$. Condition \eqref{A:eq-sibling} says that capital is predetermined: the stock at a node does
not depend on the regime drawn at that node. We write $k'=\kappa_B=\kappa_G$ for next capital. A \emph{public
state} is a triple $X=(i,\mu,\kappa)$ of the current regime, the current distribution of $(a,e)$ and a capital
tree. The tree lists contingent capital stocks for every sequence of future regimes; it does not reveal which
sequence will occur. Given $X$, the prices at every future node are known through \eqref{A:eq-prices}.

\paragraph{The update.}
On a tree whose labels lie in a compact subinterval of $(0,\infty)$, each household problem has a unique optimal
plan (Lemma~\ref{A:lem-policy} below). Write $s^X_e(a)$ for optimal saving at the root of $X$ by a household
with assets $a$ and status $e$. For a regime $j$ define the update $U_jX=(j,\mu_j,\kappa^{(j)})$: the tree
moves to the subtree below $j$, $\kappa^{(j)}_w=\kappa_{jw}$; and $\mu_j$ is the law of
$(s^X_e(a),e')$ when $(a,e)\sim\mu$ and $e'$ is drawn from $T^{ij}(e,\cdot)$. The update is defined whether or
not markets clear.

\begin{definition}[Strictly stationary sequential equilibrium]\label{A:def-equilibrium}
A \emph{strictly stationary sequential equilibrium} of the benchmark (in short, a \emph{stationary
equilibrium}) is a strictly stationary Markov process $X_t=(i_t,\mu_t,\kappa_t)$ of public states such that:
\begin{enumerate}
 \item[(i)] \emph{Productivity is the only new aggregate shock.} Given the past, $i_{t+1}$ is drawn from
 $Q(i_t,\cdot)$, and $X_{t+1}=U_{i_{t+1}}X_t$. Given the history of regimes and the initial state, the
 aggregate path is deterministic; there are no sunspots.
 \item[(ii)] \emph{Households optimize.} The saving rules in the update are the households' unique optimal
 plans at the prices of the state's own tree (finite expected discounted utility from every state reached).
 \item[(iii)] \emph{Markets clear.} Almost surely, at every date and at every node of the continuation tree,
 mean assets equal the capital label: $\int a\,d\mu_t=\kappa_{t,\varnothing}=K_t$. In particular
 \eqref{A:eq-clearing} holds and $K_{t+1}=\kappa_{t,B}$.
 \item[(iv)] \emph{Populations are admissible.} Almost surely $\mu_t$ is admissible in regime $i_t$.
\end{enumerate}
Its law is the law $\pi$ of $X_0$, which is invariant under the transition $X\mapsto U_jX$ with probability
$Q_{ij}$. Strict stationarity means that the joint law of $(X_t,X_{t+1},\dots)$ does not depend on $t$.
\end{definition}

\paragraph{What the class contains and what is not proved.}
The public state includes the regime, the whole population and the whole contingent tree of future capital. The
definition does not require that next capital, or the tree, be a function of the regime and the population. So
the class is wider than the recursive equilibria of Krusell and Smith (1998), whose state is the regime and the
wealth distribution, with a law of motion for the distribution. If such a recursive equilibrium with an
invariant law exists, it defines a stationary equilibrium in the sense of Definition~\ref{A:def-equilibrium}
(the tree is then a function of the regime and the distribution), so every bound that holds for the class holds
for it. Theorem~\ref{A:thm-existence} proves that the class is not empty. We do \emph{not} prove:
\begin{itemize}
 \item uniqueness, either of the equilibrium given the population or of the invariant law;
 \item existence of an equilibrium whose state is the regime and the wealth distribution alone, that is, a
 recursive equilibrium in the sense of Krusell and Smith (1998);
 \item that the state is a function of the infinite past of productivity alone. A stationary law may carry an
 inherited tree.
\end{itemize}
Equilibria with extrinsic randomness (sunspots) are outside the class by (i). Every theorem in this paper that
says ``in every stationary equilibrium'' refers to Definition~\ref{A:def-equilibrium}.

\paragraph{The forecast error.}
Along a stationary equilibrium, for a capital-and-regime rule $f$, write the one-quarter log error as
\[
 \eps_t(f)=\log K_{t+1}-\log f_{i_t}(K_t).
\]
It is not centered: a systematic bias of the rule is part of the error.

\begin{definition}[Long-run root mean square log error]\label{A:def-error}
Let $\pi$ be the law of a stationary equilibrium and $f$ a capital-and-regime rule.
\begin{enumerate}
 \item[(a)] The \emph{stationary RMS log error} is $\rmse_\pi(f)=\big(\E_\pi[\eps_0(f)^2]\big)^{1/2}$, the
 expectation taken under the stationary law. By stationarity it equals $(\E[\eps_t(f)^2])^{1/2}$ at every
 date. It includes the bias $\E_\pi[\eps_0(f)]$, because
 $\rmse_\pi(f)^2=\operatorname{Var}_\pi(\eps_0(f))+(\E_\pi\eps_0(f))^2$.
 \item[(b)] Along one path of an equilibrium, the \emph{upper} and \emph{lower long-run sample RMS log errors}
 are
 \[
 \overline{\rmse}(f)=\limsup_{n\to\infty}\Big(\frac1n\sum_{t=0}^{n-1}\eps_t(f)^2\Big)^{1/2},\qquad
 \underline{\rmse}(f)=\liminf_{n\to\infty}\Big(\frac1n\sum_{t=0}^{n-1}\eps_t(f)^2\Big)^{1/2}.
 \]
\end{enumerate}
Errors are reported in parts per million of log capital: $1\ppm=10^{-6}$ log units. A floor is a lower bound,
valid in every stationary equilibrium, on $\rmse_\pi(f)$ (and, where stated, almost surely on
$\underline{\rmse}(f)$); a ceiling is an upper bound on $\rmse_\pi(f)$ (and, where stated, almost surely on
$\overline{\rmse}(f)$). A ceiling on the root mean square error is not a bound on the error of each quarter.
\end{definition}

For a log-linear rule, $\eps_t=\log K_{t+1}-a_{i_t}-b_{i_t}\log K_t$. With intercepts fitted to a sample and zero mean residual in each
regime, $\rmse_\pi$ equals the pooled residual standard deviation; for a rule with given coefficients, such as
\eqref{A:eq-fitted}, it also contains the bias. The figure of about \believedppm{} ppm (\believed) is the in-sample regression error that Krusell and Smith
(1998) report for their own rule, with coefficients fitted to a simulated sample. It is not an accuracy of the
reference rule, and it is not an input to any proof here.

\subsection{Household facts}\label{A:sub-household}

The lemmas of this subsection are used throughout the paper. Lemmas~\ref{A:lem-policy}, \ref{A:lem-euler} and
\ref{A:lem-order} are analytic and hold on any capital tree with labels in a compact subinterval of
$(0,\infty)$; they hold in particular at every state of a stationary equilibrium. Lemmas~\ref{A:lem-dominance},
\ref{A:lem-tails} and \ref{A:lem-loss} hold in every stationary equilibrium and are partly computer-assisted.

Fix a capital tree with labels in $[l,H]$, $0<l<H<\infty$. Prices are then bounded: $R_j\ge1-\delta=.975$, and
$y_j$ lies between positive bounds $y_{\min}$ and $y_{\max}$. At a node with joint state $v=(i,e)$ and child
policies $c_{w}$ at the child joint states $w=(j,e')$, define for $s>0$ the \emph{Euler value}
\begin{equation}\label{A:eq-J}
 J_v(s)=\Big(\beta\sum_{w=(j,e')}P_{vw}\,\frac{R_j}{c_w(R_js+e'y_j)}\Big)^{-1},
\end{equation}
with $R_j,y_j$ evaluated at next capital $k'$ in regime $j$; set $J_v(0)=0$.

\begin{lemma}[Shape of the cash policies]\label{A:lem-policy}
On a capital tree with labels in a compact subinterval of $(0,\infty)$, from every node, joint state and
positive cash the household problem has a unique optimal plan, with finite expected discounted utility. Write
$c(x)$ and $s(x)=x-c(x)$ for the consumption and saving policies in cash at a node and joint state, extended by
$c(0)=s(0)=0$. Then:
\begin{enumerate}
 \item[(a)] $c$ is nondecreasing and concave on $[0,\infty)$; $s$ is nondecreasing and convex.
 \item[(b)] $c(x)\ge.01x$; every secant slope of $c$ lies in $[.01,1]$; every secant slope of $s$ lies in
 $[0,.99]$. In particular $s(x)\le\beta x$.
 \item[(c)] (Concave through zero.) For $s\ge0$ and $y\ge0$, the map $r\mapsto c(rs+y)/r$ is nonincreasing on
 $r>0$, and $y\mapsto c(rs+y)$ is nondecreasing. Equivalently, for $r_2>r_1>0$,
 $c(r_1s+y)\ge(r_1/r_2)\,c(r_2s+y)$.
 \item[(d)] As a function of assets $a$ at return $R$, saving $a\mapsto s(Ra+ey)$ is convex and nondecreasing
 with secant slopes in $[0,.99R]$.
 \item[(e)] The policy is jointly continuous in cash and in the tree labels (labels converging coordinatewise),
 and the convergence is uniform on compact cash intervals.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Construction.} Define an operator $\mathcal T$ on families of child consumption functions, one at every
node and joint state of the tree: given the functions $f$ at all nodes, $\mathcal T f$ at a node is
$x\mapsto J^f_v(s)$, where $J^f_v$ is \eqref{A:eq-J} with $c_w$ replaced by the children's $f_w$ and $s$ solves
$s+J^f_v(s)=x$. We apply $\mathcal T$ simultaneously at all nodes. Start one sequence at $f^0(x)=.01x$ and
another at $\bar f^0(x)=x$, at every node and state.

\emph{Well posed and bounded.} Suppose every child function satisfies $.01x\le f_w(x)\le x$ and is continuous,
nondecreasing and positive at positive cash. Then $J^f_v$ is continuous and strictly increasing on $(0,\infty)$.
On an unemployment outcome, $f_w(R_js)\le R_js$, so $R_j/f_w(R_js)\ge1/s$. The probability of unemployment next
quarter exceeds $.03$ in every joint state, so
\[
 \frac1{J^f_v(s)}\ge\beta(.03)\frac1s,\qquad\text{that is}\qquad J^f_v(s)\le\frac{s}{.03\beta}.
\]
Hence $J^f_v(s)\to0$ as $s\to0$, so $J^f_v$ is continuous on $[0,\infty)$ with $J^f_v(0)=0$; $s+J^f_v(s)$ is
continuous, strictly increasing, zero at zero and unbounded, so $s+J^f_v(s)=x$ has a unique root $s(x)$, which
is continuous and strictly increasing in $x$. From the last display, $x=s+J\le s(1+1/(.03\beta))$, so
$s(x)\ge.0288x\ge.02x$. On the other side, $f_w(x)\ge.01x$ gives $R_j/f_w(R_js+e'y_j)\le100/s$, hence
$J^f_v(s)\ge s/(100\beta)$, and $c=J\ge s/99=(x-c)/99$, that is $c\ge.01x$. Also $c=x-s\le x$. So $\mathcal T$
maps the set of such families into itself.

\emph{Order.} If $f\le g$ pointwise at every child, then $J^f_v\le J^g_v$, so the root $s$ is weakly smaller and
$c=x-s$ weakly larger under $g$: $\mathcal T$ preserves order. Since $\mathcal Tf^0\ge f^0$ and
$\mathcal T\bar f^0\le\bar f^0$, the sequences $f^n=\mathcal T^nf^0$ and $\bar f^n=\mathcal T^n\bar f^0$ are
respectively nondecreasing and nonincreasing in $n$, with $f^n\le\bar f^n$.

\emph{Shape is preserved.} The weighted harmonic mean $H(u)=(\sum_kp_k/u_k)^{-1}$ of positive numbers satisfies
\[
 H(u)=\min\Big\{\sum_kb_k^2\frac{u_k}{p_k}:\ \sum_kb_k=1\Big\},
\]
by the Cauchy--Schwarz inequality, with equality for $b_k$ proportional to $p_k/u_k$. As a minimum of linear
functions it is concave, and it is nondecreasing in each argument. If each child $f_w$ is concave and
nondecreasing, so is $s\mapsto f_w(R_js+e'y_j)/(\beta R_j)$, and $J^f_v=H$ of these is concave and nondecreasing.
Then $s\mapsto s+J^f_v(s)$ is concave and increasing, so its inverse $x\mapsto s(x)$ is convex and increasing, and
$c=x-s$ is concave. Since $J$ is nondecreasing, $c=J(s(x))$ is nondecreasing; since $s$ is nondecreasing and
$c+s=x$, both are $1$-Lipschitz. The starting functions are concave, so every $f^n$ and $\bar f^n$ is concave,
nondecreasing, $1$-Lipschitz and between $.01x$ and $x$.

\emph{Limits solve the Euler recursion.} The limits $f^\infty=\lim f^n$ and $\bar f^\infty=\lim\bar f^n$ exist
pointwise, are concave, nondecreasing, $1$-Lipschitz and between $.01x$ and $x$. By the common Lipschitz bound the
convergence is uniform on compact cash intervals, so $J^{f^n}_v\to J^{f^\infty}_v$ uniformly on compact
subintervals of $(0,\infty)$, the roots converge, and the limits satisfy $f^\infty=\mathcal Tf^\infty$ and
$\bar f^\infty=\mathcal T\bar f^\infty$ at every positive cash.

\emph{Both limits are optimal; they coincide.} Take either limit $f$ and the plan it generates from cash $x_0>0$:
$c_t=f(x_t)$ and $s_t=x_t-c_t$ at the node and state of date $t$. By the bounds above $s_t\ge.02x_t$, and next cash
is at least $R\,s_t\ge.975(.02)x_t$; so $x_t\ge x_0(.0195)^t>0$, and the Euler equation
\begin{equation}\label{A:eq-euler}
 \frac1{c_t}=\beta\,\E_t\Big[\frac{R_{t+1}}{c_{t+1}}\Big]
\end{equation}
holds at every date, because $f=\mathcal Tf$ states exactly this at positive cash. Cash grows at most
geometrically, $x_{t+1}\le R_{\max}x_t+y_{\max}$, and $c_t\ge.01x_t$; so $|\log c_t|$ grows at most linearly in
$t$ and the expected discounted sum of $|\log c_t|$ is finite. For every feasible plan the positive parts of
$\log\widetilde c_t\le\log\widetilde x_t$ have a finite expected discounted sum by the same upper recursion. Let
$(\widetilde c_t,\widetilde s_t)$ be any feasible plan from the same cash with positive consumption (a plan with
zero consumption at a node of positive probability has utility $-\infty$). Put $\Delta s_t=s_t-\widetilde s_t$ and
$\Delta s_{-1}=0$; then $\widetilde c_t-c_t=\Delta s_t-R_t\Delta s_{t-1}$. Concavity of $\log$ gives
\[
 \E\sum_{t=0}^n\beta^t(\log\widetilde c_t-\log c_t)\le\E\sum_{t=0}^n\beta^t\frac{\Delta s_t-R_t\Delta s_{t-1}}{c_t}
 =\beta^n\E\Big[\frac{\Delta s_n}{c_n}\Big]\le99\beta^n .
\]
The equality uses \eqref{A:eq-euler}: $\Delta s_{t-1}$ is known at $t-1$, so
$\E[\beta^tR_t\Delta s_{t-1}/c_t]=\E[\beta^{t-1}\Delta s_{t-1}/c_{t-1}]$, and the sum telescopes. The last
inequality uses $\Delta s_n\le s_n\le99c_n$, which is $c\ge.01x$. All expectations are finite sums over the
finitely many regime and job histories of length $n$. Letting $n\to\infty$ shows that no feasible plan does
better. The objective is strictly concave and every finite history has positive probability, so the optimal
plan is unique. Hence the plans of $f^\infty$ and $\bar f^\infty$ coincide, and $f^\infty=\bar f^\infty=:c$ at
every node, state and positive cash.

\emph{Properties (a)--(b).} They hold for $c$ as limits of the iterates. For the slopes: $c$ is concave on
$[0,\infty)$ and $c(x)\ge.01x$ on the whole half-line. For $x<x'$ and any $X>x'$, concavity gives
$(c(x')-c(x))/(x'-x)\ge(c(X)-c(x))/(X-x)$, and the right side is at least $(.01X-c(x))/(X-x)\to.01$ as
$X\to\infty$. So every secant slope of $c$ is at least $.01$, and at most $1$ because $s$ is nondecreasing. Hence
the secant slopes of $s=x-c$ lie in $[0,.99]$, and $s(x)\le.99x=\beta x$ follows from $c(x)\ge.01x$.

\emph{Property (c).} Let $0<r_1<r_2$. By concavity and $c(y)\ge c(0)=0$,
\[
 c(r_1s+y)=c\Big(\tfrac{r_1}{r_2}(r_2s+y)+\big(1-\tfrac{r_1}{r_2}\big)y\Big)
 \ge\tfrac{r_1}{r_2}\,c(r_2s+y)+\big(1-\tfrac{r_1}{r_2}\big)c(y)\ge\tfrac{r_1}{r_2}\,c(r_2s+y).
\]
Dividing by $r_1$ gives the monotonicity in $r$; monotonicity in $y$ is (a).

\emph{Property (d).} $a\mapsto Ra+ey$ is affine with slope $R$, and $s$ is convex with slopes in $[0,.99]$.

\emph{Property (e).} At depth $n$, each iterate $f^n$ and $\bar f^n$ at a node depends only on the finitely many
labels within $n$ generations below it. By induction it is jointly continuous in cash and these labels: the Euler
value is continuous in $(s,\text{labels})$, and the root of a continuous, strictly increasing equation is
continuous in its parameters. The limit $c$ is the increasing limit of the continuous $f^n$, hence lower
semicontinuous, and the decreasing limit of the continuous $\bar f^n$, hence upper semicontinuous, jointly in
cash and labels under coordinatewise convergence. So $c$ is jointly continuous. On a compact set of cash levels
and the compact label box this continuity is uniform.
\end{proof}

The proof is the one of \prog{code/floor/previous/prior/evidence/now_review/existence.md}, Section~1. An earlier proof by
finite horizons and diagonal limits (\prog{code/floor/previous/prior/evidence/ks_path/prior/existence/existence.md},
Section~2) gives the same conclusions. The independence of the two is limited: both use the same harmonic-mean
representation, the same bounds $.01x$ and $.02x$, the same ordering argument and the same verification identity.

\begin{lemma}[Euler equation, positive saving and Euler inversion]\label{A:lem-euler}
Under the hypotheses of Lemma~\ref{A:lem-policy}, at every node and joint state $v=(i,e)$:
\begin{enumerate}
 \item[(a)] (Positive saving.) At positive cash $x$, saving is positive: $s(x)\ge.02x$. A plan with zero saving
 at positive cash has utility $-\infty$, since unemployment next quarter has probability above $.03$ and then
 brings zero cash.
 \item[(b)] (Euler equation.) At positive cash, $1/c(x)=\beta\sum_wP_{vw}R_j/c_w(R_js(x)+e'y_j)$ with equality.
 \item[(c)] (Euler inversion.) $J_v$ of \eqref{A:eq-J}, built with the true child policies, is nondecreasing,
 concave and zero at zero. For every $s\ge0$ the point $(s+J_v(s),J_v(s))$ lies on the graph of $c$: the
 household with cash $s+J_v(s)$ saves $s$ and consumes $J_v(s)$.
 \item[(d)] (Ordinates.) If $w\le J_v(s)$, then $c(s+w)\ge w$, and every chord through such points and the
 origin lies below $c$. If $u\ge J_v(s)$, then $c(x)\le\max\{x-s,\,u\}$ for every $x\ge0$.
 \item[(e)] (Aggregate Euler inequality.) In a stationary equilibrium, almost surely at every date,
 \begin{equation}\label{A:eq-aggeuler}
 C_t\le\sum_jQ_{i_tj}\,\frac{C_{t+1,j}}{\beta R_j(K_{t+1})},
 \end{equation}
 where $C_{t+1,j}$ is mean consumption at the child node with regime $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) were shown in the proof of Lemma~\ref{A:lem-policy}: the true policy is the fixed point
$c=\mathcal Tc$, and the bound $s\ge.0288x$ holds at the fixed point. (c) is the definition of
$\mathcal T$ at the fixed point, with the shape shown there. (d) Let $w\le J_v(s)$ and $x_0=s+J_v(s)$, so
$c(x_0)=J_v(s)$. Since $c$ is $1$-Lipschitz and $s+w\le x_0$, $c(s+w)\ge c(x_0)-(x_0-s-w)=w$. Chords below
concave functions stay below them, and $c(0)=0$. For the upper ordinate let $x\ge0$ and $\sigma=s(x)$. If
$\sigma\le s$, then $c(x)=J_v(\sigma)\le J_v(s)\le u$. If $\sigma>s$, then $c(x)=x-\sigma<x-s$.
(e) By (b), $c$ is the weighted harmonic mean of the numbers $c_w/(\beta R_j)$ with weights $P_{vw}$, and a
harmonic mean is at most the arithmetic mean:
\[
 c\le\sum_wP_{vw}\frac{c_w(R_js+e'y_j)}{\beta R_j}
 =\sum_jQ_{ij}\frac1{\beta R_j(k')}\sum_{e'}T^{ij}_{ee'}c_{(j,e')}(R_js+e'y_j).
\]
Integrate over the population. By exact flows, the integral of the inner sum is mean consumption of the child
population at regime $j$. All terms are integrable since $0\le c\le x$ and mean cash is finite. The inequality
holds at almost every state because almost every household has positive cash (Lemma~\ref{A:lem-tails}(a)).
\end{proof}

\begin{lemma}[Employed and unemployed at common cash]\label{A:lem-order}
Under the hypotheses of Lemma~\ref{A:lem-policy}, at every node in regime $i$ and every cash $x\ge0$,
\begin{enumerate}
 \item[(a)] $c_{i1}(x)\ge c_{i0}(x)$: at common cash, the employed consume at least as much as the unemployed;
 equivalently $J_{i1}(s)\ge J_{i0}(s)$ and $s_{i1}(x)\le s_{i0}(x)$;
 \item[(b)] for every $x\ge0$ and $y>0$, $c_{i1}(x+y)-c_{i0}(x)\ge.01y$. In particular, at a child node in regime
 $j$, an employed and an unemployed child with the same assets $a$ have consumption differing by at least
 $.01y_j(k')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We show that $\mathcal T$ preserves the ordering, starting from the iterates of the proof of
Lemma~\ref{A:lem-policy}; for both starting families the two job states have the same function, so the order
holds with equality. Suppose that at every child regime $j$, $f_{j1}\ge f_{j0}$ and $f_{j1}$ is nondecreasing.
For a parent of status $e$ the sum in \eqref{A:eq-J} is
\[
 \sum_jQ_{ij}R_j\Big[\frac{p^{ij}_e}{f_{j0}(R_js)}+\frac{1-p^{ij}_e}{f_{j1}(R_js+y_j)}\Big].
\]
Since $f_{j1}(R_js+y_j)\ge f_{j1}(R_js)\ge f_{j0}(R_js)$, the bracket is nondecreasing in $p^{ij}_e$. The factor
$Q_{ij}$ is the same for both parents, and $p^{ij}_1<p^{ij}_0$ for all moves. So the sum is smaller for the
employed parent and $J_{i1}\ge J_{i0}$. At given cash $x$ the root $s_{i1}$ of $s+J_{i1}(s)=x$ is then at most
$s_{i0}$, so $c_{i1}(x)=x-s_{i1}\ge x-s_{i0}=c_{i0}(x)$. The order passes to the limit.
(b) $c_{i1}(x+y)-c_{i0}(x)\ge c_{i1}(x+y)-c_{i1}(x)\ge.01y$ by (a) and Lemma~\ref{A:lem-policy}(b).
\end{proof}

Part (a) compares households at the same \emph{cash}. At the same \emph{assets} the employed have more cash, and
whether they also save more is a different question. It does not follow from (a) or from the higher cash alone;
it follows from the computed bound on the consumption spread in Lemma~\ref{A:lem-dominance}.

\paragraph{Notation for stationary equilibria.}
In a stationary equilibrium the policies at a state $X$ are the optimal policies on the tree of $X$; we write
$c^X_e$, $s^X_e$. They depend on the whole public state, not only on $(i,K)$. Lemmas~\ref{A:lem-policy} to
\ref{A:lem-order} apply at every state, because the labels lie in $[10^{-4},400]$ almost surely
(Theorem~\ref{A:thm-existence}(a)).

\begin{lemma}[Employed hold more, and save at least .17 more]\label{A:lem-dominance}
In every stationary equilibrium, almost surely at every date and every node of the continuation tree:
\begin{enumerate}
 \item[(a)] (Spread at equal assets; computer-assisted.) For all $a\ge0$,
 $\Delta_i(a)=c_{i1}(R_ia+y_i)-c_{i0}(R_ia)\le2.37$, with prices at current capital.
 \item[(b)] (Saving at equal assets.) $s_{i1}(a)-s_{i0}(a)\ge.17$ for all $a\ge0$, where $s_{ie}(a)$ is saving
 at assets $a$.
 \item[(c)] (Dominance.) The conditional law of assets among employed households first-order stochastically
 dominates the conditional law among unemployed households.
 \item[(d)] The law of saving among the employed dominates the law of saving among the unemployed shifted up by
 $.17$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $0\le a\le200$ this is an exact finite computation. The program builds lower and upper cash
consumption curves with the Euler ordinates of Lemma~\ref{A:lem-euler}(d), for one global capital floor $36$ and
one global ceiling $50.9$, using Lemma~\ref{A:lem-policy}(c) to choose the safe prices: high return and low wage
for lower ordinates, the reverse for upper ordinates. Lower curves start at $.01x$ and take $1{,}250$ updates;
upper curves start from a large constant and are iterated until the integers stop changing. For each asset cell
$[n/100,(n+1)/100]$, $n<20{,}000$, it evaluates the employed upper curve at cash $R_i(36)(n+1)/100+y_i(50.9)$
rounded up and the unemployed lower curve at $R_i(50.9)n/100$ rounded down. The largest differences are
$2.36927470$ (recession) and $2.35473172$ (expansion). Arithmetic: integers in units of $10^{-8}$, prices
enclosed by comparisons of 25th powers, reciprocals rounded up and Euler values rounded down. Programs:
\prog{code/floor/previous/prior/evidence/ix_households/verify.py}, which calls the kernels
\prog{code/floor/previous/prior/evidence/ks_path/forecast/floor.cpp} and \prog{code/floor/previous/prior/evidence/ks_path/price/upper.cpp}.
For $a\ge200$ the bound $\Delta_i(a)<.625$ follows from a ratio lemma for large wealth
(\prog{code/floor/previous/prior/evidence/ks_path/prior/critical/near.md}, Sections~1--2) by a backward recursion over 16
steps, also checked by \prog{code/floor/previous/prior/evidence/ix_households/verify.py}. That lemma is used with its constants, not only its sign: the ratio
recursion $d_i(a)\le h+(1+h)\max_j(p^{ij}_0-p^{ij}_1)d'_j(s_0(a))$, $h=y/(Ra)$, for
$d_i(a)=(c_{i1}(R_ia+y_i)/c_{i0}(R_ia)-1)_+$, the initial estimate $d_i(a)\le1100/a$, and the consumption bound
$c_{i0}(R_ia)\le.031a+6.3$ from the budget over 40 quarters. These inputs are proved in that note and are not
reproduced here. The computation uses $36\le K\le50.9$, which holds by
Proposition~\ref{A:prop-range}. The margin to $2.37$ is thin (about $.0007$, for $a\le200$), but the uses below
need only a bound below $y_i(36)-.17\ge2.379$. Without part (a) at all assets, even the sign in (b) is not
established: the higher cash of the employed alone does not give it.

(b) $s_{i1}(a)-s_{i0}(a)=\big(R_ia+y_i-c_{i1}(R_ia+y_i)\big)-\big(R_ia-c_{i0}(R_ia)\big)=y_i(K)-\Delta_i(a)$.
Wages increase in capital and $K>36$, so $y_i(K)\ge y_i(36)\ge2.549$; hence the difference is at least
$2.549-2.37>.17$. (With the exact maxima of (a) the difference is at least $.188$ in recessions and $.194$ in
expansions.) This is where (a) is needed: it is the computed spread, not the higher cash of the employed, that
makes the employed save more at equal assets.

(c) At a public state, let $\mu_e$ be the conditional law of assets given status $e$, and
\[
 \mathsf D=\inf\E[(A_0-A_1)_+],
\]
the infimum over all couplings of $A_0\sim\mu_0$, $A_1\sim\mu_1$. For any coupling,
$(A_0-A_1)_+=\int_0^\infty\one\{A_0>t\ge A_1\}\,dt$, and the probability of the event is at least
$(\mu_0(t,\infty)-\mu_1(t,\infty))_+$. The quantile coupling (both drawn from one uniform variable) attains
this at every $t$ at once. So $\mathsf D=\int_0^\infty(\mu_0(t,\infty)-\mu_1(t,\infty))_+dt$, a measurable
function of the state, and $\mathsf D=0$ if and only if $\mu_1$ dominates $\mu_0$. Also
$\mathsf D\le\E A_0\le K/u_i\le50.9/.04$, finite.

Fix the move $i\to j$. By exact flows, the child conditional laws are mixtures of the two parent saving laws
$\widetilde\mu_e$ (the laws of $s_{ie}(A_e)$): the unemployed child law is
$r_0\widetilde\mu_0+(1-r_0)\widetilde\mu_1$ and the employed child law is $r_1\widetilde\mu_0+(1-r_1)\widetilde\mu_1$,
with
\[
 r_0=\frac{u_ip^{ij}_0}{u_j},\qquad r_1=\frac{u_i(1-p^{ij}_0)}{1-u_j}.
\]
One has $r_0\ge r_1$ (this is $p^{ij}_0\ge u_j$, which holds since $u_j$ is a mixture of $p^{ij}_0$ and the
smaller $p^{ij}_1$); the differences $r_0-r_1$ are about $.5556$, $.5469$, $.2889$, $.3056$, all at most $.5556$.
Couple the common parts $r_1\widetilde\mu_0$ and $(1-r_0)\widetilde\mu_1$ identically. Couple the remaining mass
$r_0-r_1$ ($\widetilde\mu_0$ against $\widetilde\mu_1$) by drawing $(A_0,A_1)$ from the quantile coupling of
$(\mu_0,\mu_1)$ and applying $s_{i0}$ and $s_{i1}$. If $A_0\le A_1$, then $s_{i0}(A_0)\le s_{i0}(A_1)<s_{i1}(A_1)$
by (b). If $A_0>A_1$, then $s_{i0}(A_0)-s_{i1}(A_1)\le s_{i0}(A_0)-s_{i0}(A_1)\le.99R_i(A_0-A_1)$ by
Lemma~\ref{A:lem-policy}(d), and $.99R_i(K)\le.99R_G(36)<1.004$. So the child value satisfies
\[
 \mathsf D'\le(r_0-r_1)(1.004)\,\mathsf D\le.558\,\mathsf D .
\]
In a stationary equilibrium $\mathsf D_t$ is a function of the stationary state, so $\E\mathsf D_{t+1}=\E\mathsf
D_t<\infty$; with $\mathsf D_{t+1}\le.558\mathsf D_t$ this forces $\E\mathsf D_t=0$, so $\mathsf D_t=0$ almost
surely at each date, and hence at all (countably many) dates and nodes at once.

(d) In the quantile coupling $A_1\ge A_0$ almost surely; then $s_{i1}(A_1)\ge s_{i1}(A_0)\ge s_{i0}(A_0)+.17$.
\end{proof}

The proof is \prog{code/floor/previous/prior/evidence/ix_households/households.md}, Sections~1--2, where the contraction
factor is stated as $.76$; the computation above gives the sharper $.558$, and either suffices.

\begin{lemma}[Lower tails of cash and assets]\label{A:lem-tails}
In every stationary equilibrium, almost surely at every date:
\begin{enumerate}
 \item[(a)] (Analytic.) Almost every household has positive cash. For every $n\ge1$, the share of households whose
 cash is below $y_{\min}(.02\times.975)^{\,n-1}$ is at most $(3/4)^{n-1}$, where $y_{\min}>0$ is the smallest
 employed income on the capital range. Consequently the negative part of $\log c$ is integrable over the
 population, uniformly over almost all states.
 \item[(b)] (Conditional distribution bounds; computer-assisted.) Upper bounds on the conditional distribution
 functions of assets given the joint state are obtained by a backward recursion over $500$ quarters. In either
 regime, the share of households with assets below $1,2,3,5,7$ is at most $.014180$, $.035456$, $.067750$,
 $.177953$, $.380851$, and the richest tenth holds at most a share $.895701$ of capital. With the stronger
 capital ceiling $53$ of part (c), the bounds become $.012083$, $.031215$, $.058675$, $.156882$, $.332857$ (and
 $.781866$ below $10$), with top-tenth share at most $.874284$. These refined numbers are not used elsewhere in
 this paper.
 \item[(c)] (Wealth above 18; computer-assisted.) The cross-sectional mean excess above $18$ satisfies
 \[
 T_{18}=\int(a-18)_+\,d\mu_t\le37.1,
 \]
 and $K_t\le53$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A household employed at some date has cash at least $y_{\min}$ then. By Lemma~\ref{A:lem-euler}(a) and
$R\ge.975$, next cash is at least $.975\,s\ge.975(.02)x$; so $r$ quarters later its cash is at least
$y_{\min}(.0195)^r$. Hence cash below $y_{\min}(.0195)^{n-1}$ requires unemployment in each of the last $n$
quarters. Under exact flows, the share of today's households that were unemployed in each of the last $n$
quarters is at most $(3/4)^{n-1}$, since the conditional probability of remaining unemployed is at most
$\max_{ij}p^{ij}_0=3/4$, whatever the regime path. A stationary equilibrium has $n$ preceding quarters at every
date in the sense that the law at date $n$ equals the law at date $0$; apply the bound at date $n$ and use
stationarity. Letting $n\to\infty$ gives zero mass at zero cash. Since $c\ge.01x$, the share with $\log c$ below
$\log(.01y_{\min})+(n-1)\log(.0195)$ is at most $(3/4)^{n-1}$; summing these tail probabilities bounds the
integral of $(\log c)_-$ by a constant independent of the state.

(b) Computer-assisted. Label assets by $n(a)=\min(2000,\lfloor100a\rfloor)$. On capital cells between
descending ceilings, lower bounds on cash, and upper cash consumption curves built as in
Lemma~\ref{A:lem-euler}(d), give nondecreasing maps $T_v$ such that a parent in joint state $v$ with label $n$
has a child label at least $T_v(n)$ (true saving is nondecreasing in assets). With $m_v$ the employment shares and
$p_{vw}=m_vP_{vw}/(m_wQ_{ij})$ the share of child group $w=(j,e')$ descending from $v=(i,e)$, exact flows imply
that parent assets within a child group have the parent group's distribution. So upper bounds $A^s_w$ on the
child distribution functions satisfy
\[
 A^{s+1}_w(r)=\max_i\sum_ep_{(i,e),w}\,A^s_{(i,e)}\big(l_{(i,e)}(r)\big),\qquad
 l_v(r)=\max\{n:T_v(n)\le r\},
\]
starting from $A^0\equiv1$. After $500$ updates the bound holds at the current date, because a stationary
equilibrium can be started $500$ quarters earlier. Arithmetic: Euler kernels in integers with scale $10^8$, prices
by directed 25th-power enclosures, mixtures rounded up in multiples of $10^{-12}$, expectations as exact integer
sums. The computation starts from $36.23<K\le120$ and the jump bound $K_{t+1}-K_t<.89$ of
Proposition~\ref{A:prop-range}, which do not use this lemma. Program:
\prog{code/floor/previous/prior/evidence/ks_path/tails/run.sh} (output \prog{code/floor/previous/prior/evidence/ks_path/tails/verified.txt}); the second set of numbers is
from \prog{code/floor/previous/prior/evidence/ks_path/tails/extra.sh} in the same folder (output \prog{code/floor/previous/prior/evidence/ks_path/tails/refined.txt}); it starts from the ceiling $53$ of part (c)
with the same jump bound $.89$ and takes three rounds. Source:
\prog{code/floor/previous/prior/evidence/ks_path/tails/tails.md}.

(c) Computer-assisted, \prog{code/floor/previous/prior/evidence/ks_path/price/stock.md} with
\prog{code/floor/previous/prior/evidence/ks_path/price/run.sh}. Write $T_b=\int(a-b)_+d\mu$. A recursion of the kind in (b)
bounds the conditional distribution of assets and hence lower bounds $\mu_i(B)$ on $\int\min(a,B)\,d\mu$. On capital
cells where $\rho=\beta\overline R_i(k)<1$ (all cells from $41.3$ up to the current ceiling), saving is convex in
assets with slope at most $\rho$ (Lemma~\ref{A:lem-policy}(d)); with an upper bound $u$ on saving at assets $18$
and the chord of slope $d=(u(18)-18)_+/(18-B)$ below assets $18$,
\[
 T'_{18}\le(\rho-d)T_{18}+d\,T_B\le(\rho-d)T_{18}+d\big(t-\mu_i(B)\big)
\]
on a cell $[k,t]$, for integers $0\le B\le12$. The program checks that, on every such cell, the minimum over $B$
of $d(t-\mu_i(B))/(1-\rho+d)$ is at most $L=37.1$, and that for $K<41.3$ the direct bound
$T'_{18}\le41.3+.89-\min_i\mu_i(12)$ is below $L$. Then $(T'_{18}-L)_+\le\rho(T_{18}-L)_+$ with a common factor at
most $.999922850$; since $T_{18}\le K$ is bounded, the stationary essential supremum of $(T_{18}-L)_+$ must be
zero. The bound on $T_{18}$ improves the lower bound on aggregate consumption, through
$\E_t\min(a,18)=K-T_{18}$, and the resource constraint then lowers the capital ceiling in passes
$120\to62\to61\to53.2\to53$. The first pass is the thinnest: its least margin is $.004224$ (in expansions). All
acceptance tests use integer and rational arithmetic.
\end{proof}

\begin{lemma}[The household loss matrix]\label{A:lem-loss}
Fix a stationary equilibrium, a date, the current regime $i$ and a next regime $j$, and let $q=K_{t+1}$. For a
parent with status $e$ and saving $s$, let $p=p^{ij}_e$, let $c^-=c_{j0}(R_j(q)s)$ and
$c^+=c_{j1}(R_j(q)s+y_j(q))$ be its two possible child consumptions, $D=c^+-c^-$, $Z=pc^-+(1-p)c^+$ their arithmetic
mean and $\mathcal H=(p/c^-+(1-p)/c^+)^{-1}$ their harmonic mean.
\begin{enumerate}
 \item[(a)] (Identity.) $Z-\mathcal H=\dfrac{p(1-p)D^2}{Z+(2p-1)D}$, and $Z+(2p-1)D=c^-+pD>0$.
 \item[(b)] (Spread floors.) $D\ge.01y_j(q)>0$ (analytic). Moreover (computer-assisted) the spread at equal assets
 satisfies $c_{j1}(R_ja+y_j)-c_{j0}(R_ja)\ge D_jw(q)$ for all $a\ge0$, with $(D_B,D_G)=(.04940,\ .03902)$ and
 $w(q)=(q/36)^{.36}$.
 \item[(c)] (Loss matrix; computer-assisted.) The population mean of the gap,
 $\Lambda_{ij}=\int(Z-\mathcal H)\,d\mu_t$, taken over all parents with their actual saving, satisfies
 $\Lambda_{ij}\ge L_{ij}$, where, with rows and columns in the order $B,G$,
 \[
 L=10^{-12}\begin{pmatrix}57{,}225{,}986&19{,}073{,}033\\66{,}715{,}979&19{,}830{,}539\end{pmatrix},
 \]
 in units of child consumption, for every next capital $q$ in $[36.23,50.9]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $c^+=c^-+D$. Then $Z=c^-+(1-p)D$ and $\mathcal H=c^-(c^-+D)/(c^-+pD)$, so
\[
 Z-\mathcal H=\frac{(c^-+(1-p)D)(c^-+pD)-c^-(c^-+D)}{c^-+pD}=\frac{p(1-p)D^2}{c^-+pD},
\]
and $c^-+pD=Z+(2p-1)D$. Positivity: $c^->0$ at positive saving (Lemma~\ref{A:lem-euler}(a)).

(b) The first part is Lemma~\ref{A:lem-order}(b). The second is proved in
\prog{code/floor/previous/prior/evidence/wh_paired/sharper.md}, Section~1, from the two-outcome inequality of
\prog{code/floor/previous/prior/evidence/ks_path/pool/pool.md}, Section~3. Let $\theta$ be the infimum, over the
stationary support, of the ratio of the actual spread to the claimed $D_iw(K)$. At a node where the ratio is
close to $\theta$, employed households save at least $(W_i-D_i)w(K)$ more ($W=(2.557,2.549)$ are wage floors at
$36$); the minimum cash slope $.01$ and the two-outcome inequality then bound the spread divided by $w(K)$ below by
a harmonic expression in the children's spreads. The program checks, exactly, the case $\theta=1$: this expression exceeds
$D_i$ when every child spread is at least $D_jw(q)\times.9968$ (the factor $.9968$ bounds
$(q/K)^{.36}/\rho_j(q)$ below over all successor capitals). The margins exceed $4{,}513$ and $1{,}023$ billionths
(thin).
If $\theta<1$, concavity of the expression in $\theta$ and its strict positivity at $\theta=0$ make it exceed
$\theta D_i$ with uniform slack, which contradicts the definition of $\theta$ as an infimum. So $\theta\ge1$. Arithmetic: exact fractions, fractional powers enclosed by integer 25th-power comparisons.
Program: \prog{code/floor/previous/prior/evidence/wh_paired/spread.py} (with \prog{code/floor/previous/prior/evidence/wh_paired/verify.py}, output
\prog{code/floor/previous/prior/evidence/wh_paired/checked.txt}).

(c) Proved in \prog{code/floor/previous/prior/evidence/mid_lead/lead.md}, Section~1, and checked by
\prog{code/floor/previous/prior/evidence/mid_lead/groups.py} (output \prog{code/floor/previous/prior/evidence/mid_lead/groups.txt}) in exact rational arithmetic. The
argument: by (a), the gap is $v_eD^2/(Z+t_eD)$ with $v_e=p(1-p)$, $t_e=2p-1$; this is nondecreasing in $D$ at
fixed $Z$, so $D$ can be replaced by the floor $d=D_jw(q)$ of (b), evaluated at the left end of the capital cell.
Split the parents by current job, previous job and wealth rank (median split, ties divided proportionally), and
apply Jensen's inequality (convexity of $1/x$) within each group. By Lemma~\ref{A:lem-dominance}(d), employed
parents save at least $.17$ more in the ordered coupling; since child consumption rises with slope at least $.01$
in cash and $R_j(q)>1$, the mean of $Z$ among employed parents exceeds that among unemployed parents by at least
$g=.0017+(p^{ij}_0-p^{ij}_1)d$. Raise both job means by a common amount until their weighted average equals the
polynomial ceiling on aggregate consumption $C\le P_j(q)-\nu_j$, $\nu=(.000660,.000590)$, of
\prog{code/floor/previous/prior/evidence/ks_path/poly/polynomial.md}, evaluated at the right end of the cell; this lowers the
bound. The program checks the sign condition $v_0y^2>v_1x^2$ that places the minimum of the weighted sum at the
gap $g$, and evaluates the bound, plus a small variance bonus from the rank split, on the $1{,}467$ capital cells
$[l,l+.01]$, $l=36.23,\dots,50.89$. The minimum over cells is attained at the first cell for all four entries and
gives the matrix. The cell bounds use $36.23<q\le50.9$ (Proposition~\ref{A:prop-range}).
\end{proof}

The ordering of Lemma~\ref{A:lem-dominance} supplies only a sign. Even large errors in its constants would change
$L$ by less than $1\%$; the size of $L$ comes from the spread floor in (b) (roughly $L\propto d^2$) and from the
consumption ceiling (roughly $L\propto1/C$). It is the minimum slope $.01$ of child consumption in cash, not a
minimum slope of saving, that turns the saving gap $.17$ into the consumption gap $.0017$. The matrix is the
outcome of the group-by-group calculation of \prog{code/floor/previous/prior/evidence/mid_lead/lead.md}; a cruder one-step bound in
\prog{code/floor/previous/prior/evidence/wh_paired/sharper.md}, Section~2, gives $10^{-9}(57224,19072;66715,19830)$.

\subsection{Existence and attainment}\label{A:sub-existence}

\begin{theorem}[Existence and attainment]\label{A:thm-existence}
In the benchmark economy:
\begin{enumerate}
 \item[(a)] (Sequential existence.) From every admissible initial population there is at least one sequential
 competitive equilibrium with finite individual utility. In every sequential equilibrium with finite individual
 values, $.02F_B(K_t)\le K_{t+1}\le F_G(K_t)$; capital enters $[10^{-4},400]$ in finite time, uniformly over
 regime paths, and stays there.
 \item[(b)] (Stationary existence.) A strictly stationary sequential equilibrium
 (Definition~\ref{A:def-equilibrium}) exists. Its public state is the regime, the population and the full
 contingent tree of future capital; productivity is the only source of new aggregate risk.
 \item[(c)] (Paths.) Along every sequential equilibrium from an admissible start, almost surely every weak limit
 point of the empirical laws of the public state is the law of a stationary equilibrium. Consequently, for every
 continuous rule $f$: if $\rmse_\pi(f)\ge\underline c$ for every stationary equilibrium $\pi$, then
 $\underline{\rmse}(f)\ge\underline c$ almost surely; and if $\rmse_\pi(f)\le\bar c$ for every $\pi$, then
 $\overline{\rmse}(f)\le\bar c$ almost surely.
 \item[(d)] (Attainment.) Let $S\subset[.961,.966]^2$ be compact. The infimum of $\rmse_\pi(f)$ over all stationary
 equilibria $\pi$ and all log-linear rules $f$ with slopes $(b_B,b_G)\in S$ and arbitrary real intercepts is
 attained.
\end{enumerate}
Neither uniqueness of the equilibrium or of its invariant law, nor existence of a stationary equilibrium whose
state is the regime and the distribution alone, is established.
\end{theorem}

The proof follows \prog{code/floor/previous/prior/evidence/now_review/existence.md}, Sections~2--5, with the details written
out. Part (d) rests on this proof alone; see Remark~\ref{A:rem-oldproof}.

\begin{proof}
\emph{Step 1: two capital maps.} By Lemma~\ref{A:lem-euler}(a) and \eqref{A:eq-cashsum}, in any sequential
equilibrium with finite individual values mean saving is between $.02$ times and once total cash. (Here no bound
on the labels is assumed in advance: the bound $s\ge.02x$ uses only the Euler equation at positive cash, which
holds at any optimum with finite value because zero saving gives utility $-\infty$, and $c_w\le$ cash at the
children; this is the computation in the proof of Lemma~\ref{A:lem-policy}.) So
$.02F_B(K)\le.02F_i(K)\le K'\le F_i(K)\le F_G(K)$. Both $.02F_B(k)/k$ and $F_G(k)/k$ decrease in $k$. At
$k=10^{-4}$, $.02F_B(k)/k>7.2$; at $k=400$, $F_G(400)<399.1$ (since $400^9<9^{25}$, $400^{.36}<9$ and good
output is below $10$). So $.02F_B(k)>k$ for $k\le10^{-4}$ and $F_G(k)<k$ for $k\ge400$, each with a ratio
bounded away from one. Below $10^{-4}$ capital grows by a factor at least $.02F_B(10^{-4})/10^{-4}>1$ each
quarter; above $400$ it falls by a factor at most $F_G(400)/400<1$. So capital enters $[10^{-4},400]$ after a
number of quarters bounded in terms of $K_0$ only, and the box is absorbing. This proves the second sentence of
(a). For later use: given $k_0$, put $l=\min(k_0,10^{-4})$ and $H=\max(k_0,400)$; then $.02F_B(l)>l$ and
$F_G(H)<H$.

\emph{Step 2: sequential existence.} Fix an admissible $\mu_0$ in regime $i_0$ with mean $k_0$, and $l,H$ as in
Step~1. Fix the root label at $k_0$ and treat the labels at all other nodes as unknowns in $[l,H]$, one per pair
of siblings (so \eqref{A:eq-sibling} holds). For any such tree, Lemma~\ref{A:lem-policy} gives the optimal
policies. Starting from $\mu_0$, move the population forward through the tree by the optimal savings and the
exact flows, and map each label to the mean saving at its parent node, clipped to $[l,H]$. Call this map $\Phi$;
it maps the countable product $[l,H]^{\mathbb N}$ into itself. Each coordinate of $\Phi$ is continuous in the
product topology. Indeed, along a fixed personal history of finite length, saving is continuous in the labels
(Lemma~\ref{A:lem-policy}(e)) and bounded at depth $t$ by $C_t(1+a_0)$, by iterating $x'\le R_{\max}x+y_{\max}$;
this envelope is integrable because $\mu_0$ has finite mean; there are finitely many job histories of each
length; so dominated convergence gives continuity of each mean.

Enumerate the labels. For each $n$, freeze all labels after the first $n$ at a fixed value and apply Brouwer's
theorem to the first $n$ coordinates: there is $\kappa^n$ with $\kappa^n_m=\Phi_m(\kappa^n)$ for $m\le n$. The
box is compact, so a subsequence converges coordinatewise to some $\kappa^*$. For each fixed $m$ and all large $n$,
$\kappa^n_m=\Phi_m(\kappa^n)$; continuity of $\Phi_m$ gives $\kappa^*_m=\Phi_m(\kappa^*)$. So $\kappa^*$ is a
fixed point of $\Phi$.

At the root, mean assets equal the label $k_0$. If at some node mean assets equal the label $k$, total cash is
$F_i(k)$ by \eqref{A:eq-cashsum}, and mean saving lies in $[.02F_B(k),F_G(k)]\subset[.02F_B(l),F_G(H)]\subset[l,H]$
when $k\in[l,H]$. So clipping is inactive and the children's labels equal their actual mean assets. By induction
over the tree, markets clear at every node. The households' plans are optimal (Lemma~\ref{A:lem-policy}) with
finite utility from every admissible state, and the flows are the prescribed ones. Almost every household keeps
positive cash, because saving is positive at positive cash (Lemma~\ref{A:lem-euler}(a)) and next cash is at least
the return times saving. This proves (a).

\emph{Step 3: a compact space of public states.} Let $\Ecal$ be the set of public states $X=(i,\mu,\kappa)$ such
that: all labels lie in $[10^{-4},400]$ and satisfy \eqref{A:eq-sibling}; $\mu$ is a probability law on
$[0,\infty)\times\{0,1\}$ with unemployed share $u_i$; and, at $X$ and at every finite descendant $Y=U_wX$
(compositions of updates along a word $w$),
\begin{equation}\label{A:eq-Edef}
 D(Y)\ge0,\qquad D(U_jY)\le\rho(Y)D(Y)\quad(j=B,G),
\end{equation}
where $D(X)=k-\int a\,d\mu$ is the \emph{missing wealth} and $\rho(X)=\beta R_i(k)$, with $k=\kappa_\varnothing$.
Topology: the regime is discrete, populations carry the weak topology, labels the product topology. On this set
the updates $U_j$ are defined (labels are in a compact box).

\emph{$\Ecal$ is compact and metrizable.} The label box is a countable product of compact intervals, hence
compact metrizable. The condition $D\ge0$ gives $\int a\,d\mu\le400$, so by Markov's inequality
$\mu(a>A)\le400/A$: the populations are uniformly tight, and by Prokhorov's theorem they form a relatively
compact set. It remains to show that $\Ecal$ is closed.
(i) The share condition is closed since $e$ is discrete.
(ii) $D\ge0$ is closed: $\mu\mapsto\int a\,d\mu$ is lower semicontinuous under weak convergence (it is the
increasing limit of the continuous maps $\mu\mapsto\int\min(a,n)\,d\mu$).
(iii) $D(U_jX)\le\rho(X)D(X)$ is closed. Since $\int a\,d\mu<\infty$ and the child population's mean is
$\int s^X_e(a)\,d\mu$, the condition is equivalent to
\[
 k'-\rho(X)k\le\int g_X\,d\mu,\qquad g_X(a,e)=s^X_e(a)-\rho(X)a .
\]
The left side is continuous in $X$. The integrand is bounded above: $s\le\beta x=\rho(X)a+\beta ey_i(k)$
(Lemma~\ref{A:lem-policy}(b); this uses $c\ge.01x$ and $1-\beta=.01$), so $g_X\le\beta y_{\max}$. We show that
$X\mapsto\int g_X\,d\mu$ is upper semicontinuous \emph{jointly in the state and the law}. Let $X_n\to X$. For
fixed $m$, the functions $\max(g_{X_n},-m)$ are bounded, continuous, and converge to $\max(g_X,-m)$ uniformly on
compact asset sets (Lemma~\ref{A:lem-policy}(e), with prices continuous in the labels); since the $\mu_n$ are
tight and converge weakly to $\mu$, $\int\max(g_{X_n},-m)\,d\mu_n\to\int\max(g_X,-m)\,d\mu$. Hence
\[
 \limsup_n\int g_{X_n}d\mu_n\le\lim_n\int\max(g_{X_n},-m)\,d\mu_n=\int\max(g_X,-m)\,d\mu
 \xrightarrow[m\to\infty]{}\int g_X\,d\mu,
\]
the last limit by monotone convergence (decreasing, bounded above by $\beta y_{\max}$, and $g_X\ge-\rho a$ is
integrable). So the set where (iii) holds is closed. No uniform bound on wealth tails is needed.
(iv) Each finite update $U_w$ is continuous (below), so the conditions at every descendant are closed. A countable
intersection of closed sets is closed.

\emph{The updates are continuous and map $\Ecal$ into itself.} Let $X_n\to X$ in $\Ecal$; eventually $i_n=i$. The
label shift is continuous in the product topology. For a bounded continuous $\varphi$ on
$[0,\infty)\times\{0,1\}$,
\[
 \int\varphi\,d(\mu_n)_j=\int\sum_{e'}T^{ij}_{ee'}\varphi\big(s^{X_n}_e(a),e'\big)\,d\mu_n(a,e).
\]
The integrands are bounded by $\|\varphi\|_\infty$ and converge uniformly on compact asset sets; truncating the
asset domain using tightness, and using weak convergence for the limit integrand, the integrals converge. So
$U_j$ is continuous. The child has unemployed share $u_j$ by exact flows, and the descendants of $U_jX$ are
descendants of $X$; so $U_j\Ecal\subset\Ecal$. Hence the kernel
\[
 Ph(X)=\sum_jQ_{ij}\,h(U_jX)
\]
maps continuous functions on $\Ecal$ to continuous functions (it is Feller).

\emph{$\Ecal$ is not empty.} Take the admissible population in which every household holds assets $40$, with
unemployed share $u_i$, and an equilibrium from it by Step~2. Its labels stay in $[10^{-4},400]$ (Step~1, since
$40$ is in the box), and at every node $D=0$; so its root state lies in $\Ecal$.

\emph{Step 4: invariant laws.} Fix $X_0\in\Ecal$ and let $\nu_n=n^{-1}\sum_{t<n}\delta_{X_0}P^t$. Since $\Ecal$ is
compact, $(\nu_n)$ has weak limit points; for continuous $h$, $\int(Ph-h)\,d\nu_n=(P^nh(X_0)-h(X_0))/n\to0$, and
$Ph-h$ is continuous, so every limit point $\nu$ satisfies $\int Ph\,d\nu=\int h\,d\nu$ for all continuous $h$:
$\nu$ is invariant (Krylov--Bogoliubov). The set $\Ical$ of invariant laws on $\Ecal$ is therefore nonempty, and
it is closed (hence compact) in the weak topology because $P$ is Feller.

\emph{Step 5: every invariant law has no missing wealth.} Let $\pi\in\Ical$. Draw $X\sim\pi$ and then a household
$(a,e)\sim\mu_X$. Move them one quarter: draw $j\sim Q(i,\cdot)$, set $X'=U_jX$, $a'=s^X_e(a)$, and draw $e'$ from
$T^{ij}(e,\cdot)$. Given $X$ and $j$, the law of $(a',e')$ is exactly the population of $U_jX$; hence the triple
$(X',a',e')$ has the law $\int\pi(dX)\sum_jQ_{ij}\delta_{U_jX}(dX')\mu_{X'}(da',de')$, which equals the law of
$(X,a,e)$ because $\pi P=\pi$. So the joint process of the public state and one tagged household is stationary.

\emph{Positive cash.} Zero cash requires $a=0$ and $e=0$; $a=0$ requires zero saving last quarter, which by
Lemma~\ref{A:lem-euler}(a) requires zero cash last quarter. So zero cash at date $n$ implies unemployment at
dates $0,\dots,n$, an event of probability at most $(3/4)^n$. By stationarity, the probability of zero cash is the
same at date $0$ and date $n$; letting $n\to\infty$, cash is positive almost surely. In particular the Euler
equation (Lemma~\ref{A:lem-euler}(b)) holds for the tagged household almost surely.

\emph{A bounded supermartingale.} Define $Z=R_i(k)D(X)/c$, a nonnegative finite random variable ($c>0$ almost
surely). The child populations of $U_BX$ and $U_GX$ have the same mean $\int s\,d\mu$ and the same root label $k'$,
so $D(U_BX)=D(U_GX)=:D'$, and $D'\le\rho(X)D(X)$ by \eqref{A:eq-Edef}. Using the Euler equation,
\[
 \E[Z'\mid X,a,e]=\sum_j\sum_{e'}Q_{ij}T^{ij}_{ee'}\frac{R_j(k')D'}{c'}
 \le\beta R_i(k)D(X)\,\E\Big[\frac{R'}{c'}\,\Big|\,X,a,e\Big]=\frac{R_i(k)D(X)}{c}=Z .
\]
This conditional expectation is a finite sum. Let $h(z)=z/(1+z)$, which is bounded, increasing and strictly
concave on $[0,\infty)$. By Jensen's inequality and monotonicity,
\[
 G:=h(Z)-\E[h(Z')\mid X,a,e]\ \ge\ h(Z)-h\big(\E[Z'\mid X,a,e]\big)\ \ge0 .
\]

\emph{Strictness where wealth is missing.} Suppose $D(X)>0$. Either $D'<\rho(X)D(X)$: then
$\E[Z'\mid X,a,e]<Z$ (the weights $R'/c'$ are positive) and $G>0$ because $h$ is strictly increasing. Or
$D'=\rho(X)D(X)>0$: then at each child regime both job outcomes have positive probability and the same assets
$a'$, and by Lemma~\ref{A:lem-order}(b) their consumptions differ by at least $.01y_j(k')>0$; so $Z'$ takes
different values with positive conditional probability and strict concavity of $h$ gives $G>0$. Hence $G>0$ on
$\{D(X)>0\}$, for almost every $(a,e)$.

\emph{The zero-mean nonnegative gap.} Since $(X',a',e')$ has the law of $(X,a,e)$ and $Z$ is a measurable function
of the triple, $Z'$ has the law of $Z$; $h$ is bounded, so $\E h(Z')=\E h(Z)$, and therefore $\E G=0$. But $G\ge0$
almost surely; a nonnegative random variable with zero mean vanishes almost surely. Since $G>0$ on
$\{D(X)>0\}$, $\pi(D>0)=0$.

\emph{Descendants.} For a finite word $w$ of positive probability $Q_w$, the law of the state at date $|w|$ is $\pi$
and equals $U_wX_0$ with probability $Q_w$; so $\pi(D(U_wX)>0)\le\pi(D>0)/Q_w=0$. The same holds for positive cash.
Intersecting over the countably many words: for $\pi$-almost every $X$, there is no missing wealth and almost
every household has positive cash at $X$ and at all its descendants.

\emph{Step 6: proof of (b).} Let $\pi\in\Ical$ (Step~4) and start the Markov chain $X_{t+1}=U_{i_{t+1}}X_t$
from $X_0\sim\pi$, with $i_{t+1}\sim Q(i_t,\cdot)$. It is strictly stationary. By Step~5, almost surely at every date
and every node of the continuation tree, mean assets equal the capital label, so markets clear and the labels are
the true capital stocks; households use their unique optimal plans on the tree of the state (the update is built
from them); populations evolve by the exact flows and are admissible. This is a strictly stationary sequential
equilibrium in the sense of Definition~\ref{A:def-equilibrium}. Markets clear at almost every state and at all
its descendants; nothing is claimed at the other points of the support of $\pi$.

\emph{Step 7: the converse.} Let $(X_t)$ be any stationary equilibrium. By Step~1 and stationarity its capital
lies in $[10^{-4},400]$ almost surely at every date. Every label of the tree is the capital stock at a node that
is reached with positive probability, so all labels lie in the box almost surely. Markets clear, so $D=0$ at every
descendant and \eqref{A:eq-Edef} holds. So the law of $X_0$ is carried by $\Ecal$; it is invariant under $P$
because the state moves by $U_j$ with probability $Q_{ij}$. Hence the set of laws of stationary equilibria
equals $\Ical$, every element of which is a stationary equilibrium by Step~6.

\emph{Step 8: proof of (c).} Take a sequential equilibrium from an admissible start. By Step~1 it enters the box
after finitely many quarters; from then on its public states lie in $\Ecal$ (Step~7's argument applies to each
node), and $\E[h(X_{t+1})\mid\mathcal F_t]=Ph(X_t)$ because the next regime is drawn from $Q(i_t,\cdot)$ and
the state then moves by the update. Fix a continuous $h$ on $\Ecal$ and put $M_n=\sum_{t<n}(h(X_{t+1})-Ph(X_t))$.
The increments have zero conditional mean and are bounded by $2\|h\|_\infty$; cross terms have zero expectation,
so $\E M_n^2\le4n\|h\|^2_\infty$. Chebyshev's inequality at $n=r^2$ gives
$\Pr(|M_{r^2}|>\eps r^2)\le4\|h\|^2_\infty/(\eps^2r^2)$, which is summable in $r$; by Borel--Cantelli,
$M_{r^2}/r^2\to0$ almost surely. Between $r^2$ and $(r+1)^2$ there are at most $2r+1$ further bounded terms, so
$M_n/n\to0$. By telescoping, $n^{-1}\sum_{t<n}(Ph-h)(X_t)\to0$ almost surely. $\Ecal$ is a compact metric space,
so $C(\Ecal)$ has a countable dense subset; intersect the corresponding events of probability one. On this
event, if $\varepsilon$ is a weak limit of the empirical laws $n^{-1}\sum_{t<n}\delta_{X_t}$, then
$\int(Ph-h)\,d\varepsilon=0$ for the dense family, hence for all continuous $h$ ($P$ is a contraction in the
supremum norm). So $\varepsilon\in\Ical$, the law of a stationary equilibrium. The finite stretch before entry
into the box does not affect limits of averages.

For the transfer, the loss $L_f(X)=(\log\kappa_B-\log f_i(\kappa_\varnothing))^2$ is continuous on $\Ecal$ when $f$
is continuous: capital $K=\kappa_\varnothing$ and next capital $K'=\kappa_B$ are coordinates of the tree, not
population means, so no uniform integrability is needed. On the equilibrium path the labels are the true stocks,
so $L_f(X_t)=\eps_t(f)^2$. If $\int L_f\,d\pi\ge\underline c^2$ for all $\pi\in\Ical$ and
$n_k^{-1}\sum_{t<n_k}\eps_t^2$ converged along some subsequence to a value below $\underline c^2$, a further
subsequence of empirical laws would converge to some $\varepsilon\in\Ical$ with $\int L_f\,d\varepsilon<\underline
c^2$, a contradiction. The same argument with the inequalities reversed gives the upper statement.

\emph{Step 9: proof of (d).} On $\Ecal$, $|\log K|\le9.22$ and $|\log K'|\le9.22$ because labels are in
$[10^{-4},400]$. For slopes in $[.961,.966]$, $|\log K'-b_i\log K|\le9.22(1+.966)<18.2<20$. Replacing an intercept $a_i$ by its
clipped value in $[-20,20]$ therefore reduces $|\log K'-a_i-b_i\log K|$ pointwise, regime by regime. So the
infimum over real intercepts equals the infimum over $\Theta=S\times[-20,20]^2$, a compact set. The loss
$(X,\theta)\mapsto(\log\kappa_B-a_i-b_i\log\kappa_\varnothing)^2$ is continuous on the compact $\Ecal\times\Theta$,
hence uniformly continuous, so $(\pi,\theta)\mapsto\int L_\theta\,d\pi$ is jointly continuous on
$\Ical\times\Theta$. By Step~7, $\Ical$ is exactly the set of laws of stationary equilibria, and it is compact
(Step~4). A continuous function on a compact set attains its minimum.
\end{proof}

\begin{remark}[A second proof of the key step, and its scope]\label{A:rem-oldproof}
An earlier proof (\prog{code/floor/previous/prior/evidence/ks_path/prior/existence/existence.md}, Sections~4--6) reaches
stationary existence by a different missing-wealth step. It works on the closure of the nodes of one
equilibrium tree, proves the exact identity $D(U_jX)=\rho(X)D(X)$ there from the expansion
$s_e(a)=\rho(X)a+o(a)$ of saving at large assets (uniform over trees with labels in a compact positive interval),
and shows $\int\log\rho\,d\nu<0$ under every invariant law by strict Jensen in the Euler equation, with $\log c$
integrable by Lemma~\ref{A:lem-tails}(a). If $\{D>0\}$ had positive probability, conditioning on it would give an
invariant law under which the clipped increments of $\log D$ have zero mean, forcing $\int\log\rho=0$. The two
proofs differ only in this step; they share the household lemmas, the sequential construction and the positive
cash argument. The earlier proof yields, for each equilibrium, a compact space that depends on that
equilibrium, and therefore does not give the minimum over all stationary equilibria; part (d) of
Theorem~\ref{A:thm-existence} rests on the universal space $\Ecal$ of the proof above. In the earlier argument the
identity is applied along genuine chains of descendants and limits of chains, not to limits of terminal states,
because $D$ is only upper semicontinuous.
\end{remark}

\begin{remark}[What Theorem~\ref{A:thm-existence}(c) is used for]\label{A:rem-paths}
Floors proved for every stationary equilibrium hold, for continuous rules, almost surely for the lower long-run
sample error of every equilibrium path from an admissible start, by this compactness transfer; ceilings proved
for every stationary equilibrium hold for the upper long-run sample error. The transfer gives no rate and no
selection of an equilibrium from the initial population. A uniform version over a compact family of rules follows
in the same way from joint continuity, as in Step~9.
\end{remark}

\subsection{Bounds on capital available at this stage}\label{A:sub-range}

The following bounds hold without any assumption on forecast rules, connectedness of the support, or the wealth
distribution. Each ``eventually'' becomes ``always'' by the same stationarity argument, which we state once.

\paragraph{The stationarity step.}
Let $h$ be a level such that $\{K\le h\}$ is absorbing: $K_t\le h$ implies $K_{t+1}\le h$. Then
$\{K_{t+1}>h\}\subset\{K_t>h\}$ up to null sets, and both events have the same probability because the law of
capital is the same at every date. Hence $K_t>h$ implies $K_{t+n}>h$ for all $n$, almost surely. If, in addition,
capital above $h$ falls by a uniform amount or a uniform factor each quarter, it cannot stay above $h$ forever while
remaining positive (or above a fixed level); so $\Pr(K_t>h)=0$. The same argument applies to lower levels.

\begin{proposition}[Earlier capital range]\label{A:prop-range}
In every stationary equilibrium, almost surely at every date:
\begin{enumerate}
 \item[(a)] $10^{-4}\le K_t\le400$, and $K_t>4$ (analytic);
 \item[(b)] $K_{t+1}\ge p_{i_t}(K_t)$, where $p_i(k)=(1-b)F_i(k)-\nu_i$, $b=.04525$, $\nu=(.9375,\ .9485)$
 (computer-assisted);
 \item[(c)] $K_t>36.23$;
 \item[(d)] $K_t\le120$ (computer-assisted);
 \item[(e)] $K_{t+1}-K_t<.89$ (computer-assisted);
 \item[(f)] $K_t\le53$, together with $\int(a-18)_+d\mu_t\le37.1$ (Lemma~\ref{A:lem-tails}(c));
 \item[(g)] $K_t\le50.9$ (computer-assisted).
\end{enumerate}
So $36.23<K_t\le50.9$. This is an earlier, weaker bound: Lemma~\ref{C:lem-range} lowers the ceiling and
proves the range $(\Kmin,\Kmax]$, which lies inside it.
\end{proposition}

\begin{proof}
(a) The box is Step~1 of the proof of Theorem~\ref{A:thm-existence} with the stationarity step. For $K>4$ let
$m$ be the essential infimum of $K$. Since $K_{t+1}$ has the law of $K_t$, histories with
$K_{t+1}\in[m,m+\eps]$ have positive probability. On them $C_t=F_{i_t}(K_t)-K_{t+1}\ge F_B(m)-m-\eps$, and at
each child $C_{t+1,j}\le F_j(K_{t+1})-K_{t+2}\le F_G(m+\eps)-m$. Since $R_B\le R_G$, the aggregate Euler inequality
\eqref{A:eq-aggeuler} gives $F_B(m)-m-\eps\le(F_G(m+\eps)-m)/(\beta R_B(m+\eps))$; letting $\eps\to0$,
\[
 \beta R_B(m)\big(F_B(m)-m\big)\le F_G(m)-m .
\]
For $m\le4$ the ratio $(F_G(m)-m)/(F_B(m)-m)=(Y_G-.025m)/(Y_B-.025m)$ is at most its value at $m=4$, below
$1.0684$ (exact: $4^{16}<3^{25}$ bounds $4^{.64}$, and the good output coefficient is enclosed by 25th powers),
while $\beta R_B(m)\ge\beta R_B(4)>1.11$. This is a contradiction, so $m>4$.

(b) Computer-assisted. Put $A_i(k)=bF_i(k)+\nu_i$, so that $p_i=F_i-A_i$. The program checks the polynomial
inequality
\begin{equation}\label{A:eq-supersol}
 \sum_jQ_{ij}\frac{A_j(q)}{\beta R_j(q)}\le\frac{\nu_i+bq}{1-b}\qquad\text{for all }q>0 .
\end{equation}
Writing $t=q^{1/25}$, using the upper enclosure of the good output coefficient for output and the lower one for
returns, and multiplying the difference by $\beta R_BR_G$, gives a polynomial of degree $57$ in $t$. On the
intervals with endpoints $0,1.14,1.15,1.16,1.17$ the substitution $t=\underline t+(\overline t-\underline
t)v/(1+v)$, multiplied by $(1+v)^{57}$, and on the last ray $t=1.17+v$, gives polynomials in $v\ge0$ whose
coefficients the program verifies to be strictly positive, in exact integer arithmetic. Program: the function \texttt{poly} of \prog{code/floor/previous/prior/evidence/ks_path/prior/archive/reversals/common.py}, called by \prog{code/floor/previous/prior/evidence/ks_path/prior/archive/reversals/verify.py}.

Given \eqref{A:eq-supersol}: let $\mathsf D=\operatorname{ess\,sup}(C-A_i(K))_+$, finite because
$C\le F_G(400)$. At a history with $\eta=C-A_i(K)>0$, next capital is $q=F_i(K)-C=p_i(K)-\eta$. By
\eqref{A:eq-aggeuler}, $C_{t+1,j}\le A_j(q)+\mathsf D$, $R_j\ge1-\delta$ ($\delta=.025$ is depreciation) and
\eqref{A:eq-supersol},
\[
 A_i(K)+\eta=C\le\frac{\nu_i+b(p_i(K)-\eta)}{1-b}+\frac{\mathsf D}{\beta(1-\delta)}
 =A_i(K)-\frac{b\,\eta}{1-b}+\frac{\mathsf D}{\beta(1-\delta)},
\]
using $(\nu_i+bp_i)/(1-b)=A_i$. So $\eta\le(1-b)\mathsf D/(\beta(1-\delta))$, and taking the essential
supremum, $\mathsf D\le(1-b)\mathsf D/.96525$. Since $1-b=.95475<.96525$ and $\mathsf D$ is finite, $\mathsf
D=0$; so $C\le A_i(K)$ and $K'\ge p_i(K)$ almost surely.

(c) $p_G\ge p_B$ above $4$, both are increasing and concave, and $p_B(k)-k$ is positive at $k=4$ ($.343$) and at
$k=36.23$ ($1.58\times10^{-4}$, a thin margin), hence on $[4,36.23]$. By (a) and (b),
$K_{t+1}\ge p_B(K_t)\ge p_B(m)$ almost surely, so $m\ge p_B(m)$ by stationarity. With $m>4$ this rules out
$m\le36.23$. So $K>36.23$ almost surely.

(d) Computer-assisted, \prog{code/floor/previous/prior/evidence/ks_path/prior/dynamics/classes.md} (stationary section, item
4), program \prog{code/floor/previous/prior/evidence/ks_path/prior/dynamics/kernel.py} with \prog{code/floor/previous/prior/evidence/ks_path/prior/dynamics/floor.cpp} in the same folder. For $K\le116$, $K'\le\beta F_G(116)<117.74$
by $s\le\beta x$. For every population and $K\ge116$, unemployed households consume at least $.01R_i a$ and
employed households at least $c_{i1}(y_i)+.01R_ia$ (slope at least $.01$), so
$C\ge.01R_i(K)K+(1-u_i)\underline c_{i1}(y_i(116))$, where $\underline c_{i1}$ is a certified lower cash consumption
curve valid at all capital at least $45$ (built from the floors $p_i$ with the lower ordinates of
Lemma~\ref{A:lem-euler}(d), returns rounded up and wages down). By the resource constraint, $F_i(K)-.01R_i(K)K=\beta(1-\delta)K+(1-.01\alpha)Y_i(K)$, so
\[
 K'\le\beta(1-\delta)K+(1-.01\alpha)Y_i(K)-(1-u_i)\,\underline c_{i1}(y_i(116))\qquad(K\ge116).
\]
The right side increases in $K$; the program checks that at $K=120$ it is below $120$ (margins $.341601$ in
recessions and $.177522$ in expansions). So $K'<120$ for $116\le K\le120$, and $\{K\le120\}$ is absorbing. For
$K\ge120$ the bound minus $K$ has derivative at most $-.0138$ (since $Y_i(120)<7$ and $Y_i/K$ decreases), so above
$120$ capital falls by a uniform amount each quarter; the stationarity step gives $K\le120$. Arithmetic: integers with scale $10^8$, directed price enclosures by 25th powers,
reciprocals rounded up, Euler values rounded down. Without any computed curve, $c\ge.01x$ alone gives
$K'\le.99F_G(K)$ and so $K\le203.2$.

(e) Computer-assisted, \prog{code/floor/previous/prior/evidence/ks_path/prior/width/components.md}, Section~1, program
\prog{code/floor/previous/prior/evidence/ks_path/prior/width/widths.py}. Minimum-asset classes (a share at least $p_ep_1^{t-1}$ of status-$e$ households has assets at
least $a_t$, $t\le10$, by exact flows and monotone saving) and lower cash consumption curves at floor $36$ bound mean
consumption less $.01R_iK$ below by $1.517228$ (recessions) and $1.679231$ (expansions). With the resource
constraint, $K'-K\le.9964Y_i(K)-.03475K-c^*_i$; the right side is concave in $K$, its tangent at $41.6$ has
negative slope, and so for $K\ge36$ the right side is at most the tangent's value at $36$, which is below $.89$.
The margin is thin in expansions (the tangent's value there is about $.8892$).

(f) Lemma~\ref{A:lem-tails}(c).

(g) Computer-assisted, \prog{code/floor/previous/prior/evidence/ks_path/forecast/forecast.md}, program \prog{code/floor/previous/prior/evidence/ks_path/forecast/run.sh} in that
folder. The ceiling comes from repeated passes of a jump test, not from the consumption polynomial (which gives the
lower band). Starting from the ceiling $53$, the jump bound $.89$ and $T_{18}\le37.1$, each pass bounds the mean
residual $c-.01R_ia$ below on every capital cell (using the conditional distribution bounds of
Lemma~\ref{A:lem-tails}(b) and the identity $\E\min(a,18)=K-T_{18}\ge l-37.1$), hence bounds $K'-K$ above, and
lowers the ceiling to the largest point that an increase can reach; moves above it fall by a uniform amount, and the
stationarity step applies. The successive ceilings are $53$, $51.2$, $50.9$; the last pass leaves $50.9$ unchanged.
All acceptance tests use integer or rational arithmetic.
\end{proof}

Parts (a) and (c) of Proposition~\ref{A:prop-range} are from \prog{code/floor/previous/prior/evidence/ks_path/prior/archive/reversals/ks_reversals.tex},
pages 1--2, with the analytic steps written out above; part (d) is the lemma ``$K\le120$ in every stationary
equilibrium''. Lemmas~\ref{A:lem-dominance}, \ref{A:lem-tails}(b) and \ref{A:lem-loss}(c) use parts (c)--(g).
None of (a)--(g) uses those lemmas, except that (f) and (g) use Lemma~\ref{A:lem-tails}(b)--(c) (part (g) uses
the method of Lemma~\ref{A:lem-tails}(b), which it reruns from the ceiling $53$, not its printed numbers). The
proofs of Lemma~\ref{A:lem-tails}(c) and of the first set of numbers in Lemma~\ref{A:lem-tails}(b) use only
(a)--(e); the second, refined set uses the ceiling $53$ of Lemma~\ref{A:lem-tails}(c) and is used nowhere else.
So there is no circularity.

\providecommand{\avg}[1]{\left\langle #1\right\rangle}
\providecommand{\Lc}{\mathcal L}
\providecommand{\ind}{\mathbf 1}

\section{Lower bounds: no capital-only log-linear rule is exact}\label{B:sec}

This annex proves the lower bounds of the paper. All statements concern the benchmark economy of Annex~A and
hold in every strictly stationary sequential equilibrium in the sense of Definition~\ref{A:def-equilibrium}. We
recall what that class is, because every result below is stated for it. The public state of such an equilibrium
is the current regime, the cross-sectional population and the whole contingent tree of future capital stocks.
Productivity is the only new aggregate shock: there are no sunspots, so the aggregate path is a deterministic
function of the initial public state and the word of regimes that follows it. Theorem~\ref{A:thm-existence}
shows that such equilibria exist. Uniqueness is not proved. Nor is it proved that an equilibrium exists whose
state is the regime and the wealth distribution alone, the recursive kind used by Krusell and Smith (1998). A
lower bound proved for the wider class also holds for any equilibrium of the narrow kind, if one exists.

The error of a forecast rule is the long-run root mean square log error of Definition~\ref{A:def-error}, bias
included. We measure it in parts per million (ppm) of log capital; 1~ppm is $10^{-6}$ log units. A floor on
this error is not a bound on the error of each quarter.

The annex has five parts. Section~\ref{B:sec-mech} explains the mechanism. Section~\ref{B:sec-family} proves
that no log-linear rule with slopes near those of the reference rule is exact (Theorem~\ref{B:thm-family}).
Section~\ref{B:sec-floor} proves the floor of \floorfit{}~ppm for the reference rule (Theorem~\ref{B:thm-floor})
and reports the earlier floor and the floor map. Section~\ref{B:sec-barrier} shows that the aggregate tests used
here cannot prove a floor above \floorbarrier{}~ppm (Proposition~\ref{B:prop-floor-barrier}); this is a limit of
the method, not an upper bound on the error.
Section~\ref{B:sec-scope} collects remarks on scope.

All program paths are relative to the root of the replication package. Every program accepts a result only
through integer or rational comparisons with directed (outward) rounding. Where tables of weights or
coefficients were found by a floating-point search, the search only proposed them; it is outside the proof.

\subsection{Notation and inputs}\label{B:sec-notation}

\paragraph{The economy.} Regimes are $i,j\in\{B,G\}$, also coded $0$ (recession, B) and $1$ (expansion, G). The
regime is a Markov chain with $Q_{ii}=7/8$, $Q_{ij}=1/8$ for $i\neq j$. Employment is $e\in\{0,1\}$ (0 is
unemployed). For a regime transition $ij$, $p_e^{ij}$ is the probability of unemployment tomorrow given
employment $e$ today: $(p_0^{ij},p_1^{ij})$ is $(3/5,2/45)$ for BB, $(1/4,1/60)$ for BG, $(3/4,7/96)$ for GB and
$(1/3,1/36)$ for GG. Unemployment shares are $m_B=.10$ and $m_G=.04$. Write $A_B=.99$, $A_G=1.01(16/15)^{.64}$,
\[
F_i(K)=.975K+A_iK^{.36},\qquad R_i(K)=.975+.36A_iK^{-.64},\qquad \rho_i=.99R_i ,
\]
so $F_i$ is gross resources, $R_i$ the gross return and $\rho_i$ the discounted return. In log capital
$x=\log K$ put $S_i(x)=A_ie^{-.64x}$ (output per unit of capital) and $N_i(x)=.975+S_i(x)=F_i(e^x)/e^x$.
Aggregate consumption is $C_t=F_{i_t}(K_t)-K_{t+1}$; next capital $K_{t+1}$ is chosen at date $t$, before the next
regime is drawn.

\paragraph{Log-linear rules.} A log-linear rule forecasts $X'=\log K_{t+1}$ by $a_i+\beta_iX$ with $X=\log K_t$.
Write $d_i=1-\beta_i$. With $z=a_G/d_G$ (the expansion rest point in logs) and $p=d_Bz-a_B$ (the spread), the
rule reads
\[
X+d_i(z-X)-p\,\ind_{\{i=B\}} .
\]
The recession rest point is $z-p/d_B$ in logs; $u_B=\exp(z-p/d_B)$ and $u_G=\exp(z)$ are the rest points in
levels. The \emph{reference rule} has rest points $36.61$ and $42.46$ and slopes $.965$ and $.963$:
\begin{equation}\label{B:eq-fitted}
f_i(x)=x+d_i(z_i-x),\qquad d=(d_B,d_G)=(.035,.037),\qquad (z_B,z_G)=(\log 36.61,\log 42.46).
\end{equation}
In the $(z,p)$ coordinates it has $z_*=3.748562456\ldots$ and $p_*=.005188436\ldots$ (rounded for display).

\paragraph{Inputs from earlier parts.} The proofs below use the following facts. Each holds in every
equilibrium of the class, without any assumption on forecast accuracy.
\begin{itemize}
\item[(I1)] Capital stays in $36.23<K\le 50.9$ (Proposition~\ref{A:prop-range}); in logs, $3.58<X<3.94$. (The
sharper range $(\Kmin,\Kmax]$ is proved in Lemma~\ref{C:lem-range}; the proofs here use the weaker range, as the
source does.)
\item[(I2)] Household facts of Annex~A: cash policies are increasing and concave through zero, consumption has
cash slope in $[.01,1]$ (Lemma~\ref{A:lem-policy}); the Euler equation in inverted form
(Lemma~\ref{A:lem-euler}); the ordering of employed and unemployed households (Lemma~\ref{A:lem-order}),
including the saving gap of at least $.17$ in an ordered coupling (Lemma~\ref{A:lem-dominance}); the tail bounds (Lemma~\ref{A:lem-tails}); the
household loss matrix and the employment spread bound behind it (Lemma~\ref{A:lem-loss}).
\item[(I3)] Inherited aggregate bounds proved in earlier parts of the replication package: the unconditional
successor floor $K'\ge .95475F_i(K)-u_i$ with $u=(.9375,.9485)$ (Proposition~\ref{A:prop-range}(b)); the bound $K''/K'\le 1.02$ on capital growth;
the degree-six polynomial ceiling on aggregate consumption; and the exclusions at the 50~ppm level for rules
of the slope rectangle that are listed in Section~\ref{B:sec-family}.
\end{itemize}
Almost every household has positive cash, so the Euler equation holds for it (Annex~A).

\subsection{The mechanism}\label{B:sec-mech}

\paragraph{Same capital, different saving.} Aggregate saving is $K'=\int s_e(a)\,d\mu(a,e)$, where $\mu$ is the
population and $s_e$ is the saving policy of a household with job $e$. The policies are nonlinear in cash and
differ by job. Two populations with the same mean capital can therefore save different amounts. A forecast that
sees only capital and the regime cannot tell them apart. This is the source of every lower bound below. The
difficulty is to turn it into a number without knowing the equilibrium.

\paragraph{Job risk and the harmonic mean.} With log utility and discount factor $.99$, the Euler equation of a
household with positive cash reads $1/c\ge .99\,\E[R'/c']$, with equality when saving is positive
(Lemma~\ref{A:lem-euler}). Equivalently, current consumption is at most the harmonic mean, over next quarter's
outcomes, of next consumption divided by the discounted return. Job risk makes this harmonic mean smaller than
the arithmetic mean. For two outcomes the gap is explicit.

\begin{lemma}[Arithmetic minus harmonic mean]\label{B:lem-amhm}
Let a child be unemployed with probability $p\in(0,1)$ and consume $c_0$, and be employed otherwise and consume
$c_1$, with $c_0,c_1>0$. Put $D=c_1-c_0$ (employed minus unemployed) and $Z=pc_0+(1-p)c_1$. Then
\[
Z-\Bigl(\frac{p}{c_0}+\frac{1-p}{c_1}\Bigr)^{-1}=\frac{p(1-p)D^2}{Z+(2p-1)D}.
\]
For fixed $Z$ the right side is increasing in $D\ge 0$. Hence $D\ge d\ge 0$ implies a loss of at least
$p(1-p)d^2/(Z+(2p-1)d)$.
\end{lemma}

\begin{proof}
We have $c_0=Z-(1-p)D$ and $c_1=Z+pD$. The harmonic mean is $c_0c_1/(pc_1+(1-p)c_0)$. The denominator is
$Z+D(p^2-(1-p)^2)=Z+(2p-1)D$. The numerator is $Z^2+(2p-1)ZD-p(1-p)D^2$. Dividing gives the identity. The
denominator equals $pc_1+(1-p)c_0>0$. The derivative of $x\mapsto x^2/(Z+(2p-1)x)$ has the sign of
$2Z+(2p-1)x$, which is positive for $0\le x\le D$ because $Z+(2p-1)x>0$ there and $Z>0$.
\end{proof}

\paragraph{From households to an aggregate restriction.} Fix a date $t$ in regime $i$ and write $q=K_{t+1}$. For
each next regime $j$ let $C_j'$ be aggregate consumption at $t+1$, and let $\Lc_{ij}\ge 0$ be the population
integral of the arithmetic-minus-harmonic gaps of Lemma~\ref{B:lem-amhm} over the two job outcomes of each
household's children, in child consumption units. Fix tilts $t_{ij}>0$ with $\sum_jQ_{ij}t_{ij}=1$ and put
$\theta_{ij}=Q_{ij}t_{ij}^2$.

\begin{lemma}[Aggregate Euler inequality with a loss deduction]\label{B:lem-agg}
At every date there is $\Gamma_t\ge 0$ with
\begin{equation}\label{B:eq-agg}
C_t+\Gamma_t=\sum_j\theta_{ij}\,\frac{C_j'-\Lc_{ij}}{\rho_j(q)} .
\end{equation}
\end{lemma}

\begin{proof}
Take a household with job $e$ and positive cash, and let $h_{ej}$ be the harmonic mean over its two child job
outcomes in regime $j$ of child consumption, divided by $\rho_j(q)$. The harmonic mean over the joint outcome
$(j,e')$ is the harmonic mean over $j$ (weights $Q_{ij}$) of the $h_{ej}$. By the Cauchy-Schwarz inequality,
$(\sum_jQ_{ij}t_{ij})^2\le(\sum_jQ_{ij}t_{ij}^2h_{ej})(\sum_jQ_{ij}/h_{ej})$, so that harmonic mean is at most
$\sum_j\theta_{ij}h_{ej}$. With the Euler inequality, $c\le\sum_j\theta_{ij}h_{ej}$. Define the household slack
$\gamma_e=\sum_j\theta_{ij}h_{ej}-c\ge 0$ and $\Gamma_t=\int\gamma_e\,d\mu_t$. By Lemma~\ref{B:lem-amhm},
$\rho_jh_{ej}$ is the arithmetic mean of the child consumptions minus the gap. Integrate over the population.
Job flows are exact and do not depend on assets within a job type, so the integral of the children's arithmetic
means is $C'_j$, and the integral of the gaps is $\Lc_{ij}$.
\end{proof}

Divide \eqref{B:eq-agg} by $q=e^{X'}$. Since $C_t/q=N_i(X)e^{X-X'}-1$ and $C'_j/q=N_j(X')-e^{X''_j-X'}$, where
$X''_j$ is log capital at $t+2$ after regime $j$, the identity becomes
\begin{equation}\label{B:eq-agg-log}
\frac{\Gamma_t}{q}+N_i(X)e^{X-X'}-1=\sum_j\theta_{ij}\,\frac{N_j(X')-e^{X_j''-X'}-\Lc_{ij}e^{-X'}}{\rho_j(e^{X'})}.
\end{equation}

\paragraph{From a restriction to a lower bound.} Suppose a rule $\varphi_i$ were exact, so that
$X'=\varphi_i(X)$ and $X''_j=\varphi_j(X')$ at every date. Then \eqref{B:eq-agg-log} with $\Gamma_t\ge 0$ and
$\Lc\ge L$ for a known matrix $L>0$ becomes a condition on the rule alone: a certain function $A_i^*$ of
$(X,\varphi_i(X))$ must be nonnegative at every stock in the support. For the reference rule this condition fails on
part of the stock range: the deduction $L$, which comes from uninsured job risk, is too large there. An error
must make up the difference. To measure how large the error must be on average, we multiply the restriction by
nonnegative weights that are large where it fails, average over time, and collect the error terms. The errors
enter linearly, with coefficients that depend on the weights. The Cauchy-Schwarz or Young inequality then turns
the averaged restriction into a lower bound on the root mean square error. Two devices make this work. First,
actual capital is unknown, so the weights are placed on an auxiliary capital stock that follows the rule exactly
under the same regime shocks; the gap between actual and auxiliary capital is controlled by past errors, because
the rule contracts. Second, a potential function on the auxiliary state telescopes away the leading cross term.
Without the deduction $L$ the argument gives nothing: this is the precise sense in which the floor comes from
uninsured job risk.

The family theorem of Section~\ref{B:sec-family} uses a different route. It looks at very long, very rare
sequences of identical regimes, along which an exact rule would drive capital to its rest point, and shows that
households cannot be in equilibrium there. That route proves exactness impossible for a whole rectangle of
slopes, but the bound it gives is astronomically small.

\subsection{Strict positivity for the slope rectangle}\label{B:sec-family}

\begin{theorem}[No log-linear rule in the slope rectangle is exact]\label{B:thm-family}
Consider log-linear rules $a_i+\beta_iX$ with arbitrary real intercepts $a_B,a_G$ and slopes
\[
.964\le\beta_B\le .966,\qquad .961\le\beta_G\le .963 .
\]
In every strictly stationary sequential equilibrium of the benchmark, every such rule has long-run root mean
square log error, bias included, of at least
\[
10^{-8}\sqrt{\frac{(7/8)^H\,8^{-2002}}{H}}\;>\;10^{-77476}\ \text{log units},\qquad H=2{,}640{,}000 .
\]
The same bound holds almost surely for the lower limit of the sample root mean square error along any
equilibrium path from an admissible start, also when the coefficients are refitted after every sample.
\end{theorem}

The theorem proves strict positivity only. The number $10^{-77476}$ has no economic meaning: it is far below any
error that could be measured, and its only use is to show that no rule of the rectangle is exact. The bound rests
on extremely rare sequences of shocks and says nothing about the size of typical errors. The smallest error over
the rectangle is unknown, and we have no proof that the bound is sharp. Zero signed average error can always be
reached by shifting an intercept, which is why the statement is about mean squares.

\subsubsection{Accounting for rare histories}

A \emph{word} is a finite sequence of regimes. Fix an initial public history. A \emph{decision} is a date at
which next capital is chosen. Because there are no sunspots, the aggregate path along any word is determined by
the initial public history and the word. A \emph{test} is a finite set $\mathcal W$ of words; its nodes are the
dates reached along these words, and the error at a node is determined there, since next capital is chosen
before the next regime is drawn.

\begin{lemma}[From a violated test to a probability]\label{B:lem-rare}
Let $\gamma>0$, $p>0$ and $N\ge 1$. Suppose that, for almost every initial public history, (a) every word of
$\mathcal W$ has length at most $N$ and conditional probability at least $p$, and (b) some node of the test has an
error larger than $\gamma$ in absolute value. Then, under the stationary law,
\[
\Pr(|\eps_t|>\gamma)\ge p/N\qquad\text{and}\qquad \bigl(\E\eps_t^2\bigr)^{1/2}\ge \gamma\sqrt{p/N}.
\]
\end{lemma}

\begin{proof}
All equilibrium restrictions hold almost surely. Every finite word has positive probability. Hence, outside a
null set of initial histories, the restrictions hold at every node of the finite test at once. Let $v$ be a node
as in (b), reached at date $\tau\le N$ along a word $w$. On the event that the realized regimes after the initial
history begin with $w$, the error at date $\tau$ exceeds $\gamma$. So
$\sum_{t=1}^N\ind\{|\eps_t|>\gamma\}\ge\ind\{\text{the realized word begins with }w\}$. Take conditional
expectations: $\sum_{t=1}^N\Pr(|\eps_t|>\gamma\mid h_0)\ge p$. Take expectations and use stationarity:
$N\Pr(|\eps_0|>\gamma)\ge p$. Finally $\E\eps^2\ge\gamma^2\Pr(|\eps|>\gamma)$.
\end{proof}

No infinite word is assigned positive probability, and no frequency of an endogenous stock value is used. In the
tests below the probability of a word is counted as follows: each repetition of the current regime costs a
factor $7/8$; the first letter, each switch and each arbitrary letter cost at most a factor $1/8$.

\subsubsection{Proof of Theorem~\ref{B:thm-family}}

\paragraph{Step 1: reduction to a bounded region.} Earlier parts of the replication package prove, for every
equilibrium of the class, that a rule of the slope rectangle has error at least 50~ppm unless
\[
3.74052<z<3.76789,\qquad z-p/d_B>3.58929,\qquad .003<p<.0065 .
\]
These are the exterior tests for the expansion rest point, the recession rest point and the spread (the first
condition is the main theorem of that part, the other two are its tests on the recession rest point and on the
spread). A floor of 50~ppm is far above the bound of the theorem. It remains to treat the region above. Write
$v=.0000007$ and $\gamma=10^{-8}$. Use tests with tolerance $\gamma$, and suppose, to reach a contradiction, that
every tested error is at most $\gamma$ in absolute value.

\paragraph{Step 2: what small errors imply.} By (I1), $3.58<X<3.94$. After $n$ consecutive decisions in regime
$i$, the log distance from capital to the rest point of regime $i$ is at most $.36(.966)^n+\gamma/.034$, because
the rule contracts at rate at most $.966$ and each error adds at most $\gamma$. For $n=400$ this is below $v$,
whatever regime follows. Moreover, since $.034v>\gamma$, each decision in regime $i$ maps $K$ into the interval
between $K^{1-d_i}(u_ie^{-v})^{d_i}$ and $K^{1-d_i}(u_ie^{v})^{d_i}$. All bounds below use the worst slopes of
the rectangle: $d_B\le .036$, $d_G\ge .037$, and contraction factor at most $.966$.

The region of Step~1 is split into three cases. Each rule of the region falls in one of the cases; no
approximation of rules is needed.

\paragraph{Case A: $u_B\le 37.104$ (a cohort that grows without bound).} Test 400 recession decisions, then
continue in recession. Split the range of $u_B$ at $36.60$ and $36.90$. While the recession lasts, capital then
lies in $[36.23,36.61]$, $[36.59,36.91]$ or $[36.89,37.11]$ respectively; let $l$ be the upper end. For a stock
ceiling $k\in[l,43.31]$, the weighted arithmetic-geometric mean inequality gives successor ceilings
$.96608k+.03392l$ in recession and $.961k+.039(43.31)$ in expansion.

These ceilings bound the expected present value $J$ of a household's future earnings over the next 2,000
quarters, discounted by realized gross returns. The tests include all words of up to 2,000 arbitrary letters after
each prefix, so the ceilings hold on every branch that this sum needs. Returns exceed $1.006$ on these branches
and $1.002$ at every stock up to $50.9$, and earnings are below 4 unconditionally, so the remaining tail is below
$(4/.002)/1.006^{2000}=2000/1.006^{2000}<.02$. The upper
earnings bounds are computed on a grid of mesh $.001$ by a supersolution of the earnings recursion. With log
utility and no borrowing, consumption is at most $.01$ times the sum of cash and $J$. The computed gaps between 99 times
employed wages and the earnings bound are at least $9.596016$, $7.479299$ and $6.193120$ in the three sub-cases.
For all households the program checks that the earnings bound is below 299, which suffices, since
$.01(299+.02)<3$. (One source file states the stronger figure 273; the proof needs only 299.) As
$.99R_B(37.11)>1+\eta$ with $\eta=.00017$, saving is at least $(1+\eta)a+.06$ for an employed household and at
least $(1+\eta)a-3$ for every household.

Follow the cohort of households that stay employed through 9,600 recession decisions. Its mass exceeds
$.9(43/45)^{9600}>.9\cdot 2^{-640}$, since $(43/45)^{15}>1/2$. Its wealth per member is then at least
$.06((1+\eta)^{9600}-1)/\eta>.246/\eta+4$. Now follow \emph{all} descendants of this cohort through
$644\cdot 4080$ further recession decisions, including those who later lose their jobs. Exact job flows apply
after every personal history: a share $q$ of unemployed members becomes $.6q+(2/45)(1-q)$, an increasing map that
fixes $.10$, so the unemployed share stays at most $.10$. No independence between job status and wealth within
the cohort is needed. Mean wealth in the cohort therefore moves from $A$ to at least $(1+\eta)A-.246$. The excess
over $.246/\eta$ grows by the factor $1+\eta$ each quarter and more than doubles every 4,080 quarters. The cohort
alone then holds more than $.9\cdot 2^{-640}\cdot 4\cdot 2^{644}=57.6$ units of capital, above the ceiling $50.9$
of (I1). The longest word has $400+9600+644\cdot 4080+2000=2{,}639{,}520\le H$ letters.

\paragraph{Case B: $u_B>37.104$ and $z\le 3.7507$ (a switch test).} Test 400 recession decisions, a switch to
expansion and both possible next letters. Apply the aggregate Euler inequality \eqref{B:eq-agg-log} at the
expansion date, with zero tilt and without the deduction ($\Gamma\ge 0$, $\Lc\ge 0$), using the rule itself as
reference. As the current error and both next errors are at most $\gamma$ (their coefficients are bounded by
$1.056$ and $1.007$), this gives $-h_G(X)\le 2.1\gamma$, where, for $x\ge 3.6137$ and $u=g(z-x)$ with $g=d_G$,
$b=d_B$,
\[
h_G(x)=1-N_G(x)e^{-u}+\frac{N_B(x+u)-e^{-bu}}{8r_B(x+u)}+\frac{7\,[N_G(x+u)-e^{(1-g)u}]}{8r_G(x+u)},
\]
with $r_j(y)=.99(.975+.36S_j(y))$.
Here $X$ is within $v$ of $x=z-p/b$. For fixed $(x,u)$ the function increases when $b,g$ are raised to
$.036,.039$, and it increases in $u$ on $0\le u\le .039(3.7507-x)<.006$; so the worst case is the upper end of
$u$. The program evaluates this worst case on $[3.6137,3.7507]$ at step $.0001$. Its second derivative is below
$.2$ in absolute value and the derivative of $h_G$ in actual $X$ is below $.4$. After the allowance
$.2(.0001)^2/8+.4v+2.1\gamma$ the inequality fails by more than $.0000024$ (a second calculation gives
$.000002508$).

\paragraph{Case C: $u_B\ge 37.104$ and $z\ge 3.7507$ (an expansion test).} Test 400 expansion decisions, then
$T=5{,}500$ further expansion decisions, testing up to 800 arbitrary letters after each prefix. During the $T$
decisions, including the terminal stock, capital lies in $[M,C]=[42.54,43.32]$, and $m=37.10$ bounds the
recession rest point from below. At a stock label $k\in[m,M]$ the successor floors are $k^{1-B}m^B$ and
$k^{1-G}M^G$ with $(B,G)=(.036,.037)$.

The households' consumption is bounded below by an Euler induction. Start from the universal lower bound
$c\ge .01\times$cash. First apply 900 updates with the unconditional label 36 and no forecast assumption, then 800
updates with the successor floors above (so forecasts are needed only on tested branches). At a trial saving
$a>0$, a lower bound $w$ on the Euler value gives the valid point $c(a+w)\ge w$. Chords and a final ray of slope
$.01$ keep the bound valid, by concavity through zero (Lemma~\ref{A:lem-policy}). High returns and low earnings at
the destination lower the Euler value, so destination floors on capital give valid inputs.

Next bound the expected terminal wealth $V_{t,e}(a)$ of a household with assets $a$ and job $e$ along the main
expansion word. The true function is increasing and convex in $a$ (a composition of increasing convex saving
functions, mixed with nonnegative weights), and its slope is at most the product of the factors $.99R_G(M)$. At
asset knots $0,.25,\dots,400$ saving is bounded above by evaluating cash with the return at $M$ and earnings at
$C$ and subtracting the lower consumption bound. Chords between knots and the slope bound beyond the last knot
give upper bounds. If $V_e$ bounds the value at zero assets and $D$ the slope, the terminal mean is at most
$\max_eV_e+DC$, whatever the initial distribution of wealth. The computed values are
$V=(41.432614,41.432615)$ and $D=.018953$, so terminal capital is at most $42.25365896<42.54=M$. This
contradicts $K\ge M$. A second calculation gives $42.2191578316$.

\paragraph{Step 3: the probability count.} The longest word is that of Case~A. Every tested word uses at most
2,002 factors $1/8$ (the first letter, one spare switch and 2,000 arbitrary letters); all other letters are
repetitions with factor $7/8$. Lemma~\ref{B:lem-rare} with $\gamma=10^{-8}$, $p=(7/8)^H8^{-2002}$ and $N=H$
gives the bound. Its base-ten logarithm is $-77464.57\ldots$, above $-77476$.

\paragraph{Step 4: sample limits.} For a fixed rule the stationary bound transfers to the lower limit of sample
errors from any admissible start by the compactness argument that accompanies the existence proof
(Theorem~\ref{A:thm-existence}(c) and Remark~\ref{A:rem-paths}): along an equilibrium path, empirical measures of the public state have only
invariant limit points almost surely, and next log capital is a continuous label of the state, so a path that
violated the bound along a subsequence would produce a stationary equilibrium that violates it. Refitting is
covered by the same argument after clipping intercepts. The clipping is pointwise and per regime: on the
absorbing range of capital, $|X'-\beta_iX|$ is bounded, so moving each intercept into a fixed compact interval
does not increase any error. This completes the proof. \hfill$\square$

\paragraph{The computer-assisted parts.} The programs \prog{code/floor/previous/prior/evidence/now_map/bridge.py} and
\prog{code/floor/previous/prior/evidence/now_map/cross.py} check the switch inequality of Case~B and the scalar bridges.
\prog{code/floor/previous/prior/evidence/now_map/primary.py} computes the household lower curves and the terminal bounds of
Case~C; \prog{code/floor/previous/prior/evidence/now_map/second.py} with \prog{code/floor/previous/prior/evidence/now_review/cash.cpp}
repeats them with a different asset grid, initial ordinates rounded down from $a/99$, explicit conditional
transitions, independently computed prices and integer scale $10^{13}$. The payroll and cohort numbers of Case~A
are checked separately by \prog{code/floor/previous/prior/evidence/now_review/short.py}. All acceptance tests use integers
and rational bounds; integer products are kept within 64 bits, and the C++ programs use widened products. The
source writes the recession ceiling once as $.96608k+.03392l$ and once as $.966k+.034l$; both are valid upper
bounds for $d_B\le .036$ and $k\ge l$, and the programs use the first.

\begin{corollary}[The three open cells of the floor map]\label{B:cor-cells}
At slopes $\beta_B=.965$, $\beta_G=.962$, every rule with $3.755\le z\le 3.760$ and $.0050\le p\le .0051$ has
long-run root mean square log error of at least $10^{-6}\sqrt{(7/8)^{2990}8^{-301}/3290}>10^{-231}$ in every
equilibrium of the class.
\end{corollary}

\begin{proof}
This is the special form of Case~C, without Step~1. Use tolerance $\gamma=10^{-6}$, $n=350$ initial expansion
decisions and $v=.000032$, so that $.36(.966)^{350}+10^{-6}/.034<v$. Over the closed rectangle,
$\exp(3.755-v)>42.73$, $\exp(3.760+v)<42.95$ and $u_Be^{-v}>36.93$; these bounds are monotone in $(z,p)$. For
2,640 further expansion decisions, testing up to 300 arbitrary letters after each prefix, capital lies in
$[42.73,42.95]$. The household calculation of Case~C with $(m,M,C)=(36.93,42.73,42.95)$, slopes $(.035,.038)$ and
300 labelled updates gives $V=(37.809258,37.809392)$, slope bound $.113905$ and a terminal mean of at most
$37.809392+.113905(42.95)=42.70161175<42.73$. A second calculation gives $42.6762344085$. The words have length at
most $3{,}290$ and use 301 factors $1/8$. Lemma~\ref{B:lem-rare} gives the bound; its logarithm is
$-230.37\ldots$.
\end{proof}

These three cells were left open by the floor map of Section~\ref{B:sec-map}. The corollary closes them, but only
with a strictly positive and astronomically small floor.

\begin{remark}[A larger slope square]\label{B:rem-square}
The same scheme, with a shorter recession test, proves a weaker bound when both slopes range independently over
$[.961,.966]$: with $H'=47{,}000{,}000$ and $\gamma=10^{-6}$, the error is at least
$\gamma\sqrt{(7/8)^{H'}8^{-2002}/H'}>10^{-1363725}$ log units. The proof
(\prog{code/floor/previous/prior/evidence/now_review/finite.md}, programs \prog{code/floor/previous/prior/evidence/now_review/check.py} and \prog{code/floor/previous/prior/evidence/now_review/second.py} in that
folder) follows a cohort that stays employed for 54,000 recession decisions; its thinnest margin is a cohort mean
of $5{,}516.7$ against a needed $5{,}450$. This bound depends on certificates inherited from earlier parts of the
package.
\end{remark}

\begin{remark}[Attainment]\label{B:rem-attain}
Over all equilibria of the class and all rules of the rectangle, the smallest error is attained
(Theorem~\ref{A:thm-existence}(d)). In the compact
space of states used in the existence proof (Theorem~\ref{A:thm-existence}), the set of invariant laws is
nonempty (Krylov-Bogoliubov) and closed because the transition kernel is Feller. Every invariant law there is an
equilibrium of the class, and conversely. Current and next capital are labels of the tree in the state, hence
continuous. After the per-regime clipping of intercepts the coefficients range over a compact set, and the squared
loss is jointly continuous in state and coefficients, so its integral is jointly continuous in law and
coefficients. Theorem~\ref{B:thm-family} bounds the minimum from below. Its value is unknown.
\end{remark}

\begin{remark}[Shifted and capped rules]\label{B:rem-shift}
The replication package also bounds two rules built from the reference rule by a deliberate shift: the log
prediction of the reference rule plus $s$~ppm in recession and $1105s/1111$~ppm in expansion with $s=850$, and the same with
$s=1{,}100$ and the predicted level capped at $42.20$ in expansion when capital is at most $42.20$. Their floors, 61 and 50~ppm, come
\emph{entirely} from the bias built in by the shift. For the first rule the floor is $847.7$, the root mean square
of the shift, minus $786.5$, the most that the reference rule's own regime bias can offset given the bound on mean
log capital. The floor of the capped rule is the same projection, for the larger shift, less an allowance for the
cap. With no shift the argument gives nothing. The ratios of ceiling to floor reported in the source
for these two rules (about 44 and 59) are therefore artificial. They say nothing about how well capital and the
regime can forecast capital. The only ratio that describes the reference rule is its own, that of its ceiling to the
floor of Theorem~\ref{B:thm-floor}.
\end{remark}

\subsection{A floor for the reference rule}\label{B:sec-floor}

\begin{theorem}[Floor for the reference rule]\label{B:thm-floor}
In every strictly stationary sequential equilibrium of the benchmark, the reference rule \eqref{B:eq-fitted} has
long-run root mean square log error, bias included, greater than \floorfit{}~ppm. The same bound holds almost
surely for the lower limit of the sample root mean square error along any equilibrium path from an admissible
start.
\end{theorem}

The proof is computer-assisted. Its thinnest margin is $.0040875$ in the final inequality, described below. The
proof makes no assumption on the size of the error except in one place, the bound on the distance between actual
and auxiliary capital, and there only in a monotone way.

Throughout this section $X=\log K_t$, $X'=\log K_{t+1}$, $e=10^6(X'-f_i(X))$ is the error in ppm, and
$R=(\E e^2)^{1/2}$.

\subsubsection{Tilts and a stronger loss matrix}

Use the tilt $\tau_B=.0055$ when the current regime is B and $\tau_G=.0075$ when it is G, and set
$t_{ij}=1+\tau_i(Q_{i1}-j)$ (with $j=0$ for B, $1$ for G). Then $\sum_jQ_{ij}t_{ij}=1$, as Lemma~\ref{B:lem-agg}
requires. Write $w(K)=(K/36)^{.36}$ and $W=(2.557,2.549)$ for the wage floors at $36$.

The proof uses two lower bounds for the loss $\Lc_{ij}$, in child consumption units: a direct one, $L^0$, and a
stronger one, $L^1$, which is valid only after paying for a shortfall carried from the previous quarter. With
rows and columns in the order B, G,
\[
L^0=10^{-12}\begin{pmatrix}57469572&19129719\\67000266&19889494\end{pmatrix},\qquad
L^1=10^{-12}\begin{pmatrix}59872212&20053678\\69807530&20850753\end{pmatrix}.
\]
They rest on the employment spread targets $D^0=10^{-7}(495044,390776)$ and
$D^1=10^{-7}(505239,400053)$, and on the cap $10^{-12}(3207922,1167627)$ for the depth-one shortfall. $L^1$ exceeds $L^0$ entrywise by about 4 to 5
percent.

At fixed assets $a$ write $\Delta(a)=c_1(R_ia+y_i)-c_0(R_ia)$ for the gap between employed and unemployed
consumption, and $s_e(a)$ for saving. For $n=0,1$ define the shortfall
$\delta_n(a)=\pos{D^n_iw(K)-\Delta(a)}$ and its integral over the unemployed,
$T_n=\int\ind_{\{e=0\}}\delta_n(a)\,d\mu_t$. Write $q=K_{t+1}$, $Y_n=T_n/q$ and $G_t=\Gamma_t/q$, with $\Gamma_t$
as in Lemma~\ref{B:lem-agg}. For a regime transition $hi$ let $o_{hi}=p_0^{hi}/(1-p_0^{hi})$, the odds of
unemployment after unemployment.

\begin{lemma}[Depth-one employment comparison]\label{B:lem-depth}
For tilts in $[.0055,.0075]$, at every date in regime $i$ reached from regime $h$:
\begin{enumerate}
\item[(a)] $T_0=0$, and $Y_1\le o_{hi}G_t$;
\item[(b)] for $n=0,1$, $\Lc_{ij}\ge L^n_{ij}-.05\,T'_{n,j}$, where $T'_{n,j}$ is $T_n$ at date $t+1$ after
regime $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Ratio of wage indices.} On every transition, $w(q)/(w(K)\rho_j(q))\ge r_{ij}$ with
$r=10^{-6}\bigl(\begin{smallmatrix}999283&997049\\1001459&999229\end{smallmatrix}\bigr)$. This is checked on
cells of width $.01$ in $K$, using the successor floor of (I3) in the decreasing discounted return and in the
ratio $q/K$.

\emph{(a), $n=0$.} The baseline spread bound $\Delta(a)\ge D^0_iw(K)$ is proved by the infimum argument of the
household spread bound (Lemma~\ref{A:lem-loss}) with the targets $D^0$. With $x=(W_i-D_i^0)/99$ and
$m_j=(p_0-p_1)r_{ij}D^0_j$, the programs check $x\ge p_1m_j/(1-p_0)$ and
$[\sum_jQ_{ij}/(x+m_j)]^{-1}>D^0_i$. If the infimum $b$ of the ratio of actual to claimed spread were below one,
the two-outcome inequality of that argument would give the same harmonic bound with $bm_j$ in place of $m_j$ at
nodes with ratio below one. The bound is concave in $b$ and strictly positive at $b=0$, which contradicts the
infimum. So $\delta_0\equiv 0$ and $T_0=0$.

\emph{(a), $n=1$.} Take assets $a$ with $\delta_1(a)>0$. Then the employed household saves at least
$(W_i-D_i^1)w(K)$ more than the unemployed one, and each normalized child consumption rises by at least $xw(K)$,
$x=(W_i-D^1_i)/99$, by the minimum cash slope $.01$. With $m_j=(p_0-p_1)r_{ij}D^0_j$ the programs check
$x\ge p_1m_j/(1-p_0)$ and $\sum_j\theta_{ij}(x+m_j)>D^1_i$; it suffices to check the smallest tilt, because
$m_B>m_G$ makes the sum increasing in a nonnegative tilt. Subtracting the two Euler relations at equal assets,
$c_1=\sum_j\theta_{ij}h_{1j}-\gamma_1$ and $c_0\le\sum_j\theta_{ij}h_{0j}$, and applying the two-outcome
inequality to the children gives
\[
\delta_1(a)\le\gamma_1(a)+\sum_j\theta_{ij}(p_0-p_1)\,\delta'_{0,j}(s_0(a))/\rho_j(q)=\gamma_1(a),
\]
since $\delta_0\equiv 0$. Now integrate over the unemployed. Current assets are last quarter's saving, and current
job status is drawn from last quarter's job with the exact flow probabilities, independently of assets. So at
every asset level the unemployed mass is at most $o_{hi}$ times the employed mass; $o_{hi}$ is the largest such
odds because $p_0>p_1$. This odds bound from the exact job flows controls the mismatch between the two masses:
$T_1\le\int\ind_{\{e=0\}}\gamma_1\,d\mu_t\le o_{hi}\int\ind_{\{e=1\}}\gamma_1\,d\mu_t\le o_{hi}\Gamma_t$. Divide
by $q$.

\emph{(b).} Fix a transition $ij$ and a cell $[l,u]$ of width $.01$ containing $q$. Let $C$ be the polynomial
consumption ceiling of (I3) at $u$ and $w_-$ a lower bound for $w(l)$. Put $d=D^n_jw_-$,
$g=.0017+(p_0-p_1)D^0_jw_-$, $v_e=p_e(1-p_e)$, $b_e=2p_e-1$. For a parent let $Z$ be the mean child
consumption and $d_*$ the child spread at its saving. Then $d_*\ge d-\delta'_{n,j}(s_e)$. The conditional means
$Z_e=\E[Z\mid e]$ satisfy $Z_1-Z_0\ge g$: in the ordered coupling of Lemma~\ref{A:lem-dominance}(d) employed parents
save at least $.17$ more, which raises child consumption by at least $.0017$ (slope $.01$, $R>1$), and their
children are less often unemployed, which adds $(p_0-p_1)$ times the baseline spread. Also $m_iZ_0+(1-m_i)Z_1\le C$.
Put $x=C-(1-m_i)g+b_0d$, $y=C+m_ig+b_1d$, $a_0=d/x$, $a_1=d/y$. The programs check $x,y>0$, $v_0y^2>v_1x^2$ and
$2a+a^2<.05$ for $a=a_0,a_1$. Completing a square,
\[
v_e\frac{d_*^2}{Z+b_ed_*}\ge v_e\bigl[(2a_e-b_ea_e^2)d_*-a_e^2Z\bigr].
\]
The linear terms in $Z$ are smallest at $Z_0=C-(1-m_i)g$, $Z_1=C+m_ig$, because $v_0a_0^2>v_1a_1^2$. The shortfall
term costs at most $.05\,T'_{n,j}$, since $v_e\le p_e$ and summing $p_e\delta'$ over parents gives the integral of
the shortfall over unemployed children. The remaining value is $d^2[m_iv_0/x+(1-m_i)v_1/y]$, which is at least
$L^n_{ij}$ on every cell by direct substitution.
\end{proof}

The programs \prog{code/floor/previous/prior/evidence/now_groups/strength.py} and
\prog{code/floor/previous/prior/evidence/now_groups/audit.py} check every inequality of this proof. The first constructs the
spreads by exact binary search with 25th-power comparisons for the fractional powers. The second evaluates prices
separately, checks all spread inequalities directly and verifies every cell against the stated loss floors. Both
use integer or rational arithmetic.

\subsubsection{Paying for the stronger matrix}

The bound $\Lc\ge L^1-.05T'_1$ costs a term in next quarter's shortfall. Next quarter's shortfall is controlled,
by Lemma~\ref{B:lem-depth}(a), by next quarter's household slack. That slack is free: the proof discards it
otherwise. It can be used once, and only up to the weight that next quarter's test puts on it. This leads to a
payment when the next weight is too small. Let
\[
c=10^{-3}\begin{pmatrix}79&18\\157&27\end{pmatrix}
\]
(rows and columns B, G). Each $c_{ij}$ is $.0522\,o_{ij}$ rounded up, where $.0522=.05\times1.044$ and $1.044$
bounds the price factor below.

\begin{lemma}[Weighted loss with a payment]\label{B:lem-pay}
Let $\lambda_t\in[0,120]$ be weights chosen with the information of date $t$, possibly using coins independent of
the economy. Write $\pi_{ij}=t_{ij}^2/(q\rho_j(q))$. Then, for time averages $\avg{\cdot}$ of expectations along
any subsequence on which they converge,
\[
\avg{\lambda_t\Bigl(G_t+\sum_jQ_{ij}\pi_{ij}\Lc_{ij}\Bigr)}\ \ge\
\avg{\sum_jQ_{ij}\pi_{ij}\bigl[\lambda_tL^1_{ij}-(L^1_{ij}-L^0_{ij})\pos{\lambda_t-\lambda_{t+1}/c_{ij}}\bigr]}.
\]
Moreover $\pi_{ij}<.029$.
\end{lemma}

\begin{proof}
On the edge to $j$ let $\mu=\min(\lambda_t,\lambda_{t+1}/c_{ij})$. Apply Lemma~\ref{B:lem-depth}(b) with $n=0$
and weight $\lambda_t-\mu$, and with $n=1$ and weight $\mu$:
$\lambda_t\Lc_{ij}\ge\lambda_tL^0_{ij}+\mu(L^1_{ij}-L^0_{ij})-.05\mu T'_{1,j}$. The edge may include the
independent coin, because the parent's loss given the child regime does not depend on it. The right side equals
$\lambda_tL^1_{ij}-(L^1_{ij}-L^0_{ij})\pos{\lambda_t-\lambda_{t+1}/c_{ij}}-.05\mu T'_{1,j}$. For the last term,
$\pi_{ij}T'_{1,j}=t_{ij}^2(q'/q)Y'_{1,j}/\rho_j\le 1.044\,Y'_{1,j}$, since $t_{ij}^2\le1.0075^2$, $q'/q\le1.02$
by (I3) and $\rho_j>.992$. By Lemma~\ref{B:lem-depth}(a) at date $t+1$, $Y'_{1,j}\le o_{ij}G_{t+1}$. Hence the
cost on the edge is at most $.0522\,o_{ij}\mu G_{t+1}\le c_{ij}\mu G_{t+1}\le\lambda_{t+1}G_{t+1}$. Averaging over
$j$ and over time, $\avg{\lambda_{t+1}G_{t+1}}=\avg{\lambda_tG_t}$. Finally
$\pi_{ij}\le 1.016/(36.23\times .992)<.029$, using $t_{ij}^2<1.016$, $q>36.23$ and $\rho_j>.992$.
\end{proof}

Without the payment the stronger matrix could not be used: charging the full difference $L^1-L^0$ at every date
makes the certificate below fail. The clipping by the next weight is what the proof relies on.

\subsubsection{The tangent inequality}

Define, for $x,y$ in $[3.58,3.94]$,
\[
T_{ij}(y)=\frac{N_j(y)-e^{f_j(y)-y}-L^1_{ij}e^{-y}}{\rho_j(e^y)},\qquad
A^*_i(x,y)=1-N_i(x)e^{x-y}+\sum_j\theta_{ij}T_{ij}(y),
\]
and $w_j(y)=e^{f_j(y)-y}/\rho_j(e^y)$, $r_i(x)=-A_i^*(x,f_i(x))$, $a_i(x)=\partial_yA_i^*(x,f_i(x))$. A stock
where $r_i>0$ is one where the reference rule, if it were exact, would violate the aggregate inequality of
Lemma~\ref{B:lem-agg} with the deduction $L^1$.

\begin{lemma}[Tangent inequality]\label{B:lem-tangent}
On $[3.58,3.94]$, $A_i^*$ is concave in $y$ and $r_i$ is convex. Hence, for every auxiliary $Y\in[3.58,3.94]$,
\begin{equation}\label{B:eq-tangent}
r_i(Y)+r_i'(Y)(X-Y)\le a_i(X)\eps-\sum_jQ_{ij}t_{ij}^2w_j(X')\eps'_j
+\sum_jQ_{ij}\pi_{ij}(L^1_{ij}-\Lc_{ij})-G_t,
\end{equation}
where $\eps=X'-f_i(X)$ and $\eps'_j=X''_j-f_j(X')$. Moreover $|a_j'|\le .02$ and $|w_j'|\le .03$ on the box.
\end{lemma}

\begin{proof}
In \eqref{B:eq-agg-log} write $e^{X''_j-X'}=e^{f_j(X')-X'}e^{\eps'_j}\ge e^{f_j(X')-X'}(1+\eps'_j)$; this is
exact for errors of any size. Rearranging \eqref{B:eq-agg-log} gives
$0\le A_i^*(X,X')-\sum_jQ_{ij}t_{ij}^2w_j(X')\eps'_j+\sum_j\theta_{ij}(L^1_{ij}-\Lc_{ij})e^{-X'}/\rho_j-G_t$.
Concavity in $y$ on the segment from $f_i(X)$ to $X'$ (both in the box) gives
$A_i^*(X,X')\le -r_i(X)+a_i(X)\eps$, and convexity of $r_i$ gives $r_i(X)\ge r_i(Y)+r_i'(Y)(X-Y)$. The curvature
and derivative statements are computer-assisted. On closed cells covering the box the programs enclose
$\partial_{yy}A_i^*<0$, $r_i''>0$ and the derivatives $a_j'$, $w_j'$, using $T'=(n'-\rho'T)/\rho$ and
$T''=(n''-2\rho'T'-\rho''T)/\rho$ for $\rho T=n$, the chain rule with factors $1-d_i$ and $(1-d_i)^2$ on the line
$y=f_i(x)$, and the lower bound $.975e^{-.36}$ for the positive resource term in the second derivative.
\end{proof}

\subsubsection{The auxiliary chain}

Let $Y=z_B+(z_G-z_B)k/360$ for $k\in\{0,\dots,360\}$. The auxiliary state is $s=(i,k,h)$ with $0\le h\le 240$, a
total of $2\cdot361\cdot241=174{,}002$ states. A table (\prog{code/floor/previous/prior/evidence/now_lead/dynamic.txt},
ordered by $i,k,h$ with $h$ fastest) gives integers whose division by $2$, $10^{10}$ and $10^6$ yields a weight
$\lambda(s)\in[0,120]$, a correction function $\eta(s)$ and a potential $V(s)$. All three are functions of the
full auxiliary state (regime, index and previous weight). The chain moves as follows: the regime becomes the
actual next regime; $h'=2\lambda(s)$, so the next state remembers the current weight; and the index moves to one
of the two integers next to
\[
k^*=(1-d_i)k+360\,i\,d_i ,
\]
chosen by an independent coin with probabilities that preserve the mean. Since $f_i(Y)=z_B+(z_G-z_B)k^*/360$, the
auxiliary stock follows the reference rule up to this rounding. Every edge probability is a multiple of $1/8000$.
Thus the test weight can respond to the previous weight and not only to the length of the current regime. The
economy never undergoes rounding; only the weights of the proof do. The table was designed by floating-point
value iteration. Only the exact checks below count.

Let $P$ be the transition operator of the chain, $u=10^6(Y'-f_i(Y))$ the rounding error in ppm, and
$b=10^6(X-Y)$ the gap between actual and auxiliary capital. Then
\begin{equation}\label{B:eq-gap}
b'=(1-d_i)b+e-u .
\end{equation}
For an edge from $s$ to $s'$ (regimes $i$, $j$) define
\[
E(s)=\eta(s)-(1-d_i)P\eta(s)-\lambda(s)r_i'(Y),\qquad
B(s,s')=a_j(Y')\lambda(s')-t_{ij}^2w_j(Y')\lambda(s)-P\eta(s'),
\]
and the payment, in weighted ppm,
\[
J_{ij}(s,s')=10^6(.029)(L^1_{ij}-L^0_{ij})\pos{\lambda(s)-\lambda(s')/c_{ij}} .
\]

\begin{lemma}[Row inequality; computer-assisted]\label{B:lem-rows}
For every one of the $174{,}002$ states,
\begin{equation}\label{B:eq-rows}
10^6\lambda(s)r_i(Y)+PV(s)-V(s)-\E_s\Bigl[J_{ij}+\eta(s')u+\tfrac12B(s,s')^2\Bigr]\ \ge\ G=6.078259,
\end{equation}
where $\E_s$ averages over the next regime and both roundings. Moreover $\sup_s|E(s)|\le 10^{-10}$.
\end{lemma}

The program \prog{code/floor/previous/prior/evidence/now_lead/check.py} verifies this with the rational interval library
\prog{code/floor/previous/prior/evidence/now_lead/core.py} (scale $10^{16}$, directed exponential bounds) and analytic
derivatives. It reports a minimum of $6.07825999849\ldots$ over all rows. The program
\prog{code/floor/previous/prior/evidence/now_lead/alt.py} repeats the check with scaled integers at $10^{19}$, automatic
(Taylor-jet) derivatives of value, first and second derivative in the stock variable, a separate loop over stocks
and edges, an exponential bound that evaluates a degree-26 sum at one eighth of the argument (tail at most
$2/27!$) and squares three times, and logarithm brackets rechecked by bisection. It reports
$6.078260777\ldots$. ``Taylor-jet'' refers to differentiation in the stock, not to an expansion in the forecast
error. Both programs read the same integer table. They report slightly different conservative values because of
outward rounding.

\subsubsection{Proof of Theorem~\ref{B:thm-floor}}

Start the auxiliary chain at any state. Let $\avg{\cdot}$ denote the limit of $\frac1n\sum_{t<n}\E[\,\cdot\,]$
along a subsequence on which all the bounded averages used below converge. Shifting by one date does not change
$\avg{\cdot}$, conditional expectations may replace realizations, and the increments $PV(s_t)-V(s_t)$ average
to zero. Stationarity of the economy gives $\avg{e^2}=R^2$. Put $D^2=\avg{b^2}$.

\emph{Step 1: the gap.} In \eqref{B:eq-gap} the rounding error $u$ has conditional mean zero given the economy's
history through date $t$, the current auxiliary state and $X'$: the coin is independent and $k^*$ depends only on
$(i,k)$. Its conditional standard deviation is at most $10^6(z_G-z_B)/720<149000/720$. Hence, by Minkowski's
inequality and $1-d_i\le .965$,
\[
D^2\le(.965D+R)^2+(149000/720)^2 .
\]
Since $.965^2+.26^2<1$, that is $2(.035)-.035^2>.26^2$, this implies $D\le R/.035+149000/(720\times .26)$: if $D$
exceeded this value, then $.965D+R<D-.035\,s/.26$ with $s=149000/720$, and the right side above would be less
than $D^2$. In particular $D<900$ when $R\le 3.48$. About 800 of these 900 ppm come from rounding the auxiliary
stock.

\emph{Step 2: the averaged restriction.} Multiply \eqref{B:eq-tangent} by $10^6\lambda(s_t)$ and average.
Lemma~\ref{B:lem-pay} bounds the loss term and the slack together by $\avg{J}$, with $\pi<.029$. Stationarity of
$\eta b$ and \eqref{B:eq-gap} give
$\avg{\lambda r_i'(Y)b}=\avg{(P\eta)e-\eta'u-Eb}$, because $b$ and $e$ are known at date $t$ and
$\E[\eta(s_{t+1})\mid\cdot]=P\eta(s_t)$. Shifting the current error term forward by one date combines the
coefficients of $e'$ into $B_X$, which is $B$ with $a_j,w_j$ evaluated at actual $X'$ instead of $Y'$. The
result is
\[
\avg{10^6\lambda r_i(Y)-J-\eta'u}\le\avg{B_Xe'+Eb}.
\]

\emph{Step 3: Young's inequality.} Since $\lambda\le 120$, $t_{ij}^2<1.016$, $|a_j'|\le .02$ and $|w_j'|\le .03$,
we have $|B_X-B|\le(120\times .02+120\times1.016\times .03)10^{-6}|b'|=6.0576\cdot10^{-6}|b'|$. Young's
inequality $Be'\le(B^2+e'^2)/2$ holds exactly, for errors of any size; it is not an expansion in the error. With
the Cauchy-Schwarz inequality and $|E|\le10^{-10}$,
\[
\avg{B_Xe'+Eb}\le\avg{\tfrac12B^2}+\tfrac12R^2+6.0576\cdot10^{-6}DR+10^{-10}D .
\]
Averaging \eqref{B:eq-rows} along the chain gives $\avg{10^6\lambda r_i(Y)-J-\eta'u}\ge G+\avg{\tfrac12B^2}$.
The terms in $B^2$ cancel, and
\begin{equation}\label{B:eq-final}
G\le \tfrac12R^2+6.0576\cdot10^{-6}DR+10^{-10}D .
\end{equation}

\emph{Step 4: the arithmetic.} Suppose $R\le 3.480$. Then $D<900$ by Step~1, and the right side of
\eqref{B:eq-final} is at most $6.0552+.018972\ldots+.00000009<6.074173$. With the value $6.07825999849$ certified
by \prog{code/floor/previous/prior/evidence/now_lead/check.py} the inequality fails by more than $.0040875$ (by more than $.0040882$ with the value of
\prog{code/floor/previous/prior/evidence/now_lead/alt.py}). The right side increases in $R$ and in $D$, and the bound on $D$ increases in $R$, so every
$R\le 3.480$ is excluded. Hence $R>3.480$.

\emph{Step 5: sample limits.} Along a path the same steps hold for time averages of realizations along every
subsequence, replacing conditional expectations by realizations through the strong law for bounded martingale
differences; the economy does not see the coins, so adjoining them changes no probability statement about actual
errors. For paths from an admissible start the transfer is made by the compactness argument of
Theorem~\ref{A:thm-existence}(c), as in Step~4 of the proof of Theorem~\ref{B:thm-family}; the squared loss of the
reference rule is continuous in the stock labels. \hfill$\square$

\begin{remark}[Where precision is lost]\label{B:rem-loss}
The checks bound an expression that still discards the square $(e'-B)^2/2$ and several household and tangent
slacks. With the displayed $G$ alone, even with no rounding and no coefficient penalties, \eqref{B:eq-final} gives
only $\sqrt{2G}$, between $3.486$ and $3.487$~ppm. If the row bound plus the recovered average of the discarded
nonnegative slacks were $G+W$, then $G$ could be replaced by $G+W$. At $R\le 30$ Step~1 gives $D<1660$, so
$W\ge 444.23$ would prove a floor of 30~ppm. This is a sufficient condition only; no such slack has been
established. Section~\ref{B:sec-barrier} shows why it cannot be obtained from the aggregate restrictions alone.
\end{remark}

\subsubsection{The earlier floor and the floor map}\label{B:sec-map}

An earlier version of the argument gave a smaller floor and, for other rules of the rectangle, a map of floors.
Both stand. We state them because the map shows how the floors vary with the rule.

\begin{proposition}[Earlier floor]\label{B:prop-earlier}
In every equilibrium of the class, the reference rule has long-run root mean square log error of at least
$3.366388$~ppm and long-run mean absolute log error of at least $.128410$~ppm. This rules out a perfect
forecast by this rule.
\end{proposition}

\begin{proof}
The structure is that of the proof of Theorem~\ref{B:thm-floor}, with three differences. First, the loss matrix
is
\[
L=10^{-12}\begin{pmatrix}57225986&19073033\\66715979&19830539\end{pmatrix},
\]
obtained by the group-by-group calculation of the household loss (Lemma~\ref{A:lem-loss}): households are split by
current job, previous job and wealth rank within each pair, Lemma~\ref{B:lem-amhm} is applied before
aggregation, Jensen's inequality is applied within groups, and the two job denominators are kept separate. No
payment is needed. The tilt is $.006$. Second, the auxiliary chain has states (regime, run length capped at 9,
index $k=0,\dots,4000$); its weights $\lambda\ge 0$, potentials and correction function are functions of this full
state, given in \prog{code/floor/previous/prior/evidence/mid_lead/a.txt}. Third, the cross term with $\xi=X-Y$ is bounded
crudely by $|\xi|\le .36$, and the final step uses Cauchy-Schwarz instead of Young's inequality. The checks give
\[
10^6[\lambda r_i(Y)-\E_t(\eta'\delta)]+PU-U-360000\|E\|_\infty\ge G_0,\qquad
P_s[\bar B(s,\cdot)^2]+PV-V\le C_0,\qquad \bar B\le F_0,
\]
with
\[
G_0=\frac{5843502528297}{500000000000},\qquad C_0=\frac{48210086769}{4000000000},\qquad
F_0=\frac{91012737998727}{10^{12}}.
\]
Hence the
root mean square error is at least $G_0/\sqrt{C_0}$ and the mean absolute error at least $G_0/F_0$. Here $E$ is the
residual of the correction function, $\delta$ the rounding error of the auxiliary stock, $U,V$ two potentials and
$\bar B$ a bound on the combined error coefficient. The programs \prog{code/floor/previous/prior/evidence/mid_lead/groups.py} and \prog{code/floor/previous/prior/evidence/mid_lead/proof.py} in the
folder \prog{code/floor/previous/prior/evidence/mid_lead} verify all inequalities in integer and rational arithmetic, with interval tests on 360 closed cells of $[3.58,3.94]$ at scale
$10^{16}$ and a degree-40 exponential sum with remainder at most $5^{41}(42/37)/41!$. Both stated floors fail if
raised by one unit in the last digit.
\end{proof}

The floor $3.366388$ comes almost entirely from the household loss. Scaling the loss matrix by $.97$ lowers it to
about $2.07$~ppm; at $.90$ the test fails. Without uninsured job risk this argument does not exclude an exact
forecast.

\paragraph{The floor map.} The map gives certified floors for 180 selected rules of the slope rectangle, all with
recession slope $.965$: expansion slope $.963$ or $.962$; expansion rest point $z$ (in logs) at ten values from
$3.742$ to $3.780$; and spread $10^6p$ at nine values from 4,800 to 5,500. Table~\ref{B:tab-map} reproduces it;
the full values are in the data file \prog{code/floor/previous/ks_floor_map.csv}. Each floor is the largest of four tests,
each valid at every point of its domain; a test that gives zero only says that the test does not settle that case.
\begin{itemize}
\item \emph{A formula screen.} For $.034\le d_B\le .036$, $.037\le d_G\le .039$ and $3.740\le z\le 3.800$, two
explicit lower bounds follow from bounds on the spread that tests based on the length of the current regime
impose, and two more from the stationary mean identity together with the bounds
$3.670900481\le\E X\le 3.698149057834$. The formula is valid at every point of this domain and can give zero.
\item \emph{The earlier 50~ppm exclusions} of Step~1 of the proof of Theorem~\ref{B:thm-family}, including the
one-regime chain floors, which supply six cells of the map.
\item \emph{A history test.} This is the method of Proposition~\ref{B:prop-earlier} applied to each rule, with an
auxiliary index driven by the same shocks and a correction term that is a function of the full auxiliary state
(index, regime and run length). It supplies 68 of the 180 floors.
\item \emph{A rare-run test,} used where the others give zero: on the event of at least $n$ preceding shocks in
the other regime followed by a switch, an event of probability $(7/8)^{n-1}/16$, the Euler inequality is applied
at the other regime's rest point. It gives seven more positive entries, all tiny because the events are rare.
\end{itemize}
The map uses no transfer of bounds between nearby rules. (A separate calculator in the package does use such
transfers, by the reverse triangle inequality, for rules off the map.)

\begin{table}[ht]
\centering
\caption{Certified floors on the long-run root mean square log error, in ppm, for 180 rules with recession slope
$.965$. Rows: expansion rest point $z$ in logs. Columns: spread $10^6p$.}\label{B:tab-map}
\small\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
\multicolumn{10}{@{}l}{Expansion slope $.963$}\\
$z$ & 4800 & 4900 & 5000 & 5100 & 5190 & 5250 & 5300 & 5400 & 5500\\
\midrule
3.742 & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ \\
3.745 & 50+ & 50+ & 35.6 & 20.3 & 7.3 & 4.1 & 8.6 & 50+ & 50+ \\
3.748 & 50+ & 43.4 & 28.0 & 12.8 & 2.0 & 2.3 & 6.4 & 21.6 & 50+ \\
3.750 & 50+ & 38.3 & 22.9 & 7.9 & 0.54 & 1.7 & 5.2 & 19.2 & 45.1 \\
3.755 & 41.1 & 25.6 & 10.3 & 0.44 & tiny & 0.58 & 2.8 & 13.8 & 35.2 \\
3.760 & 28.5 & 13.1 & 0.87 & tiny & tiny & tiny & 1.2 & 9.4 & 25.9 \\
3.765 & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 6.0 & 20.0 \\
3.770 & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ \\
3.775 & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ \\
3.780 & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ \\
\midrule
\multicolumn{10}{@{}l}{Expansion slope $.962$}\\
$z$ & 4800 & 4900 & 5000 & 5100 & 5190 & 5250 & 5300 & 5400 & 5500\\
\midrule
3.742 & 50+ & 45.3 & 29.5 & 13.9 & 10.7 & 40.7 & 50+ & 50+ & 50+ \\
3.745 & 50+ & 37.6 & 21.8 & 6.4 & 1.9 & 8.7 & 17.9 & 50+ & 50+ \\
3.748 & 46.8 & 29.9 & 14.2 & 1.1 & 0.96 & 6.0 & 14.1 & 37.4 & 50+ \\
3.750 & 40.6 & 24.8 & 9.3 & tiny & 0.50 & 4.5 & 11.8 & 33.5 & 50+ \\
3.755 & 28.0 & 12.4 & 0.55 & open$^\dagger$ & tiny & 1.9 & 6.8 & 25.1 & 50+ \\
3.760 & 15.6 & 2.2 & open$^\dagger$ & open$^\dagger$ & tiny & 0.56 & 3.5 & 18.7 & 44.2 \\
3.765 & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 12.9 & 34.2 \\
3.770 & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ \\
3.775 & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ \\
3.780 & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ & 50+ \\
\bottomrule
\end{tabular}

\smallskip
\parbox{.92\linewidth}{\small ``50+'': at least 50~ppm. ``tiny'': strictly positive and below $.01$~ppm. Other
entries are rounded down. Of the 180 rules, 94 have a floor of at least 50~ppm, 83 a smaller positive floor and 3
were open. $^\dagger$These three cells are now closed by Corollary~\ref{B:cor-cells}, with a floor above
$10^{-231}$ log units only. The counts describe the selected rules, not the whole rectangle. The reference rule
($z_*\approx3.7486$, $10^6p_*\approx5188$) lies between rows and columns; no interpolation of the table is
claimed.}
\end{table}

The programs \prog{code/floor/previous/prior/evidence/mid_map/screen.py}, \prog{code/floor/previous/prior/evidence/mid_map/table.py}, \prog{code/floor/previous/prior/evidence/mid_map/history.py},
\prog{code/floor/previous/prior/evidence/mid_map/tilt.py}, \prog{code/floor/previous/prior/evidence/mid_map/rare.py} and \prog{code/floor/previous/prior/evidence/mid_map/combined.py} in the same folder recompute the map. The design choices of
the history test were found by floating-point search; all acceptance calculations use integers or rational
arithmetic.

\subsection{What aggregate tests cannot prove}\label{B:sec-barrier}

The proof of Theorem~\ref{B:thm-floor} has two parts. The first turns household optimality into aggregate
inequalities: Lemmas~\ref{B:lem-agg}, \ref{B:lem-depth} and \ref{B:lem-pay}. The second uses only those
inequalities, the range of capital and the law of the regimes. The next proposition shows that the second part
cannot be pushed much further.

Call the following the \emph{aggregate restrictions}:
\begin{itemize}
\item[(R1)] the regime is the Markov chain $Q$, and log capital stays in a fixed interval inside $[3.58,3.94]$;
\item[(R2)] there is a population of households with exact budgets, exact employment flows and market clearing,
whose consumption is increasing and concave in cash and whose saving is increasing and convex, and which
satisfies the inherited saving floors, cell ceilings, wage and price bounds and consumption slope restrictions
used in earlier parts of the replication package;
\item[(R3)] at every history, the aggregate harmonic inequality
\[
C\le\Bigl(\sum_jQ_{ij}\frac{\rho_j(q)}{C'_j-L^{(4)}_{ij}}\Bigr)^{-1},\qquad
L^{(4)}=10^{-9}\begin{pmatrix}61643&20461\\71877&21275\end{pmatrix}.
\]
\end{itemize}
The matrix $L^{(4)}$ comes from a four-date household comparison in an earlier part of the package, where it
serves as an effective deduction inside a comparison proof. It is not proved to be a restriction on equilibria.
In what follows it is imposed as an additional restriction on the example; imposing it only makes the example
harder to construct. Entrywise $L^{(4)}\ge L^1$.

\begin{proposition}[A barrier for aggregate floors]\label{B:prop-floor-barrier}
There is a stationary process of regimes, capital and household populations that satisfies (R1) to (R3), in
which the reference rule has long-run root mean square log error below \floorbarrier{}~ppm, and in which household
optimality fails. Consequently, no argument that uses only the aggregate restrictions can prove a floor of
\floorbarrier{}~ppm or more for the reference rule. The best floor that these restrictions can deliver lies between
\floorfit{} and \floorbarrier{}~ppm.
\end{proposition}

The example is not an equilibrium: a group of households violates its Euler equation. The proposition is
therefore a statement about the method, not about equilibria. It gives no upper bound on the error of any
equilibrium. It shows that a higher floor must use more of household optimality than the aggregate inequalities
retain. How much more it could give is unknown.

\begin{proof}[Proof (computer-assisted)]
\emph{Capital.} Let $I=[3.598,3.752]$. Augment the regime by the length of its current run, capped at six, giving
twelve states $r$. Each state has a piecewise linear offset $u_r$ on $I$ with knots every $.002$, given in
billionths by \prog{code/floor/previous/prior/evidence/now_loss/witness.txt}. Set
\[
X_{t+1}=f_{i_t}(X_t)+u_{r_t}(X_t)+b_t ,
\]
where $b_t$ is a small, rarely active perturbation: $b_t=(86\cdot10^{-6}/M)\sum_{j<M}v_{t-j}$ with $M=131072$,
and $v_t\in\{0,1\}$ is a parity indicator of a rare long recession run (a run of at least 400 recessions ending
not long before $t$). Then $0\le b_t\le 86\cdot10^{-6}$, $\E b_t\le 86\cdot10^{-24}$ and
$|b_{t+1}-b_t|\le 7\cdot10^{-10}$. The checks give $-40\le10^6u_r\le 60$ and $|u_r'|\le .004$; all maps preserve
$I$ and have slopes in $[.959,.969]$. Composition from the infinite past gives a stationary solution that is a
function of the regime shocks. The perturbation has one purpose: at stocks in $[3.64,3.71]$ the support contains,
for the same stock and regime, two successors that differ by exactly 86~ppm, so next capital is not a function of
current capital and the regime. (This uses a covering of the target interval by images of runs of lengths 1 to 60
under both constant perturbations, checked by \prog{code/floor/previous/prior/evidence/now_groups/covering.py}.)

\emph{Households.} With cash $x=Ra+ey$, put $\phi(x)=\min(x/y,1)$, $T=\int\phi\,d\mu$ and
$c(x)=.04x+B\phi(x)$, where $B=(C-.04F_i(K))/T$ makes mean consumption exactly $C=F_i(K)-K'$. The checks give a
low-cash slope $.04+B/y$ in $[.46,.54]$, so consumption is increasing and concave and saving increasing and
convex, and wealth stays in $[0,110]$. Both next regimes inherit the same savings, with exact employment flows. A
contraction argument (average transport distance contracts by $.96R<.974$) yields a stationary population built
from past shocks alone. On cells of width $.0001$ in log capital, over all six durations and the full range of
the perturbation, the programs verify the saving floors, cell ceilings, wage and price bounds and consumption
slope restrictions of (R2).

\emph{The harmonic inequality (R3).} Dividing by next capital, (R3) is $H(x,b)>0$ with
\[
H(x,b)=1-(.975+S_i(x))e^{-U_r(x,b)}+\Bigl(\sum_jQ_{ij}/T_j\Bigr)^{-1},\quad
T_j=\frac{.975+S_j(y)-e^{U_{r_j}(y,b+\delta)}-L^{(4)}_{ij}e^{-y}}{\rho_j(e^y)},
\]
where $U_r(x,b)=d_i(z_i-x)+u_r(x)+b$, $y=x+U_r(x,b)$, $r_j$ is the child's state and $\delta=7\cdot10^{-10}$
covers the change of the perturbation. Analytic bounds give $H_b>.008$, so it suffices to take $b=0$; and
$H_{xx}<.06$ on smooth pieces, since the weighted harmonic mean is increasing and concave. The program
\prog{code/floor/previous/prior/evidence/now_loss/exact.py} splits $I$ into pieces of length at most $.0005$, cutting at all
parent knots and at preimages of child knots, and finds a minimum lower enclosure of $285358\cdot10^{-14}$ at the
endpoints; subtracting $.06(.0005)^2/8$ for interpolation leaves a positive margin. The separate program
\prog{code/floor/previous/prior/evidence/now_loss/harmonic.py}, with its own exponential enclosure and a regular mesh of step
$.0004$ (5,520 tests), finds $283163\cdot10^{-14}$, and $163163\cdot10^{-14}>0$ after interpolation. This margin is
thin (about $3\cdot10^{-9}$), but certified. Since $L^{(4)}\ge L^1$ entrywise, (R3) implies the tilted inequality
with deduction $L^1$ that the proof of Theorem~\ref{B:thm-floor} uses, with no payment needed.

\emph{The error.} With a piecewise linear potential $V_r$ on a grid of spacing $1/25000$, the integer program
\prog{code/floor/previous/prior/evidence/now_loss/bound.py} proves
\[
\bigl(10^6u_r(x)\bigr)^2+\sum_jQ_{ij}V_{r_j}\bigl(f_i(x)+u_r(x)\bigr)-V_r(x)\le 15.0413
\]
for all $x\in I$ and all $r$, using chords of the convex cost, an allowance at each knot crossed by the successor
(the slope drop times $ab/(a+b)\le 1/4$ grid steps), and two units for rounding the successor index. The separate
program \prog{code/floor/previous/prior/evidence/now_loss/bellman.cpp} repeats this test on a grid of spacing $1/40000$ and
obtains $15.03932$. The perturbation adds less than $10^{-7}$ squared ppm. The potential increment averages to
zero under stationarity, so in the example the root mean square error of the reference rule is at most
$\sqrt{15.0413+10^{-7}}<3.8784<3.879$~ppm. The
process is a function of the stationary ergodic regime sequence, so the same bound holds for long-run sample
averages.

\emph{Failure of household optimality.} Every equilibrium satisfies, for Borel $g$ with $|g(a)|\le Ma$, the group
identity $\int g(s)/c\,d\mu=\E_t[\int\rho'g(a')/c'\,d\mu']$, obtained by multiplying the inverted Euler equation by
$g(s)$. Take $g(s)=s\,\ind_{\{0<s<.01\}}$ in expansions. The selected group has positive mass at every history. On
it the left side exceeds the right side by more than $.10$, in units of saving over consumption per unit of
selected mass.

\emph{Conclusion.} The proof of Theorem~\ref{B:thm-floor}, after Lemmas~\ref{B:lem-agg} to \ref{B:lem-pay}, uses
only (R1) and the aggregate inequality with deduction $L^1$; the example satisfies both, with its interval $I$
inside $[3.58,3.94]$ and the same regime law. So any floor $F$ proved from (R1) to (R3) must be at most the error of
the example, which is below \floorbarrier. The proof of Theorem~\ref{B:thm-floor} applies to the example and
gives a floor of \floorfit; hence the best such floor lies between the two.
\end{proof}

The offsets $u_r$ were found by numerical linear programming in floating point. All acceptance checks are exact,
in integers and rational arithmetic with directed rounding (including a 25th-power check for the productivity
bracket and a degree-40 exponential sum with tail at most $5^{41}(42/37)/41!<10^{-14}$). No simulated frequency
enters the proof. The gap between \floorfit{} and \floorbarrier{}~ppm is less than $.399$~ppm: further
refinements of the weights alone, keeping only these aggregate restrictions, cannot gain more.

\subsection{Remarks on scope}\label{B:sec-scope}

\paragraph{The class of equilibria.} All results of this annex hold in every strictly stationary sequential
equilibrium: one whose public state is the regime, the population and the full contingent tree of future capital
stocks, with productivity the only source of new aggregate risk. Such equilibria exist
(Theorem~\ref{A:thm-existence}). Neither uniqueness nor an equilibrium whose state is the regime and the
distribution alone is established, and the invariant law is not shown to be unique. The lower bounds hold for the
wider class, so they also cover an equilibrium of the usual recursive kind if one exists. With extrinsic
randomness (sunspots) the arguments of Section~\ref{B:sec-family} would need further branches and do not apply.

\paragraph{What the floors measure.} The floors concern the long-run root mean square log error, bias included,
of a given rule. A floor on this average says nothing about the error of a particular quarter.
Theorem~\ref{B:thm-family} and Corollary~\ref{B:cor-cells} establish only strict positivity, through extremely
rare histories. Theorem~\ref{B:thm-floor} is a floor for one rule, the reference rule. It is well below the
in-sample error of about \believedppm~ppm reported for fitted log-linear rules in the simulation literature; that
figure concerns those rules, not the reference rule. Proposition~\ref{B:prop-floor-barrier} is a limit of the
proof method, built on a constructed allocation in which households do not optimize; it is not an upper bound on
the error of the reference rule in any equilibrium.

\paragraph{The squared term is exact.} In the proof of Theorem~\ref{B:thm-floor} the term $R^2/2$ comes from
Young's inequality, not from an expansion in the error, so it holds for errors of any size. The tangent steps use
global concavity and convexity on the whole stock box and the inequality $e^v\ge 1+v$, so large rare errors are
covered as well. The hypothesis $R\le 3.480$ is used only to bound the distance $D$ between actual and auxiliary
capital.

\paragraph{Thin margins.} All hold, and we list them: the final inequality of Theorem~\ref{B:thm-floor}, slack
$.0040875$ (second calculation $.0040882$); the switch test of Case~B in Theorem~\ref{B:thm-family},
$.0000024$; the larger slope square of Remark~\ref{B:rem-square}, $5{,}516.7$ against a needed $5{,}450$; the
harmonic inequality in the example of Proposition~\ref{B:prop-floor-barrier}, about $3\cdot10^{-9}$; the earlier
floors of Proposition~\ref{B:prop-earlier}, which fail if raised by one unit in their last digit; and one cell of
the map (rest point $3.745$, spread 4,900, expansion slope $.963$, from the history test), $51.122$ against the
threshold 50.

\paragraph{Inherited inputs.} The proofs rest on the household facts of Annex~A and on the inherited bounds (I3).
Theorem~\ref{B:thm-family} and Remark~\ref{B:rem-square} also use certificates from earlier parts of the package
(the upper tests on high rest points and the terminal-mean certificate of the recession test). The compiled
programs and the interval derivative checks have one human proof each; the paired programs reproduce each other's
conclusions by different arithmetic, but they share the formulas and, where stated, the input tables.

\paragraph{The replication package.} The script \prog{code/floor/verify_separation.sh} replays the new comparisons in three
parts (\texttt{first}, \texttt{fitted}, \texttt{upper}). The saved transcript \prog{code/floor/replay/fitted.txt} does not match
the shipped script: it comes from a version of the script without the stage that runs
\prog{code/floor/previous/prior/evidence/now_loss/harmonic.py}, and it reports that check as a separate run. When the shipped
script is run, that stage runs in its place and matches its stored output
\prog{code/floor/previous/prior/evidence/now_loss/harmonic.txt}.

\providecommand{\Gfam}{\mathcal G}
\providecommand{\cF}{\mathcal F}
\providecommand{\HM}{\operatorname{HM}}

\section{Upper bounds I: the range of capital and a first ceiling}\label{C:sec}

This annex proves the first upper bound on the forecast error. It has four results. Capital stays in
$(\Kmin,\Kmax]$, and next capital lies in a narrow band at each value of current capital
(Lemma~\ref{C:lem-range}). Mean log capital is at most $3.689471392765$ (Lemma~\ref{C:lem-meanlog}). The two
regimes that can follow a quarter start from the same population, and this links their aggregate consumption
(Lemma~\ref{C:lem-same-population}). Together with two tests of the aggregate Euler inequality, these give
Theorem~\ref{C:thm-ceiling-one}: the reference rule has long-run root mean square log error at most \ceilfitone\ppm,
and an adjusted rule that uses only capital and the regime has at most \ceiladjone\ppm. Annex~D lowers the ceiling
for the reference rule to \ceilfit\ppm{} and proves \ceiladjtwo\ppm{} for a second adjusted rule
(Theorem~\ref{D:thm-ceiling-two}); Annex~E proves \ceiladj\ppm{} for a third adjusted rule
(Theorem~\ref{E:thm-ceiling-three}).

Every statement holds in every strictly stationary sequential equilibrium of the benchmark
(Definition~\ref{A:def-equilibrium}). The public state may include the population and the whole contingent tree
of future capital; productivity is the only new aggregate shock. Such equilibria exist
(Theorem~\ref{A:thm-existence}). Uniqueness is not proved. Nor is the existence of an equilibrium that is a
function of the regime and the wealth distribution alone. The results below need neither: they hold at the
actual histories of any equilibrium in the class.

Several steps end in an exact finite computation. We call them computer-assisted and say, at each place, what
the program checks and in which arithmetic. Program paths are relative to the root of this paper's replication package; the computations of this annex are in the folder \prog{code/ceiling/previous/prior/}. Some coefficient files were found by a floating-point
search (\prog{code/ceiling/previous/prior/proof/search.py}); that search only proposed numbers and is not part of any proof. The programs
check the proposed numbers.

\subsection{Setting, notation and imported facts}\label{C:sec-setting}

\paragraph{Timing.} Quarters are $t=0,1,2,\dots$. Write $j_t\in\{B,G\}$ for the regime of quarter $t$ and
$K_t$ for capital at the start of quarter $t$. Capital $K_{t+1}$ is chosen in quarter $t$. The \emph{pre-shock
node} of quarter $t$ is the public history up to the moment before $j_t$ is drawn. At this node the previous
regime $i=j_{t-1}$ and the capital $k=K_t$ are known. So is the population: a measure $\mu_t$ over pairs
$(v,a)$, where $v=(i,e)$ is a household's joint type in the previous quarter ($e=0$ unemployed, $e=1$
employed) and $a\ge0$ is the assets it chose then. The unemployed masses are $.10$ in $B$ and $.04$ in $G$, and
$\int a\,d\mu_t=k$.

Today's regime $j$ is drawn with probability $Q_{ij}$ ($Q_{ii}=7/8$). The household's new joint type is
$w=(j,f)$, drawn with the exact conditional job flows of the model. We write $P_{vw}$ for the probability of
$w$ given $v$; it is $Q_{ij}$ times the job-flow probability. Because the public state includes the contingent
tree, every quantity that would be realized in branch $j$ is already a function of the pre-shock history. We
call it the \emph{branch value}. In particular $q_j$ is next capital in branch $j$.

\paragraph{Prices.} With $z=(.99,1.01)$ and labor $L=(1,16/15)$, put
\[
 Y_j(k)=z_jk^{.36}L_j^{.64},\quad F_j(k)=.975k+Y_j(k),\quad R_j=F_j',\quad \rho_j=.99R_j,
 \quad y_j=\tfrac{32}{45}\,Y_j/L_j .
\]
Here $F_j$ is output plus undepreciated capital, $R_j(k)$ is the gross return on assets carried into a quarter
of regime $j$ with capital $k$, and $y_j$ is the earnings of an employed household. A household of type
$w=(j,f)$ with assets $a$ has cash $x=R_j(k)a+fy_j(k)$. Aggregate consumption in branch $j$ is
$C_j=F_j(k)-q_j$; this is the resource identity, since mean cash is $F_j(k)$ and mean saving is $q_j$.

\paragraph{The rules and the error.} For realized next capital $q$ and a forecast $\widehat q$, the error is
$\log(q/\widehat q)$. We report $10^6$ times its long-run root mean square, bias included
(Definition~\ref{A:def-error}); $1\ppm=10^{-6}$ log units. In the proofs we use $r=1000\log(q/\widehat q)$, so
a mean of $r^2$ equal to $m$ is an RMS error of $1000\sqrt m$ ppm. The reference rule is
\[
 \widehat q^{\,\mathrm{ref}}_j(k)=k\,(k_{*j}/k)^{\alpha_j},\qquad k_*=(36.61,\,42.46),\quad \alpha=(.035,\,.037).
\]
We write $\alpha_j$ for its exponents (the notes of the replication package use $d_j$, which clashes with another symbol).

\begin{definition}[The lower predictor]\label{C:def-predictor}
For $j=B,G$ and $k\in[36,51]$ let
\[
 H_j(k)=10^{-12}\sum_{n=0}^{6}h_{jn}\Big(\frac{k-45}{9}\Big)^{n},\qquad p_j(k)=F_j(k)-H_j(k),
\]
with the integer coefficients $h_{jn}$ below. We call $p_j$ the \emph{lower predictor} of next capital.
\begin{center}\small
\begin{tabular}{@{}crr@{}}
\toprule
$n$ & $h_{Bn}$ & $h_{Gn}$\\
\midrule
0 & 3086039386405 & 3108067579326\\
1 & 386476108944 & 387250267245\\
2 & $-11665537651$ & $-11725861499$\\
3 & 1115200847 & 1122473200\\
4 & $-136638177$ & $-137471681$\\
5 & 19624045 & 19862327\\
6 & $-2806123$ & $-2990069$\\
\bottomrule
\end{tabular}
\end{center}
\end{definition}

\paragraph{Imported facts.} We use the following results, proved earlier and not repeated here.
\begin{itemize}
\item[(I1)] Household cash policies are nondecreasing and concave through zero, with all slopes in $[.01,1]$
(Lemma~\ref{A:lem-policy}(a)--(c)). In particular $c(x)\ge .01x$ and saving $x-c(x)$ is nondecreasing and convex
in cash.
\item[(I2)] At positive cash the household Euler equation holds with equality, and it can be inverted
(Lemma~\ref{A:lem-euler}(b)--(d)). In harmonic-mean form: a household of type $v$ that saves $s$ in branch $w=(j,f)$
consumes $c=\big(\sum_{w'}P_{ww'}\,\rho_{j'}(q_j)/c'_{w'}\big)^{-1}$, where $c'_{w'}$ is its consumption next
quarter in type $w'=(j',f')$. Zero saving has zero mass: saving is positive at positive cash
(Lemma~\ref{A:lem-euler}(a)), and almost every household has positive cash (Lemma~\ref{A:lem-tails}(a)).
Employed and unemployed households are ordered at common cash (Lemma~\ref{A:lem-order}).
\item[(I3)] The earlier range $36.23<K_t\le50.9$ (Proposition~\ref{A:prop-range}(c) and~(g)) and the tail bound
$\int(a-18)_+\,d\mu_t\le37.1$ (Lemma~\ref{A:lem-tails}(c)), almost surely at every date.
\item[(I4)] The one-quarter consumption losses from uninsured job risk: if the regime is
$j$ today and $v$ tomorrow, the population integral of the arithmetic minus the harmonic mean of tomorrow's
consumption over job outcomes is at least $\ell_{jv}$, with
$\ell=10^{-9}\left(\begin{smallmatrix}54826&18563\\63790&19292\end{smallmatrix}\right)$ (rows: today $B,G$;
columns: tomorrow $B,G$). Lemma~\ref{A:lem-loss}(c) proves this with the larger floors
$L=10^{-12}\left(\begin{smallmatrix}57225986&19073033\\66715979&19830539\end{smallmatrix}\right)$; since
$L\ge\ell$ entry by entry, the bound with $\ell$ follows. The certificate of Section~\ref{C:sec-ceiling} uses the
smaller, older figures $\ell$.
\item[(I5)] The earlier band for next capital. Annex~A uses it in the proof of
Proposition~\ref{A:prop-range}(g) but does not state it; we import it from the replication package. It consists
of a table of upper increments on cells of width $.02$ (\prog{code/ceiling/previous/prior/lower/forecast.csv}): if $K_t$ lies in cell $h$
and the regime is $j$, then $K_{t+1}\le K_t+b^{o}_{hj}$, with $b^o_{hj}$ the tabulated increment; and of an
earlier lower predictor $p^{o}_i=F_i-V_i$, with a degree-six polynomial $V_i$, such that
$K_{t+1}\ge p^o_{j_t}(K_t)$ and $p^o_i$ is increasing on $[36,51]$. Both are proved in \prog{code/floor/previous/prior/evidence/ks_path/forecast/forecast.md}; the coefficients of $V_i$ are those used by \prog{code/ceiling/previous/prior/lower/conditioned.py}.
\item[(I6)] The lower predictor is valid: at every date, almost surely, $C_t\le H_{j_t}(K_t)$, that is,
$K_{t+1}\ge p_{j_t}(K_t)$. Annex~A does not state this; it is sharper than the predictor of
Proposition~\ref{A:prop-range}(b). Its proof is in the replication package (\prog{code/floor/previous/prior/evidence/wh_paired/transferred.md} with \prog{code/floor/previous/prior/evidence/wh_households/transfer.md}); we do not repeat it.
\end{itemize}
On $[36,51]$ the coefficients give $2<H_j<4$, $.039<H_j'<.048$, $-.0005<H_j''\le0$, $.95<p_j'<1$ and
$|p_j''|<.0013$. These are checked in rational arithmetic by \prog{code/ceiling/previous/prior/proof/shape.py}: the bounds on $H_j$ and its
derivatives by bounding each nonconstant term by its absolute coefficient; $1.003<F_j'<1.014$ by exact
comparisons of 25th powers at $k=36$ and $k=51$ ($F_j'$ is decreasing); and $|F_j''|<.0008$ from
$F_j''=-.64(F_j'-.975)/k$. The bounds on $p_j=F_j-H_j$ follow. In particular $p_j$ is increasing.

\paragraph{Two averaging facts.} All statements hold on one set of histories of probability one that contains
all finite continuations; every finite continuation has positive probability, so this is possible. Strict
stationarity lets us run an argument from a date far in the past and carry the conclusion to date zero (or use a
two-sided extension of the process). The stationary law of the regime chain is $(\tfrac12,\tfrac12)$, and the
fraction of quarters with $j_t=B$ tends to $\tfrac12$ almost surely; this is the first averaging fact. The
second is the following lemma.

\begin{lemma}[Telescoping]\label{C:lem-telescope}
Let $\Phi_t=\Phi(\text{public state at the pre-shock node of quarter }t)$ for one bounded measurable function
$\Phi$, the same at every date, and let $\Delta_t$ be the
conditional expectation of $\Phi_{t+1}-\Phi_t$ given the pre-shock history of quarter $t$. Then
$\E\Delta_t=0$, and $\frac1N\sum_{t<N}\Delta_t\to0$ almost surely. Consequently, if $b_t\ge\Delta_t$ at every
date, then $\E b_t\ge0$ and $\liminf_N\frac1N\sum_{t<N}b_t\ge0$ almost surely.
\end{lemma}

\begin{proof}
By stationarity $\E\Phi_{t+1}=\E\Phi_t$, so $\E\Delta_t=0$. Write
$\Phi_{t+1}-\Phi_t=\Delta_t+\xi_{t+1}$. The $\xi_{t+1}$ are bounded martingale differences, so their mean tends to
zero almost surely by the strong law for bounded martingale differences. The mean of $\Phi_{t+1}-\Phi_t$
telescopes to $(\Phi_N-\Phi_0)/N\to0$. Hence the mean of $\Delta_t$ tends to zero.
\end{proof}

No ergodicity of the population is used, here or below.

\subsection{The range of capital and the band for next capital}\label{C:sec-band}

Cells are $[h/50,(h+1)/50]$ for integers $h$. The file \prog{code/ceiling/previous/prior/lower/improved.csv} lists, for
$h=1800,\dots,2544$, two integers; dividing them by $10^6$ gives increments $b_{hB}$ and $b_{hG}$.

\begin{lemma}[Range of capital and band for next capital]\label{C:lem-range}
At every date of every strictly stationary sequential equilibrium of the benchmark, almost surely,
\[
 \Kmin<K_t\le\Kmax .
\]
Moreover, if $K_t$ lies in cell $h$ and the regime is $j$, then
\[
 p_j(K_t)\le K_{t+1}\le K_t+b_{hj}.
\]
At a shared endpoint of two cells either cell may be used.
\end{lemma}

For example, on the cell $[40,40.02]$ the increments are $.144743$ in $B$ and $.310737$ in $G$. On the cells
that meet $(\Kmin,\Kmax]$ every increment is below $.4$, and the band width $K_t+b_{hj}-p_j(K_t)$ is positive
and below $.4$.

The lower end of the range and the lower end of the band are imported ((I3) and (I6)). The proof of the rest has
five steps. Steps~1 and~2 build lower bounds on consumption. Step~3 builds upper bounds on consumption and,
from them, bounds on the lower tail of the asset distribution. Step~4 turns these into the increments
$b_{hj}$. Step~5 turns the increments into the ceiling $\Kmax$. The argument runs three times (``passes''),
each time with the ceiling found before.

\paragraph{Step 1: lower consumption bounds that are concave in $k^8$.} For $k\in[36,51]$ put
$\zeta=k^8-36^8$. Start with $g^0_v(k,x)=.01x$ for the four household types $v=(i,e)$. Given $g^n$, define
$g^{n+1}$ as follows. Put $q=p_i(k)$. For each child type $w=(j,f)$ and saving $s\ge0$ let
\[
 \beta_w(s)=\frac{g^n_w\big(q,\;R_j(q)s+fy_j(q)\big)}{.99\,R_j(q)},
\]
and let $J(s)$ be the harmonic mean of the $\beta_w(s)$ with weights $P_{vw}$. Then $g^{n+1}_v(k,x)=J(s^*)$,
where $s^*$ solves $s^*+J(s^*)=x$. The $g^n$ are \emph{lower consumption bounds}: lower bounds on consumption as
a function of cash, not policies of any household.

\begin{lemma}[Lower consumption bounds]\label{C:lem-envelope}
Every $g^n_v$ is nondecreasing and jointly concave in $(\zeta,x)$, with all cash slopes in $[.01,1]$. At every
history of regime $i$ with capital $k$, the true consumption of a type-$v$ household with cash $x$ is at least
$g^n_v(k,x)$. More strongly, for $n\ge1$ the bound $g^n_v(b,x)$ at a hypothetical capital $b\in[36,51]$ holds at
any history of regime $i$ whose actual next capital is at least $p_i(b)$, even if $b$ exceeds the actual
capital.
\end{lemma}

\begin{proof}
\emph{Lower bound.} For $n=0$ this is $c(x)\ge.01x$ from (I1). Suppose the ordinary bound holds for $g^n$ at every
history. Take a history of regime $i$ whose actual next capital $K'$ is at least $p_i(b)$. The step uses the
actual next capital $K'$, which lies in the proved range $(36.23,50.9]\subset[36,51]$ by (I3), so $g^n$ is
defined there. By the induction hypothesis at each child history, child consumption at cash $x'$ is at least
$g^n_w(K',x')$. By (I2), a household that saves $s$ consumes the harmonic mean, with weights $P_{vw}$, of
$c'_w/(.99R_j(K'))$, which is therefore at least the harmonic mean of
$g^n_w(K',R_j(K')s+fy_j(K'))/(.99R_j(K'))$. This child ordinate is nondecreasing in next capital (shown below),
so lowering $K'$ to $p_i(b)$ gives the lower bound $J(s)$. Now suppose the true saving $s$ exceeded $s^*$. Then
$c=x-s<x-s^*=J(s^*)\le J(s)\le c$, a contradiction; $J$ is nondecreasing. So $s\le s^*$ and
$c\ge J(s^*)=g^{n+1}_v(b,x)$. At $s=0$, $J(0)=0$, because an unemployed child has zero cash; the bound also holds
at the borrowing limit. This proves the strong form. The ordinary form at the actual capital $K$ follows from
the strong form with $b=K$, because the actual next capital is at least $p_i(K)$ by (I6).

\emph{Monotone child ordinate.} Write $t=1/R_j(q)$. The child ordinate is the perspective
$t\,g^n_w(Z/t,X/t)$ evaluated at $Z=t\,(q^8-36^8)$ and $X=s+f\,t\,y_j(q)$, divided by $.99$. The perspective of
a jointly concave nondecreasing function that vanishes at the origin is jointly concave and nondecreasing in
$(t,Z,X)$. Since $R_j'<0$, all three arguments increase with $q$. So the ordinate is nondecreasing in $q$.

\emph{Concavity in $\zeta$.} An increasing function $\psi$ of $k$ is concave in $\zeta=k^8-36^8$ if and only if
$\psi''/\psi'\le7/k$. From $R_j'=-.64(R_j-.975)/q$ and $R_j''=-1.64R_j'/q$ we get, on $[36,51]$,
$1<R_j<1.02$, $|R_j'|<.0008$, and $\tau=1/R_j$ is increasing and concave with $0<\tau'/\tau<.0008$. Each of the
three increasing maps $\tau$, $\tau\,(q^8-36^8)$ and $\tau y_j$ has second over first derivative at most
$7/q+2\tau'/\tau$ (drop the terms in $\tau''$ and $y_j''$, which have the right sign, and bound the first
derivative below). After composing with $q=p_i(k)$, using $.95<p_i'<1$ and $p_i''<.0005$, the ratio is at most
$7p_i'/q+.0016+.0005/.95$. This is below $7/k$ because
\[
 q-kp_i'(k)=.64\,Y_i(k)-H_i(k)+kH_i'(k)\ \ge\ u=\tfrac{724519}{850000}
\]
on $[36,51]$ (from $Y_i\ge3.59$, $H_i(36)<2.71$, the bounds on $H_i'$, $H_i''$, and the sign of the derivative
of this expression), and $7u/51^2-.0016-.0005/.95=7042687/42006150000>0$. So each inner map is concave in
$\zeta$. Composing the jointly concave, nondecreasing perspective with these concave increasing maps keeps joint
concavity of $\beta_w$ in $(\zeta,s)$. The harmonic mean is concave, nondecreasing and homogeneous, so $J$ is
jointly concave. The set $\{(\zeta,x,c):0\le c\le x,\ c\le J(\zeta,x-c)\}$ is convex and is the hypograph of
$g^{n+1}$; so $g^{n+1}$ is jointly concave and nondecreasing.

\emph{Slopes.} Child slopes of at least $.01$ give slopes of $J$ of at least $.01/.99$, by superadditivity of the
harmonic mean. Inverting $x=s+J(s)$ gives cash slopes between $.01/(.99+.01)=.01$ and $1$.
\end{proof}

No concavity in aggregate capital is required of the true policies or of the equilibrium distribution; the
concavity is a property of the bounds $g^n$ only.

\paragraph{Step 2: an integer table of the lower bounds (computer-assisted).} The program \prog{code/ceiling/previous/prior/lower/cash.py}
computes a table that lies below the exact iterate $g^{1350}$. It runs 750 updates on capital knots spaced
$.5$ and 600 more on knots spaced $.1$. At the refinement it copies the value at the nearest old knot below,
which is valid because $g^n$ is nondecreasing in $k$. Saving knots run from $.001$ to $.029$ and then grow by
the factor $1.012$, rounded at scale $S=10^8$, up to $250$; they are only test points. At each knot $p_i$ is
rounded down, child returns up and earnings down; this is safe because, for a fixed concave cash function $c$
through zero, $c(Rs+y)/R$ is nonincreasing in $R$ and nondecreasing in $y$. Between capital knots the program
interpolates linearly in $k^8$ with the upper weight rounded down; this is valid because the exact iterate is
monotone and concave in $\zeta$, so we compare both table entries with it first. Reciprocal terms are rounded up
at scale $10^{11}$, and the resulting Euler ordinates down. If $w\le J(s)$, the point $(s+w,w)$ lies in the
hypograph of $g^{n+1}$; so chords between retained points, and a final ray of slope $.01$, are lower bounds.
No convergence of the iteration is assumed: every stored table bounds a finite iterate. The exported table \prog{cash.dat} (not stored in the package; \prog{code/ceiling/previous/prior/lower/run.sh} writes it to temporary storage) has capital knots $36$ to $51$ in steps of $.1$.

\paragraph{Step 3: upper consumption lines and the lower tail of assets (computer-assisted).} The program
\prog{code/ceiling/previous/prior/lower/tangent.cpp} builds, for each capital ceiling $b$ on a grid descending by $.05$ from the current
global ceiling to just above $36.23$, affine upper bounds $mx+B$ on household consumption, valid at every
history with $K\le b$. It starts from $c(x)\le x$. A successor ceiling covers every next capital allowed by
the current increment table from cells below $b$, and is rounded up to the grid. At a child of type $w=(j,f)$ a
valid line gives the upper bound $ms+(B+mfy_j)/R_j$ on child consumption divided by the return, with the wage
taken at its upper and the return at its lower value. For nonnegative weights $a_w$ with positive mean, the
Cauchy--Schwarz inequality bounds the harmonic mean:
\[
 J_v(s)\le\frac{\sum_wP_{vw}a_w^2(m_ws+B^*_w)}{.99\big(\sum_wP_{vw}a_w\big)^2},
\]
where $B^*_w$ is the upper intercept in saving units. This holds at every saving once the weights are fixed;
trial savings only select lines and weights. The resulting bound $Us+V$ gives $c\le(Ux+V)/(1+U)$, rounded up.
The program makes 750 updates at the global ceiling and 160 more with the ceiling map. Every stored line is
proved by induction, using only increment bounds available before the pass.

From these lines the program derives lower bounds on saving. Use asset labels $n=\min(4000,\lfloor200a\rfloor)$.
On a cell $[d,b]$ take lower cash $R_i(b)\,n/200$ for the unemployed and $R_i(d)\,n/200+y_i(d)$ for the employed,
rounded down; for assets up to $20$ the employed cash increases with capital (its derivative has the sign of
$\tfrac{32}{45}K/L_i-.64a>0$), and larger assets are covered by monotonicity in assets. Subtract the upper
consumption bound at lower cash and round down to a label. Since saving is nondecreasing in cash, this gives a
lower saving label $T^b_v(n)$ valid at every history with $K\le b$.

Next, \prog{code/ceiling/previous/prior/lower/conditional.cpp} with \prog{code/ceiling/previous/prior/lower/conditioned.py} bounds the distribution of labels. For a
current type $w=(j,f)$, a ceiling $b$ and a label $r$, let $A_w(b,r)$ bound above the fraction of type-$w$
households whose asset label is at most $r$, at any history with $K\le b$. Given the previous regime $i$, a
type-$w$ household descends from a type $v=(i,e)$ with weight $m_vP_{vw}/(m_wQ_{ij})$ by exact flows, where $m$
are employment shares. Yesterday's capital was at most $h_i(b)$, the smallest grid ceiling with
$p^{o}_i(h_i(b))\ge b$, because $p^{o}_i$ is increasing (I5). Let $I_v(h,r)$ be the largest label $n$ with
$T^h_v(n)\le r$, or $-1$ if there is none. Exact flows give the recursion
\[
 A^{\mathrm{new}}_w(b,r)=\max_i\sum_{e=0}^1\frac{m_vP_{vw}}{m_wQ_{ij}}\,A_v\big(h_i(b),I_v(h_i(b),r)\big),
\]
with value zero at label $-1$. The maximum over $i$ appears because the previous regime is not part of the
conditioning. Starting from the trivial bound $1$, the program makes 500 updates at the global ceiling and 140
conditional updates, each time keeping the smaller of the new and the previous valid entry, and rounds up at
$10^{-12}$. Each update looks back one quarter. So the bound holds at every date that has at least 640 quarters
of history, and by stationarity at every date. It is a bound at each public history, not an average over
histories.

\paragraph{Step 4: from consumption bounds to the increment (computer-assisted).} Fix a cell $[l,h']$ of width
$.02$ and the regime $i$. By the resource identity and $\int a\,d\mu=K$,
\[
 K'-K=.9964\,Y_i(K)-.03475\,K-\int g_e(a)\,d\mu,\qquad g_e(a)=c_{ie}\big(R_i(K)a+ey_i(K)\big)-.01R_i(K)a .
\]
The integrand $g_e$ is nondecreasing and concave in $a$, by (I1). The first two terms form a concave function of
$K$; its tangent at $l$ bounds it on the cell, which gives an upper bound with the output and slope taken at
their upper values.

To bound $\int g_e\,d\mu$ below, the program \prog{code/ceiling/previous/prior/lower/band.py} takes a hypothetical capital $b$ and first
considers the event $K'\ge p_i(b)$. On this event Lemma~\ref{C:lem-envelope} (strong form) and Step~2 supply the
lower table at $b$, even if $b>K$. At assets $a=n/200$ it takes capital income $R_i(h')a$ and wages at $l$,
rounded down; the cash slope floor $.01$ justifies both substitutions. A running maximum then gives lower bounds
$g^-_e(n)$ valid at all assets of at least $n/200$. The label masses from Step~3 (at the smallest ceiling that
covers the cell) are coupled with the true conditional asset distribution by quantiles; each true asset is at
least its label divided by $200$. Since the bound is nondecreasing in assets and the label distribution is
dominated, this gives a lower bound on the population mean of $g_e$.

The tail bound (I3) adds information. For $\lambda\ge0$, the function $g_e(a)-\lambda\min(a,18)$ is bounded
below, for $a\ge n/200$, by the smaller of its lower bound at $n/200$ and at $18$ (concavity up to $18$,
monotonicity beyond). Since $\int\min(a,18)\,d\mu=K-\int(a-18)_+\,d\mu\ge l-37.1$,
\[
 \int g_e\,d\mu\ \ge\ \max_{\lambda}\big\{\mathcal J_i[z^\lambda_e]+\lambda(l-37.1)\big\},
\]
where $z^\lambda_e$ are the corrected lower values and $\mathcal J_i$ is the expectation under the label masses.
The program tries $\lambda=0$ always, and for $l>43$ the odd thousandths from $.005$ to $.039$ as well. Call the
resulting upper bound on $K'-K$ on this event $u(b)$.

On the complementary event $K'<p_i(b)$ we have $K'-K\le p_i(b)-l$. So
\[
 K'-K\le d(b)=\max\{u(b),\;p^+_i(b)-l\},
\]
where $p^+_i$ is an upper evaluation of $p_i$. Every $b$ gives a valid bound. The program tries $b=l$ and one
larger value chosen by a fixed rule from the first result (capped at $51$), keeps the better bound, rounds it up
to millionths, and keeps the better of this and all earlier bounds for the cell. All monetary quantities are
rounded in the conservative direction; Python fractions are exact, and the compiled loops use integers with
overflow checks.

\paragraph{Step 5: the ceiling.} Let $H$ be the current ceiling and $d_i(h)$ the current increment of cell $h$
in regime $i$. Let $\Lambda$ be the largest value of $(h+1)/50+\max_id_i(h)$ over the cells with
$\max_id_i(h)\ge0$, the \emph{landing level}, and let $L\ge\Lambda$ be $\Lambda$ rounded up to the next tenth
and capped at $H$. Two facts follow.
\begin{itemize}
\item Capital at or below $L$ stays at or below $L$. If the increment of the current cell is nonnegative, next
capital is at most $\Lambda\le L$; if it is negative, next capital is below current capital.
\item Capital above $L$ falls by at least $\delta$ each quarter, where $\delta>0$ is the smallest magnitude of
the finitely many negative entries of the table. Indeed a move that ends above $L$ must start in a cell with a
negative increment. So from any capital at most $H$ the path is at or below $L$ after at most
$\lceil(H-L)/\delta\rceil$ quarters, and it stays there.
\end{itemize}
So $K_t\le L$ for every $t$ beyond a fixed finite time. By stationarity $\Pr(K_0>L)=\Pr(K_t>L)=0$. This proves
the ceiling $L$ at every date.

In the final table the smallest negative step is $\delta=.000696$ (cell $[46.30,46.32]$, regime $B$). For
example, starting from $50.4$, capital that stayed above $50.3$ would have to fall by at least $.000696$ every
quarter, which is impossible for more than $\lceil .1/.000696\rceil=144$ quarters. Each pass uses its own
table, whose $\delta$ is positive because the table is finite.

\paragraph{The three passes and their margins.} The first pass starts from the ceiling $50.9$ and the earlier
increments (I5). Its landing level is $50.300470$. This misses $50.3$ by $.00047$, so the first pass proves only
the ceiling $50.4$. The second pass recomputes Steps~2--4 with the ceiling $50.4$ and the smaller of the old and
the first-pass increments. Its landing level is $50.280374$, which proves $\Kmax=50.30$ with a margin of
$.019626$. A third pass at $50.30$ lands at $50.280218$ (margin $.019782$); the binding cell is $[50.26,50.28]$
in regime $G$, with increment $.000218$. The final increments are those of \prog{code/ceiling/previous/prior/lower/improved.csv}; each is no
larger than its earlier counterpart. Rows of the table beyond the proved range are harmless. The program
\prog{code/ceiling/previous/prior/lower/run.sh} regenerates the tables and compares them with the stored files.

\begin{proof}[Proof of Lemma~\ref{C:lem-range}]
The lower bound $K_t>\Kmin$ is (I3). The bound $K_{t+1}\ge p_j(K_t)$ is (I6). The bound
$K_{t+1}\le K_t+b_{hj}$ is Step~4 in the final pass. The ceiling $K_t\le\Kmax$ is Step~5 in the second pass.
\end{proof}

\subsection{Mean log capital}\label{C:sec-meanlog}

\paragraph{A household potential.} Take the functions $V_v$ ($v$ one of the four types) and $u$ stored in
\prog{code/ceiling/previous/prior/euler/household.txt}. They are piecewise linear with integer knots $0,\dots,100$. Each $V_v$ has slopes in
$[0,1]$ and is continued with slope one beyond $100$; $u\ge0$, $u(0)=0$, and $u=0$ from $95$ on. At the
pre-shock node of quarter $t$, define
\[
 \Phi_t=\int\Big[V_v(a)-\sum_wP_{vw}\,R_j(k)\,\frac{u(a)}{c_w(a)}\Big]\,d\mu_t(v,a),
\]
where $c_w(a)$ is the consumption the household would choose in branch $w$ and $R_j(k)$ is today's return in
branch $j$. Here $\Phi_t$ is bounded: $V_v$ grows at most linearly and mean assets are bounded, while
$u(a)/c_w\le \mathrm{Lip}(u)/(.01R_j)$ because $c_w\ge.01R_j(k)a$.

\begin{lemma}[Drift of the household potential]\label{C:lem-drift}
Let $s_w(a)$ be the saving of a household with previous type $v$ and assets $a$ in branch $w=(j,f)$. The
conditional expectation of $\Phi_{t+1}-\Phi_t$ given the pre-shock history of quarter $t$ equals
$\int D_v(a)\,d\mu_t$, where
\[
 D_v(a)=\sum_wP_{vw}\Big[V_w(s_w)+\frac{R_j(k)u(a)-u(s_w)/.99}{c_w}\Big]-V_v(a).
\]
\end{lemma}

\begin{proof}
At the pre-shock node of quarter $t+1$, a household that moved to type $w$ holds assets $s_w$. Its term in
$\Phi_{t+1}$ is $V_w(s_w)-u(s_w)\sum_{w'}P_{ww'}R_{j'}(q_j)/c'_{w'}$, where $R_{j'}(q_j)$ is the return on
$s_w$ in quarter $t+1$, earned at next capital $q_j$ in next regime $j'$. The Euler equation we use is the one for
the saving choice $s_w$ made in quarter $t$ (I2): when $s_w>0$ the sum equals $1/(.99c_w)$. When $s_w=0$,
$u(0)=0$ and the term vanishes. So the term is $V_w(s_w)-u(s_w)/(.99c_w)$. Given branch $j$, a fraction
$P_{vw}/Q_{ij}$ of the type-$v$ households with assets $a$ move to $w$; this is exact flows, and job moves do not
depend on assets. Averaging over $j$ with weights $Q_{ij}$ gives
$\int\sum_wP_{vw}[V_w(s_w)-u(s_w)/(.99c_w)]\,d\mu_t$. Subtracting $\Phi_t$ gives the claim.
\end{proof}

Note that the four branch terms of $D_v(a)$ are evaluated at the \emph{same} inherited asset $a$. This is the
fact that Section~\ref{C:sec-same} exploits.

\paragraph{The drift table (computer-assisted).} The program \prog{code/ceiling/previous/prior/euler/polygon.cpp} proves, for each cell
$h=1811,\dots,2544$ and previous regime $i$, a number $r_{hi}$ (stored in \prog{code/ceiling/previous/prior/euler/drift.txt}, in units of
$10^{-10}$) such that $\int D_v\,d\mu\le r_{hi}$ whenever $K$ lies in cell $h$. It works in four parts.
\begin{itemize}
\item \emph{Enclosing saving.} On a cell let $x^+(a)$ and $x^-(a)$ be cash at the upper and lower prices. The upper
side of the saving polygon is the chord of $x^+(n)-\underline c(x^+(n))$ over integer assets $n$, where
$\underline c$ is a lower consumption bound valid for all capital in the cell (interpolated in $K^8$ from the
exported table of Step~2 in Section~\ref{C:sec-band}). Saving is nondecreasing in cash and convex in assets, so
this chord bounds it above. The lower side uses the upper lines of Step~3: $x^-(n)-U_b(x^+(n+1))$, with values up
to one knot past the last negative one replaced by zero. Between integer assets $n$ and $n+1$ this lies below
$x^-(a)-c(x^+(n+1))$, which lies below true saving. So every true saving choice on $0\le a\le100$ lies in the
polygon.
\item \emph{Edge tests.} Cut the polygon of each asset strip at every integer saving. On each piece, after
subtracting any affine function of $a$, each branch term has the form $D+N/c$ with $D$, $N$ and $c$ affine. Along
a line of constant positive $c$ it is affine, so its maximum lies on the boundary edges. The program tests every
edge in signed integer arithmetic at scale $10^8$: cash is rounded down, $D$ and $N/c$ up. The numerator uses the
upper return since $u\ge0$, and both price corners are tried in the denominator. On an edge the condition is a
quadratic inequality in the edge parameter; a sufficient integer test of the form $L\le x+y$ or
$(L-x-y)^2\le4xy$ is checked, and integer bisection finds a passing value. No floating-point optimization enters.
\item \emph{Summing the branches.} Branch bounds are chords plus residuals on each strip. Weighted by $P_{vw}$ and
less $V_v(a)$, they bound $D_v(a)$ for any joint choice of the four branch savings, a relaxation of the true joint
choice. The program adds an asset adjustment $\tau a$ and maximizes at the two strip endpoints. For $a\ge100$ the
numerator term is nonpositive, true saving grows at slope at most $.99$ times the upper return, the future
potential is nondecreasing and $1$-Lipschitz, and the current potential grows at slope one. So if $\tau\le\tau_0$,
the $Q$-mean of $1-.99R_j$ rounded down, the bound at $a=100$ covers the whole tail.
\item \emph{Averaging.} The two type maxima are averaged with the previous job shares ($(.10,.90)$ in $B$,
$(.04,.96)$ in $G$), and the smaller of $\tau h/50$ and $\tau(h+1)/50$ is subtracted, using $\int a\,d\mu=K$. For
this table the adjustment $\tau$ is searched on a grid that starts at $\tau_0$ and descends in steps of $300$
units of $10^{-8}$, by at most $.005$ in total. (The tables of Section~\ref{C:sec-same} use integer bisection
instead. Both are valid: any $\tau\le\tau_0$ gives a valid bound, and only the checked bound at the final choice
matters.)
\end{itemize}

\begin{lemma}[Mean log capital]\label{C:lem-meanlog}
In every strictly stationary sequential equilibrium of the benchmark, $\E\log K_t\le3.689471392765$, and almost
surely $\limsup_N\frac1N\sum_{t<N}\log K_t\le3.689471392765$.
\end{lemma}

\begin{proof}
Let $f_0=1.417313510601$, and for $i=B,G$ let $\varphi_i(K)=10^{-12}\sum_mc_{im}(\theta_m-K)_+^2$, with the
nodes $\theta_m$ (first column divided by $8$) and coefficients $c_{im}\ge0$ of \prog{code/ceiling/previous/prior/euler/stock.txt} (24 rows
after the first). Each $\varphi_i$ is convex
and nonincreasing. At the pre-shock node of quarter $t$, with previous regime $i$ and $K_t$ in cell $h$, put
\[
 B_t=\log K_t+f_0\,r_{hi}+\sum_jQ_{ij}\varphi_j\big(p_j(K_t)\big)-\varphi_i(K_t).
\]
The program \prog{code/ceiling/previous/prior/euler/mean.py} proves $B_t\le M^{\log}_i$ on every cell, with $M^{\log}_B=3.645460171372$ and
$M^{\log}_G=3.733482614158$. On each cell it uses the chord of the lower endpoint values of $p_j$, lowered by
$10^{-7}$ (more than the curvature cost $.0013(.02)^2/8$), then monotonicity and convexity of $\varphi_j$; the
term $-\varphi_i$ is bounded by its chord plus a Lipschitz allowance; the log chord costs at most $4\cdot10^{-8}$.
Logs are bounded above with twelve terms of the odd series and an explicit tail.

Now take expectations. By Lemma~\ref{C:lem-drift}, $r_{hi}$ bounds the conditional drift of the bounded
potential $\Phi$, so $\E r_{hi}\ge0$ by Lemma~\ref{C:lem-telescope}. In branch $j$, next capital is at least
$p_j(K_t)$ (I6) and $\varphi_j$ is nonincreasing, so $\sum_jQ_{ij}\varphi_j(p_j(K_t))$ is at least the
conditional expectation of $\varphi_{j_t}(K_{t+1})$; since the previous regime of quarter $t+1$ is $j_t$, this is
the next value of the bounded function $\varphi_{i}(K)$, and Lemma~\ref{C:lem-telescope} applies again. Hence
$\E\log K_t\le\E M^{\log}_{i_t}=\tfrac12(3.645460171372+3.733482614158)=3.689471392765$. The time-average
statement follows the same way from the almost-sure part of Lemma~\ref{C:lem-telescope} and the limiting
frequency $\tfrac12$ of each previous regime.
\end{proof}

The bound lies below the round number $3.689472$ by at least $6.07235\cdot10^{-7}$; we use the full number. It
does not use any earlier bound on mean capital.

\subsection{Two regimes that start from the same population}\label{C:sec-same}

Lemma~\ref{C:lem-drift} has one more piece of information. Both regimes that can follow a quarter start from
the same population $\mu_t$. Saving in branch $B$ and saving in branch $G$ are two choices of the same
households with the same assets. A single scalar bound on the drift discards how the consumption of the two
branches is tied together. We keep it by pricing aggregate consumption in both branches.

\paragraph{A family of drift bounds.} Let $\mathcal T=\{0,\pm.005,\pm.010,\pm.025,\pm.050,\pm.100,\pm.150\}$.
For $\eta\in\mathcal T$, add $\eta c_w$ inside the square bracket of $D_v(a)$. Because job moves are exact and do
not depend on assets, the population integral of the added term is
\[
 \int\sum_wP_{vw}\,\eta\,c_w\,d\mu_t=\eta\sum_jQ_{ij}C_j .
\]
The program \prog{code/ceiling/previous/prior/euler/weighted.cpp} proves, for each cell $h$, previous regime $i$ and $\eta\in\mathcal T$, a
number $\bar b^{\,0}_{hi}(\eta)$ (stored in \prog{code/ceiling/previous/prior/euler/weighted.txt}, 19,084 rows) with
\[
 \Delta_t+\eta\sum_jQ_{ij}C_j\le\bar b^{\,0}_{hi}(\eta),
\]
where $\Delta_t$ is the conditional expected change of $\Phi$ (Lemma~\ref{C:lem-drift}). The method is that of
the drift table. The added term is bounded by $\eta(x^*(a)-s)$, with $x^*$ the cash at the upper prices when
$\eta\ge0$ and at the lower prices when $\eta<0$; on each polygon piece this only changes the affine part. On the
tail the refinements are these. True saving is at least $95$ for $a\ge100$; the slopes of every $V_w$ on
$[95,100]$ are checked to be at least $.15$, and equal one beyond. So $V_w(s)-\eta s$ is nondecreasing with
Lipschitz constant at most $1-\eta$ for $|\eta|\le.15$, and a branch bound grows on the tail at slope at most
$(1-\eta)\,.99\,R_j+\eta R^*_j$, with $R^*_j$ the return used in $x^*$. The asset adjustment is capped
accordingly and chosen by integer bisection on $[\tau_0-.15,\tau_0]$.

\paragraph{Refinement by the lower tail of inherited assets (computer-assisted).} The programs
\prog{code/ceiling/previous/prior/extension/inherited.py} and \prog{code/ceiling/previous/prior/extension/wcdf.cpp} sharpen these numbers. At a pre-shock node of cell
$h$ with previous regime $i$, yesterday's capital was at most the smallest grid ceiling $\kappa$ with
$p^{o}_i(\kappa)\ge(h+1)/50$, by (I5). Current assets of a household of previous type $v$ are yesterday's saving.
So, by the method of Step~3 of Section~\ref{C:sec-band} (run here from the ceiling $50.9$ with the earlier
increments of (I5), 750 global and 100 local updates of the upper lines, and 500 global and 140 conditional
updates of the label bounds), the conditional probability that a household of previous type $v$ holds
assets below the integer $n\le20$ is at most a tabulated number $G_v(n)$ (rounded up at $10^{-8}$). For fixed
$\eta$ and adjustment, the checked branch bounds give values $B_v(m)$ at integer assets $m\le100$, and for any
asset of at least $n$ the drift integrand is at most $S_v(n)=\max_{m\ge n}B_v(m)$, by interpolation and the tail
bound. Since $S_v$ is nonincreasing, its mean under the law with distribution function $G_v$ (remaining mass at
$20$) bounds the true mean from above; this needs only that $G_v$ lies above the true distribution function.
The result is \prog{code/ceiling/previous/prior/extension/inherited.txt}. Every entry is at most its counterpart in
\prog{code/ceiling/previous/prior/euler/weighted.txt}. Write $\bar b_{hi}(\eta)$ for the last entry of row $(h,i,1000\eta)$ divided by
$10^{10}$, and define
\[
 \Gfam_{hi}=\min_{\eta\in\mathcal T}\Big\{\bar b_{hi}(\eta)-\eta\sum_jQ_{ij}C_j\Big\}.
\]
We write $\Gfam$ (the notes of the replication package use a symbol that clashes with the Euler test of
Section~\ref{C:sec-ceiling}). Note that $\Gfam_{hi}$ depends on the branch values $C_B$ and $C_G$.

\begin{lemma}[Two regimes from the same population]\label{C:lem-same-population}
In every strictly stationary sequential equilibrium of the benchmark, with $h$ the cell of $K_t$ and $i$ the
previous regime,
\[
 \E\,\Gfam_{h i}\ge0\qquad\text{and}\qquad\liminf_N\frac1N\sum_{t<N}\Gfam_{h_ti_t}\ge0\quad\text{almost surely.}
\]
At a shared endpoint of two cells either cell may be used.
\end{lemma}

\begin{proof}
Fix a pre-shock node. For every $\eta\in\mathcal T$,
$\Delta_t\le\bar b_{hi}(\eta)-\eta\sum_jQ_{ij}C_j$. The left side is the same quantity for every $\eta$: the
conditional expected change of one bounded potential $\Phi$, which does not depend on $\eta$. Each bound in the
family is proved pointwise in $(v,a)$ and then integrated, and all hold at the same node. So
$\Delta_t\le\Gfam_{hi}$ at every node. Lemma~\ref{C:lem-telescope} gives both claims.
\end{proof}

The minimum over $\eta$ is taken \emph{before} averaging over histories. This is the point of the lemma. A
separate bound for each $\eta$, averaged over histories, would give $\E[\bar b(\eta)-\eta\sum_jQ_{ij}C_j]\ge0$ for
each $\eta$ alone, which is weaker. The step is valid only because every bound in the family applies to the same
quantity $\Delta_t$. The coefficients $\eta$ are common to the two branches, so the restriction links the
consumption of both regimes that can follow the quarter: it limits how often both can take particular values
from the same inherited population.

\subsection{The first ceiling}\label{C:sec-ceiling}

\paragraph{The adjusted rule.} The adjusted rule starts from the lower predictor and multiplies it by a small
correction that depends only on capital and the regime:
\[
 \widehat q^{\,\mathrm{adj}}_j(k)=p_j(k)\,\exp\big(g_j(k)/1000\big).
\]
Here $g_j$ is a uniform cubic B-spline with knots at the half-integers. Let $m=\lfloor2(k-36)\rfloor$,
$\vartheta=2(k-36)-m$ and $\bar\vartheta=1-\vartheta$. Then
\[
 g_j(k)=\frac{1}{6\cdot10^{7}}\Big(\gamma_{j,m}\bar\vartheta^3+\gamma_{j,m+1}(4-6\vartheta^2+3\vartheta^3)
 +\gamma_{j,m+2}(4-6\bar\vartheta^2+3\bar\vartheta^3)+\gamma_{j,m+3}\vartheta^3\Big),
\]
with the integers $\gamma_{j,0},\dots,\gamma_{j,32}$ of Table~\ref{C:tab-g}. On $(\Kmin,\Kmax]$ one has
$0\le g_j\le5$, so the correction factor lies between $1$ and $e^{.005}$. The rule uses nothing but current
capital and the regime. It is a different rule from the reference rule; its ceiling is a statement about this rule only. The \believed{} of the simulation literature is an in-sample
figure for a rule fitted to a simulated sample, a third object; comparisons must say which rule is meant.

\begin{table}[ht]
\centering
\caption{Coefficients $\gamma_{j,n}$ of the correction $g_j$ in the adjusted rule (\prog{code/ceiling/previous/prior/proof/adjusted.txt},
last two rows).}\label{C:tab-g}
\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{\qquad}rrr@{}}
\toprule
$n$ & $B$ & $G$ & $n$ & $B$ & $G$ & $n$ & $B$ & $G$\\
\midrule
0 & 125000 & 125000 & 11 & 14630855 & 125000 & 22 & 23834641 & 15885669\\
1 & 0 & 0 & 12 & 17326538 & 3125000 & 23 & 22693808 & 15217613\\
2 & 2583556 & 0 & 13 & 21323724 & 10884659 & 24 & 20146270 & 14438322\\
3 & 9246441 & 125000 & 14 & 27667055 & 19490435 & 25 & 18511109 & 14713654\\
4 & 8409326 & 125000 & 15 & 31491014 & 22485320 & 26 & 17356945 & 15356345\\
5 & 7886755 & 125000 & 16 & 30490277 & 21099786 & 27 & 12125000 & 14625000\\
6 & 7786678 & 125000 & 17 & 28491508 & 20089834 & 28 & 5125000 & 9875000\\
7 & 7658714 & 125000 & 18 & 28065790 & 19546928 & 29 & 1125000 & 3444637\\
8 & 7478447 & 125000 & 19 & 26792916 & 19016553 & 30 & 125000 & 125000\\
9 & 7639254 & 125000 & 20 & 26505718 & 18578558 & 31 & 125000 & 125000\\
10 & 10289968 & 125000 & 21 & 25870114 & 18092516 & 32 & 0 & 0\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[A first ceiling (computer-assisted)]\label{C:thm-ceiling-one}
In every strictly stationary sequential equilibrium of the benchmark (Definition~\ref{A:def-equilibrium}):
\begin{enumerate}
\item the reference rule has long-run root mean square log error, bias included, of at most \ceilfitone\ppm;
\item the adjusted rule $\widehat q^{\,\mathrm{adj}}$, which uses only capital and the regime, has long-run root
mean square log error, bias included, of at most \ceiladjone\ppm.
\end{enumerate}
Both bounds hold for the stationary law, and almost surely for the upper limit of the time root mean square.
\end{theorem}

A ceiling on the root mean square error is not a bound on the error in each quarter. Both numbers are rounded up
from $2{,}042.77$ and $1{,}556.84$. An earlier bound for the reference rule, from the same replication package,
was 2,859 ppm. Annex~D sharpens the first number to \ceilfit\ppm{} for the same reference rule
(Theorem~\ref{D:thm-ceiling-two}). It does not sharpen the second number for the same rule: it proves
\ceiladjtwo\ppm{} for a different adjusted rule, and Annex~E proves \ceiladj\ppm{} for a third one
(Theorem~\ref{E:thm-ceiling-three}). Each of these ceilings is a statement about its own rule.

The proof has two parts. Proposition~\ref{C:prop-reduction} reduces the theorem to one deterministic inequality
at each state. A computer-assisted certificate then checks that inequality on the whole continuum of states.

\paragraph{Two tests of the aggregate Euler inequality.} For the regime $j$ and next capital $q$ put
\[
 A_j(q)=\sum_vQ_{jv}\,\frac{H_v(q)-\ell_{jv}}{\rho_v(q)} .
\]
In quarter $t$, with $j=j_t$, $k=K_t$, $q=K_{t+1}$ and $C=C_t$, define the \emph{excess of next capital over the
predictor} $X_t$ and the \emph{Euler room} $Z_t$ by
\[
 X_t=\frac{q-p_j(k)}{\rho_j(k)},\qquad Z_t=A_j(q)-C .
\]
(The notes of the replication package write $d^*_t$ and $D_t$.) Let $\phi_1(z)=z$ and $\phi_2(z)=.15-(.30-z)_+^2/.6$. Both are
nondecreasing and concave on the whole real line; $\phi_2$ is continuously differentiable and constant above
$.30$.

\begin{lemma}[Two Euler tests]\label{C:lem-tests}
For every bounded nonnegative function $\Lambda_j(q)$ and $s=1,2$, the quantity
\[
 \Lambda_{j_t}(K_{t+1})\,\phi_s(Z_t)-\Lambda_{j_{t-1}}(K_t)\,\phi_s(X_t)
\]
has nonnegative stationary mean and almost surely nonnegative lower limit of its time mean.
\end{lemma}

\begin{proof}
\emph{Step 1: $\E[X_{t+1}\mid\text{date }t]\le Z_t$.} Condition on the history up to the end of quarter $t$, so
that $j=j_t$, $q=K_{t+1}$ and $C=C_t$ are known. Next quarter the regime is $v$ with probability $Q_{jv}$, and
then aggregate consumption $C'_v$ is a branch value. Since $K_{t+2}=F_v(q)-C'_v$ and $p_v(q)=F_v(q)-H_v(q)$, we
have $X_{t+1}=(H_v(q)-C'_v)/\rho_v(q)$ in branch $v$. Now use the Euler equation of quarter $t$, for the saving
chosen in quarter $t$, with the return $R_v(q)$ earned in quarter $t+1$ at capital $q$ in regime $v$ (I2). For a
household, $c=\big(\sum_vQ_{jv}\rho_v(q)/h_v\big)^{-1}$, where $h_v$ is the harmonic mean of its next-quarter
consumption over job outcomes in regime $v$. This holds for almost every household, since zero savers have zero mass. A harmonic mean is at most the
arithmetic mean, so
$c\le\sum_vQ_{jv}h_v/\rho_v(q)$. Integrate over households. By exact flows the integral of the arithmetic means
of next-quarter consumption is $C'_v$; by (I4) the integral of the harmonic means is at most $C'_v-\ell_{jv}$.
So
\[
 C\le\sum_vQ_{jv}\frac{C'_v-\ell_{jv}}{\rho_v(q)} .
\]
Hence
$\E[X_{t+1}\mid\text{date }t]=\sum_vQ_{jv}(H_v(q)-C'_v)/\rho_v(q)\le\sum_vQ_{jv}(H_v(q)-\ell_{jv})/\rho_v(q)-C=Z_t$.

\emph{Step 2: Jensen.} Since $\phi_s$ is concave and nondecreasing,
$\E[\phi_s(X_{t+1})\mid\text{date }t]\le\phi_s(\E[X_{t+1}\mid\text{date }t])\le\phi_s(Z_t)$. The multiplier
$\Lambda_{j_t}(K_{t+1})$ is nonnegative and known at the end of quarter $t$, before the next shock. So
\[
 \E\big[\Lambda_{j_t}(K_{t+1})\big(\phi_s(Z_t)-\phi_s(X_{t+1})\big)\,\big|\,\text{date }t\big]\ge0 .
\]

\emph{Step 3: telescoping.} This is the argument of Lemma~\ref{C:lem-telescope}, the same one used in the proof
of Lemma~\ref{C:lem-same-population}. The previous regime of quarter $t+1$ is $j_t$ and its capital is
$K_{t+1}$, so $\Lambda_{j_t}(K_{t+1})\phi_s(X_{t+1})$ is the subtracted term of quarter $t+1$. Hence
\[
 \sum_{t<N}\big[\Lambda_{j_t}(K_{t+1})\phi_s(Z_t)-\Lambda_{j_{t-1}}(K_t)\phi_s(X_t)\big]
 =\sum_{t<N}\Lambda_{j_t}(K_{t+1})\big(\phi_s(Z_t)-\phi_s(X_{t+1})\big)+\text{boundary terms}.
\]
The boundary terms are bounded. Indeed all terms are bounded: by Lemma~\ref{C:lem-range}, capital lies in
$[36,51]$ and the band has width below $.4$, so $0\le X_t<.405$; and $Z_t=A_{j_t}(K_{t+1})-C_t$ is bounded because
$A_j$ is bounded on $[36,51]$ and $0\le C_t\le F_{j_t}(K_t)$. (Sharper ranges are shown in the proof of
Theorem~\ref{C:thm-ceiling-one}.) Each summand on the right has nonnegative conditional mean, and its deviation from that
mean is a bounded martingale difference. Stationarity gives the claim on the mean, and the strong law for bounded
martingale differences gives the claim on the time mean.
\end{proof}

\paragraph{The deterministic one-step test.} Let $r_j=1000\log(q_j/\widehat q_j(k))$ for the rule under study,
and let $X_j=(q_j-p_j(k))/\rho_j(k)$ and $Z_j=A_j(q_j)-C_j$ be the tests evaluated in branch $j$. For bounded
functions $U_B,U_G$ and bounded nonnegative multipliers $\Lambda^1_j,\Lambda^2_j$, put
\[
 T_{ij}=r_j^2+U_j(q_j)-U_i(k)+\sum_{s=1}^2\Big[\Lambda^s_j(q_j)\phi_s(Z_j)-\Lambda^s_i(k)\phi_s(X_j)\Big].
\]
Call $(h,i,k,q_B,q_G)$ \emph{admissible} if $k\in(\Kmin,\Kmax]$ lies in cell $h$ and
$p_j(k)\le q_j\le k+b_{hj}$ for $j=B,G$ (Lemma~\ref{C:lem-range}).

\begin{proposition}[From a one-step test to a stationary ceiling]\label{C:prop-reduction}
Suppose that, for a constant $f\ge0$ and numbers $M_B,M_G$,
\begin{equation}\label{C:eq-test}
 f\,\Gfam_{hi}+\sum_jQ_{ij}T_{ij}\le M_i
\end{equation}
at every admissible $(h,i,k,q_B,q_G)$. Then, in every strictly stationary sequential equilibrium of the
benchmark, the stationary mean of $r^2$ is at most $(M_B+M_G)/2$, and so is the upper limit of its time mean,
almost surely. The RMS error of the rule is therefore at most $1000\sqrt{(M_B+M_G)/2}$ ppm.
\end{proposition}

\begin{proof}
Let $T_t$ be $T_{ij}$ evaluated at the realized quarter: $i=j_{t-1}$, $j=j_t$, $k=K_t$, $q_j=K_{t+1}$. At
the pre-shock node of quarter $t$ the branch values are known and the tuple is admissible by
Lemma~\ref{C:lem-range}, applied in both branches: each branch is a finite continuation of positive
probability, and the lemma holds on the set of probability one fixed in Section~\ref{C:sec-setting}, which
contains all finite continuations. So $\E[T_t\mid\text{pre-shock}]=\sum_jQ_{ij}T_{ij}\le M_i-f\,\Gfam_{hi}$ by
\eqref{C:eq-test}. Now
\[
 r_t^2=T_t-\big[U_{j_t}(K_{t+1})-U_{j_{t-1}}(K_t)\big]
 -\sum_s\big[\Lambda^s_{j_t}(K_{t+1})\phi_s(Z_t)-\Lambda^s_{j_{t-1}}(K_t)\phi_s(X_t)\big].
\]
Every term is bounded, so every expectation below is finite. The $U$ terms are the change of the bounded
function $U_{j_{t-1}}(K_t)$ of the pre-shock state, so their mean is zero by stationarity. The last sum has
nonnegative mean by Lemma~\ref{C:lem-tests}. So
$\E r_t^2\le\E T_t\le\E M_{i_t}-f\,\E\Gfam_{h_ti_t}\le\E M_{i_t}$, using $f\ge0$ and
Lemma~\ref{C:lem-same-population}. The previous regime is $B$ or $G$ with probability $\tfrac12$ each, so
$\E M_{i_t}=(M_B+M_G)/2$.

For the time mean, $T_t-\E[T_t\mid\text{pre-shock}]$ is a bounded martingale difference; $|r|<45$ on the
admissible set, and every other term is bounded. Its mean tends to zero. The $U$ terms telescope to a bounded
quantity divided by $N$. The lower limit of the mean of the $\Lambda$ terms is nonnegative
(Lemma~\ref{C:lem-tests}), and so is that of $\Gfam$ (Lemma~\ref{C:lem-same-population}). The frequency of each
previous regime tends to $\tfrac12$. Hence the upper limit of the time mean of $r_t^2$ is at most
$(M_B+M_G)/2$ almost surely. Neither part uses ergodicity of the population.
\end{proof}

The almost sure statement concerns the time mean along the histories of the stationary equilibrium itself,
from any date on. For paths started from other initial conditions see Remark~\ref{A:rem-paths}.

The functions $U_j$, $\Lambda^s_j$ and the constant $f$ are proof devices; they may depend on nothing but $k$,
$q$ and the regime, and they are not part of the forecast. The forecast itself uses only $k$ and $j$.

This test can beat the pointwise band. A quarter with high saving shifts the Euler restriction of the next
quarter; the capped concave test $\phi_2$ measures the persistence that such quarters require.
Lemma~\ref{C:lem-same-population} also limits how often both regimes can have particular consumption levels from
the same inherited population. Maximizing the current error alone discards both restrictions.

\begin{proof}[Proof of Theorem~\ref{C:thm-ceiling-one}]
We verify \eqref{C:eq-test} for each rule with explicit $f$, $U_j$, $\Lambda^s_j$ and compute $M_B$, $M_G$.

\emph{Witnesses.} The files \prog{code/ceiling/previous/prior/proof/fit.txt} and \prog{code/ceiling/previous/prior/proof/adjusted.txt} give the witnesses as integers.
Their first row is $(2,10^7f)$: $f=322.0839961$ for the reference rule and $f=159.1568390$ for the adjusted rule.
The next six rows give $U_B,U_G,\Lambda^1_B,\Lambda^1_G,\Lambda^2_B,\Lambda^2_G$ as 33 coefficients each of uniform
cubic B-splines with the same knots and formula as $g_j$, at scale $10^7$. For the adjusted rule two more rows
give the $\gamma_{j,n}$ of $g_j$. The program checks that $0\le f\le2000$, that the $\Lambda$ and $g$
coefficients are nonnegative, and caps on value, slope and curvature: $(6000,381,151)$ for $U$,
$(4000,871,1101)$ for $\Lambda$ and $(5,3,4)$ for $g$. The slope and curvature caps follow from the coefficients:
the first derivative of such a spline is at most twice the largest absolute first difference of its coefficients,
and the second at most four times the largest absolute second difference, because the lower-degree spline bases
are nonnegative and sum to one.

\emph{Reduction to a box.} The certificate covers the 704 cells $h=1811,\dots,2514$, that is $[36.22,50.30]$,
which contains $(\Kmin,\Kmax]$. In a cell write $w_j(k)=k+b_{hj}-p_j(k)$ and $q_j=p_j(k)+u_jw_j(k)$ with
$0\le u_j\le1$. Each cell is split into 8 capital intervals of width $1/400$. Each $u_j$ range is split into 512
steps grouped into 32 sectors. Since $f\ge0$, the left side of \eqref{C:eq-test} is at most, for every $\eta$,
\[
 G_\eta=f\,\bar b_{hi}(\eta)+\sum_jQ_{ij}\big(T_{ij}-f\eta C_j\big).
\]
At fixed $\eta$ and $k$, $G_\eta$ is a constant plus a $Q$-weighted sum of a function of $(k,q_B)$ and a function
of $(k,q_G)$; so its maximum over $(u_B,u_G)$ splits into two separate maxima. For each capital interval, each
pair of sectors and each $\eta$, the program computes at both capital endpoints the maximum of
$T_{ij}-f\eta C_j$ over the mesh points of each branch sector (including the sector's two endpoints), mixes the
two maxima with $Q_{ij}$, adds $f\bar b_{hi}(\eta)$, and takes the larger of the two endpoint values. Then it
takes the \emph{least} value over $\eta$, and finally the largest value over sector pairs, capital intervals and
cells. The order matters. For each box we have $\sup_{\text{box}}\min_\eta G_\eta\le\min_\eta\sup_{\text{box}}G_\eta$,
so a single plane $\eta$ serves for the whole box, and no derivative of the minimum over planes is ever needed.

\emph{From the mesh to the continuum.} If a function on an interval of length $\Delta$ has second derivative at
least $-\mathcal B$ (almost everywhere, with an absolutely continuous first derivative), it exceeds its chord by
at most $\mathcal B\Delta^2/8$. We apply this first in $k$ at fixed $(u_B,u_G)$, then at each capital endpoint in
each $q_j$. Since the weights $Q_{ij}$ sum to one, one allowance per direction suffices:
\[
 \frac{5000}{8\cdot400^2}=.00390625,\qquad \frac{22000\,(.4)^2}{8\cdot512^2}\le.0016784667969,
\]
using $w_j<.4$. The curvature bounds behind $5000$ and $22000$ are derived by hand below; they come to at most
$3{,}819$ and $19{,}836$, so the allowances are generous. All derivative bounds are checked in rational arithmetic by \prog{code/ceiling/previous/prior/proof/shape.py}.

\emph{Range bounds.} On $[36,51]$: $2<H_j<4$, $.039<H_j'<.048$, $|H_j''|<.0005$, $1.003<F_j'<1.014$,
$|F_j''|<.0008$, $.95<p_j'<1$, $|p_j''|<.0013$, $.99<\rho_j<1.004$, $|\rho_j'|<.0008$, $|\rho_j''|<.000037$. By the
quotient rule $0<A_j'<.054$ and $|A_j''|<.001$. At the mesh endpoints the program checks $36<p_j<k+b_{hj}<51$,
$0<w_j<.4$ and $|A_j(p_j(k))-H_j(k)|<.001$; monotonicity of $p_j$ and $w_j$ and the derivative bound $.102$ extend
these to $|A_j(p_j)-H_j|<.005$ on the whole cell. At $q_j=p_j(k)$ we have $C_j=H_j(k)$, and $Z_j$ increases in
$q_j$ with slope $A_j'+1<1.054$. Hence
\[
 -.005<Z_j<.005+1.054\times.4<.427,\qquad 0\le X_j<.4/.99<.405 .
\]
(The notes of the replication package state $Z_j<.5$, which is true but loose.) On these ranges $|\phi_s|\le.5$, $0\le\phi_s'\le1.02$
and $|\phi_s''|\le10/3$ almost everywhere, and both $\phi_s'$ are Lipschitz. Also $|q_j-k|<.6$, so $|r|<45$ for
both rules.

\emph{Curvature in $q_j$ at fixed $k$.} The square $r^2$ is convex in $q$: $(r^2)''=2000(1000-r)/q^2>0$. The term
$-\Lambda^s_i(k)\phi_s(X_j)$ is convex in $q_j$, since $X_j$ is affine in $q_j$ and $\phi_s$ is concave. The plane
term $-f\eta C_j$ is affine. With $Z_j'\le1.054$ and $|Z_j''|<.001$, the product rule bounds the negative
curvature of $T_{ij}-f\eta C_j$ by
\[
 151+2\Big(\tfrac{1101}{2}+2\cdot871\cdot1.08+4000\cdot.0011\Big)+4000\cdot\tfrac{10}{3}\cdot1.054^2<19{,}836<22{,}000 .
\]

\emph{Curvature in $k$ at fixed $u_j$.} Here $.95<q_j'\le1$, $|q_j''|\le.0013$, $0<C_j'\le.064$,
$|C_j''|\le.0021$. Since $Z_j'=A_j'q_j'-C_j'$, $|Z_j'|\le.065$ and $|Z_j''|<.004$. Differentiating
$u_jw_j/\rho_j$ gives $|X_j'|<.052$ and $|X_j''|<.0016$. Each composed test $\phi_s(Z_j)$, $\phi_s(X_j)$ has
first and second derivatives at most $.067$ and $.019$. Each of the four products with a multiplier costs at most
$743.79$ in absolute curvature (the program checks the weaker $750$); the two $U$ terms at most $302.5$. Direct differentiation of the logarithms gives
$|r''|\le6$ (this includes $|g_j''|\le4$ for the adjusted rule), so the negative part of $(r^2)''$ costs at most
$540$. The plane adds at most $2000\cdot.15\cdot.0021$. The total is below $3{,}819<5{,}000$ (the computed bound is $3{,}818.246$).

\emph{Directed arithmetic.} The program \prog{code/ceiling/previous/prior/proof/certify.cpp} evaluates every quantity as an interval whose
endpoints are signed 64-bit integers at scale $10^{13}$. Products and quotients use 128-bit integers and round the
lower endpoint down and the upper endpoint up. Output $Y_j(n)$ at the integer anchors $n=36,\dots,51$ is bracketed
by an exact comparison of 25th powers (\prog{code/ceiling/previous/prior/proof/inputs.py}), since $(Y_j(n))^{25}=z_j^{25}n^9L_j^{16}$. For
$k=n(1+t)$ with $0\le t\le1/35$, the factor $(1+t)^{.36}$ is a degree-nine binomial sum with remainder at most
$(1/35)^{10}/(1-1/35)$. For $\log(a/b)$ the program uses $\zeta=(a-b)/(a+b)$, $|\zeta|\le1/5$, and sums
$2\zeta^m/m$ over odd $m\le21$; the tail is at most $2(1/5)^{23}/[23(1-1/25)]$. Each remainder is below one unit
and receives a full unit in both directions. Every spline evaluation is checked to stay within a single closed
knot interval. The program \prog{code/ceiling/previous/prior/proof/inputs.py} reads the increments from \prog{code/ceiling/previous/prior/lower/improved.csv} and the
family $\bar b_{hi}(\eta)$ from \prog{code/ceiling/previous/prior/extension/inherited.txt}, with assertions on every index.

\emph{Result.} The program writes \prog{code/ceiling/previous/prior/proof/checked.txt}. The mesh maxima, in units of $r^2$, are:
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
 & Reference rule & Adjusted rule\\
\midrule
Previous regime $B$, mesh maximum & 5.4375969511141 & 10.0620714787977\\
Previous regime $G$, mesh maximum & 2.8970182383623 & $-5.2257631283804$\\
Allowance in capital & .0039062500000 & .0039062500000\\
Allowance in next capital & .0016784667969 & .0016784667969\\
Upper bound on mean $r^2$ & 4.1728923115351 & 2.4237388920056\\
\midrule
Mean squared error, squared ppm & 4,172,892.3115351 & 2,423,738.8920056\\
Root mean square error before rounding, ppm & 2,042.77 & 1,556.84\\
\textbf{Ceiling, ppm} & \textbf{2,043} & \textbf{1,557}\\
\bottomrule
\end{tabular}
\end{center}
Each $M_i$ is its mesh maximum plus both allowances. The program rounds the average of the two mesh maxima up
before adding the allowances. A negative mesh maximum is possible because $T_{ij}$ contains differences of
potentials; only the average enters. The maxima occur at cells $1883$ and $2323$ for the reference rule and $1934$
and $1817$ for the adjusted rule (left capital $h/50$). Multiplying the upper bound on mean $r^2$ by $10^6$ gives
the mean squared error in squared ppm. The slacks to $2{,}043^2$ and $1{,}557^2$ are $956.6884649$ and
$510.1079944$ squared ppm. Proposition~\ref{C:prop-reduction} completes the proof.
\end{proof}

\paragraph{What is conservative.} The household losses $\ell$ of (I4) are the older, weaker figures. Larger loss
floors are valid as well: Lemma~\ref{A:lem-loss}(c) proves the matrix $L\ge\ell$ quoted in (I4). A larger $\ell$ lowers $A_j$ and hence the Euler room $Z_j$,
which tightens the restriction of Lemma~\ref{C:lem-tests}. So the newer figures could lower both ceilings a
little further. That would require a new run of the certificate, which we have not made.

\paragraph{Thin margins.} We state them openly. The first pass of the capital ceiling lands at $50.300470$ and
so proves only $50.4$; the later passes land at $50.280374$ and $50.280218$. The smallest negative capital step
is $.000696$. The interpolation allowances use $22{,}000$ and $5{,}000$ against derived curvature bounds of
$19{,}836$ and $3{,}819$ (more precisely $19{,}835.74$ and $3{,}818.25$, rounded up). The headline numbers are $2{,}042.77$ and $1{,}556.84$ before rounding up.

\subsection{What this annex does not contain}\label{C:sec-not}

The same replication-package folder contains further material in \prog{code/ceiling/previous/prior/appendices/4.tex} to
\prog{code/ceiling/previous/prior/appendices/8.tex}. It concerns bounds on household spending rates and on the ratio of employed to
unemployed consumption, the share of households with low wealth, how long the economy remembers the employment
history of households, and a stronger lower predictor. It also contains a construction meant to show what
aggregate restrictions of this kind cannot certify (\prog{code/ceiling/previous/prior/appendices/8.tex}); it is not part of any proof and
nothing about it is claimed. Nothing in this annex depends on any of this material. In particular,
Theorem~\ref{C:thm-ceiling-one} does not use the stronger lower predictor of \prog{code/ceiling/previous/prior/appendices/7.tex}: the
predictor is the one of Definition~\ref{C:def-predictor}.

Annex~\ref{D:sec} uses two statements from these files, which it states in Lemma~\ref{D:lem-facts}: the bound
$c(x)\le.01(x+581)$ on consumption (\prog{code/ceiling/previous/prior/appendices/7.tex}, Section~1), which Annex~\ref{D:sec} proves in full,
and the bound on the ratio of employed to unemployed consumption (the last two columns of the table
\prog{code/ceiling/previous/prior/mpc/checked.txt} of \prog{code/ceiling/previous/prior/appendices/4.tex}), for which it gives the structure of the argument and points to
the file of the replication package that carries it. The rest of \prog{code/ceiling/previous/prior/appendices/4.tex} to
\prog{code/ceiling/previous/prior/appendices/8.tex} is neither used nor claimed in this paper.

\providecommand{\HM}{\operatorname{HM}}
\providecommand{\cD}{\mathcal D}
\providecommand{\Ybar}{\bar Y}
\providecommand{\Xbar}{\bar X}

\section{Upper bounds II: persistence, job risk and a household potential}\label{D:sec}

This annex proves sharper ceilings than those of Annex~\ref{C:sec}. The reference rule (rest points
$(36.61,42.46)$, slopes $(.965,.963)$) has long-run root mean square log error, bias included, of at most
\ceilfit\ppm, and an explicit adjusted rule that uses only capital and the regime has at most \ceiladjtwo\ppm{}
(Theorem~\ref{D:thm-ceiling-two}). The earlier ceilings were \ceilfitone{} and \ceiladjone\ppm{}
(Theorem~\ref{C:thm-ceiling-one}). The adjusted rule of this annex is a different rule from the reference
rule and from the adjusted rule of Annex~\ref{C:sec}; its ceiling must not be compared with the \believed{}
reported in the literature for fitted rules without saying so. Annex~\ref{E:sec} sharpens the bound for an adjusted
capital-and-regime rule further.

Three new household restrictions carry the improvement. First, saving above the lower predictor today has a
cost in current consumption tomorrow and later; this caps a discounted sum of future excess saving
(Lemma~\ref{D:lem-credit}). Second, the household Euler equation also holds in the reverse direction, so a
large excess cannot vanish at once in every branch (Lemma~\ref{D:lem-persist}). Third, uninsured job risk
lowers the room left for excess saving next quarter by an amount that grows with today's excess
(Lemma~\ref{D:lem-jobrisk}). A household potential, now with capital-dependent coefficients, ties the
saving of both branches to the inherited population (Lemma~\ref{D:lem-potential}). A test function in two
continuation variables combines them (Definition~\ref{D:def-W}).

Every statement holds in every strictly stationary sequential equilibrium of the benchmark
(Definition~\ref{A:def-equilibrium}). The public state may include the population and the whole contingent
tree of future capital; productivity is the only new aggregate shock. Such equilibria exist
(Theorem~\ref{A:thm-existence}). Uniqueness is not proved, nor the existence of an equilibrium that is a
function of the regime and the wealth distribution alone. The results below need neither. No ergodicity of the
population is used.

Several steps end in an exact finite computation; we call them computer-assisted and say what the program
checks and in which arithmetic. Program paths are relative to the root of this paper's replication package; the computations of this annex are in the folder \prog{code/ceiling/previous/}, and those of Annex~\ref{C:sec} in its subfolder \prog{code/ceiling/previous/prior/}. The coefficients of the test functions were proposed by a floating-point search
(\prog{code/ceiling/previous/search/}); that search is not part of any proof, and the programs check the proposed integers.

\subsection{Set-up}\label{D:sec-setup}

\paragraph{Notation carried over.} We use the notation of Section~\ref{C:sec-setting}: the pre-shock node of a
quarter, with previous regime $i$, capital $k$ and population $\mu$; today's regime $j$ with probability
$Q_{ij}$; the household types $v=(i,e)$ (previous) and $w=(j,f)$ (new) with joint transition $P_{vw}$; branch
values; $Y_j,F_j,R_j,\rho_j=.99R_j$; the lower predictor $p_j=F_j-H_j$ (Definition~\ref{C:def-predictor}); the
cells $[h/50,(h+1)/50]$ with increments $b_{hj}$ (Lemma~\ref{C:lem-range}); the loss floors $\ell$ of (I4);
\[
 A_j(q)=\sum_vQ_{jv}\,\frac{H_v(q)-\ell_{jv}}{\rho_v(q)} ;
\]
and the facts (I1)--(I6). Two symbols change meaning in this annex. Employed earnings, written $y_j$ in
Annex~\ref{C:sec}, are written $\nu_j(k)=\tfrac{32}{45}Y_j(k)/L_j$ here, because $y$ is a continuation variable
below. The Euler room $A_j(q_j)-C_j$, written $Z_j$ in Annex~\ref{C:sec}, is written $D_j$ here, because $Z$ is a
discounted sum of future excess saving below. On $[36,51]$ we use the range bounds of
Section~\ref{C:sec-ceiling}: $.039<H_j'<.048$, $|H_j''|<.0005$, $.95<p_j'<1$, $|p_j''|<.0013$,
$.99<\rho_j<1.004$, $|\rho_j'|<.0008$, $|\rho_j''|<.000037$, $0<A_j'<.054$, $|A_j''|<.001$. They are checked in
rational arithmetic by \prog{code/ceiling/previous/prior/proof/shape.py}. (The bound $.0013$ on $|p_j''|$ is generous; the true maximum
is about $.0003$.)

\paragraph{Timing.} At a pre-shock node with previous regime $i$ and capital $k$ in cell $h$, the two branches
$j=B,G$ have next capital $q_j$ and aggregate consumption $C_j=F_j(k)-q_j$; all four numbers are branch values,
known at the node. All statements below hold on one set of histories of probability one that contains every
finite continuation (Section~\ref{C:sec-setting}).

\paragraph{Excess saving.} The \emph{excess saving} in branch $j$ is
\[
 s_j=q_j-p_j(k)=H_j(k)-C_j .
\]
By Lemma~\ref{C:lem-range}, $\Kmin<k\le\Kmax$ and
\[
 0\le s_j\le w_j(k)=k+b_{hj}-p_j(k)\le .36218790 ,
\]
on the cells $h=1811,\dots,2514$. Since $p_j'<1$, $w_j$ increases in $k$, so the last bound need only be checked
at right endpoints; the largest value, $.3621878859$, is at $h=2292$ in regime $B$. We call $w_j$ the
\emph{cap}. At a realized node of regime $j$ we write $s$ for the excess of that node.

\paragraph{The continuation variable.} At a realized node of regime $j$ put
\[
 Z=s+y,\qquad y=.84\,Z'_j+.10\,Z'_{1-j},
\]
where $Z'_j$ and $Z'_{1-j}$ are the values of $Z$ at the two successor nodes, in regime $j$ (a repeat) and $1-j$ (a
switch). The coefficients are $Q_{jv}\lambda_{jv}$ with $\lambda=.96$ on a repeat and $\lambda=.80$ on a switch:
$.84=\tfrac78(.96)$ and $.10=\tfrac18(.8)$. Define $Z_0=0$ and $Z_{n+1}=s+.84(Z_n)'_j+.10(Z_n)'_{1-j}$ on the
whole tree. The map is monotone and contracts by the factor $.84+.10=.94$. So $Z_n$ increases to the unique bounded
solution $Z$, and with $.366>.36218790$,
\[
 0\le Z\le\frac{.366}{1-.94}=6.1,\qquad 0\le Z-Z_n\le 6.1\,(.94)^n .
\]
The variable $Z$ is a proof device. Nobody needs to observe it in order to apply a forecast that uses only
capital and the regime.

\subsection{A current cost of future saving}\label{D:sec-credit}

The file \prog{code/ceiling/previous/credit/tilt.csv} has 1,408 rows $(h,j,\kappa^\circ,\gamma^\circ)$, one for each cell
$h=1811,\dots,2514$ and regime $j$. Put $\kappa_{hj}=\kappa^\circ/10^8$ and $\gamma_{hj}=\gamma^\circ/10^8$.
For example, on the cell $[40,40.02]$ in regime $B$, $\kappa=.28353836$ and $\gamma=.01678389$. The smallest
$\gamma$ is $.01300233$. Put
\[
 \bar Z=(4.643,\ 4.397),\qquad \bar y_j=.84\bar Z_j+.10\bar Z_{1-j},\quad\text{so}\quad \bar y=(4.33982,\ 4.15778).
\]

\begin{lemma}[A current cost of future saving]\label{D:lem-credit}
In every strictly stationary sequential equilibrium of the benchmark, almost surely at every node, if the
node has regime $j$ and capital in cell $h$,
\[
 s+\gamma_{hj}Z\le\kappa_{hj}.
\]
Consequently $Z\le\bar Z_j$ at every node, and
\[
 y\le Y^+_j(s)=\min\Big\{\bar y_j,\ \frac{\kappa_{hj}-s}{\gamma_{hj}}-s\Big\}.
\]
\end{lemma}

The economics is this. High excess saving in the future means high future capital. High future capital
raises the returns and wages that households expect, and through the Euler equation this raises their
consumption today. Higher consumption today means lower excess saving today. So excess saving today and
discounted future excess saving cannot both be large.

The proof has five steps. Steps~1 to~3 build lower bounds on household consumption that increase with $Z$.
Step~4 integrates them over the population. Step~5 derives the consequence.

\paragraph{Step 1: fixed trees of excesses.} Fix arbitrary excesses $d\in[0,D]$, with $D=.366$, at every node of a
finite regime tree of height $n$. Given such a tree, define comparison functions at every hypothetical capital
$k\in[36,51]$, not only at the actual one. At a node of regime $j$, propagate next capital by
$q=\min(51,\,p_j(k)+d)$. At the leaves use the lower consumption bound $g^{1350}$ of Step~2 of
Section~\ref{C:sec-band} (the table \prog{cash.dat}). At earlier nodes define $g(k,x)$ by Euler inversion:
$g(k,x)=J(s)$ at $x=s+J(s)$, where $J(s)$ is the harmonic mean, with the weights $P_{vw}$ of the parent row, of
\[
 \frac{g'_{w}\big(q,\ R_{j'}(q)s+f\nu_{j'}(q)\big)}{.99\,R_{j'}(q)},\qquad w=(j',f),
\]
and $g'_w$ is the comparison function at the child node. When the tree carries the actual excesses and $k$ is
the actual capital, $q$ is the actual next capital, which is at most $\Kmax<51$; so the clipping is inactive. Then
the argument of Lemma~\ref{C:lem-envelope} shows that actual consumption at cash $x$ is at least $g(k,x)$. The
leaf bound is valid because actual next capital is at least $p(k_{\rm leaf})$, as $d\ge0$.

For each fixed tree, every $g$ is nondecreasing and jointly concave in $(k^8-36^8,x)$, with cash slopes in
$[.01,1]$. This is the shape part of Lemma~\ref{C:lem-envelope}, with one change: next capital is now
$\min(51,p_j(k)+d)$ instead of $p_j(k)$. The proof there needs only that the three increasing maps $1/R_{j'}(q)$,
$(q^8-36^8)/R_{j'}(q)$ and $\nu_{j'}(q)/R_{j'}(q)$ have second over first derivative at most $7/q+.0016$, and that
$q-kq'$ is bounded below as there. Before clipping, $q'=p_j'$, $q''=p_j''$ and $q-kq'=p_j-kp_j'+d$, which is at
least the old value. Clipping by a minimum with a constant keeps an increasing concave composition concave. So
the same inequalities hold. Since the tree, and hence every $Z_n$ computed on it, stays fixed, comparing the
functions $g$ across hypothetical capital is legitimate: $g(l,x)\le g(k_{\rm actual},x)\le c(x)$ for $l$ below the
actual capital, by monotonicity in capital.

\paragraph{Step 2: interpolation in the present excess.} Fix the household's saving, the capital $k$ and both
child trees, and vary only the present excess $d$. Put $q_0=p_j(k)$ and $q_1=\min(51,p_j(k)+D)$. Let $\varphi$ be
any of the three maps of Step~1, and put $\mathcal A=7/36+.0016$ and $U=\mathcal AD$. Since $\varphi''/\varphi'\le\mathcal A$ on
$[36,51]$, the function $\varphi'(q)e^{-\mathcal Aq}$ is nonincreasing. Hence the fractional rise of $\varphi$ at fraction
$t$ of $[q_0,q_1]$ is at least
\[
 \frac{e^{\mathcal At(q_1-q_0)}-1}{e^{\mathcal A(q_1-q_0)}-1}\ \ge\ \frac{t}{1+U/[2(1-U)]}\ >\ .95\,t ,
\]
using $1/m!\le1/2$ for $m\ge2$ in the exponential series; numerically $U=.0717523$ and the middle factor is
$.96279$. The fraction of the interval reached at excess $d$ is at least $d/D$, also when $q_1$ is clipped. So each
of the three maps at $q=\min(51,p_j(k)+d)$ is at least its chord value with weight $\theta=.95d/D$ on $q_1$. The
child ordinate is a jointly concave nondecreasing function of the three maps (the perspective argument of
Lemma~\ref{C:lem-envelope}), and the harmonic mean is concave and nondecreasing. Hence the Euler ordinate $J(s)$
at excess $d$ is at least $(1-\theta)$ times its value at excess $0$ plus $\theta$ times its value at excess $D$.

\paragraph{Step 3: lower bounds affine in $Z_n$ (computer-assisted).} The program \prog{code/ceiling/previous/credit/gain.cpp} carries,
on capital knots $36,36.1,\dots,51$ and for each type, triples $(x_i,y_i,u_i)$ at scale $S=10^8$. They represent
the statement that the comparison function at cash $x_i$ is at least $y_i+u_iz$, where $z=Z_n/6.1\in[0,1]$ is the
normalized continuation of the node. Between cash knots it interpolates linearly; beyond the last knot it extends
with slope $.01$, holding the bonus fixed (valid because cash slopes are at least $.01$). It starts from
\prog{cash.dat} with zero bonuses, and performs $120$ steps. Each step does the following.
\begin{itemize}
\item \emph{Children.} At each trial saving (the grid of Step~2 of Section~\ref{C:sec-band}, through the first
point at or above $100$; the grid only selects test points) and at both present-excess endpoints $0$ and $D$,
it evaluates the affine child estimates in the child's own normalized continuation $z_v$. Next capital is rounded
down (safe by monotonicity of the perspective in capital at a fixed child tree); the child return is rounded up
and the wage down (safe because $c(Rs+y)/R$ is nonincreasing in $R$ and nondecreasing in $y$, by concavity
through zero, Lemma~\ref{A:lem-policy}(c)); child cash is rounded down. Interpolation in $k^8$ rounds the weight
on the upper knot down, which is valid after comparing both knot values with the exact finite comparison
function and using its monotonicity and concavity in $k^8$. Constants and bonuses are rounded down separately.
\item \emph{Corners.} At a fixed present-excess endpoint, the harmonic mean of the lower affine child estimates,
divided by $.99R$, is concave in $(z_B,z_G)$, as a harmonic mean of positive affine functions. So it is at least
the bilinear mixture of its four corner values $z_v\in\{0,1\}$. With Step~2 this gives eight corners: present
excess low or high, repeat child low or high, switch child low or high. Reciprocals are rounded up at $10^{11}$
and the ordinate down at $S$. No corner needs to be the value of any actual policy; only the affine estimate at
the actual continuation enters.
\item \emph{The bonus.} Let $h_0$ be the ordinate at the all-low corner. It is a lower bound everywhere, because
bonuses are nonnegative and the exact ordinate is nondecreasing in the present excess at fixed child trees. For
every other corner $c$ put $W_c=.064\,\mathbf 1[\text{high present}]+.84\,\mathbf 1[\text{high repeat}]
+.10\,\mathbf 1[\text{high switch}]$, and let $u=\min\{1,\min_c(h_c-h_0)_+/W_c\}$, rounded down. The product
mixture is multiaffine, so the mixture of the $W_c$ equals $.064\theta+.84z_{\rm rep}+.10z_{\rm sw}$. Hence
\[
 J(s)\ \ge\ h_0+u\,(.064\theta+.84z_{\rm rep}+.10z_{\rm sw})\ \ge\ h_0+u\,Z_{n+1}/6.1 ,
\]
because $.064\theta=.0608\,d/D\ge.06\,d/D=d/6.1$ and $z_v=Z'_{n,v}/6.1$.
\item \emph{Back to fixed cash.} The last display says that the point $(x_i+u_iz,\ y_i+u_iz)$, with
$y_i=h_0(s_i)$ and $x_i=s_i+y_i$, lies below the graph of consumption (a point $(s+w,w)$ with $w\le J(s)$ does,
because consumption has slope at most one). The cash knot must not move with $z$. Take a preceding knot $i'$ with
$x_{i'}+u_{i'}\le x_i$ (the origin if necessary). The chord between the two shifted points, evaluated at $x_i$, equals
$y_i+u_iz\,(s_i-s_{i'})/(x_i-x_{i'}+(u_i-u_{i'})z)$, which is at least
\[
 y_i+z\,u_i\,\frac{s_i-s_{i'}}{x_i-x_{i'}+(u_i-u_{i'})_+}
\]
for $z\in[0,1]$. Since consumption is concave, this is a lower bound at $x_i$. The program rounds this smaller
bonus down and corrects in descending order, so the bonuses in the formula are the uncorrected ones.
\end{itemize}
After $120$ steps the root bonus is in $Z_{120}/6.1$. Every stored number bounds a finite iterate; no
convergence is assumed. The products use signed 128-bit integers with overflow trapping.

\paragraph{Step 4: from households to the aggregate (computer-assisted).} Fix the cell $[l,r]$ of the node and
regime $j$. By the resource identity and $\int a\,d\mu=k$,
\[
 s=H_j(k)-C_j=H_j(k)-.01R_j(k)k-\int\big[c_e\big(R_j(k)a+e\nu_j(k)\big)-.01R_j(k)a\big]\,d\mu .
\]
The residual $c_e(R_ja+e\nu_j)-.01R_ja$ is nondecreasing and concave in $a$ (Lemma~\ref{A:lem-policy}). The
programs \prog{code/ceiling/previous/credit/tails.py} and \prog{code/ceiling/previous/credit/combine.py} bound its integral below. Asset labels are
$m=\min(4000,\lfloor200a\rfloor)$; upper bounds on their conditional distribution functions come from Step~3 of
Section~\ref{C:sec-band}, run with the ceiling $\Kmax$, the table \prog{code/ceiling/previous/prior/lower/improved.csv}, $750$ global
and $160$ local upper-line steps and $500$ global and $140$ local distribution steps, at the smallest covering
ceiling, rounded up at $10^{-8}$. By quantile coupling each true asset is at least its label divided by $200$. At
label $m$ the program evaluates the Step~3 table at capital $l$, with the stock weight rounded down (valid by
monotonicity of the comparison function in capital with the tree fixed, as in Step~1), at cash
$R_j(r)m/200+e\nu_j(l)$ rounded down, and subtracts $.01$ times capital income rounded up. The slope floor $.01$
justifies the lower substitutions. This gives an estimate $A_m+B_m\,Z_{120}/6.1$, valid at every true asset above
the label. Integrating with the label masses bounds the integral below.

\emph{The tail correction.} On cells with $l>43$ the program \prog{code/ceiling/previous/credit/tilt.py} also tries the tilts
$t=.005,.007,\dots,.039$. It subtracts $t\min(m/200,18)$ from the constant and, for labels below $18$, takes the
componentwise minimum with the coefficients at $18$. This bounds the residual minus $t\min(a,18)$ below, by
concavity up to $18$ and monotonicity beyond. It then adds back $t(l-37.1)$, because
\[
 \int\min(a,18)\,d\mu=k-\int(a-18)_+\,d\mu\ \ge\ l-37.1
\]
by Lemma~\ref{A:lem-tails}(c). That lemma is proved together with the capital ceiling $53$; here $K\le\Kmax$, so
it is used inside its proved range. Any tried tilt gives a valid bound (the zero tilt included); the program keeps the strongest at $z=1/2$.

Finally $H_j(k)-.01R_j(k)k$ increases in $k$, so it is bounded above at $r$ with a lower return. Together,
$s\le\mathcal M_{hj}-b\,Z_{120}/6.1$ with $b\ge0$. Since $Z_{120}\ge Z-6.1(.94)^{120}$,
\[
 s+\frac{b}{6.1}Z\le\mathcal M_{hj}+b\,(.94)^{120}.
\]
The program rounds $\kappa_{hj}=\mathcal M_{hj}+b(.94)^{120}$ up and $\gamma_{hj}=b/6.1$ down at $10^{-8}$, and
checks $b>0$. Here $(.94)^{120}=.00059613<.000597$. This proves the first claim. The untilted variant of the table
is stored as \prog{code/ceiling/previous/credit/credit.csv}; it is also valid, but too weak for Step~5.

\paragraph{Step 5: the cap on the continuation.} The program \prog{code/ceiling/previous/losses/zcap.py} checks, in integers, that
every row of \prog{code/ceiling/previous/credit/tilt.csv} satisfies
\begin{equation}\label{D:eq-row}
 \kappa_{hj}+\bar y_j\le(1+\gamma_{hj})\bar Z_j .
\end{equation}
The smallest slack is $2.153243\cdot10^{-5}$ (regime $G$, $h=2315$); in regime $B$ it is $5.903195\cdot10^{-5}$
($h=2297$). This is a thin margin. It holds only with the tilted rows, that is, only with the tail bound of
Lemma~\ref{A:lem-tails}(c): with the rows of \prog{code/ceiling/previous/credit/credit.csv}, \eqref{D:eq-row} fails by up to $.067$.

Let $e$ be the supremum, over all nodes of the continuation tree, of $(Z-\bar Z_{j(\text{node})})_+$, where
$j(\text{node})$ is the regime of the node. It is finite since $Z\le6.1$. At any node, $s+\gamma Z\le\kappa$ gives
$(1+\gamma)Z\le\kappa+Z-s=\kappa+y$, and
$y=.84Z'_j+.10Z'_{1-j}\le.84(\bar Z_j+e)+.10(\bar Z_{1-j}+e)=\bar y_j+.94e$. With \eqref{D:eq-row},
\[
 (1+\gamma)Z\le(1+\gamma)\bar Z_j+.94e ,
\]
so $Z-\bar Z_j\le.94e$ at every node, and $e\le.94e$. Hence $e=0$: $Z\le\bar Z_j$ at every node, and so
$y\le\bar y_j$. Finally $(1+\gamma)(s+y)\le\kappa+y$ gives $y\le(\kappa-s)/\gamma-s$. This proves
Lemma~\ref{D:lem-credit}.\hfill$\square$

\paragraph{Margins.} The allowance $.366$ exceeds the largest cap by $.0038121$. The chord constant
$.95\times.064=.0608$ exceeds $.06$ by $.0008$. The residual $(.94)^{120}=.00059613$ is charged as $.000597$. The
smallest $\gamma$, $.01300233$, exceeds the value $.013$ used later by $2.3\cdot10^{-6}$. The thin margin is
\eqref{D:eq-row}, above.

\subsection{Large excess saving persists}\label{D:sec-persist}

Lemma~\ref{D:lem-credit} bounds future excess saving from above. This section bounds it from below, using the
Euler equation in the reverse direction. We first state the two household facts that the proof imports.

\begin{lemma}[Two household facts]\label{D:lem-facts}
In every strictly stationary sequential equilibrium of the benchmark, almost surely at every node:
\begin{enumerate}
\item[(a)] (Human wealth.) For the types $v=BU,BE,GU,GE$ (in this order) let
\[
 h=(577.972,\ 580.952,\ 576.433,\ 578.154).
\]
Then $c_v(x)\le.01\,(x+h_v)\le.01\,(x+581)$ at every cash $x\ge0$.
\item[(b)] (Employed and unemployed consumption; computer-assisted.) There are nonincreasing functions
$\Lambda_B,\Lambda_G$ of an asset threshold $a\ge1$, tabulated in \prog{code/ceiling/previous/prior/mpc/checked.txt} (last two columns, in
millionths), such that at every node of regime $j$ and all assets $A\ge a$,
\[
 \frac{c_{j1}\big(R_jA+\nu_j\big)}{c_{j0}\big(R_jA\big)}\le1+\Lambda_j(a),
\]
with prices at the capital of that node. (We write $\Lambda$ because $D_j$ is the Euler room in this annex.)
For example $\Lambda=(3.925414,\ 3.018675)$ at $a=1$,
$(.319666,\ .370695)$ at $a=12$, $(.059789,\ .067619)$ at $a=40$ and $(.011224,\ .012581)$ at $a=400$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $R=R_{j'}$ and $\nu=\nu_{j'}$ denote the prices at the child. The program \prog{code/ceiling/previous/prior/upper/exact.py}
checks, with wages maximized and returns minimized at capital $50.9$, that
\begin{equation}\label{D:eq-hw}
 \sum_uP_{vu}\,\frac{e_u\nu_{j(u)}+h_u}{R_{j(u)}}\le h_v
\end{equation}
for all four types; the slacks are $.040123$, $.040299$, $.053687$, $.053811$. Since $\nu_j/R_j$ and $1/R_j$
increase in capital, and capital is at most $\Kmax<50.9$ (Lemma~\ref{C:lem-range}), \eqref{D:eq-hw} holds at every
node. Now suppose that at every node every child policy satisfies $c_u(x)\le t(x+h_u)$; this is true for $t=1$,
since $c\le x$. Saving is positive at positive cash (Lemma~\ref{A:lem-euler}(a)), so the Euler equation holds with
equality, and consumption is the harmonic mean of $c'_u/(.99R)$ with weights $P_{vu}$. The harmonic mean is at most
the arithmetic mean, so with $s=x-c$,
\[
 c\le\sum_uP_{vu}\frac{t\,(Rs+e_u\nu+h_u)}{.99\,R}\le\frac{t}{.99}\,(s+h_v)=\frac{t}{.99}\,(x-c+h_v),
\]
by \eqref{D:eq-hw}. Hence $c\le\frac{t}{.99+t}(x+h_v)$ at every node. The map $t\mapsto t/(.99+t)$, started at
$1$, decreases to its fixed point $.01$. So $c_v(x)\le.01(x+h_v)$.

(b) This is computer-assisted (\prog{code/ceiling/previous/prior/mpc/check.py}, \prog{code/ceiling/previous/prior/mpc/mpc.cpp}, \prog{code/ceiling/previous/prior/mpc/floor.cpp};
statement and proof in \prog{code/ceiling/previous/prior/mpc/lemma.md}). We give only the structure; the full argument, with every
rounding direction, is in that file and is not repeated here. The computation assumes
$36.23\le K\le50.9$ and $K'-K\le.45$ at every node. Both follow from Lemma~\ref{C:lem-range}, which gives
$\Kmin<K\le\Kmax$ and increments at most $.379383$; the programs use the weaker bounds $50.9$ and $.45$ (the
largest increment of the older table is $.449364$).

\emph{Risk tolerance.} For a household write $m$ for a one-sided marginal propensity to consume and $b=c/m-x$ for
the excess of risk tolerance over cash. Then $b\ge0$ by concavity through zero, and $b$ is nondecreasing in cash.
Differentiating the Euler equation (the same side of the derivative throughout) gives the identity
\[
 b=\Big[\sum_w\frac{\theta_w}{s+(e_w\nu'_w+b'_w)/R'_w}\Big]^{-1}-s,\qquad
 \theta_w=.99\,c\,P_{vw}R'_w/c'_w ,
\]
where the tilted weights $\theta_w$ sum to one by the Euler equation. The harmonic mean of $s+z_w$, less $s$, is
nondecreasing in $s$ and in each $z_w$. This allows a finite propagation of lower bounds on $b$, starting from
zero.

\emph{Consumption curves.} Lower cash curves start at $.01x$ and use Euler ordinates at high returns and low wages
(a kernel of the same kind as Step~2 of Section~\ref{C:sec-band}, at the single capital floor $36.23$; 1,300
updates). Upper curves, indexed by a
ceiling on next capital on a ladder of steps $.45$ from $36.23$ to $50.9$, use the split bound
$c(x)\le\max\{x-s,u\}$ for an upper ordinate $u\ge J(s)$ (Lemma~\ref{A:lem-euler}(d)); 600 iterations at the global
ceiling and one per lower ceiling.

\emph{Interlocking updates.} A pass updates lower bounds $B_{h,v}(x)$ on $b$ and upper bounds $\Lambda_i(a)$ on
$d_i(A)=c_{i1}(R_iA+\nu_i)/c_{i0}(R_iA)-1$ for all $A\ge a$. For $\Lambda$: with $x=R_iA$ and $s_0=x-c_{i0}(x)$,
concavity and the definition of $b$ give $c_{i1}(x+\nu_i)/c_{i1}(x)\le1+\nu_i/(x+b_{i1}(x))$, where $b_{i1}$
is taken with the right derivative at $x$ and the lower bound $B$ covers both sides. At common cash the employed
save weakly less (Lemma~\ref{A:lem-order}), so $c_{i1}(x)/c_{i0}(x)\le J_{i1}(s_0)/J_{i0}(s_0)$. This ratio of
Euler sums is at most the largest ratio over the two child regimes (the aggregate transition masses are the same
for both parent jobs), and in child regime $j$ that ratio is
$1+\lambda d^{\rm child}_j/(1+p^{ij}_1d^{\rm child}_j)$, with $\lambda=p^{ij}_0-p^{ij}_1$; it increases in
$d^{\rm child}_j$, which is bounded by the previous $\Lambda_j$. The product of the two factors, less one, is rounded up;
on finite grid cells it is also capped by the ratio of an upper to a lower consumption curve; suffix maxima cover
all $A\ge a$. For $B$: on a cash grid point $x$, saving lies between $s_-=x-U(x)$ and $s_+=x-L(x)$, a bound valid
only at $x$ itself, which is why the update is computed at grid cash and then extended to larger cash by
monotonicity of $b$. The tilted weights are bounded using these two savings, the employment ratio and the prices,
and the identity above is evaluated with $s_-$ and lower additions, each harmonic mean putting the largest
allowed weight on its smallest argument. There are 420 passes. All arithmetic is in integers with outward
rounding at $10^{-8}$ ($10^{11}$ for the terms $R/c$), prices by 25th-power enclosures, and 128-bit products. The
output entries are rounded up to millionths.
\end{proof}

Part~(a) is the human-wealth bound of \prog{code/ceiling/previous/prior/appendices/7.tex}, Section~1, and part~(b) is the employment
ratio of \prog{code/ceiling/previous/prior/appendices/4.tex} (last two columns only). Nothing else in those two files is used in this
paper. Among the lemmas below, only Lemma~\ref{D:lem-persist} uses them.

\paragraph{The reverse Euler gap (computer-assisted).} The file \prog{code/ceiling/previous/resets/checked.txt} gives, on unit cells of
next capital $q$, numbers $L_j(q)$ in millionths; their maxima are $L_B\le.038911$ and $L_G\le.027084$.

\begin{lemma}[Large excess saving persists]\label{D:lem-persist}
In every strictly stationary sequential equilibrium of the benchmark, almost surely at every node of regime $j$
with excess $s$ and next capital $q$, the next excesses $s'_v$ in the two branches $v$ satisfy
\[
 \sum_vQ_{jv}\,s'_v\ \ge\ .99\,\big(1.038\,s-L_j(q)\big)_+\ \ge\ 1.02762\,s-.03853 .
\]
Let $a_0=b_0=0$ and, for $0\le n\le12$,
\[
 a_{n+1}=.8\,(1.02762)(1+a_n),\qquad b_{n+1}=.8\,\big[.03853\,(1+a_n)+b_n\big],
\]
with $a_n$ rounded down and $b_n$ rounded up at $10^{-13}$ after the exact recursion. Then at every node
\[
 y\ \ge\ l(s)=\max_{0\le n\le13}\,(a_ns-b_n),
\]
and, with $(\kappa,\gamma)$ the row of Lemma~\ref{D:lem-credit},
\[
 s\le S_j=\min\Big\{w_j,\ \min_{0\le n\le13}\frac{\kappa+\gamma b_n}{1+\gamma(1+a_n)}\Big\}.
\]
\end{lemma}

The values are $a_1=.822096$, $b_1=.030824$, and $a_{13}=4.2589914$, $b_{13}=.6680585$; every slope $a_n$ is
below $5$ (the fixed point of the recursion is $4.621$). Since $b_n\ge0$ and $a_0=b_0=0$, $l(0)=0$.

\begin{proof}
\emph{The gap identity.} Take a household of current type $v$ that saves $\sigma$. Its four possible child types
$w=(v',f)$ have inputs $x_w=c'_w(R_{v'}(q)\sigma+f\nu_{v'}(q))/(.99R_{v'}(q))$. Its saving is positive: with zero
benefit every type has positive probability of unemployment next quarter, so a household with finite value
never saves zero (Lemma~\ref{A:lem-euler}(a)). So the Euler equation holds with equality, and its consumption is
the harmonic mean of the $x_w$ with weights $P_{vw}$. By exact job flows, the population average of the arithmetic
mean of the $x_w$ is $\sum_vQ_{jv}C'_v/\rho_v(q)$. Hence
\[
 \sum_vQ_{jv}\frac{C'_v}{\rho_v(q)}-C=\int J_v(x)\,d\mu,\qquad
 J_v(x)=\sum_wP_{vw}x_w-\Big(\sum_wP_{vw}/x_w\Big)^{-1},
\]
the population average of the joint four-outcome arithmetic minus harmonic mean. (The lower bound
$\sum_vQ_{jv}\ell_{jv}/\rho_v(q)$ on this gap is (I4); here we need an upper bound.)

\emph{The upper bound on the gap} is computed by \prog{code/ceiling/previous/resets/loss.cpp} with \prog{code/ceiling/previous/resets/tables.py}. The harmonic
mean is concave (it is the infimum of $\sum_wP_{vw}u_w^2x_w$ over $\sum_wP_{vw}u_w=1$), so $J_v$ is convex, and
adding the same nonnegative constant to every coordinate does not increase it. On a cell of next capital and an
interval $[a,b]$ of the household's saving, each $x_w$ lies between a lower input (saving $a$, high return and
low wage, the lower cash curve of Step~2 of Section~\ref{C:sec-band}) and an upper input (saving $b$, low return
and high wage, the upper lines of Step~3 there); return substitutions are valid because $c(Rs+y)/R$ is
nonincreasing in $R$. Within each child regime the inputs also satisfy $x_0\le x_1$
(Lemma~\ref{A:lem-order}) and, when $a\ge1$, $x_1\le(1+\Lambda_{v'}(a))x_0$ (Lemma~\ref{D:lem-facts}(b), with the largest
tabled threshold at most $a$). A convex function attains its maximum over this polytope at a vertex: a box corner or
the intersection of a box edge with the ordering or the ratio line. The program evaluates every vertex, rounding
the arithmetic mean up and the harmonic mean down. On the tail $[1000,\infty)$ it uses the lower inputs and the
upper input $s/99+6$, which follows from Lemma~\ref{D:lem-facts}(a): $x_w\le.01(R\sigma+\nu+581)/(.99R)\le
\sigma/99+6$ since $R>1$ and $\nu<3$; the same increment $(\sigma-1000)/99$ is added to all endpoints, which covers
the whole ray by the slope floor and only lowers the gap. Subtracting a common constant need not preserve a
ratio bound, so the tail drops the ratio constraint.

To average over the population, the program subtracts $\lambda\sigma$ for a price $\lambda$ of mean saving
($\lambda\in\{0,10^{-5},\dots,.0015\}$), takes suffix maxima over saving labels $n/200$ (a nonincreasing majorant),
averages with upper distribution functions of the labels conditional on the type (Step~3 of
Section~\ref{C:sec-band}, with all 4,000 cutoffs $n/200$), mixes the types with their exact shares and adds
$\lambda$ times the upper end of the capital cell, since mean saving is $q$. The least bound over $\lambda$ is
$L_j(q)$, rounded up to millionths.

\emph{From the gap to the excess.} Write $A^0_j(q)=\sum_vQ_{jv}H_v(q)/\rho_v(q)$, without losses. Then
$A^{0\prime}_j>.039/1.004>.038$, which uses $H_v'>.039$, $\rho_v<1.004$ and $\rho_v'\le0$. The program
\prog{code/ceiling/previous/resets/base.py} checks, on capital knots from $36.22$ to $50.30$ at spacing $.02$, in exact arithmetic,
that $A^0_j(p_j(k))\ge H_j(k)$, with margins of at least $65{,}583$ and $36{,}570$ billionths after the
interpolation charge $.002(.02)^2/8$ (using $|(A^0_j\circ p_j-H_j)''|<.002$). Hence
$A^0_j(q)-C\ge H_j(k)+.038(q-p_j(k))-C=1.038\,s$. Since $C'_v=H_v(q)-s'_v$,
\[
 \sum_vQ_{jv}\frac{s'_v}{\rho_v(q)}=A^0_j(q)-\sum_vQ_{jv}\frac{C'_v}{\rho_v(q)}\ \ge\ 1.038\,s-L_j(q).
\]
On the capital range $\rho_v(q)>.99$, and $s'_v\ge0$, so $\sum_vQ_{jv}s'_v\ge.99\sum_vQ_{jv}s'_v/\rho_v(q)$ and
$\sum_vQ_{jv}s'_v\ge0$. This gives the first inequality. The second follows from $.99\times1.038=1.02762$ and
$.99\times.038911=.03852189\le.03853$.

\emph{Where the factor $.8$ comes from.} Since $Z'\ge0$,
\[
 .8\sum_vQ_{jv}(s'_v+y'_v)=.8\big(\tfrac78Z'_j+\tfrac18Z'_{1-j}\big)=.7\,Z'_j+.1\,Z'_{1-j}\ \le\ .84\,Z'_j+.10\,Z'_{1-j}=y .
\]
On a repeat $.84>.7$; on a switch the coefficients are equal, so the inequality is exactly tight there.

\emph{The recursion.} The claim $y\ge a_0s-b_0=0$ holds. Suppose $y'\ge a_ns'-b_n$ at every node. Then, at every
node, since $1+a_n\ge0$,
\[
 y\ge.8\sum_vQ_{jv}\big((1+a_n)s'_v-b_n\big)\ge.8\big[(1+a_n)(1.02762s-.03853)-b_n\big]=a_{n+1}s-b_{n+1}.
\]
Rounding $a_n$ down and $b_n$ up only weakens the line, since $s\ge0$. So $y\ge l(s)$.

\emph{The cap.} Lemma~\ref{D:lem-credit} gives $y\le(\kappa-s)/\gamma-s$. With $y\ge a_ns-b_n$ this is equivalent,
for $\gamma>0$, to $s\le(\kappa+\gamma b_n)/(1+\gamma(1+a_n))$. With $s\le w_j$ this proves the bound $S_j$.
(Dropping the condition $l(s)\le\bar y_j$ only weakens the cap.)
\end{proof}

\paragraph{Margins.} The intercept $.03853$ exceeds $.99\times.038911$ by $8.11\cdot10^{-6}$; this is a thin margin.
The margins of $A^0_j(p_j)-H_j$ are at least $65{,}583$ and $36{,}570$ billionths. The bound
\eqref{D:eq-hw} has slack at least $.040$. The factor $.8$ is tight on switches.

\subsection{Job risk reduces the next available excess}\label{D:sec-jobrisk}

Uninsured job risk makes the harmonic mean in the Euler equation smaller than the arithmetic mean. Annex~C used a
constant floor $\ell$ on this loss (I4). The loss is larger when households save more, because then aggregate
saving is high and more of it is held by households whose consumption reacts to job loss. This section makes the
floor depend on the excess.

\paragraph{The planes.} At a pre-shock node with previous regime $i$ and capital $k$ in cell $h$, consider
branch $j$, with excess $s=s_j$ and continuation $Z=s+y$. For the parents of the node, with inherited assets $a$,
let $c_0,c_1$ be today's consumption at assets $a$ if unemployed or employed, $p$ the probability of
unemployment given the parent's type and the transition $ij$, $\bar c=pc_0+(1-p)c_1$, and $\mathcal H_p$ the
harmonic mean with the same weights (zero at zero). The population loss is
$\mathfrak L_{ij}=\int(\bar c-\mathcal H_p(c_0,c_1))\,d\mu$. The file \prog{code/ceiling/previous/losses/gain_loss.txt} has, for each
cell $h$ and each pair $(i,j)$, ten rows $(h,i,j,t,v,g)$ with $t\in\{1,2,5,10,15,25,40,65,100,160\}$. Put
\[
 E_{ij}(s)=\max\Big\{0,\ \max_t\big[10^{-10}\big(v+g\,(s+l(s))\big)+.001\,t\,s-\ell_{ij}\big]\Big\},
 \qquad X_{ij}=\frac{s_j+E_{ij}(s_j)}{\rho_j(k)},
\]
with the rounded $l$ of Lemma~\ref{D:lem-persist}, the row of the cell $h$ of the stock $k$ at the node where the
loss occurs, and every $g\ge0$ (the smallest is $223{,}318$).

\begin{lemma}[Job risk reduces the next available excess]\label{D:lem-jobrisk}
In every strictly stationary sequential equilibrium of the benchmark, almost surely at every pre-shock node:
\begin{enumerate}
\item[(a)] in each branch $j$, $\mathfrak L_{ij}\ge\ell_{ij}+E_{ij}(s_j)$;
\item[(b)] in each branch $j$, with $D_j=A_j(q_j)-C_j$ and with $X'_{jv}$ the value of $X$ at the successor node of
regime $v$ (previous regime $j$, capital $q_j$, excess $s'_v$),
\[
 C_j\le\sum_vQ_{jv}\,\frac{C'_v-\ell_{jv}-E_{jv}(s'_v)}{\rho_v(q_j)},\qquad\text{hence}\qquad
 \sum_vQ_{jv}X'_{jv}\le D_j .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The floor $\mathfrak L_{ij}\ge\ell_{ij}$ is (I4). The program \prog{code/ceiling/previous/losses/gain_loss.cpp} proves, for every
row, $\mathfrak L_{ij}\ge10^{-10}(v+gZ)+.001\,t\,s$, as follows. For $\eta=t/1000$ and any $1\le z\le1/p$, with
$\alpha=(1-pz)/(1-p)$, the Cauchy--Schwarz form of the harmonic mean gives
$\mathcal H_p(c_0,c_1)\le pz^2c_0+(1-p)\alpha^2c_1$, so the loss plus $\eta\bar c$ is at least
$p(1+\eta-z^2)c_0+(1-p)(1+\eta-\alpha^2)c_1$. The coefficient of $c_1$ is nonnegative; the program uses the lower
bound on $c_1$, and the lower or upper bound on $c_0$ according to the sign of its coefficient. The lower bounds
are those of Lemma~\ref{D:lem-credit}, Step~3, in the form $l_e+g_e\,\omega$ with $g_e\ge0$ and
$\omega=Z_{120}/6.1$ (the exported table \prog{gain.dat}), interpolated at lower cash and lower capital with the
tree fixed; the upper bound on $c_0$ uses the upper lines of Step~3 of Section~\ref{C:sec-band}, with an allowance
of $.00001$ per unit of assets for the return. On the last label the program takes $z=1$ and assets $20$, valid
because the loss is nonnegative and $\bar c-.01R_ja$ is nondecreasing. Suffix minima of the intercepts and of the
intercepts plus slopes give a bound $(1-\omega)m_n+\omega M_n$ that is nondecreasing in the label; averaging with the
label masses (as in Lemma~\ref{D:lem-credit}, Step~4) and the type shares $(.10,.90)$ or $(.04,.96)$ bounds
$\mathfrak L_{ij}+\eta(C_j-.01R_jk)$ below by $m+\Delta\omega$ with $\Delta\ge0$. Since $\omega\ge Z/6.1-.0006$, and
$C_j=H_j(k)-s$ with $H_j$ increasing and $R_j$ decreasing, this gives the row. All roundings are directed;
products use signed 128-bit integers.

Since $g\ge0$ and $Z=s+y\ge s+l(s)$ (Lemma~\ref{D:lem-persist} at the same node), each row gives
$\mathfrak L_{ij}\ge10^{-10}(v+g(s+l(s)))+.001ts$. Each of these planes and $\ell_{ij}$ is a lower bound, so
$\mathfrak L_{ij}\ge\max\{\ell_{ij},\text{planes}\}=\ell_{ij}+E_{ij}(s)$.

(b) Take a household of the node of branch $j$, with saving $\sigma$. Its Euler equation reads
$1/c\ge\sum_vQ_{jv}\rho_v(q_j)\sum_f\pi_{vf}/c'_{vf}$, where $\pi_{vf}$ are its job probabilities in regime $v$. This
nested form is identical to the joint harmonic mean over the four child types. So $c$ is at most the
$Q$-weighted harmonic mean over $v$ of $h_v/\rho_v(q_j)$, where $h_v$ is the harmonic mean over jobs in regime
$v$. We keep the inner (job) harmonic mean exact and replace only the outer (regime) harmonic mean by the arithmetic
mean: $c\le\sum_vQ_{jv}h_v/\rho_v(q_j)$. Only the inequality $c\le$ harmonic mean is used, which holds also at a
borrowing constraint; so this step does not need positive saving. Integrate over households. By exact flows the
integral of the job arithmetic means in regime $v$ is $C'_v$, so the integral of $h_v$ is $C'_v-\mathfrak L_{jv}$,
and by (a) at the successor node this is at most $C'_v-\ell_{jv}-E_{jv}(s'_v)$. This is the first claim. With
$C'_v=H_v(q_j)-s'_v$ it becomes
\[
 \sum_vQ_{jv}\frac{s'_v+E_{jv}(s'_v)}{\rho_v(q_j)}\le\sum_vQ_{jv}\frac{H_v(q_j)-\ell_{jv}}{\rho_v(q_j)}-C_j=D_j .
\qedhere\]
\end{proof}

\paragraph{The order of the two harmonic means.} The Euler equation first averages over next quarter's jobs and
then over next quarter's regimes. Only the outer average is replaced by an arithmetic mean. The inner average is
exactly where the job-risk loss sits, and it is kept.

\paragraph{Zero saving.} Households with zero saving have zero mass (Lemma~\ref{A:lem-euler}(a)); in any case
Lemma~\ref{D:lem-jobrisk} uses only the Euler inequality, while Lemma~\ref{D:lem-persist} uses the equality and has
it. At zero excess, $l(0)=0$, so $E_{ij}(0)=\max\{0,\max_t10^{-10}v-\ell_{ij}\}$ and $X_{ij}\ge0$. At zero excess the
Euler room $D_j$ is positive but tiny: at the capital knots it lies in $[1.17011121,\ 1.54325406]\cdot10^{-5}$
(\prog{code/ceiling/previous/proof/knots.cpp}).

\subsection{A household potential}\label{D:sec-potential}

Annex~C used a household potential with coefficients that do not depend on capital
(Section~\ref{C:sec-meanlog}) and a family of drift bounds indexed by the price $\eta$
(Section~\ref{C:sec-same}). Here the coefficients are affine in capital, and the drift bound depends on where
the two branch choices lie inside their bands.

\paragraph{The potential.} The file \prog{code/ceiling/previous/final/potential.txt} gives, at integer assets $0,\dots,200$, ten columns in
units of $10^{-8}$: $V^0_v$ for the four types (order $BU,BE,GU,GE$), $U^0$, and then $V^1_v$, $U^1$. Interpolate
linearly in assets and put
\[
 V_v(k,a)=V^0_v(a)+(k-40)V^1_v(a),\qquad U(k,a)=U^0(a)+(k-40)U^1(a).
\]
For $a\ge200$, $V_v(k,a)=V_v(k,200)+a-200$. The function $U(\cdot,a)$ is zero for $a\le1$ and for $a\ge191$
(\prog{code/ceiling/previous/final/strict.cpp} asserts this for both columns); in between it takes both signs. At the pre-shock node of
quarter $t$ put
\[
 \Pi_t=\int\Big[V_v(k,a)-\sum_wP_{vw}\,R_j(k)\,\frac{U(k,a)}{c_w}\Big]\,d\mu_t(v,a),
\]
where $c_w$ is the consumption the household with previous type $v$ and assets $a$ would choose as type
$w=(j,f)$. $\Pi$ is bounded: for $a>1$, $c_w\ge.01R_j(k)a>.01R_j(k)$, so each $U$-term is at most
$100\max|U|$; and $V_v$ has bounded slopes on $[0,200]$ and slope one beyond, while $\int a\,d\mu=k\le\Kmax$.

\paragraph{The drift bound.} Put $u_j=s_j/w_j(k)\in[0,1]$. The file \prog{code/ceiling/previous/final/upper.txt} has rows
$(h,i,1000\eta,A_{00},A_{01},A_{10},A_{11})$ for the cells $h=1811,\dots,2514$, $i=B,G$ and the thirteen prices
$\eta\in\mathcal T=\{0,\pm.005,\pm.010,\pm.025,\pm.050,\pm.100,\pm.150\}$ of Section~\ref{C:sec-same}; the four
integers are corner values in units of $10^{-10}$ at $(u_B,u_G)=(0,0),(0,1),(1,0),(1,1)$. Let
$\mathcal B^{hi}_\eta(u_B,u_G)$ be their bilinear interpolant, and
\[
 \cD_i=\min_{\eta\in\mathcal T}\Big[\mathcal B^{hi}_\eta(u_B,u_G)-\eta\sum_jQ_{ij}C_j\Big].
\]

\begin{lemma}[A household potential]\label{D:lem-potential}
In every strictly stationary sequential equilibrium of the benchmark, at every pre-shock node,
\[
 \E\big[\Pi_{t+1}-\Pi_t\,\big|\,\text{pre-shock history of quarter }t\big]\le\cD_i .
\]
\end{lemma}

\begin{proof}
\emph{The identity.} A household that has type $w=(j,f)$ in quarter $t$ saves $a^+_w$ and holds it at the pre-shock
node of quarter $t+1$, where capital is $q_j$. Its term in $\Pi_{t+1}$ is
$V_w(q_j,a^+_w)-U(q_j,a^+_w)\sum_{w'}P_{ww'}R_{j'}(q_j)/c'_{w'}$. The sum over $w'$ is already written into
$\Pi_{t+1}$; it is exactly the right side of the household's Euler equation for the saving $a^+_w$, multiplied by
$1/.99$. So the Euler identity is used pathwise inside $\Pi_{t+1}$, in each branch, not merely in expectation.
If $a^+_w>1$, saving is positive and the Euler equation holds with equality, so the term equals
$V_w(q_j,a^+_w)-U(q_j,a^+_w)/(.99c_w)$. If $a^+_w\le1$, $U(q_j,a^+_w)=0$ and the same formula holds trivially.
Because $U$ takes both signs, an Euler inequality would not suffice; the equality is needed, and it is needed only
where $U\ne0$. By exact job flows, given branch $j$ a fraction $P_{vw}/Q_{ij}$ of the households with previous type
$v$ and assets $a$ moves to $w$. Averaging over $j$ with weights $Q_{ij}$ and adding
$\eta\sum_jQ_{ij}C_j=\int\sum_wP_{vw}\eta c_w\,d\mu$, the conditional expected increment of $\Pi$ plus
$\eta\sum_jQ_{ij}C_j$ equals the integral over $\mu_t$ of
\begin{equation}\label{D:eq-increment}
 \sum_wP_{vw}\Big[V_w(q_j,a^+_w)+\eta c_w+\frac{R_j(k)U(k,a)-U(q_j,a^+_w)/.99}{c_w}\Big]-V_v(k,a).
\end{equation}

\emph{One potential for all $\eta$.} $\Pi$ does not depend on $\eta$. So if, for each $\eta$, the integral of
\eqref{D:eq-increment} is at most $\mathcal B^{hi}_\eta(u_B,u_G)$, then the conditional expected increment is at most
$\mathcal B^{hi}_\eta(u_B,u_G)-\eta\sum_jQ_{ij}C_j$ for every $\eta$ at once, and hence at most their minimum
$\cD_i$. This is why the minimum may be taken before any expectation over histories, as in
Lemma~\ref{C:lem-same-population}. Both branches start from the same inherited population $\mu_t$: the term
$\eta\sum_jQ_{ij}C_j$ is the integral over the same households, with the same assets, of their consumption in the
two branches. So one $\eta$, common to both branches, links the saving of both regimes that can follow the
quarter.

\emph{Corners bound the interior.} Freeze the actual population, saving, consumption and prices in
\eqref{D:eq-increment}, and treat only the capital arguments $k,q_B,q_G$ of $V$ and $U$ as variable. Since $V$ and
$U$ are affine in capital, the frozen expression is a sum $\mathcal C_0(k)+\mathcal C_B(q_B)+\mathcal C_G(q_G)$ of
affine functions. The program \prog{code/ceiling/previous/final/grid.py} computes lower endpoint values of $p_j$ on each cell (output
rounded down by 25th powers, then rounded down again after subtracting $H_j$, then lowered by a further $10^{-7}$);
let $\underline p_j(k)$ be their chord. Then $0\le p_j-\underline p_j\le10^{-7}+2\cdot10^{-8}+.0013(.02)^2/8
=1.85\cdot10^{-7}$. Write $q_j=(1-x_j)\underline p_j(k)+x_j(k+b_{hj})$. Each $q_j$ is bilinear in $(k,x_j)$, so the frozen expression is multiaffine in
$(k,x_B,x_G)$ and equals its trilinear interpolation over the eight corners. This is exact affinity, not convexity,
and it holds only because the household data are the same at every corner. The corners need not be equilibria;
at each corner the price and saving enclosures of the cell still apply to the frozen data. Integration over the
population is linear and keeps the property. So the conditional quantity is at most the bilinear interpolation in
$(x_B,x_G)$ of the corner bounds, each maximized over the two endpoints of the capital cell.

\emph{From $x_j$ to $u_j$.} Exactly, $x_j-u_j=\varepsilon(1-x_j)/(k+b_{hj}-p_j)$ with
$\varepsilon=p_j-\underline p_j\in[0,1.85\cdot10^{-7}]$; the chord widths exceed $.16$ and the range of the four corner values
of every row is below $.1$ (both checked by \prog{code/ceiling/previous/final/post.py}), so each partial derivative of the bilinear
interpolant is at most $.1$, and the change of coordinates costs at most $2(.1)(1.85\cdot10^{-7})/.16=2.3125\cdot
10^{-7}$. \prog{code/ceiling/previous/final/post.py} adds $2.5\cdot10^{-7}$ to every entry. The largest range actually met is
$.0448291684$.

\emph{How each corner is certified (computer-assisted).} The program \prog{code/ceiling/previous/final/strict.cpp} bounds the integral of
\eqref{D:eq-increment} at each corner, cell, previous regime and $\eta$, in signed integer arithmetic.
\begin{itemize}
\item \emph{Saving polygons.} For assets $0\le a\le200$, the saving of each type lies in the polygon of
Section~\ref{C:sec-meanlog} (``Enclosing saving''), with the upper side from the lower consumption table and the
lower side from the upper lines; \prog{code/ceiling/previous/final/inputs.py} extends the integer knots from $100$ to $200$ with the same
directed formulas (the argument does not depend on the range, and the lower table covers cash up to $250$). The
program checks that the knots are monotone and that the lower side at $a=200$ is at least $191$.
\item \emph{Edge tests.} Each unit asset strip is cut at integer saving. On each piece, $D+N/c$ with $D,N,c$
affine is affine on lines of constant cash, so its maximum is on the edges; each edge is checked by the quadratic
integer test of Section~\ref{C:sec-meanlog}. Future $V_w$ is rounded up and current $V_v$ down; $U(k,a)R$ is
rounded up, with the larger return if the rounded $U$ is positive and the smaller if negative; $U(q_j,a^+)$ is
rounded down; $\eta c_w$ uses the upper prices if $\eta\ge0$ and the lower prices otherwise; both price corners are
tried in the denominator; divisions round outward.
\item \emph{Distribution bins.} Upper bounds on the conditional distribution functions of inherited assets at the
integer thresholds $n\le20$, given the previous type, come from Section~\ref{C:sec-same} (``Refinement by the lower
tail''). The program gives the mass between thresholds $n-1$ and $n$ to the suffix maximum of the bound from $n$ on,
and the remaining mass to the bound at $20$; since the suffix maximum is nonincreasing, this bounds the mean. Types
are mixed with weights $(.10,.90)$ in $B$ and $(.04,.96)$ in $G$.
\item \emph{Mean assets.} An adjustment $\tau a$ is added before taking suffix maxima, and $\tau$ times the
appropriate end of the cell is subtracted afterwards, using $\int a\,d\mu=k$; any $\tau$ up to the tail cap is
valid, and only the final choice matters.
\item \emph{The tail beyond $200$.} There saving is at least $191$, so both $U$-terms vanish. On $[191,200]$ each
$V_w(q,\cdot)$ has slope between $.15$ and $1$ (the program checks the nine segments at capital $36$ and $51$, and
$V$ is affine in capital); beyond $200$ the slope is one by definition. Saving grows with slope at most $.99R$.
So each branch term grows at slope at most $(1-\eta).99R^++\eta R^*$, with $R^*$ chosen by the sign of $\eta$,
and the current term at slope one. With $\tau$ capped by the resulting slope, the bound at asset $200$ covers the
tail.
\end{itemize}
The table has 18,304 rows and 73,216 corner values. The program \prog{code/ceiling/previous/final/run.sh} regenerates its inputs, checks
them against \prog{code/ceiling/previous/final/data.sha256}, compiles with overflow trapping and compares the output with the stored
table.
\end{proof}

\paragraph{What this rules out.} Two populations with the same capital can save at different rates. The lemma links
today's choices in both branches to tomorrow's asset distribution, and the expected changes of $\Pi$ must average to
zero over time. A sequence of choices that makes $\cD_i$ negative on average cannot occur in a stationary equilibrium,
even if each single choice lies inside its band.

\subsection{The second ceiling}\label{D:sec-ceiling}

\paragraph{The rules.} The reference rule is
$\widehat q^{\,\mathrm{ref}}_j(k)=k\,(k_{*j}/k)^{\alpha_j}$ with $k_*=(36.61,42.46)$ and $\alpha=(.035,.037)$
(Section~\ref{C:sec-setting}). The adjusted rule of this annex is
\[
 \widehat q^{\,\mathrm{adj2}}_j(k)=p_j(k)\,\exp\big(g_j(k)/1000\big),
\]
with $p_j$ the lower predictor (Definition~\ref{C:def-predictor}) and $g_j$ the uniform cubic B-spline of
Section~\ref{C:sec-ceiling}: with $m=\lfloor2(k-36)\rfloor$, $\vartheta=2(k-36)-m$, $\bar\vartheta=1-\vartheta$,
\[
 g_j(k)=\frac{1}{6\cdot10^{7}}\Big(\gamma_{j,m}\bar\vartheta^3+\gamma_{j,m+1}(4-6\vartheta^2+3\vartheta^3)
 +\gamma_{j,m+2}(4-6\bar\vartheta^2+3\bar\vartheta^3)+\gamma_{j,m+3}\vartheta^3\Big),
\]
now with the integers of Table~\ref{D:tab-g}. The rule uses nothing but current capital and the regime. A
double-precision implementation for illustration is \prog{code/ceiling/previous/proof/forecast.py}; the certificate uses directed integer
evaluation.

\begin{table}[ht]
\centering
\caption{Coefficients $\gamma_{j,n}$ of the correction $g_j$ in the adjusted rule of this annex
(\prog{code/ceiling/previous/proof/adjusted.txt}, last two rows).}\label{D:tab-g}
\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{\qquad}rrr@{}}
\toprule
$n$ & $B$ & $G$ & $n$ & $B$ & $G$ & $n$ & $B$ & $G$\\
\midrule
0 & 27195966 & 32500000 & 11 & 7925081 & 1001438 & 22 & 19909429 & 12238307\\
1 & 12195966 & 17500000 & 12 & 13889119 & 3820005 & 23 & 20323179 & 13423726\\
2 & 2664186 & 2500000 & 13 & 19613793 & 9971220 & 24 & 18857804 & 12050969\\
3 & 5632405 & 0 & 14 & 21798221 & 13957586 & 25 & 18213114 & 11168265\\
4 & 4374625 & 883634 & 15 & 21379675 & 12726521 & 26 & 17769665 & 10394987\\
5 & 4186430 & 1723309 & 16 & 20767385 & 13009992 & 27 & 16655866 & 9713977\\
6 & 4261918 & 1224484 & 17 & 22794607 & 15900803 & 28 & 17226834 & 8337669\\
7 & 4647857 & 515135 & 18 & 23085956 & 15960623 & 29 & 15027473 & 7454219\\
8 & 4313754 & 1696452 & 19 & 21761016 & 14900328 & 30 & 15433092 & 6776873\\
9 & 4190469 & 1005470 & 20 & 27939280 & 17725076 & 31 & 3338711 & 5938407\\
10 & 4383120 & 1125362 & 21 & 30174355 & 21231692 & 32 & 0 & 0\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[A second ceiling (computer-assisted)]\label{D:thm-ceiling-two}
In every strictly stationary sequential equilibrium of the benchmark (Definition~\ref{A:def-equilibrium}):
\begin{enumerate}
\item the reference rule has long-run root mean square log error, bias included, of at most \ceilfit\ppm;
\item the adjusted rule $\widehat q^{\,\mathrm{adj2}}$ of Table~\ref{D:tab-g}, which uses only capital and the
regime, has long-run root mean square log error, bias included, of at most \ceiladjtwo\ppm.
\end{enumerate}
Both bounds hold for the stationary law, and almost surely for the upper limit of the time root mean square.
\end{theorem}

These are fixed values of this annex. Before rounding up they are about $1{,}423.70$ and $1{,}143.20$ ppm
($1{,}423.7021$ and $1{,}143.1990$, each rounded up at the fourth decimal). A ceiling on the root mean square error is not a
bound on the error in each quarter, and the two ceilings alone do not rank the errors of the two rules. The adjusted
rule is a different rule from the reference rule; its ceiling must not be compared with the \believed{} reported for
fitted rules without saying so.

\paragraph{The test function.} For $r>0$ let $\phi_r(x)=r/2-(r-x)_+^2/(2r)$; it is nondecreasing, concave and
continuously differentiable, with $0\le\phi_r'\le1$ for $x\ge0$ and $|\phi_r''|\le1/r$ where defined.

\begin{definition}[The test function]\label{D:def-W}
For $i=B,G$, capital $k$ and two continuation variables $x,y$, let
\[
 W_i(k,x,y)=\omega_{0i}(k)+\omega_{1i}(k)\,x+\omega_{2i}(k)\,\phi_{.29}(x)+\omega_{3i}(k)\,y
 +\omega_{4i}(k)\min(x,.11y)+\omega_{5i}(k)\,\phi_{.14}(x),
\]
where each $\omega_{ni}$ is a uniform cubic B-spline in $k$ with density $d$ (knots spaced $1/d$ from $36$; the
formula above with $2$ replaced by $d$ and $15d+3$ coefficients), with integer coefficients at scale $10^7$ given in
the witness file \prog{code/ceiling/previous/proof/adjusted.txt} ($d=2$) or \prog{code/ceiling/previous/proof/fitted.txt} ($d=1$), rows $\omega_{0B},\omega_{0G},
\omega_{1B},\dots,\omega_{5G}$ after the first row. The coefficients of $\omega_1,\omega_2,\omega_4,\omega_5$ are
nonnegative; $\omega_0$ and $\omega_3$ may have either sign.
\end{definition}

So $W_i$ is nondecreasing in $x$: $\phi_r'\ge0$, $\min(x,.11y)$ is nondecreasing in $x$, and the multiplying
splines are nonnegative. It need not increase in $y$, because the second continuation variable is known exactly
(Lemma~\ref{D:lem-next} below). The first row of each witness file gives $d$ and $10^7f$:
$f=207.6361953$ for the adjusted rule and $f=352.1786103$ for the reference rule. (The witness files were proposed
by the floating-point search; the reference-rule file has two zero rows in place of $g$.)

\paragraph{The two continuation variables.} At a pre-shock node with previous regime $i$ put
\[
 \Xbar=\sum_jQ_{ij}X_{ij},\qquad \Ybar=\sum_jQ_{ij}\lambda_{ij}(s_j+y_j),
\]
with $X_{ij}$ of Lemma~\ref{D:lem-jobrisk}, $y_j$ the continuation variable of the node of branch $j$, and
$\lambda_{ii}=.96$, $\lambda_{i,1-i}=.8$.

\begin{lemma}[Two continuation variables]\label{D:lem-next}
In branch $j$ the next pre-shock node has previous regime $j$, capital $q_j$, $\Xbar'\le D_j$ and $\Ybar'=y_j$.
Hence $W_j(q_j,\Xbar',\Ybar')\le W_j(q_j,D_j,y_j)$.
\end{lemma}

\begin{proof}
$\Xbar'=\sum_vQ_{jv}X'_{jv}\le D_j$ by Lemma~\ref{D:lem-jobrisk}(b). $\Ybar'=\sum_vQ_{jv}\lambda_{jv}(s'_v+y'_v)
=.84Z'_j+.10Z'_{1-j}=y_j$ by the definition of $y$. Monotonicity of $W_j$ in $x$ gives the inequality.
These statements hold conditionally on the whole public history and leave the individual successor choices free.
\end{proof}

\paragraph{The deterministic test.} For a rule $\widehat q$ let $r_j=1000\log(q_j/\widehat q_j(k))$. Call
$(h,i,k,s_B,s_G,y_B,y_G)$ \emph{admissible} if $k$ lies in cell $h\in\{1811,\dots,2514\}$, $i\in\{B,G\}$, and for
$j=B,G$
\[
 0\le s_j\le S_j,\qquad l(s_j)\le y_j\le Y^+_j(s_j).
\]
In terms of these, $q_j=p_j(k)+s_j$, $C_j=H_j(k)-s_j$, $D_j=A_j(q_j)-C_j$, $u_j=s_j/w_j(k)$, and $X_{ij}$, $\Xbar$,
$\Ybar$, $\cD_i$ are as above. Suppose that for a constant $f\ge0$ and numbers $m_B,m_G$
\begin{equation}\label{D:eq-test}
 f\,\cD_i+\sum_jQ_{ij}\big[r_j^2+W_j(q_j,D_j,y_j)\big]-W_i(k,\Xbar,\Ybar)\le m_i
\end{equation}
at every admissible point.

\begin{proposition}[From the test to a stationary ceiling]\label{D:prop-reduction}
If \eqref{D:eq-test} holds, then in every strictly stationary sequential equilibrium of the benchmark the stationary
mean of $r^2$ is at most $(m_B+m_G)/2$, and so is the upper limit of its time mean, almost surely. The root mean
square error of the rule is therefore at most $1000\sqrt{(m_B+m_G)/2}$ ppm.
\end{proposition}

\begin{proof}
\emph{The realized point is admissible.} At the pre-shock node of quarter $t$, Lemma~\ref{C:lem-range} gives
$0\le s_j\le w_j$; Lemma~\ref{D:lem-credit} gives $y_j\le Y^+_j(s_j)$; Lemma~\ref{D:lem-persist} gives
$y_j\ge l(s_j)$ and $s_j\le S_j$. The planes $E_{ij}$ use the rounded $l$, as in Lemma~\ref{D:lem-jobrisk}.

\emph{One step.} Let $\Phi_t=W_{i_t}(K_t,\Xbar_t,\Ybar_t)+f\,\Pi_t$, a function of the pre-shock history. It is
bounded: the splines are bounded, $0\le\Xbar<.45$, $0\le\Ybar\le.96\max_j\bar Z_j<5$ by Lemma~\ref{D:lem-credit}, and
$\Pi$ is bounded (Section~\ref{D:sec-potential}). By Lemma~\ref{D:lem-next}, Lemma~\ref{D:lem-potential} and $f\ge0$,
\[
 \E[\Phi_{t+1}-\Phi_t\mid\text{pre-shock}]\le\sum_jQ_{ij}W_j(q_j,D_j,y_j)-W_i(k,\Xbar,\Ybar)+f\,\cD_i .
\]
Also $\E[r_t^2\mid\text{pre-shock}]=\sum_jQ_{ij}r_j^2$. With \eqref{D:eq-test},
$b_t=m_{i_t}-\E[r_t^2\mid\text{pre-shock}]$ dominates the conditional expected change of the bounded function
$\Phi$.

\emph{Averaging.} Lemma~\ref{C:lem-telescope} gives $\E b_t\ge0$, so $\E r_t^2\le\E m_{i_t}=(m_B+m_G)/2$, since the
previous regime is $B$ or $G$ with probability $\tfrac12$ each. For the time mean, the same lemma gives
$\liminf_N\frac1N\sum_{t<N}b_t\ge0$ almost surely; $r_t^2-\E[r_t^2\mid\text{pre-shock}]$ are bounded martingale
differences ($|r|<45$ on the admissible set), whose mean tends to zero; and the frequency of each previous regime
tends to $\tfrac12$. Here $m_G$ is negative for both rules; the frequencies enter as limits, not as bounds, so this
is harmless. Hence the upper limit of the time mean of $r_t^2$ is at most $(m_B+m_G)/2$ almost surely. Neither part
uses ergodicity of the population.
\end{proof}

This is the argument of Proposition~\ref{C:prop-reduction}, with the function $W$ in place of the potentials and
multipliers used there. Why the pre-shock state? Both branch choices come from the same inherited population. The
nonlinear test applies to their conditional average before either branch is selected. The term $\min(x,.11y)$
prices a joint restriction that would disappear if the two continuation bounds were checked separately.

The rest of this section proves \eqref{D:eq-test} for both rules with the values of Table~\ref{D:tab-result}.

\paragraph{Witness checks.} The program \prog{code/ceiling/previous/proof/check.cpp} reads each witness and checks $0\le f\le500$, the signs
of Definition~\ref{D:def-W}, and bounds on the absolute value, first derivative and second derivative of every
spline. They follow from the largest absolute coefficient, and the largest first and second differences times $d$
and $d^2$, because the lower-degree spline bases are nonnegative and sum to one:
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
 & $\omega_0$ & $\omega_1$ & $\omega_2$ & $\omega_3$ & $\omega_4$ & $\omega_5$ & $g$\\
\midrule
value & 6001 & 4001 & 4001 & 33 & 401 & 3001 & 7\\
slope & 391 & 901 & 901 & 16 & 161 & 801 & 4\\
curvature & 241 & 1201 & 1201 & 16 & 221 & 1201 & 6\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Finite maximization.} Split each cell into $n_k$ capital intervals of length $\delta=1/(50n_k)$. At each
capital endpoint, replace $w_j$ in $S_j$ by the enlarged cap $w_j+.05\delta$ and round the resulting value up at
$10^{-13}$. Since $0<w_j'<.05$, the saving values feasible at any interior capital are feasible at both endpoints of
its interval. The left side of \eqref{D:eq-test} is extended algebraically to the endpoints, even where $u_j$ slightly
exceeds one ($u_j\le1+.05\delta/.16\le1.0008$); the economic statement Lemma~\ref{D:lem-potential} is needed only on
the true domain. At each endpoint:
\begin{itemize}
\item \emph{Saving vertices.} The interval $[0,S_j]$ is split into $n_s$ parts. Each vertex is labelled by the active
line of $l$, the active job-loss line (or zero), the active part of $Y^+_j$, and the side of $.11Y^+_j$ relative to
$D_j$. Where neighboring labels differ, bisection inserts a pair of vertices at most $10^{-11}$ apart across the
change, until every neighboring pair agrees or is that close.
\item \emph{The current minimum.} For fixed savings, $-\omega_{4i}\min(\Xbar,.11\Ybar)=\max\{-\omega_{4i}\Xbar,
-.11\omega_{4i}\Ybar\}$. For each of the two linear choices the expression separates into a part for branch $B$ and a
part for branch $G$; the program uses the same choice in both branches and takes the larger of the two sums. This is
exact.
\item \emph{Heights.} For each branch and choice, the dependence on $y_j$ is piecewise linear with one possible kink at
$D_j/.11$. The program evaluates the two limits $l(s_j)$ and $Y^+_j(s_j)$ and the kink clipped to the interval; the
maximum over these three is exact. At a rounded cap the upper limit is replaced by $\max\{l,Y^+_j\}$.
\item \emph{Rectangles and the drift term.} For each pair of neighboring vertices in $s_B$ and in $s_G$ (a rectangle),
and for each $\eta$, the program computes the maximum over the four corners of the score including
$f[\mathcal B^{hi}_\eta(u_B,u_G)-\eta\sum_jQ_{ij}C_j]$, and then the least of these thirteen maxima: one $\eta$ per
rectangle. The order matters. Choosing a different minimizing $\eta$ at each corner could miss an interior maximum.
The program stops testing planes on a rectangle once one plane bounds all four corners by the running maximum.
\end{itemize}
The mesh maximum for previous regime $i$ is the largest value over rectangles, capital endpoints and cells. The
program also checks, at every vertex, $|r|<45$, $0\le X_{ij}<.45$, $0<D_j<.45$, $.11\,l(s_j)\le D_j$, and at zero
saving $0<D_j<.00002$. (An unused penalty field of the program's input is zero in both runs.)

\paragraph{Directed arithmetic.} All quantities are intervals with endpoints signed integers at scale $10^{13}$;
products use 128-bit integers and divisions round outward. Output at integer capitals is bracketed by 25th powers
(\prog{code/ceiling/previous/proof/generate.py}). For $k=n(1+t)$, $0\le t\le1/35$, the factor $(1+t)^{.36}$ is a degree-nine binomial sum
with remainder at most $(1/35)^{10}/(1-1/35)$. For a logarithm the program uses $\zeta=(a-b)/(a+b)$, $|\zeta|\le1/5$,
and the odd series through degree $21$, with tail at most $2(1/5)^{23}/[23(1-1/25)]$. Each remainder is below one unit
and is charged a full unit in both directions. Spline evaluations are checked to stay within one knot interval. The
integers $a_n,b_n$ of Lemma~\ref{D:lem-persist} are computed exactly by \prog{code/ceiling/previous/proof/generate.py}, which also reads and
checks the indices of \prog{code/ceiling/previous/prior/lower/improved.csv}, \prog{code/ceiling/previous/credit/tilt.csv}, \prog{code/ceiling/previous/losses/gain_loss.txt} and
\prog{code/ceiling/previous/final/upper.txt}.

\paragraph{From the mesh to the continuum.} Two lemmas cover the gaps. Both use the chord inequality: a function on
an interval of length $\Delta$ whose second derivative is at least $-\mathcal K$ (with absolutely continuous first
derivative) exceeds its chord by at most $\mathcal K\Delta^2/8$. Write $\Psi_\eta$ for the left side of
\eqref{D:eq-test} with $\cD_i$ replaced by the single plane $\mathcal B^{hi}_\eta-\eta\sum_jQ_{ij}C_j$.

\begin{lemma}[Interpolation in saving]\label{D:lem-interp-saving}
Fix a capital endpoint. Let a rectangle of the mesh have the plane $\eta$ chosen by the program. Then at every
admissible point whose savings lie in the rectangle, $\Psi_\eta$ is at most the rectangle's value plus
\begin{equation}\label{D:eq-allow-s}
 61000\,(.37/n_s)^2/8+.0002 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Matching segments.} Suppose the labels at the two ends of a side agree. Then $l$ equals its common active line
on the segment ($l$ is a maximum of affine functions, so it lies above that line and below its chord, which is the
line). The job-loss term $E$ is a maximum of affine functions once $l$ is affine, so it equals its common active line.
$Y^+_j$ is a minimum of two affine functions and equals its active one. Since $\partial D_j/\partial s_j=1+A_j'>1$ and
$Y^+_j$ is nonincreasing, the sign of $D_j-.11Y^+_j$ changes at most once, so agreeing labels fix it. Also
$.11\,l\le D_j$, because $l(0)=0$ and all slopes of $l$ are below $5$.

\emph{Strips.} At each end of a side mark the heights $l$, $Y^+_j$ and the clipped $D_j/.11$ between them. Connect
like heights by chords, and interpolate at fixed proportion within each of the two strips. The strip boundaries are
chords of $l$, of $Y^+_j$ and of the clipped $D_j/.11$, not $D_j/.11$ itself; so every path is affine, and every
feasible interior height lies on such a path. On a path, $|y_s|\le80$: the upper slope is at most $1+1/.013<78$, the
lower below $5$, the middle at most $1.054/.11<10$ or an endpoint slope. At the rounded cap the same argument applies
with $\max\{l,Y^+_j\}$.

\emph{Terms.} Along affine paths, $\Xbar$ and $\Ybar$ are affine, and $-W_i(k,\cdot,\cdot)$ is convex at fixed $k$
($-\phi_r$ and $-\min$ are convex and their coefficients are nonnegative); so it lies below its chord and needs no
charge. The squared error is convex in saving: $(r^2)''=2000(1000-r)/q^2>0$. The plane is affine in each $s_j$ at
fixed $k$, and bilinear in $(s_B,s_G)$, so its bilinear interpolation is exact. In the future term
$\omega_{4j}\min(D_j,.11y_j)$, on the lower strip the minimum is at most $.11y_j$ and on the upper strip at most
$D_j$; each branch agrees with the minimum at both ends of the path. With $D_s<1.054$, $|D_{ss}|<.001$, $|y_s|\le80$ and
$|(.11y)_s|<9$, the product rule $|(bc)''|\le|b''c|+2|b'c'|+|bc''|$ bounds the negative curvature of the future
terms per unit branch weight by
\[
 241+3\times2{,}503.8+47{,}075.2+2{,}640+3{,}020.0\le60{,}487.6<61{,}000
\]
($\omega_0$; the three products $\omega_1x$, $\omega_2\phi$, $\omega_5\phi$; the terms in $\phi''$; $\omega_3y$;
$\omega_4\min$). The program \prog{code/ceiling/previous/proof/calculus.py} checks this in rational arithmetic and prints $60{,}488$
rounded up. Apply the chord inequality first in $s_B$, then in $s_G$, with the one plane $\eta$ of the rectangle; the
branch weights $Q_{ij}$ sum to one. The mesh spacing is at most $.37/n_s$, because the rounded cap is below $.37$ by
far more than a mesh unit.

\emph{Ties and tiny segments.} The checked interval widths are at most $10^{-10}$ for the loss and the cap and
$2\cdot10^{-10}$ for the comparison with $D$. A common loss line misses the true chord by at most $10^{-10}$; the cap
is within $3\cdot10^{-10}$ of its line; projecting an interpolated height costs at most $6\cdot10^{-10}$; a near tie
in the future minimum costs at most $401\cdot10^{-9}$. On a segment of length at most $10^{-11}$ with differing
labels, project onto the nearer end, moving saving by at most $10^{-11}$ and height by at most $80$ times that. With
score slopes below $10^5$ in saving and $10^3$ in height, $|X_s|<1.21$, and a current slope in $x$ below $12{,}000$,
these costs total about $4\cdot10^{-6}$ per coordinate, within the reserve $.0002$.
\end{proof}

\begin{lemma}[Interpolation in capital]\label{D:lem-interp-stock}
Fix $s_B,s_G,y_B,y_G$ admissible at an interior capital of an interval of length $\delta$. Let $\eta_0,\eta_1$ be
planes for which $\Psi_{\eta_0}$ at the left endpoint and $\Psi_{\eta_1}$ at the right endpoint are bounded by the
mesh maximum plus \eqref{D:eq-allow-s}. Then $\min(\Psi_{\eta_0},\Psi_{\eta_1})$ at the interior point exceeds that
bound by at most
\begin{equation}\label{D:eq-allow-k}
 5300\,\delta^2/8+.001(401)\,\delta/2+.074\,f\,\delta/4 .
\end{equation}
\end{lemma}

\begin{proof}
The same savings and heights are admissible at both endpoints (enlarged caps), and $\kappa,\gamma,l,Y^+_j$ do not
depend on capital within a cell.

\emph{Derivative bounds.} Besides the range bounds of Section~\ref{D:sec-setup}: at zero saving the program checks
$0<D_j<.00002$ at the capital knots; by the chain rule $|D_{kk}|\le.001+.054(.0013)+.0005<.0017$, so on the whole range
$D_j$ at zero saving oscillates by less than $.00002+.0017(.02)^2/8=.000020085<.0000201$. A one-sided step of $.15$
inside the range and Taylor's formula give $|D_k|\le.0000201/.15+.0017(.15)/2$ at zero saving, and changing $s$ adds at
most $.001(.37)$; so $|D_k|<.001$. The numerator of $X_{ij}$ does not depend on capital, so with $X<.45$,
$|X_k|<.45(.0008)/.99<.0004$ and $|X_{kk}|<.00002$. For $u=s/w$: $w>.16$, $|w'|<.05$, $u\le1.0008$, so $|u'|<.32$ and
$|u''|<.22$. The range of the four corner values of every row of \prog{code/ceiling/previous/final/upper.txt} is at most $.0448291684<.045$,
so each partial derivative of $\mathcal B$ is at most $.046$ and the mixed one at most $.09$. Finally $|r_j|<45$ and
$|r_j''|<8$.

\emph{Smooth parts.} For fixed smooth branches, the negative curvature in $k$ is at most: future and current bundles of
spline terms, each at most $2{,}273.4$ ($\omega_0$ 241.5; three products $3\times609.7$; $\phi''$ terms .04;
$\omega_3y$ 80.1; $\omega_4\min$ 122.7); the squared error $2\times45\times8=720$; the drift plane with $f\le500$, $19.4$.
The total is $5{,}286.2<5{,}300$ (checked in rational arithmetic by \prog{code/ceiling/previous/proof/calculus.py}, which prints $5{,}287$
rounded up). This is a thin margin. The curvature charge is $5300\,\delta^2/8$.

\emph{Branch changes.} The current $-\omega_{4i}\min$ is a maximum of two smooth branches; use the branch active at the
interior point, which lies below its chord plus curvature and hence below the chord of the maximum. For the future
$\omega_{4j}\min(D_j(k),c)$ with $c=.11y_j$ constant in $k$: if $D_j\le c$ at one end and $D_j\ge c$ at the other, then
at fraction $t$, $\min(D_j,c)\le(1-t)D_j+tc$, and $D_j$ moves by at most $.001\,t\delta$; this exceeds the chord of the
endpoint minima by at most $.001\,\delta\,t(1-t)\le.001\delta/4$. The charge $401(.001)\delta/2$ is twice this; the
extra covers the variation of $\omega_{4j}$ itself, a term of order $10^{-7}\delta$.

\emph{Two planes.} Before the factor $f$, the stock derivative of each plane is below
\[
 2(.045)(1.004)(.32)+.15(.048)<.037 .
\] If $\Psi_{\eta_0}$ and $\Psi_{\eta_1}$ have chords $c_0,c_1$, then
$c_0(t)-\bar c(t)=ta$ and $c_1(t)-\bar c(t)=(1-t)b$, where $\bar c$ is the chord of the two endpoint
values used, and $a+b\le.074f\delta$ is the difference of slopes. If $a<0$ or $b<0$, one of the two chords lies
below $\bar c$ and there is nothing to charge. Otherwise
\[
 \min(ta,(1-t)b)\le t(1-t)(a+b)\le.074f\delta/4 .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D:thm-ceiling-two}]
At an admissible point with capital in an interval of the mesh, $f\cD_i$ is at most $f$ times either plane, so the left
side of \eqref{D:eq-test} is at most $\min(\Psi_{\eta_0},\Psi_{\eta_1})$. By Lemma~\ref{D:lem-interp-saving} at both
endpoints and Lemma~\ref{D:lem-interp-stock} in between, it is at most the mesh maximum plus \eqref{D:eq-allow-s} plus
\eqref{D:eq-allow-k}. So \eqref{D:eq-test} holds with $m_i$ equal to this sum. Proposition~\ref{D:prop-reduction}
completes the proof; the values are in Table~\ref{D:tab-result}.
\end{proof}

\begin{table}[ht]
\centering
\caption{The certified values. Scaled entries are in units of $10^{-13}$ of a squared thousandth of a log unit
(\prog{code/ceiling/previous/proof/adjusted.out}, \prog{code/ceiling/previous/proof/fitted.out}).}\label{D:tab-result}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
 & Adjusted rule & Reference rule\\
\midrule
$(n_k,n_s)$ & $(12,320)$ & $(8,224)$\\
$f$ & $207.6361953$ & $352.1786103$\\
Mesh maximum, previous regime $B$ & 33173590709733 & 97408639666696\\
Mesh maximum, previous regime $G$ & $-7414923385622$ & $-57708773006678$\\
Capital allowance \eqref{D:eq-allow-k} & 85765604663 & 209301357264\\
Saving allowance \eqref{D:eq-allow-s} & 103939697266 & 210040198502\\
Scaled upper bound on mean $r^2$ & 13069038963985 & 20269274885775\\
\midrule
Mean squared error, squared ppm & 1,306,903.90 & 2,026,927.49\\
Root mean square error before rounding, ppm & 1,143.20 & 1,423.70\\
\textbf{Ceiling, ppm} & \textbf{\ceiladjtwo} & \textbf{\ceilfit}\\
Slack to the squared ceiling, squared ppm & 1,832.10 & 848.51\\
\bottomrule
\end{tabular}
\end{table}

The scaled upper bound is the average of the two mesh maxima, rounded up, plus both allowances. A mesh maximum may be
negative, because the test contains differences of signed functions; only the average enters. The maxima occur at
cells $1851$ and $1835$ for the adjusted rule and $2220$ and $2455$ for the reference rule. Multiplying by $10^{-7}$
gives squared ppm: $1{,}306{,}903.8963985$ and $2{,}026{,}927.4885775$, below $1{,}144^2=1{,}308{,}736$ and
$1{,}424^2=2{,}027{,}776$ by $1{,}832.1036015$ and $848.5114225$, and above $1{,}143^2$ and $1{,}423^2$. The program
\prog{code/ceiling/previous/proof/run.sh} recompiles the checker with overflow trapping, runs both witnesses and compares the transcripts;
\prog{code/ceiling/previous/proof/summary.py} rechecks the allowances, the averages and the ceilings in exact arithmetic.

\paragraph{Thin margins.} We state them openly. The row inequality \eqref{D:eq-row}: smallest slack $2.15\cdot10^{-5}$,
and it needs the tail bound of Lemma~\ref{A:lem-tails}(c). The intercept of Lemma~\ref{D:lem-persist}: $8.11\cdot10^{-6}$.
The factor $.8$ is tight on switches. The capital curvature: $5{,}286.2$ against $5{,}300$. The saving curvature:
$60{,}487.6$ against $61{,}000$. The corner range $.0448291684$ against $.045$. The change of coordinates
$2.3125\cdot10^{-7}$ against $2.5\cdot10^{-7}$. The headline slacks: $1{,}832.10$ and $848.51$ squared ppm.

\subsection{What this annex does not contain}\label{D:sec-not}

The replication-package folder of this annex also contains a construction that is meant to show what aggregate
tests of the kind used here cannot certify (\prog{code/ceiling/previous/final_barrier/}, with two earlier variants in \prog{code/ceiling/previous/barrier/} and
\prog{code/ceiling/previous/revised_barrier/}). It is not part of any proof here and is not used. Nothing about it, in particular no
statement about what these tests can or cannot certify, is claimed as a result of this paper. The same holds for the illustration in
\prog{code/ceiling/previous/resets/PROOF.md} that refers to an earlier constructed process, for the saving corollary at the end of
\prog{code/ceiling/previous/credit/PROOF.md}, for the static loss rows of \prog{code/ceiling/previous/losses/loss.txt}, for the alternative tables in
\prog{code/ceiling/previous/weighted/} and \prog{code/ceiling/previous/revised/}, and for everything in \prog{code/ceiling/previous/prior/appendices/} other than the two facts of
Lemma~\ref{D:lem-facts}.

\providecommand{\HM}{\operatorname{HM}}
\providecommand{\avg}[1]{\langle #1\rangle}
\providecommand{\cB}{\mathcal B}
\providecommand{\cS}{\mathcal S}
\providecommand{\cP}{\mathcal P}

\section{Upper bounds III: charging job risk and wealth changes to the same households}\label{E:sec}

This annex proves Theorem~\ref{E:thm-ceiling-three}. An explicit forecast of next capital that uses only current
capital and the current regime has long-run root mean square log error, bias included, of at most \ceiladj\ppm{}
($\ceiladjexact$). The bound holds in every strictly stationary sequential equilibrium of the benchmark
(Definition~\ref{A:def-equilibrium}). In this class the public state may include the population and the whole
contingent tree of future capital, and productivity is the only new aggregate shock. Such equilibria exist
(Theorem~\ref{A:thm-existence}). Uniqueness is not proved. Nor is the existence of an equilibrium that is a
function of the regime and the wealth distribution alone. The results below need neither: they hold at the
actual histories of any equilibrium in the class.

The rule of this annex is a different rule from the reference rule; the reference rule keeps the ceiling of
Annex~D, \ceilfit\ppm{} (Theorem~\ref{D:thm-ceiling-two}). The new rule is also different from the adjusted rules
of Annexes~C and~D. Its ceiling must not be compared with the \believed{} reported in the literature for a fitted
log-linear rule without saying so. No lower bound on the error of the new rule is proved.

Several steps end in an exact finite computation. We call them computer-assisted and say, at each place, what the
program checks and in which arithmetic. Program paths are relative to the root of this paper's replication package; the computations of this annex are in the folder \prog{code/ceiling/}. The files of the computations of Annex~D lie in its subfolder \prog{code/ceiling/previous/}. A floating-point search (folder \prog{code/ceiling/search/}) proposed the coefficients of the rule and of the
proof functions. That search is not part of any proof; the programs check the proposed numbers.

\subsection{What is new relative to Annex D}\label{E:sec-new}

Annex~D proves a ceiling by a one-step test, \eqref{D:eq-test}, that combines three restrictions: a cost of
future saving, the loss that uninsured job risk imposes on consumption, and a restriction on how the household
distribution can change. This annex sharpens each of them in one way.

\paragraph{The cost of uncertainty about the regime is kept.} A household's Euler equation takes two harmonic means
in a row: first over next quarter's job outcomes, then over next quarter's regimes. Annex~D keeps the first (that
is the job-risk loss of Lemma~\ref{D:lem-jobrisk}) but bounds the second by the arithmetic mean, and so discards
it. The gap between the two means is positive whenever the two regimes leave households with different room to
consume. When saving is high in one branch and low in the other, this gap forces the consumption of the
preceding quarter down. Lemma~\ref{E:lem-regime} keeps the gap. It is a second harmonic mean, taken over regimes.

\paragraph{The whole excess job loss is charged.} Annex~D uses the job-risk loss only through its lower bound, the
floor $\ell_{ij}$ plus a plane $E_{ij}$ in saving. The actual loss can be larger. Here the excess $m$ of the actual
loss over that lower bound enters the test with its full weight. It appears twice: it raises the cost of regime
uncertainty (Lemma~\ref{E:lem-regime}), and it can be traded against the change in the household distribution
(Lemma~\ref{E:lem-quadratic}). The excess is not observed. Lemma~\ref{E:lem-eliminate} removes it by an exact
maximization over all $m\ge0$.

\paragraph{Job risk and wealth changes are charged to the same households.} Annex~D bounds the expected change of a
household potential with coefficients affine in capital (Lemma~\ref{D:lem-potential}). Here the coefficients are
quadratic in capital, and one potential serves for two families of bounds. The first family prices aggregate
consumption in both regimes, as in Annex~D. The second family also charges the job-risk loss of the households
whose saving choices change the distribution. The job loss and the change of wealth then come from the same
households with the same inherited assets. A bound that treated them separately could, in effect, use one
population for the job loss and another for the saving. Both families bound the same quantity, so the minimum
over all of them can be taken at each history.

The rest of the structure is that of Annex~D: two continuation variables summarize the future, a test function $W$
prices them, and a deterministic inequality on a finite mesh, with interpolation allowances, yields the ceiling.

\subsection{Setting and the results of Annexes C and D that are used}\label{E:sec-setting}

\paragraph{Timing and prices.} We use the notation of Annex~C (Section~\ref{C:sec-setting}). At the pre-shock node
of a quarter the previous regime $i$, the capital $k$ and the population $\mu$ over pairs $(v,a)$ of previous
joint type and inherited assets are known. Today's regime is $j$ with probability $Q_{ij}$, where $Q_{ii}=7/8$.
A household of previous type $v$ moves to the joint type $w=(j,e)$ ($e=0$ unemployed, $e=1$ employed) with
probability $P_{vw}$: this is $Q_{ij}$ times the exact conditional job-flow probability. In branch $j$ the
households choose assets whose mean is next capital $q_j$; because the public state includes the contingent tree,
$q_j$ and every other quantity of branch $j$ are known at the pre-shock node. With
$Y_j(k)=z_jk^{.36}L_j^{.64}$, $z=(.99,1.01)$ and $L=(1,16/15)$,
\[
 F_j(k)=.975k+Y_j(k),\qquad R_j=F_j',\qquad \rho_j=.99R_j,\qquad C_j=F_j(k)-q_j .
\]
For a family $b_B,b_G$ of branch quantities write $\avg{b}=\avg{b_j}=\sum_jQ_{ij}b_j$, with $i$ the previous regime.

\paragraph{Lower predictor and saving coordinates.} Let $H_j$ and $p_j=F_j-H_j$ be the polynomial and the lower
predictor of Definition~\ref{C:def-predictor}. On $[36,51]$,
\begin{gather*}
 .039<H_j'<.048,\qquad |H_j''|<.0005,\qquad .95<p_j'<1,\\
 |p_j''|<.0013,\qquad .99<\rho_j<1.004,\qquad |\rho_j'|<.0008;
\end{gather*}
these are the range bounds proved in rational arithmetic in the proof of Theorem~\ref{C:thm-ceiling-one}. In
particular $H_j$ is increasing and $\rho_j$ is decreasing. By Lemma~\ref{C:lem-range}, $36.23<k\le50.30$. Choose
the cell $h\in\{1811,\dots,2514\}$ with $k\in[h/50,(h+1)/50]$ (at a shared endpoint either cell may be used), and
let $b_{hj}$ be the increments of that lemma (columns 3 and 4 of row $h$ of \prog{code/ceiling/previous/prior/lower/improved.csv},
divided by $10^6$). Put
\[
 s_j=q_j-p_j(k)=H_j(k)-C_j,\qquad w_j(k)=k+b_{hj}-p_j(k),\qquad u_j=s_j/w_j(k).
\]
Lemma~\ref{C:lem-range} gives $0\le s_j\le w_j$. Since $w_j'=1-p_j'\in(0,.05)$, the width $w_j$ increases with $k$,
and at fixed saving the normalized coordinate $u_j$ decreases with $k$.

\paragraph{Continuation (Lemmas~\ref{D:lem-credit} and~\ref{D:lem-persist}).} At a realized node let $Z=s+y$ with
$y=.84Z'_j+.10Z'_{1-j}$, where $Z'$ refers to the two branches of the next quarter; $Z$ is the bounded solution
obtained by iteration from zero. The coefficients are $Q_{jv}\nu_{jv}$ with $\nu=.96$ on a repeat of the regime
and $\nu=.80$ on a switch. (Annex~D writes $\lambda$ for these weights; here $\lambda$ indexes the joint tables of
Section~\ref{E:sec-household}, so we write $\nu$. Annex~D's $\nu_j$, the employed earnings, does not appear in this
annex.) Lemma~\ref{D:lem-credit} gives $s+\gamma_{hj}Z\le\kappa_{hj}$ for the constants
$(\kappa_{hj},\gamma_{hj})$ of Annex~D, read from \prog{code/ceiling/previous/credit/tilt.csv} at scale $10^8$, with
$\gamma_{hj}\ge.013$, and hence
\[
 y_j\le Y^+_j(s_j)=\min\{\bar y_j,\ (\kappa_{hj}-s_j)/\gamma_{hj}-s_j\},\qquad \bar y=(4.33982,\,4.15778).
\]
Lemma~\ref{D:lem-persist} (the reverse Euler restriction) gives $y_j\ge l(s_j)$ with
$l(s)=\max_{0\le n\le13}(a_ns-b_n)$, where $a_0=b_0=0$,
\[
 a_{n+1}=.8(1.02762)(1+a_n),\qquad b_{n+1}=.8\big[.03853(1+a_n)+b_n\big],
\]
and $a_n$ is rounded down and $b_n$ up at $10^{-13}$ after the exact recursion. Thus $l(0)=0$, $l\ge0$, $l$ is
convex, and its slopes are at most $a_{13}<4.26<5$. The two restrictions together cap saving:
\[
 s_j\le S_j=\min\Big\{w_j,\ \min_{0\le n\le13}\frac{\kappa_{hj}+\gamma_{hj}b_n}{1+\gamma_{hj}(1+a_n)}\Big\}.
\]
The proof of Lemma~\ref{D:lem-persist} uses the two household facts of Lemma~\ref{D:lem-facts} (a bound on
consumption by human wealth, and a computer-assisted bound on the ratio of employed to unemployed consumption).
Through $l$ and $S_j$ this annex inherits both facts.

\paragraph{Job risk (Lemma~\ref{D:lem-jobrisk}).} For a household of previous type $v$ and a regime $j$, take the
arithmetic mean of its consumption over the two job outcomes minus their harmonic mean, both at the actual
conditional job probabilities. Let $L_{ij}$ be the population average of this gap. Lemma~\ref{D:lem-jobrisk}
gives $L_{ij}\ge\ell_{ij}+E_{ij}(s_j)$, where
\[
 \ell=10^{-9}\begin{pmatrix}54826&18563\\63790&19292\end{pmatrix},\qquad
 E_{ij}(s)=\max\Big\{0,\ \max_{(t,v,g)}\big[10^{-10}\big(v+g\,(s+l(s))\big)+.001\,ts-\ell_{ij}\big]\Big\},
\]
and the maximum runs over the ten rows $(h,i,j,t,v,g)$ of \prog{code/ceiling/previous/losses/gain_loss.txt} for the cell. The
program \prog{code/ceiling/proof/generate.py}, which writes the input of the final check, asserts $v\le0$ and
$0\le g\le6\cdot10^7$ for exactly the rows it passes on; the largest $t$ is $160$. Hence $E_{ij}(0)=0$, $E_{ij}$ is
nondecreasing and convex (a maximum of convex functions, as $g\ge0$ and $l$ is convex), and its slope is at most
$.160+.006(1+5)=.196$ wherever it is defined.

\paragraph{Averages over histories.} We use Lemma~\ref{C:lem-telescope}: if $\Phi_t$ is a bounded function of the
pre-shock history, the conditional expected change of $\Phi$ has stationary mean zero and almost surely a time
mean that tends to zero. No ergodicity of the population is used anywhere in this annex.

\paragraph{Notation of Annex D.} Most symbols are those of Annex~D. The exceptions are these. The population job
loss $L_{ij}$ above is Annex~D's $\mathfrak L_{ij}$. The weights $\nu=(.96,.80)$ are Annex~D's $\lambda$. Below,
$x_j$ is Annex~D's $X_{ij}$, $x=\avg{x_j}$ is its $\bar X$, and $Y^*$ is its $\bar Y$. The quantity $D_j$ of
Section~\ref{E:sec-regime} is Annex~D's $D_j=A_j(q_j)-C_j$, with Annex~D's function
$A_j(q)=\sum_vQ_{jv}(H_v(q)-\ell_{jv})/\rho_v(q)$; in that notation $\avg{T_j}=A_i(k)$. We write
$\mathcal A_j$ for Annex~D's function $A_j$, because $A_j$ has another meaning here (Section~\ref{E:sec-regime}).
The coefficient functions $U^*,L^*,P^*,M^*,N^*,R^*$ of the test function \eqref{E:def-W} play the roles of
Annex~D's $\omega_0,\dots,\omega_5$, and the ordinary tables $\cB_{\eta,0}$ play the role of Annex~D's
$\mathcal B^{hi}_\eta$. The letter $m$ denotes the excess job loss here; the constants of the test are $M_i$.

\subsection{A cost of regime uncertainty}\label{E:sec-regime}

Fix a pre-shock node with previous regime $i$ and capital $k$. Define, for $j=B,G$,
\[
 T_j=\frac{H_j(k)-\ell_{ij}}{\rho_j(k)},\qquad
 x_j=\frac{s_j+E_{ij}(s_j)}{\rho_j(k)},\qquad
 m_j=\frac{L_{ij}-\ell_{ij}-E_{ij}(s_j)}{\rho_j(k)},
\]
and $x=\avg{x_j}$, $m=\avg{m_j}$, $\bar E=\avg{E_{ij}(s_j)/\rho_j}$. By Lemma~\ref{D:lem-jobrisk}, $m_j\ge0$.
The variable $x$ is a function of capital and the two savings; $m$, the excess job loss, is not observed. Since
$\ell$ is a constant matrix, $T_j$ depends only on $k$, $i$ and $j$. Let $C_-$ be aggregate consumption in the
preceding quarter and put
\[
 X^*=\avg{T_j}-C_- .
\]
Throughout this annex
\[
 A_j=T_j-x_j-m_j\qquad(j=B,G).
\]
This is the only meaning of $A_j$ here. Since $x_j\ge0$ and $m_j\ge0$, we have $A_j\le T_j$.

\begin{lemma}[A cost of regime uncertainty]\label{E:lem-regime}
At every pre-shock node,
\[
 X^*\ \ge\ x+.032\,d^2+.982\,m,
\]
where
\[
 d=\min\big\{.035,\ \max\big(0,\ .015+.996s_B-1.21s_G,\ -.017+.996s_G-1.21s_B\big)\big\}.
\]
\end{lemma}

\begin{proof}
\emph{Step 1: two harmonic means.} Consider a household that was alive in the preceding quarter and chose there
the assets $a$ with which it enters this quarter. Its saving $a$ is positive: with a zero benefit and a positive
chance of unemployment for every type, zero saving would mean zero consumption in a branch of positive
probability, which is incompatible with a finite value. So its Euler equation holds with equality
(Lemma~\ref{A:lem-euler}). Let $c_-$ be its consumption in the preceding quarter and $c_{j,e}$ its consumption
today in regime $j$ and job $e$. With the conditional job probabilities $\pi_{j,e}$ of its type,
\[
 \frac1{c_-}=\sum_jQ_{ij}\,\rho_j(k)\sum_e\frac{\pi_{j,e}}{c_{j,e}}
 =\sum_jQ_{ij}\frac{\rho_j(k)}{h_j},\qquad \frac1{h_j}=\sum_e\frac{\pi_{j,e}}{c_{j,e}} .
\]
So $h_j$ is the harmonic mean over jobs, and $c_-$ is the harmonic mean over regimes, with weights $Q_{ij}$, of
$\alpha_j=h_j/\rho_j(k)$. We write $\HM(\alpha_B,\alpha_G)=(Q_{iB}/\alpha_B+Q_{iG}/\alpha_G)^{-1}$, extended by
continuity to arguments equal to zero.

\emph{Step 2: concavity.} For positive arguments a direct computation gives
\[
 Q_{iB}\alpha_B+Q_{iG}\alpha_G-\HM(\alpha_B,\alpha_G)=\frac{Q_{iB}Q_{iG}\,(\alpha_B-\alpha_G)^2}{Q_{iB}\alpha_G+Q_{iG}\alpha_B}.
\]
(Multiply out: the numerator of the difference is
$Q_{iB}Q_{iG}(\alpha_B^2+\alpha_G^2)+\alpha_B\alpha_G(Q_{iB}^2+Q_{iG}^2-1)=Q_{iB}Q_{iG}(\alpha_B-\alpha_G)^2$.)
The weight of $B$ multiplies the argument of $G$ in the denominator. A square of a linear form divided by a
positive linear form is convex, so the gap is convex and $\HM$ is concave. It is also positively homogeneous.
For both previous regimes $Q_{iB}Q_{iG}=\frac78\cdot\frac18=\frac7{64}$.

\emph{Step 3: integration.} Aggregate consumption of the preceding quarter is $C_-=\int c_-$, the integral over
the households. By concavity and homogeneity of $\HM$ (Jensen's inequality for a probability measure),
\[
 C_-=\int\HM(\alpha_B,\alpha_G)\le\HM\Big(\int\alpha_B,\int\alpha_G\Big).
\]
By exact job flows the integral of the arithmetic mean over jobs of today's consumption in regime $j$ is $C_j$,
so $\int h_j=C_j-L_{ij}$. Since $C_j=H_j-s_j$,
\[
 \int\alpha_j=\frac{H_j-s_j-L_{ij}}{\rho_j}=T_j-x_j-m_j=A_j .
\]
Each $A_j$ is positive: it is a population average of positive harmonic means divided by $\rho_j>0$. Hence
\begin{align*}
 X^*=\avg{T_j}-C_-\ &\ge\ \avg{T_j}-\HM(A_B,A_G)
 =\avg{T_j}-\avg{A_j}+\frac{7}{64}\,\frac{(A_G-A_B)^2}{Q_{iB}A_G+Q_{iG}A_B}\\
 &=x+m+\frac{7}{64}\,\frac{(A_G-A_B)^2}{Q_{iB}A_G+Q_{iG}A_B}.
\end{align*}

\emph{Step 4: numerical facts (computer-assisted in part).} We use four facts.
\begin{itemize}
\item[(a)] $.015<T_G-T_B<.017$ and $T_j<3.4$ for $36.22\le k\le50.30$ and both $i$. The program
\prog{code/ceiling/proof/harmonic.py} checks this in exact rational arithmetic. At each $k=n/500$ it brackets production by an
integer $25$th-power comparison, using $Y_j(k)^{25}=z_j^{25}k^9L_j^{16}$, encloses $\rho_j$ accordingly, and rounds
$T_j$ down at one end and up at the other. On each interval of length $.002$ both $T_B$ and $T_G$ increase,
because $H_j$ increases and $\rho_j$ decreases (range bounds above); so taking opposite endpoints of the interval
gives valid bounds for the difference. The certified values are: smallest difference $.0150611240$, largest
$.0166128679$, largest level $3.3462552155$.
\item[(b)] $.99<\rho_j<1.004$ (range bounds above, from Annex~C).
\item[(c)] $E_{ij}(0)=0$ and $0\le E_{ij}'\le.196$, from the assertions $v\le0$ and $0\le g\le6\cdot10^7$ in
\prog{code/ceiling/proof/generate.py} and the slope bound $5$ of $l$.
\item[(d)] $H_j$ increasing, from $H_j'>.039$ (range bounds above).
\end{itemize}
The program \prog{code/ceiling/proof/harmonic.py} certifies only (a); it takes (b)--(d) as inputs and checks the arithmetic
that uses them. From (b) and (c),
\[
 .996\,s_j\le\frac{s_j}{1.004}\le x_j\le\frac{1.196\,s_j}{.99}\le1.21\,s_j .
\]

\emph{Step 5: the separation $d$.} By (a) and Step~4,
\[
 (T_G-x_G)-(T_B-x_B)\ge .015+.996s_B-1.21s_G,\qquad (T_B-x_B)-(T_G-x_G)\ge-.017+.996s_G-1.21s_B .
\]
If $d>0$, it is at most the larger of these two lower bounds; so in all cases
$d\le|(T_G-x_G)-(T_B-x_B)|$. Each $m_j$ is nonnegative and each weight $Q_{ij}$ is at least $1/8$, so
$m_j\le8m$ and $|m_G-m_B|\le8m$. Hence $|A_G-A_B|\ge(d-8m)_+$.

\emph{Step 6: the last step.} The denominator $Q_{iB}A_G+Q_{iG}A_B$ is at most $\max_jA_j\le\max_jT_j<3.4$, by
$A_j\le T_j$ and (a). Since $7/(64\cdot3.4)=.03217\ldots>.032$,
\[
 X^*\ge x+m+.032\,(d-8m)_+^2\ge x+m+.032\,(d^2-16dm).
\]
The last inequality holds in both cases: if $d\ge8m$ then $(d-8m)^2=d^2-16dm+64m^2$; if $d<8m$ then
$d^2-16dm=d(d-16m)\le0$. Finally $d\le.035$ gives $1-.032\cdot16\,d\ge1-.512\cdot.035=.98208>.982$, so
$X^*\ge x+.032d^2+.982m$.
\end{proof}

The program \prog{code/ceiling/proof/harmonic.py} also asserts the constants used in Step~6 and Step~4: $.032<7/(64\cdot3.4)$,
$.982<1-16(.032)(.035)$, $.996<1/1.004$ and $(1+.160+6\cdot.006)/.99<1.21$.

\paragraph{The next value of $X^*$.} Suppose branch $j$ is realized. At the next pre-shock node the previous
regime is $j$, capital is $q_j$, and the consumption of the preceding quarter is $C_j$. By definition, the next
value of $X^*$ is therefore exactly
\[
 D_j=\sum_vQ_{jv}\frac{H_v(q_j)-\ell_{jv}}{\rho_v(q_j)}-C_j .
\]
This is an identity, not an estimate. It is a branch value, known at the present node. Keeping the consumption of
the preceding quarter as a state variable is what lets the household inequality be used without assuming a
Markov law for capital. The quantity $X^*$ enters only the proof; the forecast does not use it.

\subsection{Simultaneous household bounds}\label{E:sec-household}

\paragraph{The household potential.} The file \prog{code/ceiling/mesh/potential.txt} has 201 rows, for the integer assets
$a=0,\dots,200$, and fifteen integer columns. Divided by $10^8$, its three blocks of five columns give, for
$r=0,1,2$, the coefficients $V^r_{BU},V^r_{BE},V^r_{GU},V^r_{GE},U^r$ of $(k-40)^r$. Between integer assets each
coefficient is interpolated linearly. For a previous joint type $v$ put
\[
 V_v(k,a)=\sum_{r=0}^2V_v^r(a)(k-40)^r,\qquad U(k,a)=\sum_{r=0}^2U^r(a)(k-40)^r .
\]
Above $a=200$, $V_v(k,\cdot)$ is continued with slope one and $U(k,\cdot)$ by zero. The verifiers check, row by
row: $V^2_v\ge0$ and $U^2\le0$; all quadratic coefficients vanish for $a\ge191$; every coefficient of $U$ vanishes
for $a\le1$ and for $a\ge191$; on $[191,200]$ the slopes of each $V_v$ in assets lie between $.15$ and $1$ at
$k-40=-4$ and $k-40=11$, which suffices because there these slopes are affine in $k$. The same file is used,
byte for byte, by all three household programs (in \prog{code/ceiling/mesh/}, \prog{code/ceiling/joint/} and \prog{code/ceiling/fine/}), and
\prog{code/ceiling/proof/run.sh} compares the copies.

At a pre-shock node with capital $k$ define
\[
 \Pi=\int\Big[V_v(k,a)-\sum_{w=(j,e)}P_{vw}\,\frac{R_j(k)\,U(k,a)}{c_w}\Big]\,d\mu(v,a),
\]
where $c_w$ is the consumption the household chooses in branch $w$. The quantity $\Pi$ is bounded: $U$ vanishes
outside $(1,191)$, consumption satisfies $c_w\ge.01R_j(k)a$ by the slope floor of Lemma~\ref{A:lem-policy}, so the
ratio term is bounded; $V_v$ grows at most linearly in assets, and mean assets equal $k\le50.30$. The potential
is a proof device. It is not observed by the forecaster.

\begin{lemma}[Expected change of the potential]\label{E:lem-identity}
Let $\E_-$ denote the conditional expectation given the public history before today's regime is drawn, and
$\Delta\Pi$ the change of $\Pi$ from today's pre-shock node to the next one. Let $a^+_w$ be the saving of a
household in branch $w=(j,e)$. Then
\[
 \E_-\Delta\Pi=\int\Big\{\sum_{w=(j,e)}P_{vw}\Big[V_w(q_j,a^+_w)+\frac{R_j(k)U(k,a)-U(q_j,a^+_w)/.99}{c_w}\Big]-V_v(k,a)\Big\}\,d\mu(v,a).
\]
\end{lemma}

\begin{proof}
At the next pre-shock node, a household that moved to type $w$ holds the assets $a^+_w$, capital is $q_j$, and
its term in the next $\Pi$ is $V_w(q_j,a^+_w)-U(q_j,a^+_w)\sum_{w'}P_{ww'}R_{j'}(q_j)/c'_{w'}$, with $c'_{w'}$ its
consumption in the next quarter. Here $P_{ww'}$ is the true conditional probability given the household's whole
history, because job flows are exact and the regime chain is the only new public shock; next prices depend only
on the next regime $j'$ and on $q_j$. If $a^+_w>0$, the Euler equality (Lemma~\ref{A:lem-euler}) gives
$\sum_{w'}P_{ww'}R_{j'}(q_j)/c'_{w'}=1/(.99c_w)$. If $a^+_w\le1$, then $U(q_j,a^+_w)=0$ and the term vanishes
whatever the Euler relation is; so at zero saving, where only the Euler inequality holds, nothing is lost. In both
cases the term equals $V_w(q_j,a^+_w)-U(q_j,a^+_w)/(.99c_w)$. Exact job flows make the mass of type-$v$ households
with assets $a$ that move to $w$ equal to $P_{vw}$ times their mass, independently of $a$. Averaging over $j$ with
weights $Q_{ij}$ and subtracting $\Pi$ gives the formula.
\end{proof}

Two consequences are used below. First, the four branch terms of a household are evaluated at the same inherited
asset $a$. Second, for any constant $\eta$, adding $\eta c_w$ inside the square bracket adds exactly
$\eta\avg{C_j}$ to the right side, because the exact flows make the population mean of consumption in branch $j$
equal to $C_j$ and the employment shares are exact ($.10$ and $.04$ unemployed).

\paragraph{The two families of planes.} Let
$\mathcal T=\{0,\pm.005,\pm.010,\pm.025,\pm.050,\pm.100,\pm.150\}$ (thirteen prices) and
$\mathcal T_1=\{-.010,-.005,0,.005,.010,.025\}$ (six prices).
\begin{itemize}
\item \emph{Ordinary table ($\lambda=0$).} Each row of \prog{code/ceiling/mesh/upper.txt} starts with $h$, $i$ and $1000\eta$,
$\eta\in\mathcal T$, followed by 25 integers in units of $10^{-10}$. Column $4+5b+g$ is the value at the node
$(u_B,u_G)=(b/4,g/4)$, $0\le b,g\le4$; so the regime-$B$ index is the outer one. Let $\cB_{\eta,0}$ be the
piecewise bilinear interpolant of these 25 values on the 16 small squares of side $1/4$. There are 18,304 rows
(704 cells, two previous regimes, thirteen prices).
\item \emph{Joint table ($\lambda=1,\dots,8$).} Each row of \prog{code/ceiling/fine/upper.txt} starts with $h$, $i$, $1000\eta$
and $\lambda$, with $h\le2099$, $\eta\in\mathcal T_1$ and $\lambda\in\{1,\dots,8\}$, followed by four integers in
units of $10^{-10}$: the values at the corners $(u_B,u_G)=(0,0),(0,1),(1,0),(1,1)$, in this order. Let
$\cB_{\eta,\lambda}$ be their bilinear interpolant on the unit square. There are 27,744 rows.
\end{itemize}

\begin{lemma}[Simultaneous household bounds (computer-assisted)]\label{E:lem-quadratic}
At every pre-shock node with previous regime $i$ and capital $k$ in cell $h$, $1811\le h\le2514$,
\begin{equation}\label{E:eq-household}
 \E_-\Delta\Pi\ \le\ \cB_{\eta,\lambda}(u_B,u_G)-\eta\avg{C_j}+\lambda(\bar E+m)
\end{equation}
for every $\eta\in\mathcal T$ with $\lambda=0$, and, if $h\le2099$, also for every $\eta\in\mathcal T_1$ and
$\lambda\in\{1,\dots,8\}$. All these bounds hold at the same node for the same potential $\Pi$. At a shared
endpoint of two cells either cell may be used.
\end{lemma}

The correction $\lambda(\bar E+m)$ is the entire excess job loss: by the definitions,
\[
 \bar E+m=\avg{(L_{ij}-\ell_{ij})/\rho_j} .
\]
Neither part may be dropped. At high saving the plane $E_{ij}$ is positive, and a bound with $\lambda m$ alone
could be false. For $\lambda>0$ the table bounds a \emph{penalized} change: it bounds
$\E_-\Delta\Pi-\lambda(\bar E+m)$, not $\E_-\Delta\Pi$ alone.

\paragraph{Why one common potential.} Both regimes that can follow the quarter start from the same population of
inherited assets, and the saving choices in both branches are choices of the same households. A separate upper
bound for each regime could, in effect, use a different distribution of inherited assets in each. The household
test avoids this: for each previous type it holds the inherited asset fixed, bounds the sum over all four branches
(two regimes, two jobs) at that asset, and only then integrates over the population. Every plane, ordinary or
joint, bounds the same number $\E_-\Delta\Pi$ at the node, so the minimum over all planes may be taken at each
history, before any expectation over histories (compare Lemma~\ref{C:lem-same-population}). This is what
Lemma~\ref{E:lem-test} uses.

The rest of this section proves Lemma~\ref{E:lem-quadratic}. The proof of the ordinary table is in
\prog{code/ceiling/mesh/PROOF.md}; that of the joint tables is in \prog{code/ceiling/joint/Grid.md}, \prog{code/ceiling/joint/PROOF.md} and
\prog{code/ceiling/fine/PROOF.md}. We give the argument in full and say what each program checks.

\subsubsection*{The ordinary table}

\paragraph{Freezing the household data.} Fix a true pre-shock node in cell $h$, a previous regime $i$ and a price
$\eta$. Freeze the population, all savings and consumptions in the four branches, and all prices of the node. In
the integrand of Lemma~\ref{E:lem-identity} plus $\eta c_w$, vary only the capital arguments of $V$ and $U$:
replace the current capital by $K\in[h/50,(h+1)/50]$ and the next capital in branch $j$ by
\[
 Q^*_j(K,\xi_j)=(1-\xi_j)\Lambda_j(K)+\xi_j(K+b_{hj}),\qquad 0\le\xi_j\le1,
\]
where $\Lambda_j$ is a chord of $p_j$ over the cell, lowered so that $0\le p_j-\Lambda_j\le1.85\cdot10^{-7}$ (the
program \prog{code/ceiling/mesh/grid.py} computes it; the bound uses $|p_j''|<.0013$). Write $F(K,\xi_B,\xi_G)$ for the
resulting population integral. These artificial arguments need not be feasible equilibria. They do not change any
saving or consumption.
\begin{itemize}
\item At fixed $K$ the dependence on $\xi_B$ and on $\xi_G$ is additively separate, and each part is convex: for a
household and a job the coefficient of $(Q^*_j-40)^2$ is $V^2_w(a^+_w)-U^2(a^+_w)/(.99c_w)\ge0$. So $F$ is a sum of
a convex function of $\xi_B$ and a convex function of $\xi_G$. In particular $F$ is separately convex, and it lies
below the bilinear interpolant of any upper bounds at the corners of a square.
\item At fixed $(\xi_B,\xi_G)$ the future terms are convex in $K$ (the same signs, and $Q^*_j$ is affine in $K$).
The current terms $-V_v(K,a)+\sum_wP_{vw}R_j(k)U(K,a)/c_w$ have the coefficient $-V^2_v+R_jU^2/c_w\le0$ on
$(K-40)^2$, so they are concave in $K$. On an interval of length $.02$ the chord of $(K-40)^2$ exceeds the
function by $x(1-x)(.02)^2\le.0001$ at the fraction $x$. The program evaluates each current potential at the two
cell endpoints with $(K_b-40)^2-.0001$ in place of $(K_b-40)^2$. Interpolating these modified endpoint values
bounds the current $V$ from below and the current $U$ from above, which are the directions needed because
$R_j/c_w>0$. Hence the larger of the two endpoint bounds bounds $F$ on the whole cell.
\end{itemize}

\paragraph{Saving polygons.} Work at quarter assets $a_n=n/4$, $0\le n\le800$. At a cell and a shock let
$x^-(a)\le x^+(a)$ be cash at the lower and upper prices of the cell, affine in $a$.
\begin{itemize}
\item \emph{Upper saving.} At $a_n$, evaluate a lower bound on consumption from the integer table of Annex~C
(Section~\ref{C:sec-band}, Step~2, interpolated in cash and in $k^8$) at $x^+(a_n)$ rounded up, and subtract it from
that cash. Since saving is nondecreasing in cash, this bounds saving at $a_n$ from above; running maxima keep the
bound. Between two knots the chord is valid because saving is convex in assets. This convexity comes from the
household policies of Lemma~\ref{A:lem-policy}: at each fixed continuation tree, cash policies are concave through
zero with slopes in $[.01,1]$, so saving is convex in cash, and cash is affine in assets.
\item \emph{Lower saving.} The tangent construction of Annex~C (Section~\ref{C:sec-band}, Step~3), run with the
ceiling $50.30$, the increments of \prog{code/ceiling/previous/prior/lower/improved.csv} and 750 global and 160 conditional
updates, gives affine upper bounds $c\le\mathfrak mx+\mathfrak b$ on consumption with $0\le\mathfrak m\le1$. The
slope check $0\le\mathfrak m\le1$ is made on this tangent output by \prog{code/ceiling/mesh/cdf2.py} (in its function
\texttt{determine}); \prog{code/ceiling/mesh/inputs2.py}, which builds the polygons from the same output, does not repeat it.
For a strip choose the line at the lower cash of the strip midpoint, rounded down. At actual cash $x$, saving is at
least $(1-\mathfrak m)x-\mathfrak b$, which is nondecreasing in $x$; hence $s(a)\ge(1-\mathfrak m)x^-(a)-\mathfrak b$
on the whole strip. At a shared knot take the smaller of the two adjacent estimates, at lower cash rounded down,
with the product rounded down. If a knot estimate is negative, replace all entries through one knot past the last
negative one by zero (so that the chord on the crossing strip does not exceed the positive part of the line), use
nonnegative saving on zero strips, and take suffix minima. All these steps only lower the values. The integers are
at scale $10^8$.
\end{itemize}
Every true choice of saving at an inherited asset in a strip lies in the polygon between these two chords.

\paragraph{Edge tests.} Cut each polygon at the integer savings. On a piece, each branch term is
$\mathcal D+\mathcal N/c$, where $\mathcal D$ (future $V$, the price term $\eta c$, and any affine adjustment),
the numerator $\mathcal N$ (the two $U$ terms) and $c=x-s$ are affine in $(a,s)$: the coefficients are linear in
assets between knots, and the future arguments lie between two integer savings. Along a line of constant $c>0$ the
term is affine, so its maximum over the piece is on the boundary. On an edge the condition ``term $\le$ bound''
becomes, after clearing the positive denominator, a quadratic inequality in the edge parameter $t\in[0,1]$ of the
form $(1-t)X+tY-t(1-t)\mathsf L\ge0$. The program tests the sufficient integer conditions $X+Y\ge\mathsf L$ or
$(\mathsf L-X-Y)^2\le4XY$ in signed integer arithmetic. The several upward roundings of future $V$, of the price
term and of the subtracted base are covered because the test uses the chord of the computed endpoint values of
$\mathcal D$, which dominates the true affine part; the $+1$ allowances of the integer test cover the floored
consumptions. The origin of the unemployed strip, where cash and numerator are zero, is handled by continuity. A
first pass bounds each vertical edge; the second pass subtracts these bounds, interpolated affinely, and starts
from zero, since the excess on a vertical is then nonpositive. At a shared knot the larger of the two neighboring
excess bounds is added. The edge test is the one of Annex~C (Section~\ref{C:sec-meanlog}), applied to the
integrand of Lemma~\ref{E:lem-identity}.

\paragraph{From households to the population.} At each common inherited asset the four branch bounds are mixed
with the weights $P_{vw}$, and a lower bound for the current potential is subtracted. For an integer adjustment
$\tau$, $\tau n$ is added at index $n$ (a slope $4\tau/10^8$ per unit of assets). Above asset $200$: both saving
bounds at $200$ are at least $191$, so $U$ vanishes; the future $V$ has slope between $.15$ and $1$, so
$V_w(q,s)-\eta s$ is nondecreasing with slope at most $1-\eta$; and saving grows at most at slope $.99R$ by the
slope floor. So a branch bound grows on the tail at slope at most $(1-\eta).99R+\eta R^*$, with $R^*$ the return
used for the price term, while the current $V$ grows at slope one. If $\tau$ does not exceed the resulting tail cap
(divided by $4$ and rounded down), every suffix maximum bounds the adjusted integrand on the whole ray of assets
above its index. The conditional distribution of inherited assets enters through Annex~C
(Section~\ref{C:sec-band}, Step~3), run with labels at quarter assets: with $A_v(\bar k,r)$ the upper distribution
function of labels for joint type $v$ and $T^{\bar k}_v$ the smaller saving-label map,
\[
 \Pr\big(a<n/4\,\big|\,v\big)\le10^{-12}A_v\big(\bar k,\max\{r:T^{\bar k}_v(r)<50n\}\big),\qquad 1\le n\le80,
\]
with value zero on the empty set, rounded up to $10^{-8}$; the remaining mass is placed at index $80$ (asset 20).
Here $\bar k$ is the covering predecessor ceiling, found as in Annex~C, or $50.30$ if none passes. Since suffix
maxima are nonincreasing, their mean under this dominating distribution function bounds the true mean (couple by
quantiles). The two previous types are averaged with the exact previous-employment shares, and the adjustment is
undone by subtracting $\tau$ times mean inherited assets, which is $k$, using the cell endpoint appropriate to the
sign of $\tau$. Any $\tau$ at or below the cap gives a valid bound; the program searches for a good one, and only
the checked bound at the final choice matters. Finally the larger of the two current-stock endpoints is taken.

\paragraph{Finer assets.} For $h\le2099$ and $1000\eta\in\{-150,-100,-50,-25\}$ the program repeats the whole test
with twentieth assets: each quarter strip is split into five, the saving chords are interpolated at the new knots
with lower ends rounded down and upper ends up, and each quarter-asset distribution entry is repeated five times
(valid by monotonicity). Both tests bound the same frozen quantity at the same artificial arguments, so the
node-wise minimum is valid. There are 57,800 such checks; 57,713 lower their node.

\paragraph{Convexity and interpolation of the table.} At an interior node of a row or a column, convexity of $F$ in
that coordinate bounds its value by the average of its two neighbors. So a node bound may be replaced by the
smaller of itself and the average of its two neighboring bounds, rounded up; this is repeated over rows and
columns, and no convergence is needed (each replacement is valid by induction). The program \prog{code/ceiling/mesh/post.py}
then adds $(b-2)^2+(g-2)^2$ units of $10^{-10}$ (at most eight units) and checks that all second differences of
the table are nonnegative in both directions, so that the bilinear interpolant is separately convex: its slope
jumps across grid lines are nonnegative. The same program checks that the absolute first partials of the
interpolant at all patch corners are at most $.075$ and that the constant mixed partial on each patch has absolute
value at most $.6$.

\paragraph{Change of coordinates.} At the true node choose $\xi_j=(q_j-\Lambda_j)/(k+b_{hj}-\Lambda_j)$. Then
$Q^*_j=q_j$ and $F$ is the true expression. With $\delta_j=p_j-\Lambda_j\in[0,1.85\cdot10^{-7}]$ an exact
computation gives
\[
 \xi_j-u_j=\frac{\delta_j\,(k+b_{hj}-q_j)}{(k+b_{hj}-\Lambda_j)(k+b_{hj}-p_j)}\in\Big[0,\ \frac{\delta_j}{k+b_{hj}-\Lambda_j}\Big],
\]
because $k+b_{hj}-q_j\le k+b_{hj}-p_j$. The program \prog{code/ceiling/mesh/post.py} checks $k+b_{hj}-\Lambda_j>.16$ at both cell
endpoints (it is affine in between). So $|\xi_j-u_j|\le1.85\cdot10^{-7}/.16$, and the interpolant changes by at
most $2(.075)(1.85\cdot10^{-7})/.16=1.734375\cdot10^{-7}$. The program adds $2{,}500$ units ($2.5\cdot10^{-7}$) to
every node. The result, as a function of $(u_B,u_G)$, is $\cB_{\eta,0}$. Subtracting $\eta\avg{C_j}$, the frozen
integrand gives \eqref{E:eq-household} with $\lambda=0$.

\subsubsection*{The joint tables}

\paragraph{Keeping the two job outcomes of a household together.} Fix a previous type $v$ and a regime $j$. Let
$p$ be the conditional probability of unemployment, $c_0,c_1$ the household's consumption when unemployed and
employed, and $\HM_p(c_0,c_1)=(p/c_0+(1-p)/c_1)^{-1}$. For any real $\zeta_0,\zeta_1$ with
$p\zeta_0+(1-p)\zeta_1=1$, the Cauchy--Schwarz inequality gives, with $(\pi_0,\pi_1)=(p,1-p)$,
\[
 1=\Big(\sum_e\pi_e\,\zeta_e\sqrt{c_e}\,\frac{1}{\sqrt{c_e}}\Big)^2\le\Big(\sum_e\pi_e\zeta_e^2c_e\Big)\Big(\sum_e\frac{\pi_e}{c_e}\Big),
 \qquad\text{so}\qquad \HM_p(c_0,c_1)\le p\,\zeta_0^2c_0+(1-p)\,\zeta_1^2c_1 .
\]
No sign condition on $\zeta_e$ is needed, and the inequality holds trivially when a $c_e$ is zero. Let
$\mathcal G=pc_0+(1-p)c_1-\HM_p(c_0,c_1)\ge0$ be the household's gap. The order of the next two steps matters.
Since $\mathcal G\ge0$ and $1/\rho_j>1/1.004>.996$ (range bounds of Annex~C),
\[
 -\lambda\frac{\mathcal G}{\rho_j}\ \le\ -.996\,\lambda\,\mathcal G\ \le\ .996\,\lambda\big[p(\zeta_0^2-1)c_0+(1-p)(\zeta_1^2-1)c_1\big].
\]
The factor $.996$ is applied to the nonnegative gap first, and the Cauchy--Schwarz inequality second. Applied in
the other order, to the bracket, which can have either sign, the step would not be valid. Adding the price term
$\eta(pc_0+(1-p)c_1)$, the two jobs receive the effective prices
\[
 \eta+.996\lambda(\zeta_0^2-1)\quad\text{on }c_0,\qquad \eta+.996\lambda(\zeta_1^2-1)\quad\text{on }c_1 .
\]
The pair $(\zeta_0,\zeta_1)$ is chosen jointly. Both jobs belong to the same household with the same inherited
asset, and the probability $p$ is the one in the definition of $L_{ij}$ in Lemma~\ref{D:lem-jobrisk}. The
household's weights in this pricing are $P_{vw}=Q_{ij}\pi_e$, the same weights as in the identity of
Lemma~\ref{E:lem-identity}. So the loss that is charged is paid by the same households whose choices enter the
change of wealth. Integrated over the population and over $j$, the penalty is $-\lambda\avg{L_{ij}/\rho_j}$. The
remaining part of $-\lambda(\bar E+m)=-\lambda\avg{(L_{ij}-\ell_{ij})/\rho_j}$ is the baseline credit
$\lambda\avg{\ell_{ij}/\rho_j}\le\lambda\avg{\ell_{ij}}/.99$ (as $\ell>0$ and $\rho>.99$); the program adds it,
rounded up at $10^{-10}$.

\paragraph{The menu of prices.} The program \prog{code/ceiling/joint/joint.cpp} uses the transition matrix in units of
$1/11520$; for each $(v,j)$ the two integers $a,b$ satisfy $(a+b)/11520=Q_{ij}$ and $a/(a+b)=p$. Its fee menu is a
list of integers from $-150$ to $750$, in thousandths. For each menu entry $\mathfrak q\ge1000\eta$ it chooses, by
integer bisection on the $10^{-8}$ grid, $d\ge0$ with $.996\lambda\,d(2+d)\le(\mathfrak q-1000\eta)/1000$, and it
discards choices with $ad>b$. Then $\zeta_0=1+d$ and $\zeta_1=1-ad/b\ge0$ satisfy $p\zeta_0+(1-p)\zeta_1=1$. The
first price is rounded up to $\mathfrak q/1000$, which is safe because consumption is nonnegative. The second price
$[1000\eta+996\lambda(ad/b)(ad/b-2)]/1000=\eta+.996\lambda(\zeta_1^2-1)$ is rounded up at $10^{-9}$; if it lies below the smallest menu entry it
is raised to that entry, and otherwise the bound is interpolated between the two neighboring menu entries. This
interpolation is valid: each fixed household choice contributes affinely in the price, so the supremum is convex
in the price. The menu contains $\mathfrak q=1000\eta$, which gives $d=0$ and the original prices.

\paragraph{One pair of prices on each strip.} On assets through $60$, let $v_{n\mathfrak q}$ be the upper vertex
value at index $n$ for the price pair $\mathfrak q$, obtained by the edge tests above with the two jobs weighted by
$a$ and $b$. Put $\underline m_n=\min_{\mathfrak q}v_{n\mathfrak q}$ and
$g_n=\min_{\mathfrak q}\max(v_{n\mathfrak q}-\underline m_n,\ v_{n+1,\mathfrak q}-\underline m_{n+1})$, and use
$\underline m_n+\max(g_{n-1},g_n)$ at vertex $n$. On strip $n$ the pair attaining $g_n$ gives one affine upper
bound that lies below the chord of these vertex values. So a single pair of prices serves on the whole strip.

\paragraph{The cutoff at asset 60.} Above inherited assets $60$ the program uses the original pair of prices
($d=0$). For a household there this replaces the term $-\lambda\mathcal G/\rho_j\le0$ by zero. That raises the
quantity bounded, so it is the safe direction. At asset $60$ the larger of the two adjacent bounds is taken. The
tail beyond $200$, the adjustment cap and the integration use the original price $\eta$ only. The two regimes are
mixed and divided by the common denominator, the result is rounded up, and the current lower $V$ is subtracted.
Saving polygons, distribution labels and integration are those of the ordinary table, at quarter assets
(\prog{code/ceiling/joint/Grid.md}); the inputs are regenerated and compared by hash with those of the ordinary table.

\paragraph{Interpolation in current and next capital.} The joint table bounds the same population quantity, with
the same potential, at the same artificial corners. For a fixed next-capital corner, each household contribution
is convex in each $\xi_j$ separately at fixed current capital, as above, so the bilinear interpolant of the corner
bounds is an upper bound. The interpolation is done first with the actual penalty held fixed. At each next-capital
corner separately the penalty is then replaced by $.996\lambda$ times the exact paired gap below the cutoff and by
zero above it.

In current capital the joint table differs from the ordinary one: prices vary within the cell, so consumption
$c=R(k)a+e\,\omega(k)-s$ varies, with $\omega$ the employed income. At the lower endpoint the program uses the upper
return and the lower income, at the upper endpoint the reverse; the enclosures of the inherited price program are
widened by two units of $10^{-8}$, which covers their directed rounding. The current quadratic $(k-40)^2$ is
replaced by $(k-40)^2-.0001$ at both endpoints; for the term $-V(k,a)$ this covers the whole interpolation error.
For the remaining terms the program \prog{code/ceiling/joint/curve.py} checks, in rational arithmetic on every quarter-asset
strip and for both regimes, $1.003\le R\le1.015$, $0\le\omega\le3$, $|q_j-40|\le4$, $|q_j-k|\le1$ and
$|q_j'-1|\le.06$ at either next-capital corner, and hence
\[
 -.0008\le R'\le0,\quad 0\le R''\le.000037,\quad 0\le\omega'\le.03,\quad -.00055\le\omega''\le0 .
\]
With uniform bounds on consumption in each job over the strip (lower cash minus upper saving and the reverse,
outer bounds over the stock range of the table), it bounds the derivatives of $c$ and of
$\mathcal N=R(k)U(k,a)-U(q_j,s)/.99$, and obtains
\[
 -\big(\mathcal N/c+\eta c\big)''\le.046,\qquad .996\,\mathcal G''\le.009 .
\]
For the gap it uses
$\mathcal G''=p(1-c_1^2/\bar z^2)c_0''+(1-p)(1-c_0^2/\bar z^2)c_1''+2p(1-p)(c_0'c_1-c_1'c_0)^2/\bar z^3$ with
$\bar z=(1-p)c_0+pc_1$. This curvature argument is applied before the prices are chosen; the prices may differ at
the two endpoints, because each bounds the actual quantity at its own endpoint. The actual penalty
$-\lambda\mathcal G/\rho_j(k)$ is at most $-.996\lambda\mathcal G(k)$ at every $k$. On the unemployed strip that
starts at zero, $\mathcal N$ vanishes identically. For inherited assets above $200$ the bound is the value at asset
$200$ and the upper saving there, plus $[(.99+.01\eta)R(k)-1](a-200)$, whose coefficient is convex in $k$, so
endpoint checks suffice. The total curvature is at least $-(.046+.009\lambda)$, and the excess over the chord on a
cell of length $.02$ is at most $(.046+.009\lambda)(.02)^2/8$. The program \prog{code/ceiling/joint/post.py} adds exactly
$23{,}000+4{,}500\lambda$ units of $10^{-10}$.

\paragraph{Change of coordinates in the joint table.} Each four-corner row has range below $.01$, so the partials
of its bilinear interpolant are below $.01$. With the exact formula for $\xi_j-u_j$ above, the conversion costs at
most $2(.01)(1.85\cdot10^{-7})/.16=2.3125\cdot10^{-8}$, and the program adds $250$ units ($2.5\cdot10^{-8}$) per
corner. The same program checks the row ranges.

\paragraph{Twentieth assets at the lower corner.} The program \prog{code/ceiling/fine/fine.cpp} repeats the joint test at the
corner $(0,0)$ with twentieth assets: each quarter strip is divided into five, the saving chords are interpolated
at the new knots with outward rounding, and each quarter-asset distribution entry is repeated five times. The
choices stay inside the quarter polygons, so the curvature bound and the charges $23{,}000+4{,}500\lambda$ and
$250$ are unchanged. Both values bound the same quantity, and \prog{code/ceiling/fine/post.py} keeps the smaller one; it
improves 26,954 of the 27,744 lower corners. The other three corners are those of \prog{code/ceiling/joint/}. The table so
obtained is \prog{code/ceiling/fine/upper.txt}.

\paragraph{What the programs check, and in which arithmetic.} The household programs \prog{code/ceiling/mesh/combo.cpp},
\prog{code/ceiling/joint/joint.cpp} and \prog{code/ceiling/fine/fine.cpp} use signed integers with 128-bit intermediate products, assertions
and trapping of signed overflow. Every rounding is outward: future $V$ up, future $U$ down, current $V$ down,
current $U$ up and then multiplied by the return endpoint appropriate to its sign, the price term by the sign of
$\eta$, distribution entries up, means up, tail caps down. No floating-point optimization enters. The inputs
(saving polygons, distribution labels, the coordinate chords) are regenerated by \prog{code/ceiling/mesh/inputs2.py},
\prog{code/ceiling/mesh/cdf2.py} and \prog{code/ceiling/mesh/grid.py} (identical copies in \prog{code/ceiling/joint/}) and compared with recorded hashes.
The post-processors \prog{code/ceiling/mesh/post.py}, \prog{code/ceiling/joint/post.py} and \prog{code/ceiling/fine/post.py} add the allowances and check
the convexity, partial and range conditions. The run scripts \prog{code/ceiling/mesh/run.sh}, \prog{code/ceiling/joint/run.sh} and
\prog{code/ceiling/fine/run.sh} compare the tables and transcripts byte for byte with the stored files. In all, the ordinary
table has 18,304 rows and 457,600 node values, and the joint table 27,744 rows and 110,976 corner values.

This proves Lemma~\ref{E:lem-quadratic}: each table entry bounds the same $\E_-\Delta\Pi$, with the stated
correction, at every node of its cell.

\paragraph{Thin margins in the household bounds.} We state them openly. Largest absolute first partial of the
ordinary interpolant: $.0604775892$ against $.075$; mixed partial: $.0385525824$ against $.6$. Coordinate allowance
of the ordinary table: $1.734375\cdot10^{-7}$ against $2.5\cdot10^{-7}$. Curvature bounds of the joint table:
$.045727$ against $.046$, and $.008353$ against $.009$. Corner ranges: $.0060057192$ (joint) and $.0061414122$ (after
the twentieth-asset refinement) against $.01$. Coordinate conversion of the joint table: $2.3125\cdot10^{-8}$ against
$2.5\cdot10^{-8}$, a slack of $1.875\cdot10^{-9}$ per corner. The price factor uses $1/1.004-.996=1/62{,}750$ of
slack; the largest $\rho_j$ on the range is about $1.00296$.

\subsection{The one-step test}\label{E:sec-test}

\paragraph{Two continuation variables.} At a pre-shock node put
\[
 Y^*=\avg{\nu_{ij}(s_j+y_j)} .
\]
If branch $j$ is realized, the next value of $Y^*$ is $\sum_vQ_{jv}\nu_{jv}(s'_v+y'_v)=.84Z'_j+.10Z'_{1-j}=y_j$, by
the definition of $y$. Together with the identity for $D_j$ in Section~\ref{E:sec-regime}, this describes exactly
how the two variables $X^*$ and $Y^*$ move. Both enter only the proof.

\paragraph{The test function.} For $r>0$ let $\phi_r(t)=r/2-(r-t)_+^2/(2r)$; it is nondecreasing, concave,
continuously differentiable, and constant for $t\ge r$. For each previous regime $i$ define
\begin{equation}\label{E:def-W}
 W_i(k,t,y)=U^*_i(k)+L^*_i(k)\,t+P^*_i(k)\,\phi_{.29}(t)+M^*_i(k)\,y+N^*_i(k)\min(t,.11y)+R^*_i(k)\,\phi_{.05}(t).
\end{equation}
This has the form of the test function of Definition~\ref{D:def-W}, with $U^*,\dots,R^*$ in place of
$\omega_0,\dots,\omega_5$, the radius of the last term $.05$ in place of $.14$, and new coefficients. The coefficients are uniform cubic B-splines in $k$ with knots at the half-integers
from $36$, evaluated as $g_j$ in Definition~\ref{E:def-rule} below, with 33 coefficients each at scale $10^{-7}$.
They are the twelve rows after the first line of \prog{code/ceiling/proof/adjusted.txt}, in the order $U^*,L^*,P^*,M^*,N^*,R^*$
and $B$ before $G$; the last two rows of the file are the coefficients of the forecast, and the first line gives the
spline density $2$ and $10^7f$, where $f=217.4829857$ is the weight of the household potential. The coefficients
of $L^*,P^*,N^*,R^*$ are nonnegative, so these functions are nonnegative, and $W_i$ is nondecreasing in $t$. At fixed
$k$, $W_i$ is concave in $(t,y)$: it is a sum of linear terms, concave functions of $t$ with nonnegative weights,
and a nonnegative multiple of a minimum of linear functions. The functions $W_i$ and the weight $f$ are proof
devices; the forecast does not use them.

\paragraph{The score of a plane.} Write $r_j=1000\log\big(q_j/\widehat q_j(k)\big)$ for the error of the rule in
branch $j$, in thousandths. For each available plane $(\eta,\lambda)$ put
\[
 \cS_{\eta,\lambda}=\avg{r_j^2+W_j(q_j,D_j,y_j)}+f\big[\cB_{\eta,\lambda}(u_B,u_G)-\eta\avg{C_j}+\lambda\bar E\big].
\]
The available planes are those of Lemma~\ref{E:lem-quadratic}: $\lambda=0$ with $\eta\in\mathcal T$, and, for
$h\le2099$, $\lambda\in\{1,\dots,8\}$ with $\eta\in\mathcal T_1$.

\begin{lemma}[The test]\label{E:lem-test}
Let $v=\min\{.01,\ .032d^2+.982m\}$, with $d$ as in Lemma~\ref{E:lem-regime}. Suppose that for each previous
regime $i$ there is a number $M_i$ such that
\begin{equation}\label{E:eq-test}
 \min_{(\eta,\lambda)}\big\{\cS_{\eta,\lambda}+f\lambda m\big\}-W_i\big(k,\,x+v,\,Y^*\big)\ \le\ M_i
\end{equation}
for every cell $h$, every $k$ in the cell with $36.23<k\le50.30$, all $s_B,s_G$ with $0\le s_j\le S_j$, all
$y_B,y_G$ with $l(s_j)\le y_j\le Y^+_j(s_j)$, and every $m\ge0$. Then, in every strictly stationary sequential
equilibrium of the benchmark, the stationary mean of $r^2$ and, almost surely, the upper limit of its time mean are
at most $(M_B+M_G)/2$. So the long-run root mean square log error of the rule, bias included, is at most
$1000\sqrt{(M_B+M_G)/2}$ ppm, both for the stationary law and almost surely for the upper limit of the time root
mean square.
\end{lemma}

\begin{proof}
At an actual pre-shock node the tuple $(h,k,s_B,s_G,y_B,y_G)$ is in the tested set: Lemma~\ref{C:lem-range} gives
the range and $0\le s_j\le w_j$, Lemmas~\ref{D:lem-credit} and~\ref{D:lem-persist} give
$l(s_j)\le y_j\le Y^+_j(s_j)$ and $s_j\le S_j$, and the actual excess loss $m$ is nonnegative by
Lemma~\ref{D:lem-jobrisk}. So \eqref{E:eq-test} holds there with the actual $m$.

Put $\Phi=W_i(k,X^*,Y^*)+f\Pi$ at each pre-shock node. By Lemma~\ref{E:lem-regime}, $X^*\ge x+.032d^2+.982m\ge
x+v$, and $W_i$ is nondecreasing in its second argument, so $W_i(k,X^*,Y^*)\ge W_i(k,x+v,Y^*)$. (Capping $v$ at
$.01$ only weakens the bound.) In branch $j$ the next node has previous regime $j$, capital $q_j$, $X^*=D_j$ and
$Y^*=y_j$, all known now; so the conditional expectation of the next value of $W$ is $\avg{W_j(q_j,D_j,y_j)}$. By
Lemma~\ref{E:lem-quadratic} and $f>0$, for every available plane,
$f\,\E_-\Delta\Pi\le f[\cB_{\eta,\lambda}-\eta\avg{C_j}+\lambda\bar E]+f\lambda m$. Because every plane bounds the
same $\E_-\Delta\Pi$, we may take the minimum over planes at the node. Hence
\[
 \E_-\big[r^2+\Phi_{\rm next}-\Phi\big]\le\min_{(\eta,\lambda)}\{\cS_{\eta,\lambda}+f\lambda m\}-W_i(k,X^*,Y^*)\le M_i .
\]
All quantities are bounded on the feasible set: $|r_j|<45$, $X^*$ and $Y^*$ lie in bounded ranges, the spline
coefficients are bounded, and $\Pi$ is bounded. Taking stationary means, the change of $\Phi$ has mean zero
(Lemma~\ref{C:lem-telescope}), and the previous regime is $B$ or $G$ with probability $\frac12$ each; so
$\E r^2\le(M_B+M_G)/2$. For the time mean, subtract the conditional expectation from the realized sum: the
differences are bounded martingale differences, whose time mean tends to zero almost surely; the changes of $\Phi$
telescope to a bounded quantity divided by the number of quarters; and the frequency of each previous regime
tends to $\frac12$. Taking square roots gives the claim. No ergodicity of the population is used.
\end{proof}

The consumption of the preceding quarter in $X^*$, the population, the job losses and both continuation variables
enter only this proof. The forecast is evaluated without observing any of them.

\paragraph{Eliminating the unobserved job loss.} The test \eqref{E:eq-test} must hold for every $m\ge0$. The next
lemma reduces this to a finite computation on a rectangle of savings at a fixed capital. Fix $k$ and a rectangle
$[\underline s_B,\bar s_B]\times[\underline s_G,\bar s_G]$ of savings. Replace the two affine expressions in $d$ by
their least values on the rectangle,
\[
 d_0=\min\big\{.035,\ \max\big(0,\ .015+.996\underline s_B-1.21\bar s_G,\ -.017+.996\underline s_G-1.21\bar s_B\big)\big\},
 \qquad v_0=.032\,d_0^2 .
\]
Then $d_0\le d$ on the whole rectangle. Let $x_+$ be an upper bound of $x$ at the vertex $(\bar s_B,\bar s_G)$;
since $E_{ij}$ is nondecreasing, $x$ is nondecreasing in each saving at fixed $k$, so $x\le x_+$ on the rectangle.
For $z\ge0$ and $t=\min(.01,z)$ put
\[
 \Psi(z)=L^*_i(k)\,t+P^*_i(k)\big[\phi_{.29}(x_++t)-\phi_{.29}(x_+)\big]+R^*_i(k)\big[\phi_{.05}(x_++t)-\phi_{.05}(x_+)\big].
\]
$\Psi$ is nondecreasing and concave: it is a concave nondecreasing function of $t$, and $t=\min(.01,z)$ is concave
and nondecreasing. At any point of the rectangle and any continuation,
\[
 W_i(k,x+\min(.01,z),Y^*)-W_i(k,x,Y^*)\ \ge\ \Psi(z),
\]
because each $\phi_r$ has decreasing increments and $x\le x_+$, the coefficients are nonnegative, and the omitted
increment of $N^*_i\min(t,.11Y^*)$ is nonnegative.

\begin{lemma}[Eliminating the unobserved job loss]\label{E:lem-eliminate}
On the rectangle, let $\sigma_0$ be an upper bound, valid at every point and every feasible continuation, for
$\min_{\eta\in\mathcal T}\cS_{\eta,0}-W_i(k,x,Y^*)$. Let $\sigma_\lambda$ be such an upper bound for
$\cS_{\eta,\lambda}-W_i(k,x,Y^*)$ for one joint plane $(\eta,\lambda)$, $\lambda\ge1$, and put
$\omega=(\sigma_0-\sigma_\lambda)_+$. Then for every point of the rectangle, every feasible continuation and every
$m\ge0$, the left side of \eqref{E:eq-test} is at most $\sigma_0-\Psi(v_0)$, and it is also at most
\begin{equation}\label{E:eq-reduce}
 \sigma_0-\min\Big\{\omega+\Psi(v_0),\ \Psi\Big(v_0+\frac{.982\,\omega}{f\lambda}\Big)\Big\}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $m\ge0$. Since $d\ge d_0$ and $\Psi$ is nondecreasing, the increment of $W_i$ from $x$ to $x+v$ is at least
$\Psi(.032d^2+.982m)\ge\Psi(v_0+.982m)$. The minimum over planes is at most the minimum of the two chosen bounds. So
the left side of \eqref{E:eq-test} is at most
\[
 G(m)=\min\{\sigma_0,\ \sigma_\lambda+f\lambda m\}-\Psi(v_0+.982m).
\]
Dropping the joint plane gives $G(m)\le\sigma_0-\Psi(v_0)$. If $\omega=0$ this is \eqref{E:eq-reduce}. If
$\omega>0$, put $m^*=\omega/(f\lambda)$; here $f>0$. For $m\ge m^*$ the minimum equals $\sigma_0$ and $\Psi$ is
nondecreasing, so $G(m)\le G(m^*)=\sigma_0-\Psi(v_0+.982\omega/(f\lambda))$. For $0\le m\le m^*$, $G$ is linear
minus concave, hence convex, so its maximum is at an endpoint: $G(0)=\sigma_0-\omega-\Psi(v_0)$ or $G(m^*)$.
\end{proof}

The order of the operations matters. For each plane the maximum over the four corners of the rectangle is taken
first, and the minimum over planes second; a different minimizing plane at each corner could miss an interior
maximum. The program may stop testing planes on a rectangle once the running bound is at most the largest value
found so far.

\paragraph{Maximizing over continuations.} At fixed capital and savings, the planes do not depend on the
continuation $y$; only the branch terms $M^*_jy_j+N^*_j\min(D_j,.11y_j)$ and the current terms
$-M^*_iY^*-N^*_i\min(x,.11Y^*)$ do. Write $-N^*_i\min(x,.11Y^*)=\max\{-N^*_ix,\ -.11N^*_iY^*\}$ and choose the same
one of the two linear terms for both branches. Each branch is then concave and piecewise linear in $y_j$, with a
single possible kink at $D_j/.11$, so its maximum over $[l(s_j),Y^+_j(s_j)]$ is attained at an end of the interval
or at $D_j/.11$ clipped to it. Sum the branches with the weights $Q_{ij}$ and take the larger of the results for the
two choices. Where the rounded upper end falls below the lower end, the upper end is replaced by the lower one.
Using $x$ rather than $x+v$ in the current term is safe, as $N^*_i\min(t,.11Y^*)$ is nondecreasing in $t$.

\subsection{The rule and its ceiling}\label{E:sec-ceiling}

\begin{definition}[The adjusted rule of this annex]\label{E:def-rule}
For $j=B,G$ and $36.23<k\le50.30$, let $p_j(k)=.975k+Y_j(k)-H_j(k)$ be the lower predictor of
Definition~\ref{C:def-predictor}, and
\[
 \widehat q_j(k)=p_j(k)\exp\big(g_j(k)/1000\big).
\]
Here $g_j$ is a uniform cubic B-spline with knots at the half-integers from $36$: with $n=\lfloor2(k-36)\rfloor$,
$\vartheta=2(k-36)-n$ and $\bar\vartheta=1-\vartheta$,
\[
 g_j(k)=\frac{1}{6\cdot10^{7}}\Big(\gamma_{j,n}\bar\vartheta^3+\gamma_{j,n+1}(4-6\vartheta^2+3\vartheta^3)
 +\gamma_{j,n+2}(4-6\bar\vartheta^2+3\bar\vartheta^3)+\gamma_{j,n+3}\vartheta^3\Big),
\]
with the integers $\gamma_{j,0},\dots,\gamma_{j,32}$ of Table~\ref{E:tab-g}.
\end{definition}

\begin{table}[ht]
\centering
\caption{Coefficients $\gamma_{j,n}$ of the correction $g_j$ in the rule of Definition~\ref{E:def-rule}
(\prog{code/ceiling/proof/adjusted.txt}, last two rows). They differ from those of Table~\ref{C:tab-g}.}\label{E:tab-g}
\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{\qquad}rrr@{}}
\toprule
$n$ & $B$ & $G$ & $n$ & $B$ & $G$ & $n$ & $B$ & $G$\\
\midrule
0 & 28644190 & 40534720 & 11 & 6525785 & 616635 & 22 & 57804555 & 60000000\\
1 & 13644190 & 25534720 & 12 & 12565292 & 2929522 & 23 & 60000000 & 60000000\\
2 & 3056208 & 10534720 & 13 & 16379814 & 8007545 & 24 & 60000000 & 60000000\\
3 & 4968227 & 0 & 14 & 17604082 & 10342084 & 25 & 60000000 & 60000000\\
4 & 4770605 & 1965280 & 15 & 18171104 & 11654774 & 26 & 60000000 & 60000000\\
5 & 4744082 & 103128 & 16 & 19730920 & 13709553 & 27 & 60000000 & 60000000\\
6 & 3746440 & 3105978 & 17 & 20713906 & 14408445 & 28 & 60000000 & 60000000\\
7 & 4115081 & 0 & 18 & 20784173 & 16671261 & 29 & 60000000 & 60000000\\
8 & 3422223 & 992805 & 19 & 23938199 & 27558907 & 30 & 60000000 & 60000000\\
9 & 4191513 & 801813 & 20 & 28109111 & 42558907 & 31 & 60000000 & 60000000\\
10 & 3551321 & 516726 & 21 & 43109111 & 57529453 & 32 & 47500000 & 47500000\\
\bottomrule
\end{tabular}
\end{table}

All coefficients are nonnegative and at most $6\cdot10^7$, and the four basis weights are nonnegative and sum to
$6$; so $0\le g_j\le6$, and the correction factor lies between $1$ and $e^{.006}$. For example, at $k=40$ the rule
gives $39.88399405$ in regime $B$ and $40.08597629$ in regime $G$, to eight decimals. The exact rule uses every
integer of Table~\ref{E:tab-g} and of Definition~\ref{C:def-predictor}. The program \prog{code/ceiling/proof/forecast.py}
evaluates the rule in floating point for convenience; the proof uses the exact integers.

\begin{theorem}[A third ceiling (computer-assisted)]\label{E:thm-ceiling-three}
In every strictly stationary sequential equilibrium of the benchmark (Definition~\ref{A:def-equilibrium}), the rule
$\widehat q$ of Definition~\ref{E:def-rule}, which uses only current capital and the current regime, has long-run
root mean square log error, bias included, of at most 995 ppm. The bound holds for the stationary law, and almost
surely for the upper limit of the time root mean square.
\end{theorem}

We state the scope plainly.
\begin{itemize}
\item This is a different rule from the reference rule $k(k_{*j}/k)^{\alpha_j}$; the reference rule keeps the
ceiling \ceilfit\ppm{} of Annex~D (Theorem~\ref{D:thm-ceiling-two}), and this annex does not improve it. The rule
is also different from the adjusted rules of Annexes~C and~D. Its ceiling must not be compared with the
\believed{} reported in the literature for a fitted log-linear rule without saying so.
\item No lower bound on the error of this rule is proved. The floor of Annex~B concerns the reference rule and says
nothing about this one.
\item The forecast can be evaluated from current capital and the regime alone. The population, the job losses, the
consumption of the preceding quarter and the continuation variables enter only the proof.
\item A ceiling on the root mean square error is not a bound on the error in each quarter. The theorem does not
establish uniqueness of equilibrium.
\item A floating-point search proposed the coefficients of the rule and of the proof functions (folder
\prog{code/ceiling/search/}). It is outside the proof.
\end{itemize}

The proof checks \eqref{E:eq-test} on a finite mesh with directed integer arithmetic and covers the points between
mesh points by two interpolation lemmas. We first describe the mesh, then the two lemmas, then the certified
numbers.

\paragraph{The witness.} The file \prog{code/ceiling/proof/adjusted.txt} has fifteen lines: the density $2$ and $10^7f$ with
$f=217.4829857$; the twelve rows of $W$; and the two rows of the rule. The verifier \prog{code/ceiling/proof/check.cpp} checks
$0\le f\le500$, the nonnegativity of the coefficients of $L^*,P^*,N^*,R^*$, the caps $P^*\le2100$ and $R^*\le1300$,
and caps on the value, on the first difference times $2$ and on the second difference times $4$ of the coefficients
(in units of $10^7$): $(6001,391,241)$ for $U^*$, $(4001,901,1201)$ for $L^*$ and $P^*$, $(33,16,16)$ for $M^*$,
$(401,161,221)$ for $N^*$, $(3001,801,1201)$ for $R^*$ and $(7,4,6)$ for $g$. Because the lower-degree spline bases
are nonnegative and sum to one, these bound the absolute value, first and second derivative of each spline. The
program \prog{code/ceiling/proof/summary.py} repeats these checks with the tighter value caps $2100$ for $P^*$ and $1300$ for
$R^*$, which are the bounds the curvature computations use, and checks that the last two rows coincide with the
lists of the rule.

\paragraph{The mesh.} The 704 cells $h=1811,\dots,2514$ cover $[36.22,50.30]\supset(36.23,50.30]$. Each cell is
split into $n_k=12$ intervals, so the checking stocks are $k=h/50+n/600$, $n=0,\dots,12$, and $\Delta=1/600$. At
each checking stock and in each branch the saving grid runs from $0$ to the cap $S_j$, with steps at most $1/n_s$
below $.05$ (the point $.05$ is inserted if crossed) and at most $1.5/n_s$ above it, $n_s=1400$. Points are inserted
by bisection until every neighboring pair has the same active labels, or is within $10^{-11}$. The labels are the
active line of $l$, the active line of $E_{ij}$ (including zero), the active term of $Y^+_j$, and the side of
$.11Y^+_j=D_j$. At each saving vertex the branch terms are maximized over the continuation as described above. For
every rectangle of consecutive vertices the program computes, for each available plane, the maximum over the four
corners of a bound on $\cS_{\eta,\lambda}-W_i(k,x,Y^*)$, takes $\sigma_0$ as the least of these over the ordinary
planes, applies \eqref{E:eq-reduce} for each joint plane (for $h\le2099$), and keeps the least result. The largest
value over all rectangles, checking stocks and cells is the mesh maximum for the previous regime $i$.

\paragraph{Directed arithmetic.} The verifier \prog{code/ceiling/proof/check.cpp} encloses every quantity in an interval whose
endpoints are signed integers at scale $10^{13}$; products use 128-bit integers, divisions round outward, and
signed overflow traps. Production at the integer anchors $36,\dots,51$ is bracketed by exact integer 25th roots
(\prog{code/ceiling/proof/generate.py}); between anchors $(1+t)^{.36}$ is a degree-nine binomial sum with an explicit remainder,
and logarithms use the odd series of $\log\frac{1+\zeta}{1-\zeta}$ through degree 21 with an explicit tail, as in
Annex~C. Each remainder receives a full unit in both directions. Every spline evaluation is checked to stay within
one closed knot interval. The program asserts, at each checking stock, $w_j>.16$, $0<S_j<.37$, $S_j<w_j$,
$p_j>36$, $p_j+S_j<51$, $0<D_j(0)<2\cdot10^{-5}$, and, at each saving vertex, $0\le x<.45$, $0<D_j<.45$ and
$|r_j|<45$. The ordinary table is evaluated at the lower endpoints of the normalized coordinates, whose enclosures
have width below $10^{-10}$ (asserted); with partials at most $.075$ and $f\le500$ this costs at most
$2(.075)(10^{-10})(500)$, and the program adds $75{,}000$ units of $10^{-13}$ to each such evaluation. Joint planes
are evaluated with interval coordinates, choosing the endpoint of $u_Bu_G$ by the sign of its coefficient. In the
reduction \eqref{E:eq-reduce} every quantity is rounded in the safe direction: $d_0$ and $v_0$ down, $x_+$ up, the
argument $v_0+.982\omega/(f\lambda)$ down (using the upper endpoint of $f$), and $\Psi$ down, with lower endpoints of
the nonnegative coefficients. For the increments of $\phi_r$ the program uses the exact formula: with $z_0=(r-x_+)_+$
and $a_0=\min(t,z_0)$, $\phi_r(x_++t)-\phi_r(x_+)=a_0(2z_0-a_0)/(2r)$. The program also carries an additional
penalty term on repeated regimes; its coefficient is zero in every input (\prog{code/ceiling/proof/generate.py} writes $0$), so
it plays no role. The input file is written by \prog{code/ceiling/proof/generate.py}, which reads the tables with assertions on
every index; it also checks, on the ordinary table, the bounds on partials and the separate convexity used below,
and on the joint table the row ranges below $.01$. The program \prog{code/ceiling/proof/knots.cpp} checks that, at zero saving,
$D_j$ lies in $[1.17011121,1.54325406]\cdot10^{-5}$ at every stock knot of spacing $.02$.

\begin{lemma}[Saving interpolation]\label{E:lem-saving}
Fix a checking stock, a previous regime and a plane. On every rectangle of consecutive saving vertices, at every
point and every feasible continuation, $\cS_{\eta,\lambda}-W_i(k,x,Y^*)$ exceeds the largest of its corner bounds
(each maximized over the continuations at the corner) by at most
\[
 \eps_s=\frac{52000}{8n_s^2}+.0002 .
\]
\end{lemma}

\begin{proof}
\emph{Paths.} Take a segment between consecutive vertices in one saving coordinate, say $s_j$, with matched labels.
On it $l$ is affine, the active job-loss line makes $E_{ij}$ affine up to its endpoint error, the upper cap is one
affine function, and the side of $.11Y^+_j=D_j$ does not change. (The side can change only in one direction,
because $D_j=\mathcal A_j(q_j)-C_j$ has slope $1+\mathcal A_j'(q_j)>1$ in $s_j$, with $\mathcal A_j'\in(0,.054)$,
while $Y^+_j$ is nonincreasing.) At each end mark the three heights $l(s_j)$, $Y^+_j(s_j)$ and $D_j/.11$ clipped
between them. The strips between like heights are bounded by the \emph{chords} of these heights between the two
ends, not by the curves themselves; so the paths below are affine. A feasible interior point lies in one strip, at
some proportion $\theta$ between its lower and upper chord; join it to the points of the same proportion at the
two ends, which are feasible there. Along such a path $x$ and $Y^*$ are affine.

\emph{Convex parts.} Each ordinary plane $\cB_{\eta,0}$ is separately convex in $(u_B,u_G)$ (checked on the table),
and $u_j$ is affine in $s_j$ at fixed capital, so no knots of the inner mesh need to be inserted. A joint plane is
bilinear, and the restored term $f\lambda\bar E$ is a positive multiple of a convex function of the savings. The
term $-\eta\avg{C_j}=-\eta\avg{H_j-s_j}$ is affine. The current term $-W_i(k,x,Y^*)$ is convex along the paths,
because $W_i$ is concave in $(t,y)$ and $x,Y^*$ are affine there. The squared error $r_j^2$ is convex in $q_j$:
$(r_j^2)''=2000(1000-r_j)/q_j^2>0$ as $|r_j|<45$.

\emph{Concave parts.} The remaining future terms $W_j(q_j,D_j,y_j)$, with $q_j=p_j+s_j$, depend on $s_j$ alone and
carry the weight $Q_{ij}$. On the paths $|\partial_sD_j|\le1.054$, $|\partial_s^2D_j|\le.001$, $|\partial_sy_j|\le80$
(the upper slope is at most $1+1/.013$ and the middle slope $1.054/.11$) and $|\partial_s(.11y_j)|<9$. By the product
rule, with the coefficient bounds of the witness, $\phi_r'\in[0,1]$ and $\phi_r''=-1/r$ on $t<r$, the program
\prog{code/ceiling/proof/calculus.py} bounds the negative curvature in $s_j$ in rational arithmetic by $50{,}341$, with
$P^*\le2100$ and $R^*\le1300$ and the radii $.29$ and $.05$. On the middle strip $\partial_s^2y_j=\theta\,
\partial_s^2D_j/.11$ is not zero; this adds at most $33\times.001/.11<.31$, which is absorbed by the slack below
$52{,}000$. For $s_j\ge.05$ we have $D_j>s_j\ge.05$, since $D_j$ has slope above one and $D_j(0)>0$, so
$\phi_{.05}(D_j)$ is constant and the bound falls to $21{,}457$; and $1.5^2\times21{,}457<52{,}000$.

\emph{The chord inequality.} A function on an interval of length $\delta$ whose second derivative is at least $-C$
exceeds its chord by at most $C\delta^2/8$. Apply this in each coordinate. A separately convex function lies below
the bilinear interpolation of its corner values, and the concave parts depend on one coordinate each, with weights
$Q_{ij}$ that sum to one. So a single allowance $52{,}000/(8n_s^2)$ covers both coordinates. The bilinear
interpolation of corner bounds is at most their maximum.

\emph{Ties, rounding and tiny segments.} The checked interval widths for the extra loss, the upper cap and the
comparison with $D_j$ are at most $1$, $1$ and $2$ times $10^{-10}$. A selected loss line misses the true chord by at
most $10^{-10}$, the clipped height can be projected within $6\cdot10^{-10}$, and a near tie in the future minimum
costs at most $401\cdot10^{-9}$. On a segment shorter than $10^{-11}$ across a change of labels, use the nearer
endpoint instead, moving saving by at most $10^{-11}$ and height by at most $80$ times this. The score has slope at
most $10^5$ in saving and $10^3$ in height, including the restored loss and the mesh terms. All these errors
together fit in the reserve $.0002$.
\end{proof}

\begin{lemma}[Stock interpolation]\label{E:lem-stock}
Let $k$ lie between two consecutive checking stocks $k_0<k_1=k_0+\Delta$ of a cell, and hold the savings, the
continuations and $m$ fixed. Then the left side of \eqref{E:eq-test} at $k$ exceeds the larger of its certified
bounds at $k_0$ and $k_1$ by at most
\[
 \eps_k=\frac{5600\,\Delta^2}{8}+\frac{.001(401)\,\Delta}{2}+\frac{.031\,f\,\Delta}{4}.
\]
\end{lemma}

\begin{proof}
\emph{Coverage.} The caps from Lemmas~\ref{D:lem-credit} and~\ref{D:lem-persist} are constant on the cell, and the
bounds $l(s)\le y\le Y^+_j(s)$ do not depend on $k$. The verifier asserts $S_j<w_j$ at every checking stock, so the
cap $w_j$ never binds; in addition the caps are enlarged at both endpoints by $.05\Delta$, which covers the change of
$w_j$ since $0<w_j'<.05$. So a saving and continuation feasible at $k$ are tested at both $k_0$ and $k_1$, and the
normalized savings stay below one. With $m$ fixed, $v$ is fixed (it depends on the savings and $m$ only) and the
terms $f\lambda m$ are constant in $k$. The certified endpoint bound, obtained from \eqref{E:eq-reduce}, dominates
the score at that endpoint for every fixed $m$.

\emph{Smooth curvature.} For fixed smooth choices the program \prog{code/ceiling/proof/calculus.py} bounds the negative
curvature in $k$ of the score of a single plane by $5{,}345$. It uses $|r_j|<45$ and $|\partial_k^2r_j|<8$ (cost
$720$ for the square); for the future and current $W$ terms, $|\partial_kD_j|<.001$, $|\partial_k^2D_j|<.0017$,
$q_j'\le1$, $|q_j''|\le.0013$ and $x+v<.46$; and for the planes, $f\le500$ times
$2(.075)(.22)+2(.6)(.32)^2+.15(.0005)+8(.00002)$, from $|u_j'|\le.32$, $|u_j''|\le.22$, the mesh partials,
$|H_j''|<.0005$ and $|\partial_k^2(E_{ij}/\rho_j)|<.00002$. The bound $|\partial_kD_j|<.001$ follows from the knot
check: at zero saving $D_j\in(10^{-5},2\cdot10^{-5})$ at the stock knots of spacing $.02$, and with
$|\partial_k^2D_j|<.0017$ the chord error is at most $.0017(.02)^2/8<10^{-7}$; so the oscillation of $D_j(\cdot,0)$
is below $.0000201$, a one-sided step of $.15$ inside the range gives
$|\partial_kD_j(k,0)|\le.0000201/.15+.0017(.15)/2$, and moving the saving up to $.37$ adds at most $.001(.37)$.

\emph{Kinks.} Crossing a grid line of the ordinary table gives an upward jump of slope in $k$: $u_j$ decreases in
$k$ ($u_j'=-u_jw_j'/w_j\le0$) and the table is separately convex, so the jump is convex and needs no allowance;
simultaneous crossings add. The current term $-N^*_i\min(x+v,.11Y^*)$ is a maximum of two smooth terms, so its kinks
are convex too. The future term $N^*_j\min(D_j,.11y_j)$, with $y_j$ fixed, has a concave kink with slope jump at
most $401\times|\partial_kD_j|\le.401$; a concave kink of slope jump $J$ raises the function above its chord by at
most $J\Delta/4$, and the charge $.001(401)\Delta/2$ is an upper bound for it. The functions $\phi_r$ are
continuously differentiable and the splines twice so.

\emph{Changing the minimizing plane.} Write $g^w_j=w_j'/w_j\in[0,.32]$. At fixed savings, the derivative in $k$ of
an ordinary plane before multiplication by $f$ is
\[
 -\sum_jg^w_ju_j\,\partial_j\cB_{\eta,0}-\eta\avg{H_j'} ,
\]
since $u_j'=-g^w_ju_j$ and $\partial_kC_j=H_j'$. On a small square of the table and for fixed $g^w$ this is bilinear
in $(u_B,u_G)$, so its range is attained at the four corners; with $.039\le H_j'\le.048$, the integer comparisons in
\prog{code/ceiling/proof/generate.py} place it in $[-.009,.020]$ for every row of the table. For a joint plane the absolute
derivative is at most $2(.01)(.32)+.025(.048)+8(.0004)=.0108$, from the row ranges below $.01$, $|\eta|\le.025$,
$\lambda\le8$ and $|\partial_k(E_{ij}/\rho_j)|\le.45(.0008)/.99^2<.0004$ (the restored loss). The terms $f\lambda m$
are constant in $k$ because $m$ is held fixed. So the derivatives of any two planes differ by at most $.0308<.031$.
Let $\cP_0$ and $\cP_1$ be the planes that minimize at $k_0$ and $k_1$, and let $\delta$ be the difference of their
chords, so that $\delta(0)\le0\le\delta(1)$ and $\delta(1)-\delta(0)\le.031f\Delta$. At the fraction $t$ of the
interval, the smaller of the two chords exceeds the interpolation of the two endpoint minima by at most
$\min\{t\,\delta(1),(1-t)(-\delta(0))\}\le t(1-t)(\delta(1)-\delta(0))\le.031f\Delta/4$. Each plane's own curvature
is covered by the smooth bound, which holds for every plane, so the common curvature and kink allowances are added
once. Interpolating the chosen planes separately before taking the smaller value avoids assuming that one plane is
optimal on a whole interval. Adding the three parts proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{E:thm-ceiling-three}]
By Lemmas~\ref{E:lem-eliminate}, \ref{E:lem-saving} and~\ref{E:lem-stock}, the left side of \eqref{E:eq-test} at
any tested point is at most the mesh maximum for its previous regime plus $\eps_s+\eps_k$ (the allowance $\eps_s$
is common to all planes, so it passes through \eqref{E:eq-reduce} unchanged). So \eqref{E:eq-test} holds with
$M_i$ equal to the mesh maximum plus $\eps_s+\eps_k$, and each allowance enters the average $(M_B+M_G)/2$ once.
The verifier \prog{code/ceiling/proof/check.cpp}, run by \prog{code/ceiling/proof/run.sh}, gives the following integers in units of
$10^{-13}$ of a squared thousandth; the two maxima precede both allowances.
\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Directed value\\
\midrule
Previous $B$, mesh maximum (cell 1812, substep 10) & 22593169893548\\
Previous $G$, mesh maximum (cell 2020, substep 12) & $-2976229998997$\\
Stock allowance $\eps_k$, $n_k=12$, $\Delta=1/600$ & 50877663432\\
Saving allowance $\eps_s$, $n_s=1400$ & 35163265307\\
\midrule
Half-sum of maxima, rounded up, plus both allowances & \textbf{9894510876015}\\
\bottomrule
\end{tabular}
\end{center}
Each of the three parts of $\eps_k$, and $\eps_s$, is rounded up at $10^{-13}$: $\eps_k=.0019444\ldots+.00033416\ldots+.0028091\ldots$ with
$f=217.4829857$, and $\eps_s=.0033163\ldots+.0002$. The half-sum of the maxima is $9808469947275.5$, rounded up to
$9808469947276$. The upper bound on the mean of $r^2$ is therefore $.9894510876015$ squared thousandths, that is
$989{,}451.0876015$ squared ppm, or $994.71$ ppm before rounding up. Lemma~\ref{E:lem-test} gives the ceiling
$995$ ppm, both for the stationary law and almost surely for the upper limit of the time root mean square. A
negative maximum is possible because the test contains changes of signed functions; only the average enters. The
program \prog{code/ceiling/proof/summary.py} reconstructs the allowances, the average and the conversion in exact rational
arithmetic.
\end{proof}

\paragraph{Thin margins.} The margin of the theorem is thin, and we state it openly. The bound is
$989{,}451.09$ squared ppm. The slack to $995^2=990{,}025$ is $573.91$ squared ppm, about $.058\%$ of it; the slack to
$1{,}000^2$ is $10{,}548.91$ squared ppm. A ceiling of $994$ would need at most $988{,}036$ and is not proved. At
$n_s=1400$ the saving allowance could grow to about $.00409$ before $995$ failed; it is $.00352$. The other close
comparisons are: the spread $T_G-T_B$ is at least $.0150611$ against $.015$ in Lemma~\ref{E:lem-regime};
$7/(64\cdot3.4)=.03217$ against $.032$; $1-.512\cdot.035=.98208$ against $.982$; the derivative spread of the planes,
$.0308$ against $.031$; the saving curvature, $50{,}341$ against $52{,}000$; the stock curvature, $5{,}345$ against
$5{,}600$; at zero saving, $D_j$ in $[1.17\cdot10^{-5},1.55\cdot10^{-5}]$ against $(10^{-5},2\cdot10^{-5})$; and the
margins of the household tables listed at the end of Section~\ref{E:sec-household}.

\paragraph{Replication.} The script \prog{code/ceiling/run_all.sh} at the root of the folder reruns the household tables, the
input generation and the final check, and compares every stored table and transcript with the regenerated one. For
the final inequality on the stored tables alone, \prog{code/ceiling/proof/run.sh} runs \prog{code/ceiling/proof/harmonic.py},
\prog{code/ceiling/proof/calculus.py}, \prog{code/ceiling/proof/knots.cpp}, \prog{code/ceiling/proof/check.cpp} and \prog{code/ceiling/proof/summary.py}.

\subsection{What this annex does not claim}\label{E:sec-not}

The theorem concerns one explicit rule. It gives no ceiling below \ceilfit\ppm{} for the reference rule, and no
lower bound for the rule of this annex. It does not bound the error of a single quarter. It rests on the results
of Annexes~A, C and~D listed in Section~\ref{E:sec-setting}, and on the computations described above.

\providecommand{\esssup}{\operatorname*{ess\,sup}}
\providecommand{\klo}{k_{\mathrm{lo}}}
\providecommand{\khi}{k_{\mathrm{hi}}}
\providecommand{\cF}{\mathcal F}

\section{A miss on some history: pointwise lower bounds in every equilibrium}\label{F:sec}

Annexes C to E bound the long-run root mean square of the forecast error from above. This annex goes the other
way, but for a different quantity. It shows that in every equilibrium the one-quarter error of a capital-and-regime
forecast is large on some histories: there is a set of positive probability on which next capital lies above
the forecast by more than a stated amount. The forecasts are the lower predictor of Annex~C and the reference
rule. The bound is on the essential supremum of the error, not on its root mean square. It therefore does not
contradict the small root mean square errors that the simulation literature reports for fitted log-linear rules,
or the ceilings of the earlier annexes. What it does rule out is a proof that controls every history by a narrow
interval around one of these forecasts.

The economic reason is simple. Let $d$ be the capital at which the gross return in a recession makes a patient
household exactly indifferent to saving, $.99R_B(d)=1$. Below $d$ the return is high enough that an employed
household, which saves more than it needs to smooth consumption, accumulates assets that then grow
geometrically. If next capital were always close to a forecast that pushes capital below $d$ during a long
recession, a cohort of employed households would eventually own more than the whole capital stock. So next
capital cannot stay that close to the forecast on every history. The proof is by contradiction and does not
say on which histories the forecast misses.

Every statement holds in every strictly stationary sequential equilibrium of the benchmark
(Definition~\ref{A:def-equilibrium}). The public state may include the population and the whole contingent tree
of future capital; productivity is the only new aggregate shock. Such equilibria exist
(Theorem~\ref{A:thm-existence}). Uniqueness is not proved, nor is the existence of an equilibrium that is a
function of the regime and the wealth distribution alone. The theorem needs neither.

\subsection{Statement}\label{F:sec-statement}

\paragraph{Notation.} We use the timing and prices of Annex~C (Section~\ref{C:sec-setting}). Quarter $t$ has
regime $j_t\in\{B,G\}$ and starting capital $K_t$; next capital $K_{t+1}$ is chosen in quarter $t$. With
$z=(.99,1.01)$ and $L=(1,16/15)$,
\begin{gather*}
 Y_j(k)=z_jk^{.36}L_j^{.64},\qquad F_j(k)=.975k+Y_j(k),\\
 R_j(k)=F_j'(k)=.975+.36\,Y_j(k)/k,\qquad y_j(k)=\tfrac{32}{45}\,Y_j(k)/L_j .
\end{gather*}
$R_j(k)$ is the gross return on assets carried into a quarter of regime $j$ with capital $k$; it decreases in
$k$. $y_j(k)$ is the earnings of an employed household; it increases in $k$. The unemployment benefit is zero.
A household of type $(j,b)$ ($b=1$ employed, $b=0$ unemployed) that carries assets $a\ge0$ into the quarter has
cash $x=R_j(k)a+by_j(k)$, consumes $c$, and carries $x-c\ge0$ into the next quarter. Market clearing says that
capital equals the population integral of assets.

The \emph{lower predictor} of Definition~\ref{C:def-predictor} is, for $k\in[36,51]$,
\[
 p_j(k)=F_j(k)-H_j(k),\qquad H_j(k)=10^{-12}\sum_{n=0}^{6}h_{jn}\Big(\frac{k-45}{9}\Big)^{n},
\]
with the integer coefficients
\begin{center}\small
\begin{tabular}{@{}crr@{}}
\toprule
$n$ & $h_{Bn}$ & $h_{Gn}$\\
\midrule
0 & 3086039386405 & 3108067579326\\
1 & 386476108944 & 387250267245\\
2 & $-11665537651$ & $-11725861499$\\
3 & 1115200847 & 1122473200\\
4 & $-136638177$ & $-137471681$\\
5 & 19624045 & 19862327\\
6 & $-2806123$ & $-2990069$\\
\bottomrule
\end{tabular}
\end{center}
The reference rule is $f_j(k)=k\,(k_{*j}/k)^{\alpha_j}$ with $k_*=(36.61,42.46)$ and $\alpha=(.035,.037)$, that
is, $f_B(k)=36.61^{.035}k^{.965}$ and $f_G(k)=42.46^{.037}k^{.963}$. Finally let
\[
 d=\Big(\frac{.36(.99)}{1/.99-.975}\Big)^{25/16}=37.3973433446\ldots
\]
Since $L_B=1$, $R_B(k)=.975+.36(.99)k^{-.64}$, so $d$ is the unique capital with $.99R_B(d)=1$. Note that
$\log(d/f_B(d))=.035\log(d/36.61)$.

The \emph{stationary law} is the common law, at any date $t$, of the triple $(K,i,q)=(K_t,j_t,K_{t+1})$: current
capital, current regime and next capital. An essential supremum below is taken under this law, jointly over both
regimes.

\begin{theorem}[A positive-probability one-quarter miss; computer-assisted]\label{F:thm-miss}
In every strictly stationary sequential equilibrium of the benchmark, under the stationary law,
\begin{align}
 \esssup\,\log\frac{q}{p_i(K)}&\ \ge\ \log\frac{d}{p_B(d)}\ >\ .0010455, \label{F:eq-mult}\\
 \esssup\,\big(q-p_i(K)\big)&\ \ge\ d-p_B(d)\ >\ .0390797, \label{F:eq-add}\\
 \esssup\,\log\frac{q}{f_i(K)}&\ \ge\ .035\log\frac{d}{36.61}\ >\ .0007447. \label{F:eq-fit}
\end{align}
In particular, with positive probability the one-quarter log error of the reference rule exceeds $\missfit\ppm$
($.074\%$).
\end{theorem}

The three numbers on the right are $\log(d/p_B(d))=.00104553\ldots$, $d-p_B(d)=.03907975\ldots$ and
$.035\log(d/36.61)=.00074473\ldots$; the stated decimals are rounded down. The last sentence of the theorem
follows from~\eqref{F:eq-fit}: if the set where $\log(q/f_i(K))>.0007447$ had probability zero, the essential
supremum would be at most $.0007447$.

\begin{corollary}[No narrow interval on every history]\label{F:cor-interval}
In every strictly stationary sequential equilibrium of the benchmark, the event $q>p_i(K)\exp(.001)$ has
positive probability under the stationary law. Hence no proof can establish $p_i(K)\le q\le p_i(K)\exp(.001)$
on every history. For the geometric midpoint $\widehat q=p_i(K)\exp(.0005)$ of that interval, the one-quarter log
error $\log(q/\widehat q)$ exceeds $.0005455$ ($545.5\ppm$) on a set of positive probability. So such an interval
argument cannot certify a $500\ppm$ ceiling with the geometric midpoint.
\end{corollary}

\begin{proof}
By~\eqref{F:eq-mult}, $\esssup\log(q/p_i(K))>.0010455>.001$, so $\log(q/p_i(K))>.001$ with positive probability.
Also $\esssup\log(q/\widehat q)=\esssup\log(q/p_i(K))-.0005>.0005455$.
\end{proof}

\subsection{What the theorem does and does not say}\label{F:sec-scope}

\paragraph{Positive probability only.} Each line of Theorem~\ref{F:thm-miss} bounds an essential supremum from
below. It says that the error exceeds the stated number on a set of positive probability. It says nothing about
how large that probability is, or how often such quarters occur along a path. It gives no lower bound on the
root mean square error. The bounds are one-sided: next capital lies \emph{above} the forecast. The essential
supremum is taken jointly over both regimes; the proof needs the envelope in both regimes, so it does not give a
statement about recessions alone.

\paragraph{Nothing about how often.} The proof is by contradiction and does not locate the histories on which
the error is large. Its argument follows a very long run of consecutive recessions. The length of that run
depends on how close a hypothetical violation would be to the threshold, and the proof gives no bound on it.
Under the regime chain a given run of $N$ recessions has probability $\tfrac12(7/8)^{N-1}$. Because the theorem
bounds only an essential supremum, it is compatible with a small root mean square error (the simulation
literature reports about $\believedppm\ppm$ in sample for fitted log-linear rules), and with the root mean
square ceilings of Annexes~C to~E. A ceiling on the root mean square error is not a bound on each quarter's
error. The theorem shows that no bound on each quarter's error of the reference rule, holding almost surely,
can be as small as $\missfit\ppm$.

\paragraph{What it rules out.} A natural route to an upper bound is to show that next capital lies, on every
history, in a narrow interval around a forecast, and then to use the midpoint. Corollary~\ref{F:cor-interval}
shows that for the lower predictor this route cannot deliver $500\ppm$: the upper end $p_i\exp(.001)$ is violated
with positive probability in every equilibrium. This holds however good the description of household behavior
is, because the theorem holds in every equilibrium. It places no comparable restriction on a proof of a
long-run root mean square ceiling that allows rare large errors.

\paragraph{What it uses.} The proof uses the range $\Kmin<K_t\le\Kmax$ of Lemma~\ref{C:lem-range}, the household
Euler inequality and finite value (Lemmas~\ref{A:lem-euler} and~\ref{A:lem-policy}), and the exact conditional
job flows, the regime chain, strict stationarity and market clearing of Definition~\ref{A:def-equilibrium}. It
does \emph{not} use any ceiling of Annexes~C to~E. It does not use the inequality $q\ge p_i(K)$ of Annex~C
directly; that inequality enters only through the proof of the range in Annex~C, which uses it. The lower
predictor enters only as a fixed function against which the error is measured.

\subsection{Proof of Theorem~\ref{F:thm-miss}}\label{F:sec-proof}

Fix an equilibrium in the class. We argue by contradiction for each of the three lines at once. Throughout,
let
\[
 \klo=37.40,\qquad \khi=43.78,\qquad u_B(k)=\klo+.966(k-\klo),\qquad u_G(k)=\khi+.965(k-\khi).
\]
Note $\Kmin<d<\klo$, $u_B(\khi)<\khi$ and $u_G(\khi)=\khi$.

\subsubsection{Step 1: the common envelope}

Suppose the first (weak) inequality in one of the three lines fails.

\emph{Line~\eqref{F:eq-mult}.} Then $\esssup\log(q/p_i(K))=\log m$ for some real $m$ with $0<m<d/p_B(d)$. (The
essential supremum is finite because $q$ and $p_i(K)$ lie in a bounded interval of positive numbers.) Put
$g_i=m\,p_i$.

\emph{Line~\eqref{F:eq-add}.} Then $\esssup(q-p_i(K))=c$ with $c<d-p_B(d)$. Put $g_i=p_i+c$.

\emph{Line~\eqref{F:eq-fit}.} Then $\esssup\log(q/f_i(K))=\log m$ with $0<m<d/f_B(d)$. Put $g_i=m\,f_i$.

In each case
\begin{equation}\label{F:eq-env}
 K_{t+1}\le g_{j_t}(K_t)\quad\text{almost surely},
\end{equation}
and $g_B(d)<d$, because the multiplier or increment is strictly below its critical value. The program of
Section~\ref{F:sec-constants} shows $d/p_B(d)<1.001047$, $d-p_B(d)<.0391$ and $d/f_B(d)<1.000746$. So the
hypothesized $m$ or $c$ is below the corresponding upper value
\[
 m_1=1.001047,\qquad c_1=.0391,\qquad m_2=1.000746 .
\]

\paragraph{All dates and all continuations.} By strict stationarity,~\eqref{F:eq-env} holds almost surely at
each date. A countable union of null sets is null, so it holds almost surely at all dates at once. Every finite
word of regimes has positive probability (at least $\tfrac12(1/8)^{n-1}$ for a word of length $n$), so the
envelope also holds almost surely conditionally on any such word. Below we fix one set of histories of
probability one on which~\eqref{F:eq-env} holds at every date, the range of Lemma~\ref{C:lem-range} holds at every
date, and the household facts of Annex~A hold for almost every household.

\begin{lemma}[Envelope properties; computer-assisted]\label{F:lem-envelope}
In each of the three cases, $g_B$ and $g_G$ are increasing, and
\begin{align}
 0<g_i'(k)<1&\qquad(\Kmin\le k\le\Kmax),\label{F:eq-slope}\\
 g_i(k)\le u_i(k)&\qquad(\klo\le k\le\khi).\label{F:eq-cap}
\end{align}
\end{lemma}

\begin{proof}
The program \prog{code/miss/tube.py} runs every test with the upper values $m_1$, $c_1$, $m_2$. Each test is
monotone in the multiplier or the increment, so it carries over to any smaller hypothesized $m$ or $c$. The tests
are as follows; their arithmetic is described in Section~\ref{F:sec-constants}.

\emph{Slopes of $p_j$.} On $[36,54]$ we have $|(k-45)/9|\le1$, so each nonconstant term of $H_j$ is bounded by its
absolute coefficient. This gives $.039<H_j'<.048$ and $|H_j''|<.0005$. The return is decreasing, and its values
at $k=36$ and $k=51$ give $1<R_j<1.014$ on $[36,51]$. Since $R_j'=-.64(R_j-.975)/k$, also $|R_j'|<.0008$ there.
Hence $p_j'=R_j-H_j'$ lies in $(1-.048,\;1.014-.039)$, so $p_j'>0$ and $m_1p_j'<m_1(1.014-.039)<1$. These slope
bounds hold on $[36,51]$, which contains the capital range. The additive form $p_j+c$ has the same slope.

\emph{Slopes of $f_j$.} $f_j'(k)=(1-\alpha_j)f_j(k)/k\le .965\,f_j(k)/k$, and $f_j(k)/k=(k_{*j}/k)^{\alpha_j}$
decreases in $k$. The program checks $f_j(\Kmin)/\Kmin<1.01$. So $0<m_2f_j'<m_2(.965)(1.01)<1$ for $k\ge\Kmin$.

\emph{Caps for $p_j$.} Let $\phi(k)=u_j(k)-m_1p_j(k)$ or $\phi(k)=u_j(k)-p_j(k)-c_1$. The program evaluates
$\phi$ from an upper bound for $p_j$ at the 639 nodes $\klo+n/100$, $n=0,\dots,638$ (the last node is $\khi$).
Between two nodes, at spacing $h=.01$, a twice differentiable function is at least the smaller of its two
endpoint values minus $\max|\phi''|\,h^2/8$. Here $|\phi''|\le m_1|p_j''|$ and
$|p_j''|\le|R_j'|+|H_j''|<.0013$. The program checks that the minimum nodal value of $\phi$ exceeds
$m_1(.0013)(.01)^2/8$ (this charge is also used, conservatively, for the additive form).

\emph{Cap for $m_2f_B$.} The function $m_2f_B$ is concave, so it lies below its tangent at $\klo$. The program
checks that the tangent starts below $u_B$, $\klo-m_2f_B(\klo)>.0000562$, and has smaller slope,
$m_2(.965)f_B(\klo)/\klo<.965<.966$. So the tangent, and with it $m_2f_B$, lies below $u_B$ on $[\klo,\khi]$.

\emph{Cap for $m_2f_G$.} The program checks $42.46^{37}m_2^{1000}<43.34^{37}$, that is,
$m_2\,42.46^{.037}<43.34^{.037}$. By the weighted inequality of arithmetic and geometric means,
$m_2f_G(k)<43.34^{.037}k^{.963}\le .963k+.037(43.34)$. This is linear in $k$, and the program checks that it is
below $u_G(k)-.003$ at $k=\klo$ and $k=\khi$, hence on $[\klo,\khi]$.
\end{proof}

\subsubsection{Step 2: capital is at most 43.78, and a long recession keeps it below $d$}

\begin{lemma}[Bounded capital and the recession trap]\label{F:lem-trap}
Under the hypothesis of Step~1:
\begin{enumerate}
\item[(a)] The essential supremum $M$ of $K_t$ satisfies $M\le\khi$.
\item[(b)] There are $l\in(\Kmin,d)$ and an integer $N_0$ with the following property. If $j_t=\dots=j_{t+N-1}=B$
with $N\ge N_0$, then $K_s<l$ for $s=t+N_0,\dots,t+N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{C:lem-range}, $M\le\Kmax$. Since $g_i$ is increasing and $K_t\le M$ almost surely,
\eqref{F:eq-env} gives $K_{t+1}\le g_{j_t}(M)\le\max_ig_i(M)$ almost surely. By stationarity $K_{t+1}$ has the
same law as $K_t$, so $M\le\max_ig_i(M)$. Suppose $M>\khi$. By~\eqref{F:eq-slope} and~\eqref{F:eq-cap},
\[
 g_i(M)<g_i(\khi)+(M-\khi)\le u_i(\khi)+M-\khi\le M
\]
for both $i$, a contradiction. So $M\le\khi$.

(b) By~\eqref{F:eq-slope}, $k\mapsto g_B(k)-k$ is strictly decreasing on $[\Kmin,\Kmax]$. It is negative at $d$.
By continuity choose $l$ strictly between $\Kmin$ and $d$, close enough to $d$ that $g_B(l)<l$, and put
$\delta=l-g_B(l)>0$. In a recession quarter with $K_s\ge l$, $K_{s+1}\le g_B(K_s)\le K_s-\delta$. In a recession
quarter with $K_s<l$, $K_{s+1}\le g_B(K_s)\le g_B(l)<l$. Since $K_t\le\khi$ by (a), at most
$N_0=\lfloor(\khi-l)/\delta\rfloor+1$ consecutive recession quarters bring capital below $l$ (if it stayed at
or above $l$ for $N_0$ quarters it would end at most $\khi-N_0\delta<l$), and further recession quarters keep
it there.
\end{proof}

The numbers $l$, $\delta$ and $N_0$ depend on the hypothesized violation. No bound on them, uniform over
violations, is needed: the argument only has to reach a contradiction for each fixed violation.

\subsubsection{Step 3: a bound on expected discounted earnings}

For a household in quarter $t$ define its discounted future earnings
\[
 W_t=\sum_{n\ge1}\frac{b_{t+n}\,y_{j_{t+n}}(K_{t+n})}{D_{t,n}},\qquad D_{t,n}=\prod_{s=1}^{n}R_{j_{t+s}}(K_{t+s}),
\]
where $b_s\in\{0,1\}$ is its employment in quarter $s$. Earnings start one quarter ahead and are discounted by the realized
gross returns. Let $\cF_t$ be the household's information in quarter $t$ (the public history, including the
contingent tree, and its own history).

\begin{lemma}[Expected payroll; computer-assisted]\label{F:lem-payroll}
Under the hypothesis of Step~1, almost surely: if $K_t\le\klo$ and the household's type in quarter $t$ is $(B,1)$,
then $\E[W_t\mid\cF_t]\le 252.927740$. For any type, if $K_t\le\khi$, then $\E[W_t\mid\cF_t]\le278.096334$.
\end{lemma}

\begin{proof}
\emph{Labels.} Use the grid of $6{,}381$ labels $k=\klo+n/1000$, $n=0,\dots,6380$, which runs from $\klo$ to
$\khi$. For a label $k$ and a current regime $i$, let $\tau_i(k)$ be $u_i(k)$ rounded up to the grid. Since
$u_i(\khi)\le\khi$ and $u_i$ is increasing, $\tau_i(k)$ is again a label. If $K_t\le k$ for a label $k$ and
$j_t=i$, then by~\eqref{F:eq-env}, monotonicity of $g_i$ and~\eqref{F:eq-cap},
\[
 K_{t+1}\le g_i(K_t)\le g_i(\max(K_t,\klo))\le g_i(k)\le u_i(k)\le\tau_i(k).
\]
This covers true capital below $\klo$ through the label $\klo$. Every history has a label, because
$K_t\le\khi$ by Lemma~\ref{F:lem-trap}(a).

\emph{The operator.} For types $v=(i,e)$ and $w=(j,b)$ let $P_{vw}$ be the probability of type $w$ next quarter
given type $v$ now: $Q_{ij}$ times the job-flow probability. By Definition~\ref{A:def-equilibrium} this is also
the conditional probability given $\cF_t$, whatever the rest of the history. For a function $X_v(k)$ on types and
labels define
\[
 (TX)_v(k)=\sum_{w=(j,b)}P_{vw}\,\frac{b\,y_j(\tau_i(k))+X_w(\tau_i(k))}{R_j(\tau_i(k))}.
\]
$T$ is monotone: $X\le X'$ implies $TX\le TX'$.

\emph{Induction.} Let $W_t^N$ be the sum defining $W_t$ cut off after $n=N$. We claim: for every $N$, every label
$k$ and type $v$, on the event that $K_t\le k$ and the type is $v$,
$\E[W_t^N\mid\cF_t]\le(T^N0)_v(k)$. For $N=0$ both sides are zero. For the step, write
$W_t^N=\big(b_{t+1}y_{j_{t+1}}(K_{t+1})+W^{N-1}_{t+1}\big)/R_{j_{t+1}}(K_{t+1})$. On the event that the next type
is $w=(j,b)$, we have $K_{t+1}\le\tau_i(k)$. Wages increase and returns decrease with capital, so
$y_j(K_{t+1})\le y_j(\tau_i(k))$ and $R_j(K_{t+1})\ge R_j(\tau_i(k))>0$. By the induction hypothesis, applied in
quarter $t+1$ with the label $\tau_i(k)$, $\E[W^{N-1}_{t+1}\mid\cF_{t+1}]\le(T^{N-1}0)_w(\tau_i(k))$. Taking
expectations given $\cF_t$ proves the claim. No monotonicity of $T^N0$ in the label is needed, because the claim
is indexed by an upper label.

\emph{The certificate.} The program exhibits a nonnegative $V$ on the grid with $V\ge TV$ (the check is described
in Section~\ref{F:sec-constants}; it is done with rounding that can only increase the right side). Then by
induction $T^N0\le T^NV\le V$ for all $N$. As $N\to\infty$, $W^N_t$ increases to $W_t$, and monotone convergence
gives $\E[W_t\mid\cF_t]\le V_v(k)$. The certified values are $V_{(B,1)}(\klo)=252.927740$ and
$\max_{v,k}V_v(k)=278.096334$.
\end{proof}

\subsubsection{Step 4: consumption is at most one percent of cash plus earnings}

\begin{lemma}[Consumption bound]\label{F:lem-consumption}
Let a household in quarter $t$ have cash $x$, consume $c$, and let $\overline W\ge\E[W_t\mid\cF_t]$. Then
$c\le .01(x+\overline W)$.
\end{lemma}

\begin{proof}
By Lemmas~\ref{A:lem-euler} and~\ref{A:lem-policy}, the household's value is finite, its consumption is positive,
and it satisfies the Euler inequality
\[
 \frac1{c_s}\ \ge\ .99\,\E\Big[\frac{R_{j_{s+1}}(K_{s+1})}{c_{s+1}}\ \Big|\ \cF_s\Big]
\]
at every quarter $s$. Equality is not needed; the inequality, which allows for the no-borrowing constraint,
suffices. Write $c_n=c_{t+n}$ and $D_n=D_{t,n}$ with $D_0=1$. Since $R_{j_{t+n}}(K_{t+n})$ is known in quarter
$t+n$, iterating the inequality gives $\E[D_n/c_n\mid\cF_t]\le1/(.99^nc)$. The function $1/z$ is convex, so by
Jensen's inequality
\[
 \E\Big[\frac{c_n}{D_n}\ \Big|\ \cF_t\Big]\ \ge\ \Big(\E\Big[\frac{D_n}{c_n}\ \Big|\ \cF_t\Big]\Big)^{-1}\ \ge\ .99^n c .
\]
Next, the budget. Let $a_{t+n+1}=x_{t+n}-c_n\ge0$ be assets carried out of quarter $t+n$, and
$x_{t+n+1}=R_{j_{t+n+1}}(K_{t+n+1})\,a_{t+n+1}+b_{t+n+1}y_{j_{t+n+1}}(K_{t+n+1})$. Dividing by $D_{n+1}$ and
summing from $n=0$ to $N$, the terms telescope:
\[
 \sum_{n=0}^{N}\frac{c_n}{D_n}+\frac{a_{t+N+1}}{D_N}=x+\sum_{n=1}^{N}\frac{b_{t+n}y_{j_{t+n}}(K_{t+n})}{D_n}
 \ \le\ x+W_t .
\]
Drop the nonnegative asset term and take expectations given $\cF_t$:
$\sum_{n=0}^N.99^nc\le x+\overline W$. Let $N\to\infty$; since $\sum_n.99^n=100$, $100c\le x+\overline W$.
\end{proof}

\subsubsection{Step 5: an employed cohort outgrows the capital stock}

Put $\eta=.99R_B(l)-1$. Since $l<d$ and $R_B$ is decreasing, $\eta>.99R_B(d)-1=0$.

\paragraph{Saving in a long recession.} Consider a recession quarter $s$ with $K_s<l$, and a household carrying
assets $a_s\ge0$ into it. Its cash is $x_s=R_B(K_s)a_s+b_sy_B(K_s)$, and it carries $a_{s+1}=x_s-c_s$ out. By
Lemma~\ref{F:lem-consumption}, $a_{s+1}\ge .99x_s-.01\overline W$. Since $K_s<l$, $.99R_B(K_s)>1+\eta$; since
$K_s>\Kmin$, $y_B(K_s)>y_B(\Kmin)$.
\begin{itemize}
\item If the household is employed, then $K_s<l<\klo$ and Lemma~\ref{F:lem-payroll} allow
$\overline W=252.927740$, and
\[
 a_{s+1}\ \ge\ (1+\eta)a_s+.01\big(99\,y_B(\Kmin)-252.927740\big)\ \ge\ (1+\eta)a_s+.001,
\]
because $.01\big(99\,y_B(\Kmin)-252.927740\big)>.0086$ (Section~\ref{F:sec-constants}), well above $.001$.
\item Whatever its employment, Lemma~\ref{F:lem-payroll} allows $\overline W=278.096334$, so
$a_{s+1}\ge(1+\eta)a_s-3$.
\end{itemize}

\paragraph{The cohort.} Choose an integer $n$ with $.001\big((1+\eta)^n-1\big)>6$, and an integer $m\ge0$ to be
fixed below. Consider the event $E$ that $j_t=B$ for $t=0,1,\dots,N_0+n+m-1$. Its probability is
$\tfrac12(7/8)^{N_0+n+m-1}>0$. On $E$, Lemma~\ref{F:lem-trap}(b) gives $K_s<l$ for $s=N_0,\dots,N_0+n+m$.

Let the cohort be the households employed in each of the quarters $N_0,\dots,N_0+n-1$. Unemployment in a recession
is exactly $.10$, and an employed household stays employed from one recession quarter to the next with
probability $1-2/45=43/45$. With exact conditional job flows (Definition~\ref{A:def-equilibrium}) the cohort has
mass $.9(43/45)^{n-1}>0$.

By the first bullet, applied $n$ times from $a_{N_0}\ge0$, every cohort member has
\[
 a_{N_0+n}\ \ge\ .001\sum_{r=0}^{n-1}(1+\eta)^r=\frac{.001\big((1+\eta)^n-1\big)}{\eta}\ >\ \frac6\eta .
\]
From then on, by the second bullet, whatever the members' jobs: if $a_s\ge6/\eta$ then
$a_{s+1}\ge(1+\eta)a_s-3\ge(1+\eta/2)a_s$, because $(\eta/2)a_s\ge3$. So the bound $a_s\ge6/\eta$ persists, and
\[
 a_{N_0+n+m}\ \ge\ (1+\eta/2)^m\,\frac6\eta
\]
for every cohort member. Assets are nonnegative, so by market clearing
\[
 K_{N_0+n+m}\ \ge\ .9\Big(\frac{43}{45}\Big)^{n-1}(1+\eta/2)^m\,\frac6\eta .
\]
Choose $m$ so large that the right side exceeds $\Kmax$. This contradicts $K_{N_0+n+m}<l$ on $E$, an event of
positive probability on which all the steps above hold almost surely.

So the hypothesis of Step~1 is false in each of the three cases. This proves the weak inequalities of
Theorem~\ref{F:thm-miss}. The strict decimal inequalities are certified in Section~\ref{F:sec-constants}. \qed

\begin{remark}
The cohort argument works on the whole contingent tree and does not use any recursive structure of the
equilibrium. It adapts to one-sided envelopes a recession-cohort and payroll argument used in earlier notes of
this work. Only the stock range, the Euler inequality with finite value, and the exact job flows are imported.
\end{remark}

\subsection{The certified constants}\label{F:sec-constants}

All numbers of this annex come from one program, \prog{code/miss/tube.py}, whose saved output is
\prog{code/miss/tube.txt}. It needs Python~3.10 or later and NumPy. It stops with an error if any check fails.

\paragraph{Arithmetic.} Prices, predictors and thresholds use Python integers and exact rational fractions. Every
fractional power is bracketed by an integer root. For example $Y_j(k)=(z_j^{25}k^9L_j^{16})^{1/25}$ is bracketed
between $y/10^{12}$ and $(y+1)/10^{12}$, where $y$ is the integer $25$th root of $10^{300}z_j^{25}k^9L_j^{16}$
rounded down, verified by $y^{25}\le\cdot<(y+1)^{25}$; the reference rule is bracketed in the same way with integer
$200$th and $1000$th roots. The exponential in the threshold comparisons is bounded above by
$1+x+x^2/2+x^3/6+x^4/(24(1-x))$, valid for $0<x<1$. The payroll recursion uses 64-bit integers, with the
directed rounding described below.

\paragraph{Thresholds.} The integer $16$th root brackets $d$:
$37.397343344643<d<37.397343344644$, and both ends lie in $(\Kmin,\klo)$. Write $d_-$ and $d_+$ for these ends.
Since $p_B$ and $f_B$ are increasing, $d/p_B(d)$ lies between $d_-/p_B(d_+)$ and $d_+/p_B(d_-)$, evaluated with
the outward bounds of $p_B$; likewise for $f_B$. Since $p_B'<1$, $k-p_B(k)$ is increasing, so
$d-p_B(d)$ lies between $d_--p_B(d_+)$ and $d_+-p_B(d_-)$. The program obtains
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Certified interval & Check \\
\midrule
$d/p_B(d)$ & $[1.001046080524,\ 1.001046080525]$ & $\exp(.0010455)<\cdot<m_1=1.001047$\\
$d/f_B(d)$ & $[1.000745015828,\ 1.000745015829]$ & $\exp(.0007447)<\cdot<m_2=1.000746$\\
$d-p_B(d)$ & $[.039079751956,\ .039079751959]$ & $.0390797<\cdot<c_1=.0391$\\
\bottomrule
\end{tabular}
\end{center}
The slack over the bound for $\exp(.0010455)$ is more than $3.3797\times10^{-8}$; over the bound for
$\exp(.0007447)$, more than $3.8469\times10^{-8}$; and $d-p_B(d)$ exceeds $.0390797$ by more than
$5.19\times10^{-8}$. These are the margins of the decimals in Theorem~\ref{F:thm-miss}: they reflect only the
rounding of the stated decimals. The upper checks against $m_1$, $m_2$, $c_1$ make every hypothesized violation in
Step~1 subject to the tests run with $m_1$, $m_2$, $c_1$. The margins $m_1-d/p_B(d)$ and $m_2-d/f_B(d)$ are only
about $9.2\times10^{-7}$ and $9.8\times10^{-7}$, and $c_1-(d-p_B(d))$ is about $2.0\times10^{-5}$; they need
only to be positive.

\paragraph{Envelope tests.} For each regime the program checks, with exact fractions: $2<H_j<4$,
$.039<H_j'<.048$ and $|H_j''|<.0005$ on $[36,54]$ by the absolute-coefficient bound; $R_j(36)<1.014$ and
$R_j(51)>1$; $.64(R_j(36)-.975)/36<.0008$; $m_1(R_j(36)-.039)<1$; $f_j(\Kmin)/\Kmin<1.01$ and
$m_2(.965)(1.01)<1$; the tangent and arithmetic-geometric mean tests of Lemma~\ref{F:lem-envelope}; and the 639
nodal tests for the forms $m_1p_j$ and $p_j+c_1$ with the interpolation charge $m_1(.0013)/80{,}000$. The minimum
nodal slacks after the charge are
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
 & $u_j-m_1p_j$ & $u_j-p_j-c_1$\\
\midrule
$j=B$ & $>.000056834452$ & $>.000073619655$\\
$j=G$ & $>.000901099633$ & $>.007589875316$\\
\bottomrule
\end{tabular}
\end{center}
The recession caps are thin, about $5.7\times10^{-5}$ for the multiplicative form and $7.4\times10^{-5}$ for the
additive form. For the reference rule, the tangent value slack at $\klo$ exceeds $.0000562$, its slope is below the
cap slope by more than $.001$, and the expansion line has slack at least $.003$. All these are certified in exact
arithmetic; thin here means only that a coarser envelope $u_B$ would fail.

\paragraph{Payroll.} On the $6{,}381$ labels the program computes, for each regime, the gross return from the
lower bound of $Y_j$, rounded down to a multiple of $10^{-8}$, and the employed earnings from the upper bound of
$Y_j$, rounded up to a multiple of $10^{-6}$. Values are integers in units of $10^{-6}$. The transition
probabilities $P_{vw}$ are exact integers over the common denominator $11{,}520$; each row is positive and sums to
$11{,}520$. They are built from the regime chain ($7/8$, $1/8$) and the exact conditional job flows of
unemployment tomorrow given unemployment and employment today: BB $(3/5,2/45)$, BG $(1/4,1/60)$, GB $(3/4,7/96)$,
GG $(1/3,1/36)$. One application of the computed operator $\widehat T$ divides $by+X$ by the rounded-down return
and rounds up, averages with the integer weights and rounds up, and reads the result at the label
$\tau_i(k)$, computed as $\lceil .966n\rceil$ in a recession and $6380-\lfloor.965(6380-n)\rfloor$ in an
expansion. Each of these roundings can only increase the value, so $\widehat TX\ge TX$ for every nonnegative
$X$.

The program iterates $\widehat T$ $1{,}800$ times from zero and adds $.01$ to every entry. These iterations only
locate a candidate $V$ and are not part of the proof. The proof uses only the final check, done in integers:
$V\ge0$ and $V-\widehat TV\ge0$ entrywise, so $V\ge\widehat TV\ge TV$. The minimum slack is $69$ units, that is
$.000069$. The values at $k=\klo$ are $250.293758$, $252.927740$, $253.357827$ and $254.885417$ for the types
$(B,0)$, $(B,1)$, $(G,0)$, $(G,1)$, and the largest entry is $278.096334$. Finally, with $y_B(\Kmin)$ bounded below
exactly, the program checks $99\,y_B(\Kmin)-252.927740>.1$ and reports the lower bound $.861061$. So
$.01\big(99\,y_B(\Kmin)-252.927740\big)>.0086$, against the $.001$ used in Step~5.

\paragraph{Overflow.} Before each step the program checks $0\le V\le300$ (in units, $3\times10^{8}$), earnings
below $3$ and returns in $(1,2)$. The largest numerator before division is then below $304\times10^{14}$, and the
weighted sums are below $304\times10^{6}\times11{,}520$, both far inside the signed 64-bit range. The
label indices are checked to stay in the grid.


\begin{thebibliography}{99}\small

\bibitem{ahn2018} Ahn, S., Kaplan, G., Moll, B., Winberry, T. and Wolf, C. (2018). When inequality matters for
macro and macro matters for inequality. \emph{NBER Macroeconomics Annual} 32, 1--75.
\href{https://doi.org/10.1086/696046}{doi:10.1086/696046}.

\bibitem{algan2010} Algan, Y., Allais, O. and Den Haan, W. J. (2010). Solving the incomplete markets model with
aggregate uncertainty using parameterized cross-sectional distributions. \emph{Journal of Economic Dynamics
and Control} 34(1), 59--68. \href{https://doi.org/10.1016/j.jedc.2009.03.010}{doi:10.1016/j.jedc.2009.03.010}.

\bibitem{atashbar2026} Atashbar, T. (2026). Wealth dispersion and aggregate saving in two- and three-period
{Krusell-Smith} economies: certified examples. Version 1.0, December 2026. Preprint, not yet peer reviewed.
\url{https://github.com/tatashbar/krusell-smith-finite-horizon-certified-examples}.
\href{https://doi.org/10.5281/zenodo.24792950}{doi:10.5281/zenodo.24792950}.

\bibitem{auclert2021} Auclert, A., Bard\'oczy, B., Rognlie, M. and Straub, L. (2021). Using the sequence-space
{Jacobian} to solve and estimate heterogeneous-agent models. \emph{Econometrica} 89(5), 2375--2408.
\href{https://doi.org/10.3982/ECTA17434}{doi:10.3982/ECTA17434}.

\bibitem{bhandari2021} Bhandari, A., Evans, D., Golosov, M. and Sargent, T. J. (2021). Inequality, business
cycles, and monetary-fiscal policy. \emph{Econometrica} 89(6), 2559--2599.
\href{https://doi.org/10.3982/ECTA16414}{doi:10.3982/ECTA16414}.

\bibitem{boppart2018} Boppart, T., Krusell, P. and Mitman, K. (2018). Exploiting {MIT} shocks in
heterogeneous-agent economies: the impulse response as a numerical derivative. \emph{Journal of Economic
Dynamics and Control} 89, 68--92. \href{https://doi.org/10.1016/j.jedc.2018.01.002}{doi:10.1016/j.jedc.2018.01.002}.

\bibitem{brumm2017} Brumm, J., Kryczka, D. and Kubler, F. (2017). Recursive equilibria in dynamic economies
with stochastic production. \emph{Econometrica} 85(5), 1467--1499.
\href{https://doi.org/10.3982/ECTA13047}{doi:10.3982/ECTA13047}.

\bibitem{cao2020} Cao, D. (2020). Recursive equilibrium in {Krusell} and {Smith} (1998). \emph{Journal of
Economic Theory} 186, 104978. \href{https://doi.org/10.1016/j.jet.2019.104978}{doi:10.1016/j.jet.2019.104978}.

\bibitem{carroll2000} Carroll, C. D. (2000). Requiem for the representative consumer? {Aggregate} implications
of microeconomic consumption behavior. \emph{American Economic Review} 90(2), 110--115.
\href{https://doi.org/10.1257/aer.90.2.110}{doi:10.1257/aer.90.2.110}.

\bibitem{chipeniuk2014} Chipeniuk, K., Katz, N. H. and Walker, T. (2014). Approximate aggregation in the
neoclassical growth model with ideosyncratic shocks. Preprint.
\href{https://arxiv.org/abs/1404.4665v1}{arXiv:1404.4665v1}.

\bibitem{cozzi2015} Cozzi, M. (2015). The {Krusell-Smith} algorithm: are self-fulfilling equilibria likely?
\emph{Computational Economics} 46(4), 653--670.
\href{https://doi.org/10.1007/s10614-014-9470-7}{doi:10.1007/s10614-014-9470-7}.

\bibitem{denhaan2010a} Den Haan, W. J. (2010a). Assessing the accuracy of the aggregate law of motion in
models with heterogeneous agents. \emph{Journal of Economic Dynamics and Control} 34(1), 79--99.
\href{https://doi.org/10.1016/j.jedc.2008.12.009}{doi:10.1016/j.jedc.2008.12.009}.

\bibitem{denhaan2010b} Den Haan, W. J. (2010b). Comparison of solutions to the incomplete markets model with
aggregate uncertainty. \emph{Journal of Economic Dynamics and Control} 34(1), 4--27.
\href{https://doi.org/10.1016/j.jedc.2008.12.010}{doi:10.1016/j.jedc.2008.12.010}.

\bibitem{denhaan2010c} Den Haan, W. J., Judd, K. L. and Juillard, M. (2010). Computational suite of models
with heterogeneous agents: incomplete markets and aggregate uncertainty. \emph{Journal of Economic Dynamics
and Control} 34(1), 1--3. \href{https://doi.org/10.1016/j.jedc.2009.07.001}{doi:10.1016/j.jedc.2009.07.001}.

\bibitem{denhaan2010d} Den Haan, W. J. and Rendahl, P. (2010). Solving the incomplete markets model with
aggregate uncertainty using explicit aggregation. \emph{Journal of Economic Dynamics and Control} 34(1),
69--78. \href{https://doi.org/10.1016/j.jedc.2008.12.008}{doi:10.1016/j.jedc.2008.12.008}.

\bibitem{feng2014} Feng, Z., Miao, J., Peralta-Alva, A. and Santos, M. S. (2014). Numerical simulation of
nonoptimal dynamic equilibrium models. \emph{International Economic Review} 55(1), 83--110.
\href{https://doi.org/10.1111/iere.12042}{doi:10.1111/iere.12042}.

\bibitem{krusell1998} Krusell, P. and Smith, A. A., Jr. (1998). Income and wealth heterogeneity in the
macroeconomy. \emph{Journal of Political Economy} 106(5), 867--896.
\href{https://doi.org/10.1086/250034}{doi:10.1086/250034}.

\bibitem{krusell2006} Krusell, P. and Smith, A. A., Jr. (2006). Quantitative macroeconomic models with
heterogeneous agents. In \emph{Advances in Economics and Econometrics: Theory and Applications, Ninth World
Congress}, Vol.~1, Cambridge University Press, 298--340.
\href{https://doi.org/10.1017/CBO9781139052269.010}{doi:10.1017/CBO9781139052269.010}.

\bibitem{kubler2002} Kubler, F. and Schmedders, K. (2002). Recursive equilibria in economies with incomplete
markets. \emph{Macroeconomic Dynamics} 6(2), 284--306.
\href{https://doi.org/10.1017/S136510050203105X}{doi:10.1017/S136510050203105X}.

\bibitem{kubler2005} Kubler, F. and Schmedders, K. (2005). Approximate versus exact equilibria in dynamic
economies. \emph{Econometrica} 73(4), 1205--1235.
\href{https://doi.org/10.1111/j.1468-0262.2005.00614.x}{doi:10.1111/j.1468-0262.2005.00614.x}.

\bibitem{lyasoff2026} Lyasoff, A. (2026). The time-interlaced self-consistent master system of
heterogeneous-agent models. Preprint, version 12 of 13 December 2026 (first version 2023).
\href{https://arxiv.org/abs/2303.12567v12}{arXiv:2303.12567v12}.

\bibitem{maliar2010} Maliar, L., Maliar, S. and Valli, F. (2010). Solving the incomplete markets model with
aggregate uncertainty using the {Krusell-Smith} algorithm. \emph{Journal of Economic Dynamics and Control}
34(1), 42--49. \href{https://doi.org/10.1016/j.jedc.2009.03.009}{doi:10.1016/j.jedc.2009.03.009}.

\bibitem{miao2006} Miao, J. (2006). Competitive equilibria of economies with a continuum of consumers and
aggregate shocks. \emph{Journal of Economic Theory} 128(1), 274--298.
\href{https://doi.org/10.1016/j.jet.2005.01.005}{doi:10.1016/j.jet.2005.01.005}.

\bibitem{peralta2010} Peralta-Alva, A. and Santos, M. S. (2010). Problems in the numerical simulation of models
with heterogeneous agents and economic distortions. \emph{Journal of the European Economic Association}
8(2--3), 617--625. \href{https://doi.org/10.1111/j.1542-4774.2010.tb00531.x}{doi:10.1111/j.1542-4774.2010.tb00531.x}.

\bibitem{prohl2018a} Pr\"ohl, E. (2018a). Existence and uniqueness of recursive equilibria with aggregate and
idiosyncratic risk. Working paper, University of Amsterdam, version of 20 September 2018.
\href{https://doi.org/10.2139/ssrn.3250651}{doi:10.2139/ssrn.3250651}.

\bibitem{prohl2018b} Pr\"ohl, E. (2018b). Approximating equilibria with ex-post heterogeneity and aggregate
risk. Working paper, University of Amsterdam, version of 10 October 2018.
\href{https://doi.org/10.2139/ssrn.2620937}{doi:10.2139/ssrn.2620937}.

\bibitem{reiter2010} Reiter, M. (2010). Solving the incomplete markets model with aggregate uncertainty by
backward induction. \emph{Journal of Economic Dynamics and Control} 34(1), 28--35.
\href{https://doi.org/10.1016/j.jedc.2008.11.009}{doi:10.1016/j.jedc.2008.11.009}.

\bibitem{santos2000} Santos, M. S. (2000). Accuracy of numerical solutions using the {Euler} equation
residuals. \emph{Econometrica} 68(6), 1377--1402.
\href{https://doi.org/10.1111/1468-0262.00165}{doi:10.1111/1468-0262.00165}.

\bibitem{santos2005} Santos, M. S. and Peralta-Alva, A. (2005). Accuracy of simulations for stochastic dynamic
models. \emph{Econometrica} 73(6), 1939--1976.
\href{https://doi.org/10.1111/j.1468-0262.2005.00642.x}{doi:10.1111/j.1468-0262.2005.00642.x}.

\bibitem{walsh2025} Walsh, K. J. and Young, E. R. (2025). Equilibrium multiplicity in {Aiyagari} and
{Krusell-Smith}. Working paper, version of 19 November 2025; first issued as Federal Reserve Bank of Cleveland
Working Paper 24-13. \href{https://doi.org/10.26509/frbc-wp-202413}{doi:10.26509/frbc-wp-202413}.

\bibitem{young2005} Young, E. R. (2005). Approximate aggregation. Paper presented at Computing in Economics and
Finance 2005, Society for Computational Economics, No.~141.
\url{https://ideas.repec.org/p/sce/scecf5/141.html}.

\bibitem{young2010} Young, E. R. (2010). Solving the incomplete markets model with aggregate uncertainty using
the {Krusell-Smith} algorithm and non-stochastic simulations. \emph{Journal of Economic Dynamics and Control}
34(1), 36--41. \href{https://doi.org/10.1016/j.jedc.2008.11.010}{doi:10.1016/j.jedc.2008.11.010}.

\end{thebibliography}
\end{document}